\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amsthm,amssymb,mathtools,bm}
\usepackage[margin=1.05in]{geometry}
\usepackage{microtype}
\usepackage{booktabs,array,enumitem}
\usepackage{xcolor,tikz}
\usetikzlibrary{arrows.meta,calc,positioning,decorations.pathreplacing,patterns}
\usepackage[font=small,labelfont=bf,labelsep=period]{caption}
\usepackage{fancyhdr,needspace}
\definecolor{paperlink}{RGB}{0,0,114}
\definecolor{lowerline}{RGB}{23,73,125}
\definecolor{upperline}{RGB}{169,68,31}
\definecolor{guide}{RGB}{100,106,115}
\definecolor{saving}{RGB}{0,104,89}
\definecolor{window}{RGB}{214,231,236}
\tikzset{flow/.style={-{Stealth[length=2.1mm]},line width=.73pt},
 pathA/.style={draw=lowerline,line width=1.25pt,line join=round},
 pathB/.style={draw=upperline,line width=1.25pt,line join=round,dash pattern=on 5pt off 1.8pt},
 trace/.style={draw=guide,densely dashed},markpoint/.style={fill=black,circle,inner sep=1.25pt}}
\usepackage[hypertexnames=false]{hyperref}
\hypersetup{colorlinks=true,linktoc=all,linkcolor=paperlink,citecolor=paperlink,
 urlcolor=paperlink,pdfstartview=FitH,bookmarksopen=true,bookmarksopenlevel=0,
 pdftitle={Fluctuations and curvature in planar first-passage percolation},
 pdfsubject={Passage times, geodesics and regularity of the limit shape on the square lattice.}}
\usepackage{bookmark}
\setlist[itemize]{leftmargin=2em,itemsep=.25em,topsep=.35em}
\setlist[enumerate]{leftmargin=2.25em,itemsep=.25em,topsep=.35em}
\newtheorem{maintheorem}{Theorem}

\newtheorem{proposition}{Proposition}[section]
\newtheorem{lemma}[proposition]{Lemma}
\newtheorem{corollary}[proposition]{Corollary}
\newtheorem{theorem}[proposition]{Theorem}
\theoremstyle{definition}
\newtheorem{definition}[proposition]{Definition}
\theoremstyle{remark}

\numberwithin{equation}{section}
\allowdisplaybreaks[1]
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\one}{\mathbf 1}
\newcommand{\diff}{\mathop{}\!\mathrm d}
\newcommand{\Tmin}{\tau_*}
\newcommand{\mv}{\mu_\perp}
\newcommand{\mx}[1]{|#1|_\infty}
\newcommand{\nearest}[1]{\lfloor #1\rceil}
\newcommand{\Rbar}{\overline R}
\newcommand{\dd}{\mathfrak d}
\newcommand{\Bw}{\mathcal B}
\newcommand{\cts}{\mathsf C}
\newcommand{\COST}{\mathsf D}
\newcommand{\step}[1]{\smallskip\noindent\emph{#1.}\enspace}
\makeatletter
\renewcommand*\l@section{\@dottedtocline{1}{0pt}{2.25em}}
\makeatother
\makeatletter
\renewcommand*\l@part[2]{\par\addvspace{.7em}\noindent\textbf{#1}\par\nobreak\smallskip}
\makeatother
\newcommand{\contentsgroup}[1]{%
  \par\Needspace{8\baselineskip}\addvspace{2.2ex}%
  \refstepcounter{part}\addcontentsline{toc}{part}{\thepart\texorpdfstring{\enspace}{ }#1}%
  \noindent{\color{lowerline}\large\bfseries \thepart\enspace #1\par}\nobreak
  \vspace{.5ex}\hrule height .35pt\nobreak
}
\DeclareMathOperator{\Cov}{Cov}
\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\Lip}{Lip}
\DeclareMathOperator{\diam}{diam}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\sign}{sgn}
\DeclareMathOperator{\clip}{clip}
\DeclareMathOperator{\epi}{epi}
\date{}
\begin{document}
\markboth{Fluctuations and curvature in planar first-passage percolation}{}

\thispagestyle{plain}
\begin{center}
  {\LARGE Fluctuations and curvature in planar first-passage percolation\par}
\end{center}
\bigskip
\begin{abstract}
We study first-passage percolation on the square lattice with independent, identically distributed edge weights which have a finite exponential moment. We prove that at distance $n$ the variance is of order $n^{2/3}$ in every direction, with a stretched exponential tail for fluctuations on the scale $n^{1/3}$. We also prove that the boundary of the limit shape is uniformly convex and $C^{2,\gamma}$. 
\end{abstract}

\section{Introduction}\label{intro}

Give the unoriented nearest-neighbor edges of~$\Z^2$ independent, identically distributed nonnegative weights~$\tau_e$ of law~$\nu$. Write~$T(x,y)$ for the infimum of the sums of the weights along paths from~$x$ to~$y$. Subadditivity gives the time constant~\cite{HW}
\begin{equation*}
 \mu(z)=\lim_{k\to\infty}\frac{\E[T(0,kz)]}{k}\qquad(z\in\Z^2)\,.
\end{equation*}
Extend~$\mu$ to~$\R^2$ by homogeneity and continuity. Its unit ball is the \emph{limit shape}. For the shape theorem see Richardson~\cite{Rich} and Cox and Durrett~\cite{CD}.

Let~$\Tmin=\inf\supp\nu$. Write~$p_c=1/2$ and~$\vec p_c$ for the critical probabilities of ordinary and oriented bond percolation on~$\Z^2$, respectively. For the value of~$p_c$ see~\cite{H,K80}. The oriented steps are the two coordinate vectors~$e_1,e_2$. We assume
\begin{equation}\label{U}\tag{U}
 \E[\exp(b\tau_e)]<\infty\ \text{for some }b>0\,,
 \qquad
 \begin{cases}
  \nu(\{0\})<p_c &\text{if }\Tmin=0\,,\\
  \nu(\{\Tmin\})<\vec p_c &\text{if }\Tmin>0\,.
 \end{cases}
\end{equation}
The condition on the atom at~$\Tmin$ is \emph{usefulness} in the terminology of van den Berg and Kesten~\cite[Definition~2.8]{BK93}. We write~$|z|$ for the Euclidean norm and~$\asymp$ for two inequalities up to positive constant factors.

\begin{maintheorem}[Fluctuations and curvature]\label{th:main}
Assume~\eqref{U}. Uniformly for~$z\in\Z^2\setminus\{0\}$,
\begin{equation}\label{main:size}
 \Var[T(0,z)]\asymp |z|^{2/3}\,,\qquad \E[T(0,z)]-\mu(z)\asymp |z|^{1/3}\,.
\end{equation}
For every~$v\ge1$,
\begin{equation}\label{main:tail}
 \PP\big(|T(0,z)-\mu(z)|>C v^2 |z|^{1/3}\big)\le\exp(-v)\,.
\end{equation}
The boundary of the limit shape is uniformly convex and~$C^{2,\gamma}$ for some~$\gamma>0$.
\end{maintheorem}

The results in this paper, and the paper itself, were generated by Astra 6.3 in perpetual mode, working during an approximately 18-hour interval on December 12-13, 2026, prompted by Scott Armstrong. There was no human input in the mathematical ideas. A complete formalization of the results here in the Lean 4 proof assistant are available in the repository:
\begin{center}
\url{https://github.com/scottnarmstrong/FPP-fluctuations}\,.
\end{center}
There one can find a proof, also written by Astra 6.3, of the convergence of the fluctuations to the KPZ directed landscape, see:
\begin{center}
\url{
https://github.com/scottnarmstrong/FPP-fluctuations/blob/main/research/archive/20261214T084954Z/landscape.pdf
}
\,.
\end{center}
\clearpage
\thispagestyle{plain}
\tableofcontents
\clearpage
\markboth{1\enspace Introduction}{}

\subsection{The shape and the size of the fluctuations}

Why should the exponent governing a random distance say anything about the smoothness of a deterministic curve? Put~$g(t)=\mu(1,t)$ for~$t\in\R$. Consider three destinations on the same vertical line. Start with~$(n,nt)$ and move the endpoint up or down by~$w$. The average increase in the time constant is
\begin{equation}\label{intro:second}
 n\dd_t(w/n)\,,\qquad \dd_t(u)=\tfrac12\big(g(t+u)+g(t-u)\big)-g(t)\,.
\end{equation}
The average removes the linear cost of changing direction. The remaining quantity is nonnegative by convexity. It makes sense even on a flat segment or at a corner (Figure~\ref{fig:chord}).

\begin{figure}[htb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
 \begin{scope}
  \draw[thin,guide] (0,-.36)--(0,2.77) (4.38,-.36)--(4.38,2.77);
  \fill[window!70] (0,1)--(4.38,2.49)--(4.38,-.03)--cycle;
  \draw[pathA] (4.38,2.49)--(0,1)--(4.38,-.03);
  \draw[pathB] (0,1)--(4.38,1.23);
  \node[markpoint] at (0,1) {};
  \node[left] at (0,1) {$0$};
  \foreach \y/\textlabel in {2.49/{nt+w},1.23/{nt},-.03/{nt-w}}{
    \node[markpoint] at (4.38,\y) {};
    \node[right] at (4.46,\y) {$\textlabel$};}
  \draw[guide,thin,<->,>=Stealth] (0,-.57)--(4.38,-.57);
  \node[fill=white,inner sep=2pt] at (2.19,-.57) {$n$};
 \end{scope}
 \begin{scope}[xshift=9.75cm]
  \draw[guide,thin] (-2.72,-.3)--(2.72,-.3);
  \foreach \x/\y/\slope in {-2.15/1.26/{t-u},0/.2/t,2.15/2.5/{t+u}}{
    \draw[trace] (\x,-.3)--(\x,\y);
    \node[below] at (\x,-.3) {$\slope$};}
  \draw[pathA] (-2.15,1.26) .. controls (-.71667,-.56667) and (.71667,-.15333) .. (2.15,2.5);
  \draw[pathB] (-2.15,1.26)--(2.15,2.5);
  \foreach \x/\y in {-2.15/1.26,2.15/2.5,0/1.88,0/.2}
    \node[markpoint] at (\x,\y) {};
  \draw[saving,thick,<->,>=Stealth] (0,.28)--(0,1.8);
  \node[left,saving] at (-.03,1.01) {$\dd_t(u)$};
  \node[right,lowerline] at (1.60,1.28) {$g$};
 \end{scope}
\end{tikzpicture}
\caption{The outer chords have slopes~$t\pm u$, where~$u=w/n$. Their mean cost divided by~$n$ is the height of the dashed secant at~$t$. The middle chord costs~$ng(t)$, giving the vertical difference~$\dd_t(u)$.}\label{fig:chord}
\end{figure}

To compare~\eqref{intro:second} with a random change in cost, cross a strip of length~$n$ from height~$i$ on the left face to any site on the right. Credit the path~$q$ per unit of net height gained. Write~$F_{n,q}(i)$ for the minimum cost. Theorem~\ref{c:stat} shows that moving the start by~$w$ changes this minimum by at most~$C\sqrt w$ in~$L^2$. The constant is independent of~$n$ when the tilt~$q$ stays in a compact subinterval of~$(-\mu(e_2),\mu(e_2))$.

Balancing the two changes suggests a cost scale~$Q=R(n,t)$ and a transverse scale~$W$ given by
\begin{equation}\label{intro:units}
 n\dd_t(W/n)=Q\,,\qquad W=Q^2\,.
\end{equation}
Write~$\nearest{v}=\lfloor v+1/2\rfloor$ and~$T_{n,t}=T(0,(n,\nearest{nt}))$. Our first main step is Theorem~\ref{w:natural}. Without assuming any curvature, we obtain
\begin{equation*}
 \Var[T_{n,t}]\asymp R(n,t)^2\qquad (n\ge1,\ |t|\le1)\,.
\end{equation*}
Thus if~$\dd_t(u)$ is of order~$u^p$ near zero, the variance has exponent~$2(p-1)/(2p-1)$. For~$p=2$ this gives~$2/3$. The second main step is to prove quadratic behavior at \emph{every} slope. We return to the same strip experiment and measure the effect of separating two groups of starts to leading order.

\paragraph{Scope.}
The atom condition matters even for bounded, strictly positive weights. Let~$\nu$ give probability~$p\in(\vec p_c,1)$ to one and~$1-p$ to two. The limit shape then has a flat edge~\cite{Mar}. See also the earlier example of Durrett and Liggett~\cite{DL} in Richardson's model. The variance in the diagonal direction stays bounded~\cite[p.~980, Case~2]{NP}, as recalled by Zhang~\cite[(1.11)]{zhang}. Under~\eqref{U}, an atom at a positive minimum can still have mass greater than~$1/2$. In particular the proof must allow arbitrarily long paths made entirely of minimum-weight edges. We use Jacquet's pattern theorem~\cite{J} to find edges that can be lowered on paths of small cost.

\paragraph{Related work.}
For the prediction of one-third fluctuations and its relation to exactly solvable models, see Auffinger, Damron and Hanson~\cite[Chapters~3--4]{ADH}. Under~\eqref{U}, Newman and Piza~\cite[Theorem~2]{NP} give the variance lower bound~$c\log n$. The upper bound~$Cn/\log n$ was proved for two equiprobable positive weights by Benjamini, Kalai and Schramm~\cite{BKS}, extended to nearly gamma laws with an exponential moment by Bena\"im and Rossignol~\cite{BR} and to the generality needed here by Damron, Hanson and Sosoe~\cite{DHS}.

Chatterjee~\cite{Ch} and Auffinger and Damron~\cite{AD} prove the KPZ relation under hypotheses on the fluctuation and wandering exponents~$\chi,\xi$. Combining the directional relation~$\chi=p\xi-(p-1)$ discussed in~\cite[Section~3]{AD} with~$\xi=2\chi$ suggested by~\eqref{intro:units} gives the variance exponent~$2\chi=2(p-1)/(2p-1)$. Our argument works with second differences at finite scales.

For rotationally invariant planar models, Basu, Sidoravicius and Sly~\cite{BSS} relate concentration, wandering and the error in the mean. Their second paper~\cite{BSS2} treats a power improvement on linear variance for a class of Riemannian models. Armstrong and Bou-Rabee~\cite{ABI,AB} give a power improvement in dimensions~$d\ge2$ under rotational invariance and on the lattice at directions admitting a nondegenerate quadratic expansion with error~$O(|h|^{2+\delta})$. Their use of independent strips is a starting point for our proof.

OpenAI~\cite[Theorems~1.1--1.2]{OAI} obtained strict convexity for exponential weights and differentiability for Gamma weights. Armstrong and Bou-Rabee~\cite[Theorems~C and~D]{ABG} extend these conclusions to laws whose mass at the minimum is less than~$1/2$, under weaker moment hypotheses than ours. We derive the shape estimates used here directly from~\eqref{U}.

Two identities suggested comparing starting points one step farther apart. Rassoul-Agha, Shen, Zhang and Zheng~\cite[Corollary~1.3]{RSZZ} express the derivative of the free-energy covariance for the O'Connell--Yor polymer with zero terminal data in terms of a meeting probability. For the directed landscape with flat data, Ruixuan Zhang~\cite[Theorem~1.1]{RZ} identifies the negative derivative of the height covariance with the meeting probability at every positive separation. Gu, Quastel and Xian~\cite[Theorem~2.1]{GQX} give the integrated identity. See also the earlier integration by parts of Gu and Quastel~\cite{GQ} for KPZ. We use a finite difference of the expected minimum over two families of paths in Sections~\ref{contacts} and~\ref{h:sec}.

\subsection{Outline of the proof}

Sections~\ref{contacts}--\ref{q:natural} identify the fluctuation scale in terms of the shape. Sections~\ref{d:sec}--\ref{x:sec} determine the shape through the response formula of Theorem~\ref{h:response}. Section~\ref{j:sec} deduces Theorem~\ref{th:main} from this formula. Its proof in Sections~\ref{i:sec}--\ref{x:sec} uses the variable scales in~\eqref{intro:units} throughout.

\paragraph{Moving the starting points.}
Start two paths at different heights, delaying the second by an amount~$c$. If their optimal costs without delay are~$u_1,u_2$, the winning cost is~$\min(u_1,u_2+c)$. Its graph has a single bend at~$c=u_1-u_2$. Integrating in~$c$ records the square of this difference, as in~\eqref{c:int}. Thus to prove the second moment bound it suffices to control the integrated change when one start moves by one lattice step.

Grow the two sets of reachable sites in order of arrival. Translate the weights discovered by the first growth as its start moves. This coupling preserves independence. It can cost extra where the two growths compete near an optimal path. We call such places contacts. Sections~\ref{contacts}--\ref{redraw} bound their expected number integrated over the delay. The proof makes a fast crossing near a contact. If competition persists far beyond it, two disjoint paths must both have made large savings. This is much less likely than making one fast crossing.

\paragraph{An upper bound that applies before differentiability.}
Suppose the fluctuations were much larger than the unit~$Q$ of~\eqref{intro:units}. At the larger cost scale the corresponding transverse width is small compared with the square of that scale. Moving the starts now has negligible integrated cost in rescaled units. We put a convex penalty around a chosen point on each face. Comparing translations from both ends shows that the limiting minimum is unchanged when both penalty centers move together, in the \emph{same} environment. Far enough apart, two such experiments use independent weights with high probability. The limiting minimum must therefore be deterministic. Sections~\ref{u:scales}--\ref{u:pen} turn this observation into an upper bound, initially with a supremum over shorter lengths. At a corner the bound confines paths so tightly that the variance contributed by the edges in this narrow region contradicts the bound itself (Section~\ref{u:smooth}).

\paragraph{A lower bound and strict convexity.}
When we move two starts apart, fresh weights become available between them. Near a change of winner they can yield a strict saving. This rules out excessive concentration of crossing costs over a whole interval of slopes. If the time constant were nearly affine there, joining paths at the two extreme slopes would give just such concentration.

We use this argument twice. The first contact estimate (Theorem~\ref{c:main}) gives a weak form of strict convexity by Sections~\ref{s:orient}--\ref{f:flat}. This improves the contact estimate itself (Proposition~\ref{f:allC}). We can now separate the starts by a fixed distance and obtain a power bound on flatness (Theorem~\ref{f:shape}). Finally, Sections~\ref{w:intrinsic}--\ref{q:natural} show that the passage time beats the time constant by a multiple of~$Q$ with positive probability. This removes the supremum over shorter lengths and gives~\eqref{w:eqv}.

\paragraph{Geometry of nearly optimal paths.}
Sections~\ref{d:sec}--\ref{g:profiles} control changes of scale, costs of detours and the motion of a path near one end. Sections~\ref{k:many} and~\ref{a:sec} bound the number of disjoint cheap crossings and the probability of a near tie between separated paths. These bounds will force intersections when we exchange parts of two environments.

\paragraph{Measuring the change to leading order.}
Give arbitrary starting prices to two ordered groups~$A,B$ on the first face of a long strip. Let~$U_A,U_B$ be their minimum costs, including the prices. Write~$V_0(c)=\E[\min(U_A,U_B+c)]$, and~$V_d(c)$ for the same expectation after moving the lower group down by~$d$. In the layered strip and parameter range of Section~\ref{h:sec}, with~$n=k^{20}$, Theorem~\ref{h:response} gives for bounded Lipschitz tests~$\phi$
\begin{equation*}
 \frac1d\int_\R \phi(c/Q)\big(V_0(c)-V_d(c)\big)\,\diff c
 =\Gamma_{n,t}\E[\phi((U_A-U_B)/Q)]+O_\phi(n^{-\theta})\,.
\end{equation*}
The coefficient is common to all prices and a range of terminal tilts. The law of~$U_A-U_B$ on the right is the negative second derivative of~$V_0$ in the delay. Adding a centered Gaussian of variance~$2d\max(0,\Gamma_{n,t})$ to one group's prices therefore has the same leading effect on the expected minimum. Iterating replaces the spacings between consecutive starts by independent Brownian increments (Proposition~\ref{h:gauss}).

\paragraph{Why the shape becomes smooth.}
Join a length~$n$ strip to a much longer one. The second strip supplies the prices on the joining column. The comparison just described lets us use Brownian prices when computing the expected minimum. Changing the terminal tilt now shifts a Gaussian coordinate. This gives a smooth approximation to the concave function~$\psi(p)=\inf_t(g(t)-pt)$ after rescaling, with the magnitude of the second derivative bounded above and away from zero. Even though the approximations depend on~$n$, one approximation controls two successive scales. The resulting errors in the ratio of second differences are summable. We obtain uniform convexity and H\"older continuity of the curvature in Section~\ref{j:sec}, completing the deduction of Theorem~\ref{th:main}.

\paragraph{Why the coefficient is common.}
Move the displacement through the strip one layer at a time. This writes the left side as a sum of signed contributions near places where the families approach. For the right side, follow the two optimizers until they first agree at a layer boundary and record a unit contribution there.

Now take a second, independent experiment. An exchange that preserves exterior prices up to additive constants interchanges the signed and unit contributions. This gives the cancellation in~\eqref{i:exchange}. To match the prices exactly we bring paths close, force an intersection in unchanged layers and interchange their remaining pieces there. The radius is chosen from the weights. Section~\ref{x:sec} arranges that a second exchange selects the same radius and restores both samples.

\begin{table}[ht]
\centering
\small
\renewcommand{\arraystretch}{1.13}
\begin{tabular*}{\linewidth}{@{}l@{\extracolsep{\fill}}lr@{}}
 \toprule
 \textbf{Notation} & \textbf{Meaning} & \textbf{Definition}\\
 \midrule
 $g(t),\dd_t(u)$ & Time constant~$\mu(1,t)$ and its second difference & \eqref{intro:second}\\
 $D_N(i,j), F_{N,q}(i)$ & Strip distance and minimum with a terminal tilt & \eqref{b:D}, \eqref{c:flat}\\
 $R(s,t),\Rbar(s,t)$ & Cost scale and its majorant & \eqref{u:R}\\
 $\zeta,\ell_t$ & Gradient of~$\mu$ and supporting form at~$(1,t)$ & \eqref{u:gradmu}\\
 $P(v),p$ & Transverse coordinate~$v_2-tv_1$ and slope~$g'(t)$ & \eqref{d:tangent}\\
 $Q_s,W_s,u_s$ & Cost, transverse and angular scales at length~$s$ & \eqref{d:units}\\
 $A(\pi),K(l,y)$ & Cost and norm after subtracting the support & \eqref{d:red}, \eqref{g:shape}\\
 $\psi(p),t_p$ & Minimum of~$g(t)-pt$ and its location & \eqref{g:dual}\\
 $n,L,N,d$ & Reference length, layer length, strip length, shift & \eqref{h:sizes}, \eqref{h:long}\\
 $U_A,U_B,\Delta$ & Two priced minima and their difference & \eqref{h:U}\\
 $\mathcal R,\Gamma_{n,t}$ & Response and its coefficient & \eqref{h:resp}, \eqref{R}\\
 $X_o,Y_o$ & Signed contribution and first agreement at a cut & \eqref{i:X}, \eqref{i:Y}\\
 $\mathfrak m$ & Weighted measure on pairs of sites and samples & \eqref{x:measure}\\
 \bottomrule
\end{tabular*}
\end{table}

\section{Passage times and crossings}\label{basics}

Throughout the paper we assume~\eqref{U}. Positive constants~$c,C$ may change at each occurrence and are uniform in translations and the indicated directions. We use numbered constants locally, in particular~$c_1,c_2,\ldots$ when~$c$ denotes a delay. An event holds with overwhelming probability at length~$n$ if its complement has probability~$O_D(n^{-D})$ for each~$D>0$.

A path is simple. A walk can repeat edges and pays for each traversal. Write~$\#\pi,T(\pi)$ for length and cost. By Kesten's length bound~\cite[Proposition~5.8]{K86},
\begin{equation}\label{b:length}
 \PP(\exists\text{ path }\pi\text{ from }0,\ \#\pi\ge r,\ T(\pi)\le c r)\le C\exp(-cr)\,.
\end{equation}
For a prescribed path the exponential moment gives
\begin{equation}\label{b:pres}
 \PP(T(\pi)>C\#\pi+u)\le C\exp(-c(\#\pi+u))\quad(u\ge0)\,.
\end{equation}
Thus almost surely there are only finitely many paths of bounded cost from each site. A path of minimum cost, called a geodesic, exists in any connected subgraph. Subadditivity of~$a(z)=\E[T(0,z)]$, the bound~$a(z)\le|z|_1\E[\tau_e]$ and~\eqref{b:length} give the norm~$\mu$ in Section~\ref{intro}, with~$c|z|\le\mu(z)\le a(z)$ and all the symmetries of the square.

We recall two standard estimates. For concentration at the square-root scale see Kesten~\cite{K93} and Talagrand~\cite[Section~8]{Tal}. For the entropy proof see Damron, Hanson and Sosoe~\cite[Corollary~A.5]{DHSc} and, for the lower tail, Damron and Kubota~\cite[Theorem~2.1]{DK}. We use the argument of~\cite[Section~3.4.2]{ADH} with a cutoff on the length of the path. For the error in the mean see Damron and Kubota~\cite[Proposition~1.1]{DK}, who sharpen Alexander's estimate~\cite{Ale}, and Tessera~\cite[Theorem~1.3]{Tes}.

\begin{proposition}\label{b:ordinary}
For~$z\ne0$, $n=|z|$ and~$u\ge1$,
\begin{align}
 \PP\big(|T(0,z)-a(z)|>C(\sqrt{nu}+u)\big)&\le \exp(-u)\,,\label{b:tail}\\
 0\le a(z)-\mu(z)&\le C\sqrt{n\log(2+n)}\,.\label{b:mean}
\end{align}
\end{proposition}

\begin{proof}
Restrict to paths with at most~$C_0 n$ edges and denote the minimum by~$Y$. Write~$Y'$ for its version with just~$\tau_e$ independently replaced by~$\tau'_e$. For~$Z=\exp(\lambda Y)$ use entropy tensorization, Jensen's inequality in each coordinate and exchangeability to get
\begin{align*}
 \E[Z\log Z]-\E[Z]\log\E[Z]
 &\le\sum_e\E[\one_{\{Y'>Y\}}(\exp(\lambda Y')-Z)\lambda(Y'-Y)]\\
 &\le \lambda^2\sum_e\E[Z\one_{\{e\in\pi\}}(\tau'_e)^2\exp(|\lambda|\tau'_e)]
 \le C n\lambda^2\E[Z]
\end{align*}
for~$|\lambda|\le b/2$. Indeed an increase requires~$e$ on the old minimizer~$\pi$ and is bounded by the independent~$\tau'_e$. Integrating the derivative of~$\lambda^{-1}\log\E[\exp(\pm\lambda Y)]$ from zero gives~$\log\E[\exp(\pm\lambda(Y-\E[Y]))]\le C n\lambda^2$. This gives~\eqref{b:tail} for~$Y$. By~\eqref{b:length} and~\eqref{b:pres} the restriction changes the answer with exponentially small probability for large~$C_0$, hence changes the mean exponentially little by Cauchy--Schwarz. This suffices for~$u\le c_1 n$, and a prescribed path suffices above that range.

For the mean use the planar fact that every continuous curve~$\eta$ from~$0$ to~$2z$ has a chord of displacement~$z$. Indeed~$\eta(t)-\eta(s)-z$ on the boundary of~$0\le s\le t\le1$ traces an arc from~$-z$ to~$z$, its negative and a point. If nonvanishing it winds an odd number of times, so it must vanish inside. This is the planar case of Burago's curve partition lemma~\cite{Bur}. For a polygonal curve one can also apply the Hobby--Rice theorem~\cite{HR} to its two coordinate derivatives. At most two cuts suffice, so one sign occupies a single interval and gives the required chord.

An interpolated geodesic to~$2z$ stays in a ball of radius~$C n$, and every pair in the ball costs at least its mean minus~$C\sqrt{n\log(2+n)}$, outside probability~$O(n^{-4})$. Cut at vertices nearest in path order to the ends of the chord. The middle displacement and the sum of the two others are both~$z+O(1)$. By subadditivity the three means sum to at least~$2a(z)-C$. Thus~$a(2z)\ge2a(z)-C\sqrt{n\log(2+n)}$. Iteration gives~\eqref{b:mean}.
\end{proof}

\subsection{Heavy edges}\label{b:heavysec}

Call an edge heavy if~$\tau_e\ge v_*$, choosing~$v_*>\Tmin$ with positive upper tail. Add one to each heavy weight, obtaining~$T^+,\mu^+$.

The two norm inequalities below express strict comparison and a strict gap above~$\Tmin|v|_1$. See van den Berg and Kesten~\cite{BK93} and Marchand~\cite{Mar}. We use the single-edge pattern in Jacquet's proof of strict comparison~\cite[Theorem~1.7 and Section~3.1.2]{J}.

\begin{lemma}\label{b:strict}
For every~$v\in\R^2$,
\begin{equation}\label{b:strictest}
 \mu^+(v)-\mu(v)\ge c|v|\,,\qquad \mu(v)-\Tmin |v|_1\ge c|v|\,.
\end{equation}
Any walk~$\pi$ from~$x$ to~$y$ has at least~$T^+(x,y)-T(\pi)$ heavy traversals.
\end{lemma}

\begin{proof}
The assertion about a walk follows by testing it in the increased weights. For the norm comparison apply Jacquet's theorem~\cite[Theorem~1.5]{J} to the \emph{increased} law, still useful. The pattern of a horizontal bond of weight at least~$v_*+1$ has positive probability and satisfies the two-face condition of~\cite[Definition~1.2]{J} with normals~$\pm e_1$. With probability at least~$1-C\exp(-c|z|)$ every new geodesic to~$z$ uses at least~$c|z|$ such bonds. Testing it in the old field gives the first comparison on passing to the limit. The second follows since an old geodesic pays at least~$\Tmin |z|_1+(v_*-\Tmin)(T^+(0,z)-T(0,z))$.
\end{proof}

\subsection{Product inequalities}\label{b:product}

We use Harris's inequality~\cite{H} for monotone events of the same kind and the van den Berg--Kesten inequality~\cite{BK}. In particular the probability of realizing upper cost bounds on edge-disjoint walks is at most the product of the individual probabilities, for deterministic classes of walks and bounds. For the general inequality on countable products see Arratia, Garibaldi and Hales~\cite[Theorem~10]{AGH}.

For strict bounds on paths with Gamma weights, OpenAI~\cite[Lemma~6.1]{OAI} rounds the independent uniforms up before applying the quantile function. To allow weak bounds in the presence of atoms we round down. For a finite list of walks evaluate the quantile function at dyadic truncations of independent uniforms, taking quantile zero equal to~$\Tmin$. Apply~\cite{BK} to the independent bits with reversed order and pass to the limit by almost sure convergence. Exhaustion and approximation from below give the general assertion, including strict bounds. For comparisons of successive pieces of a path with independent copies see Kesten~\cite[(4.13)]{K86} and Alexander~\cite[Theorem~2.3]{A93}.

\subsection{Strips}\label{b:strips}

Following the strip construction in~\cite[Section~1.1]{AB}, delete the vertical edges on both faces of~$0\le x_1\le N$, $N\ge2$ an integer, and write~$d$ for the resulting strip distance. Set
\begin{equation}\label{b:D}
 s_i=(0,i)\,,\qquad z_j=(N,j)\,,\qquad D_N(i,j)=d(s_i,z_j)\,.
\end{equation}
Consecutive strips are independent. Paths between faces touch them only at the ends since boundary vertices have degree one. A unit strip has only horizontal edges.

Near the diagonal the tilt along the face of an ordinary strip may be too large for the estimates of Section~\ref{contacts}. We also use oblique strips~$0\le l\le N$ with~$(l,j)=(x_1+\epsilon x_2,x_2)$. In these coordinates the steps are
\begin{equation}\label{b:oblique}
 \pm(1,0)\,,\qquad \pm(1,\epsilon)\,,\qquad \epsilon\in\{-1,1\}\,.
\end{equation}
In the oblique strip boundary vertices can have degree two. In either chart~$\mu$ acts on physical displacements and~$\mv$ denotes its value on the vector corresponding to a unit increase of the height. Physical~$\ell^1$ length is at most three times the coordinate maximum norm. In a rectangle of width at least two, any two vertices can be joined inside it in at most~$C$ times their coordinate distance in steps. Replace missing vertical steps by paths through an adjacent column. In the oblique strip this also works at width one.

Crossings in opposite orders on the two faces meet by planarity, extending the ends horizontally if necessary. Exchanging tails gives the Monge inequality
\begin{equation}\label{b:monge}
 D_N(i,j)+D_N(i',j')\le D_N(i,j')+D_N(i',j)
 \qquad(i<i',\ j<j')\,.
\end{equation}
This property is preserved by adding endpoint prices and by composing two such costs via minimization over an intermediate height, since the order must reverse in at least one factor.

For consistent choices minimize lexicographically, using a fresh independent field of uniform~$[1,2]$ secondary weights. Cycles cost strictly positive secondary weight and distinct simple paths with a common start have different edge sets. Thus the choice is almost surely unique and consistent on subpaths. With a fixed terminal price paths continue together once they meet. Prices are primary unless specified otherwise.

\contentsgroup{Moving the starting points}
\section{Two competing families of paths}\label{contacts}

We adapt the two-source comparison of the companion paper~\cite[Section~2]{G}. Here a path may collect a credit for its displacement, and ties and zero weights are allowed.

A path starts at~$s_i$ and chooses any point on the opposite face. It receives a credit~$q$ per unit of net height gained. We call the minimum a \emph{flat cost} because the destination is free after subtracting the linear tilt. The process
\begin{equation}\label{c:flat}
 F_{N,q}(i)=\min_j\{D_N(i,j)-q(j-i)\}
\end{equation}
is stationary in~$i$. The following estimate determines the transverse scale. We prove it at the end of this section using Theorem~\ref{c:main}.

\begin{theorem}\label{c:stat}
In either strip, for~$N\ge2$ and~$|q|\le\mv-\kappa$, $\kappa>0$,
\begin{equation}\label{c:L2}
 \E\big[(F_{N,q}(i)-F_{N,q}(j))^2\big]\le C_\kappa |i-j|\,.
\end{equation}
\end{theorem}

\subsection{Integration over the starting time}\label{c:integration}

Let~$u_1,u_2$ be the flat costs at~$i<j$. Delay the second start by~$c$. The winning time carries information about the \emph{square} of the difference, since
\begin{equation}\label{c:int}
 \int_{-M}^M\min(u_1,u_2+c)\,\diff c
 =M(u_1+u_2)-\frac{M^2}2-\frac{(u_1-u_2)^2}2
   +\frac{\big(|u_1-u_2|-M\big)_+^2}2\,.
\end{equation}
Raise the first start by one and write~$u_1'=F_{N,q}(i+1)$. By stationarity and square integrability (justified below~\eqref{c:apriori}),
\begin{multline}\label{c:onediff}
 \lim_{M\to\infty}\int_{-M}^M
 \big(\E[\min(u_1',u_2+c)]-\E[\min(u_1,u_2+c)]\big)\,\diff c\\
 =\frac12\E[(u_1-u_2)^2]-\frac12\E[(u_1'-u_2)^2]\,.
\end{multline}
We need only bound the integral from above by a constant and telescope. To compare the minima, we grow both populations in order of arrival, translating the weights discovered by the first. The expense comes from edges where the two populations compete near an optimal path.

\subsection{Offers and contacts}\label{c:def}

We now allow prices on both faces. On a finite integer interval~$I$ give each~$s_i$ two offers, $G_1(i)$ and~$G_2(i)+c$. A path pays the offer it accepts and a terminal price~$f_0(j)$ at~$z_j$. Require
\begin{equation}\label{c:lip}
 \max\{\Lip G_1,\Lip G_2,\Lip f_0\}\le\mv-\kappa\,,
 \qquad G_1-G_2\ \text{strictly increasing on }I\,.
\end{equation}
The functions are given on~$\Z$. Alternatively allow a single start for each family, with the first strictly below the second and arbitrary offers, keeping only the restriction on~$f_0$. Write~$I_1=I_2=I$ in the first case and use the respective singletons in the second. Define
\begin{align*}
 A_k(x)&=\min_{i\in I_k}\big\{G_k(i)+d(s_i,x)\big\}+c\one_{\{k=2\}}\,,&
 D(x)&=\min\{A_1(x),A_2(x)\}\,,\\
 V(x)&=\min_{j\in\Z}\{d(x,z_j)+f_0(j)\}\,,&
 U&=\min_x\{D(x)+V(x)\}\,.
\end{align*}
We call~$D(x)$ the arrival time and~$V(x)$ the remaining cost. A route is a walk with its initial and terminal costs included. Write~$u_i$ for the minimum of family~$i$ alone with the lag omitted. Thus~$U=\min(u_1,u_2+c)$.
Call~$x$ of strict type~$i$ if~$A_i(x)$ is strictly smaller. Every minimizing prefix to~$x$ has this strict type throughout, by substitution. The starts used on strict prefixes of type~$1$ lie below those of type~$2$ by~\eqref{c:lip}. Ties between families at any vertex or at the terminal minimum occur only at countably many lags per field, immaterial in lag integrals.

\begin{definition}\label{c:contact}
A contact at~$x$ with allowance~$h\ge1$ is the event
\begin{equation}\label{c:E}
 E_x(h,c)=
 \left\{D(x)+V(x)\le U+h\,,\
 \begin{array}{c}
 \text{both strict types occur within}\\
 \text{passage time }h\text{ of }x
 \end{array}\right\}\,.
\end{equation}
Call vertices of the two strict types in the closed~$d$-ball witnesses. Set
\begin{equation}\label{c:J}
 J(h)=\int_\R \sum_x\PP(E_x(h,c))\,\diff c\,,
\end{equation}
summing over the vertices of the strip.
\end{definition}
From either witness we can continue via~$x$ at total cost at most~$U+3h$ by the Lipschitz bounds on~$D,V$ in~$d$. Hence
\begin{equation}\label{c:band}
 E_x(h,c)\ \Longrightarrow\ |u_1-u_2-c|\le3h\,.
\end{equation}

\begin{theorem}[Contact estimate]\label{c:main}
Assume~\eqref{U}. There is~$a>0$ such that
\begin{equation}\label{c:bound}\tag{$\cts_a$}
 J(h)\le C\exp\left(\frac{C h}{(\log(2+h))^a}\right)
 \qquad(h\ge1)\,.
\end{equation}
The constants are uniform in the two strip conventions, the lengths and the offers above. They can depend on~$\kappa$ and the law.
\end{theorem}
Sections~\ref{rates} and~\ref{redraw} prove this estimate. In~\eqref{c:integrable} a contact at allowance~$h$ will cost a factor~$\exp(-c_1 h)$, so any subexponential bound on~$J(h)$ would suffice. The logarithmic power will matter in Section~\ref{s:orient}.

For fixed starts and strip we have the preliminary bound
\begin{equation}\label{c:apriori}
 J(h)\le C_{N,I_1,I_2}(1+h)^3\,.
\end{equation}
Indeed, from any one start, routes within~$3h$ of optimal for that start stay within radius~$C(N+h+Y)$, with~$\PP(Y>u)\le C\exp(-c_1u)$. Compare with a horizontal crossing. At transverse distance~$r\ge N$ the crossing costs at least~$(\mv-\kappa/2)r-CN$ before prices except with probability~$C\exp(-c_1 r)$ by~\eqref{b:tail}. Thus~\eqref{c:lip} bounds the terminal displacement, then~\eqref{b:length} bounds the radius, erasing loops up to each visit. This gives attainment and all cost moments, also for~$V$ from any vertex. Count the area and use~\eqref{c:band}.

\subsection{The order of contacts}\label{c:top}

\begin{lemma}\label{c:order}
In a common field, at the same lag and allowance, any two contacts~$x,y$ satisfy
\begin{equation}\label{c:plan}
 d(x,y)\le |D(x)-D(y)|+10h\,.
\end{equation}
\end{lemma}
\begin{proof}
At~$x$ take minimizing prefixes to the two witnesses and a minimizing tail from~$x$. At~$z$ on these arms, respectively,
\begin{equation*}
 D(z)\le D(x)+2h-d(x,z)\,,\qquad D(z)\ge D(x)+d(x,z)-h\,,
\end{equation*}
by optimality and~$D+V\ge U$. If~\eqref{c:plan} fails, no prefix meets the other contact's tail. Each arm from~$x$ misses the closed ball~$B_d(y,2h)$, and each arm from~$y$ misses~$B_d(x,2h)$. A prefix and tail of the same contact can meet only inside its ball. Opposite prefixes are disjoint by strictness.

Extend the starts to the left and join the two starts of each type outside the strip. Their order keeps the two joins disjoint. Join the terminal ends to the right. Stopping the arms at first entrance into their balls from outside leaves three disjoint connected sets, each adjacent to both balls and accessible from the outer face. Add an exterior vertex adjacent to all three. Contract the three sets and the two balls. The resulting~$K_{3,3}$ minor contradicts planarity (Figure~\ref{fig:arms}).
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
 \coordinate (x) at (-3.35,0);
 \coordinate (y) at (3.35,0);
 \draw[pathA] (x) .. controls (-2.5,1.04) and (-1.7,1.15) .. (0,1.15)
                    .. controls (1.7,1.15) and (2.5,1.04) .. (y);
 \draw[pathB] (x) .. controls (-2.5,-1.04) and (-1.7,-1.15) .. (0,-1.15)
                    .. controls (1.7,-1.15) and (2.5,-1.04) .. (y);
 \draw[line width=1.1pt] (x) -- (y);
 \foreach \i in {x,y}{\node[draw,circle,fill=window,minimum size=8mm,inner sep=.3mm] at (\i) {$\i$};}
 \foreach \i in {-1.15,0,1.15}{\node[markpoint,inner sep=2pt] at (0,\i) {};}
 \node[above=2pt] at (0,0) {tails};
 \node[above=2pt,lowerline] at (0,1.15) {type 1 prefixes};
 \node[below=2pt,upperline] at (0,-1.15) {type 2 prefixes};
\end{tikzpicture}
\caption{The graph after contraction, before adding the exterior vertex. The vertices~$x,y$ represent the two balls. Each black dot represents a pair of arms joined outside the strip. In any planar drawing one of the three dots is separated from the outer face.}\label{fig:arms}
\end{figure}

\subsection{Replacing an exceptional square}\label{c:regular}

Local estimates at a contact must allow for selection of the site by the paths. We pay for this by increasing~$h$. Write~$B(x,r)$ for the closed square in maximum norm~$\mx\cdot$, intersected with the strip. For small fixed~$\epsilon_*>0$ impose at large dyadic~$r$, for all~$u,v\in B(x,r)$,
\begin{equation}\label{c:coarse}
 \mu(v-u)-\epsilon_* r\le d(u,v)\le C r\,.
\end{equation}
Use prescribed paths inside the square for the upper test. Test the lower bound inside~$B(x,C_*r)$, excluding also paths from the smaller square to the outer boundary of cost below the norm diameter of the smaller square. For large~$C_*$ the failure probability is~$C\exp(-c_1 r)$ by~\eqref{b:length}--\eqref{b:tail}. Say~$x$ is regular from~$r$ if these local tests hold at all dyadic radii at least~$r$.

\begin{lemma}[Replacement]\label{c:erase}
Let~$r\ge h$ be large and dyadic. For each vertex~$x$ let~$\mathcal E_x$ depend only on edges internal to~$B(x,C_* r)$, be independent of the lag in its definition and have probability at most~$\epsilon$. Then
\begin{equation}\label{c:erasebd}
 \int_\R\sum_x\PP\big(E_x(h,c),\ x\text{ regular from }2r,\ \mathcal E_x\big)\,\diff c
 \le C\epsilon\big(r^3+J(Cr)\big)\,.
\end{equation}
The size constant~$C_*$ can be increased, changing~$C$.
\end{lemma}
\begin{proof}
We keep the weights outside the square fixed. The point is to recover both strict types after resampling. Far from the starts we find witnesses on the two old prefixes. Near the starts we use the order of the offers.

Within distance~$C_4 r$ of either singleton start or end of~$I$ use~\eqref{c:band} directly, giving~$C\epsilon r^3$. Elsewhere fix the lag. Suppose one filling realizes the event on the left. With conditional probability at least~$1/2$ a fresh filling connects all pairs in the enlarged square at cost~$\le C_5 r$, by~\eqref{b:pres}. We claim that every such filling gives~$E_x(Cr,c)$.

The old upper test at a larger radius gives the same cost bound, allowing excursions. Replacing between first and last visits therefore changes distances, $D,V,U$ by at most~$C_5 r$ each. It remains to find strict witnesses. The old ones are within~$C_6r$ by the lower tests, and first arrival at the square in either field takes until at least~$D(x)-C_5 r$ in old notation. If both strict prefixes start farther than~$M r$ away, stop them at distance~$Mr/2$. For large~$M$ these arrivals precede that first arrival by~\eqref{c:coarse}, retaining strict types and within new time~$Cr$ of~$x$.

Otherwise take~$C_4>M$ so we are in the interval case. For~$i_*$ nearest~$x_2$ in~$I$ and~$G=\min(G_1,G_2+c)$ we have~$D(x)\le G(i_*)+C_M r$. Both starts are within~$C'_M r$ of~$x$. Indeed for~$l=|i-i_*|$ each prefix costs at least~$(\mv-2\epsilon_*)l-C_M r$, while the offer saves at most~$(\mv-\kappa)l$. Take~$\epsilon_*<\kappa/20$. Hence the preference changes within~$C''_M r$ of~$i_*$. Choose~$M'\gg C''_M$, then~$C_4$ large so~$i_\pm=i_*\pm\lceil M'r\rceil$ belong to~$I$. At~$s_{i_-}$ a winning or tying second offer must travel height~$l\ge M'r/2$. Its fresh distance is at least~$(\mv-8\epsilon_*)l-C_5 r>(\mv-\kappa)l$, impossible. Similarly~$s_{i_+}$ has strict second type. Both are within new time~$Cr$.

Thus whenever the conditional probability on the left is positive it is at most~$\epsilon$ and the enlarged contact has conditional probability at least~$1/2$. Average and sum.
\end{proof}

\subsection{Moving the starting points}\label{c:move}

Let~$H_x$ be one plus the sum of weights internal to~$B(x,10)$. Theorem~\ref{c:main} implies
\begin{equation}\label{c:integrable}
 \int_\R\E\Big[\sum_x H_x\one_{E_x(H_x,c)}\Big]\,\diff c\le C\,.
\end{equation}
Indeed for large dyadic~$h$ and~$h/2<H_x\le h$ use Lemma~\ref{c:erase} at the largest failing dyadic radius~$r\ge2h$, or at~$r=h$ with event~$H_x>h/2$ if regular from~$2h$. The bound~$Ch\sum_{r\ge h}\exp(-c_1r)(r^3+J(Cr))$ is summable by~\eqref{c:bound}.

Suppose family~$1$ moves by~$\sigma=\pm1$ in the second coordinate. In the interval case we allow its new starts in~$I+\sigma$ with the unchanged function~$G_1$ evaluated there. In the singleton case just specify its new offer at the displaced point. Family~$2$ is unchanged. We couple the original field of weights with a new field for the displaced problem. Write~$U'$ for the new minimum.

\begin{proposition}\label{c:shift}
For almost every~$c$ there is a coupling of the two product fields such that
\begin{align}
 U'&\le U+\sum_x H_x\one_{E_x(H_x,c)}\nonumber\\
 &\quad +\one_{\{u_1<u_2+c\}}\big(G_1(i+\sigma)-G_1(i)+f_0(j+\sigma)-f_0(j)\big)\,.\label{c:cost}
\end{align}
Here~$i,j$ are the initial and final heights of any minimizing path in the old field.
\end{proposition}
\begin{proof}
Run Dijkstra's algorithm from the offers, breaking ties by fixed rules. Finalize vertices in order of arrival, revealing unread incident weights. Sublevels are finite by~\eqref{b:length}. For almost every lag there are almost surely no ties between types. Before we read an edge we know which of its endpoints is finalized first and its strict type.

Send each weight to its translate by~$\sigma e_2$ for type~$1$ and to its own edge for type~$2$. Discard it if the destination is occupied. Fill unused destinations independently. Equivalently, presample independent destination weights and read the requested value as the old weight, using a fresh independent one on repeated requests. This gives the old product law by predictability, and unused values stay independent of the exploration. Finite histories suffice since each destination has at most two preimages.

Translate a winning path if of type~$1$. Every lost weight means that an edge one step away had opposite label and took its destination. From the old traversal start~$x$ a prescribed path reaches the opposite vertex within time~$H_x$, which also bounds the conflicting weight. Thus~$E_x(H_x,c)$ holds and~$x$ is charged only once. The endpoint terms give~\eqref{c:cost}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{c:stat} assuming Theorem~\ref{c:main}]
Use offers~$qi,qj+c$, terminal price~$-qy$ and new offer~$q(i+1)$. The endpoint terms cancel. Integrate~\eqref{c:cost}, use~\eqref{c:integrable} in~\eqref{c:onediff} and telescope.
\end{proof}

\section{One fast crossing and two disjoint crossings}\label{rates}

To locate a contact, follow a minimizing tail and redraw a square farther along it. A large saving there should settle the competition. Two later strict witnesses would have to make comparable savings on disjoint prefixes. We need the probability of one fast path to dominate that of two disjoint paths, even when each of the two is allowed an extra~$Mh$.

\subsection{The cost of a small saving}\label{r:rate}

We use the lower-tail rate function of Kesten~\cite[Theorem~5.2]{K86}, with the argument measured as a saving from the time constant. For general directions see Verges~\cite[Theorem~1.1]{Ver}.

For a rational vector~$v$ with~$\mx{v}=1$ let~$D$ be a positive integer such that~$Dv$ is integral. Define
\begin{equation}\label{r:I}
 I_v(a)=\lim_{k\to\infty}-\frac1{kD}
 \log\PP\big(T(0,kD v)\le kD(\mu(v)-a)\big)\,.
\end{equation}
By~\eqref{b:strictest}, $\mu(v)-\Tmin |v|_1\ge4a_*$ for some uniform~$a_*>0$ in both charts, using physical~$\ell^1$ length. For~$a<2a_*$ a shortest coordinate path realizes the threshold at exponential cost by taking weights within~$a_*/3$ of~$\Tmin$. Positive association and concatenation give existence by subadditivity, independence of~$D$, and convexity at rational proportions. Local boundedness gives continuity and convexity. The rate vanishes on~$(-\infty,0]$ by Proposition~\ref{b:ordinary} and continuity, while~\eqref{b:tail} gives
\begin{equation}\label{r:quad}
 I_v(a)\ge c_1 a^2\qquad (0\le a\le a_*)\,.
\end{equation}

For the comparison in Proposition~\ref{r:onevstwo} we want the extra allowance~$Mh$ to change the logarithm of the probability of one fast path by little compared with its magnitude. We therefore bound the slopes of~$I_v$ near zero. Write~$(\mathsf I_K)$ for the following assertion, uniform in~$v$ for large integers~$s$,
\begin{equation}\label{r:flat}\tag{$\mathsf I_K$}
 I_v(y)-I_v(x)\le (\log s)^{-K}(y-x)
 \qquad(0\le x\le y\le 1/s)\,.
\end{equation}

\begin{proposition}\label{r:initial}
Under~\eqref{U}, $(\mathsf I_{1/20})$ holds.
\end{proposition}

To decrease weights economically we need a thin set containing the geodesic. At this stage we know nothing about its straightness at any specified scale. The sum of squared errors below is the one-dimensional case of Dorronsoro's estimate for affine approximation~\cite{Dor}. See Orponen~\cite[Theorem~1.1]{Orp} with~$p=\infty$ applied to each coordinate. Interpolation at the endpoints costs at most twice the best uniform affine error.

\begin{lemma}\label{r:cover}
Fix~$C_0<\infty$. Let~$0<\eta<1/10$ and~$\log n\ge C\eta^{-2}$. There is a deterministic collection of edge sets, grouped by the scales~$l=n2^{-j}$ in~$[n^{1/10},n^{1/5}]$, with the following properties.
\begin{enumerate}
\item Every lattice path of at most~$C_0 n$ steps starting at zero is contained in some member.
\item At a fixed scale~$l$ there are at most~$\exp(C(n/l)\log(C/\eta))$ members and each contains at most~$C n\eta l$ edges.
\end{enumerate}
The constants may depend on~$C_0$.
\end{lemma}

\begin{proof}
Parametrize the path at constant speed by~$X:[0,n]\to\R^2$. On a dyadic interval~$H$ let~$e_H$ be the uniform distance from its linear interpolant divided by~$|H|$, and~$\delta_H$ the analogous midpoint error. Orthogonality of dyadic velocity increments, of magnitude~$2\delta_H$, gives~$\sum_{j\ge0}2^{-j}\sum_{H\text{ at level }j}\delta_H^2\le C$. Successive interpolation gives
\begin{equation*}
 e_H\le\sum_{k\ge0}2^{-k}\max_{\substack{H'\subseteq H\\|H'|=2^{-k}|H|}}\delta_{H'}\,.
\end{equation*}
By Cauchy--Schwarz the square is bounded by the sum of~$C2^{-3k/2}\delta_{H'}^2$ over these~$k,H'$. Averaging costs~$2^k$, so the same square sum bound holds for~$e_H$. Some allowed level has average~$e_H\le\eta$.

Round endpoints to mesh~$\eta l$, with~$C\eta^{-2}$ choices per step. Also record~$k_H=\lceil e_H/\eta\rceil$. Their sum is at most~$2n/l$, giving~$\exp(Cn/l)$ lists. Take the edges meeting the~$(k_H+3)\eta l$ neighborhoods of the rounded chords. Each chord uses at most~$C(1+k_H)\eta l^2$ edges since~$e_H$ is bounded.
\end{proof}

We lower a sparse set of weights by taking minima with fresh samples, as in Bates and Chatterjee~\cite[(2.4), (4.9)]{BC}. The second moment estimate below also appears for a different replacement rule in~\cite[Part~I, (4.1)]{ABG}. For the corresponding change of scale for Gamma weights see~\cite[Section~4]{OAI}. We give the argument separately for use again in Section~\ref{f:flat}. Let~$z$ be a nearest lattice point to~$nv$. Fix~$c_2>0$ small enough that with probability at least~$1/2$ there is a path from~$0$ to~$z$ of cost at most~$\mu(z)+n^{3/5}$, length at most~$C_0 n$ and with at least~$c_2 n$ heavy edges. This holds for~$C_0$ and~$n$ large by~\eqref{b:length}, Proposition~\ref{b:ordinary} and Lemma~\ref{b:strict}, using also the passage time estimates in the increased law.

\begin{lemma}\label{r:tilt}
Suppose a deterministic set of at most~$V$ edges contains such a path with probability at least~$\exp(-H)$. For~$C n^{-2/5}\le\alpha\le1$,
\begin{equation}\label{r:tiltbd}
 I_v(c_3\alpha)\le C\frac{1+H+V\alpha^2}{n}\,.
\end{equation}
Here~$c_3>0$ depends only on~$c_2$ and the law.
\end{lemma}

\begin{proof}
Independently on the set replace each weight with probability~$\alpha$ by its minimum with a fresh sample. Given the old field on the stated event, select a witnessing path. On its heavy edges count replacements with sample at most~$(v_*+\Tmin)/2$. With probability at least~$1/2$ this saves~$c_4\alpha n\ge2n^{3/5}$. The density~$f$ of the minimum relative to~$\nu$ satisfies~$0\le f\le2$, so the product of the new densities~$1+\alpha(f-1)$ has second moment at most~$\exp(V\alpha^2)$. Cauchy--Schwarz gives
\begin{equation*}
 \PP(T(0,z)\le\mu(z)-c_4\alpha n/2)\ge\tfrac14\exp(-2H-V\alpha^2)\,.
\end{equation*}
Concatenate~$k$ translates for~$k$ divisible by~$D$, correcting the displacement by~$k(nv-z)$ at cost~$O(k)$ with probability tending to one. Use positive association and let~$k\to\infty$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{r:initial}]
Take~$n=s^4$ and~$\eta=(\log s)^{-1/5}$. By Lemma~\ref{r:cover} one scale carries probability at least~$c_1/\log n$. At that scale a fixed member contains a path as in Lemma~\ref{r:tilt} with
\begin{equation*}
 H\le C(n/l)\log\log s\,,\qquad V\le C n\eta l\,.
\end{equation*}
Choose~$\alpha=(\log s)^{1/10}/l$. Then~$V\alpha^2\le C n/l$, and~$l\le s^{4/5}$ implies both~$\alpha\gg n^{-2/5}$ and~$c_3\alpha\ge2/s$. By convexity and nonnegativity every secant slope on~$[0,1/s]$ is bounded by
\begin{equation*}
 \frac{I_v(c_3\alpha)}{c_3\alpha-1/s}
 \le C\frac{\log\log s}{(\log s)^{1/10}}\le(\log s)^{-1/20}
\end{equation*}
for all sufficiently large~$s$. This is~\eqref{r:flat}.
\end{proof}

\subsection{A finite crossing}\label{r:finite}

For~$z\in\Z^2$ with~$\mx{z}=\ell$ put~$v=z/\ell$ and define
\begin{equation*}
 \mathcal T(z,h)=\{w\in\Z^2:\dist_\infty(w,[0,z])\le h\}\,.
\end{equation*}

\begin{lemma}\label{r:tube}
Let~$0<\delta<1/10$, $0<a<a_*$, $h\ge C\delta^{-C}$ and~$\ell\ge h$. If~$I_v(a)\le1$, then with probability at least~$\exp(-\ell(I_v(a)+\delta))$ there is a path in~$\mathcal T(z,h)$ from zero to~$z$ of cost at most
\begin{equation*}
 \mu(z)-a\ell+\delta\ell\,.
\end{equation*}
\end{lemma}

\begin{proof}
Take~$m=\lceil C_1\delta^{-3}\rceil$, $n=k\ell$, $k\to\infty$. The event defining the rate at length~$n$ has probability at least~$\exp(-n(I_v(a)+\delta/10))$. Requiring a path of length~$\le C_0 n$ costs at most a factor two by~\eqref{b:length}. Cut at successive first exits to maximum distance~$m$, retaining the last piece. Record displacements~$u$ and costs rounded up to integers~$t$. There are~$\le C_0 n/m+1$ pieces and~$\exp(C(n/m)\log(2m))$ possible lists by counting compositions of the total rounded cost~$O(n)$.

Let~$r(u,t)$ be minus the log probability of a path from~$0$ to~$u$ in~$[-m,m]^2$ costing at most~$t$. For each list the cut points are fixed and these events occur disjointly. Hence some list satisfies
\begin{equation*}
 \sum u=nv\,,\quad \sum t\le n(\mu(v)-a+\delta/4)\,,\quad
 \sum r(u,t)\le n(I_v(a)+\delta/3)\,,
\end{equation*}
taking~$C_1$ large. Carath\'eodory's theorem applied to the average in~$\R^4$ gives at most five triples with the same sums weighted by nonnegative numbers~$n\lambda_i$, $\sum\lambda_i\le C/m$.

At~$s=0,m,2m,\ldots,\ell$, including the last partial step, prescribe cumulative counts~$\lfloor s\lambda_i\rfloor$. Concatenate between these times in fixed order. The endpoint stays within~$5m$ of~$sv$ at the cuts and each batch has bounded size. All boxes lie within~$Cm$ of the chord. Correct the last displacement by a prescribed path with bounded weights at cost and negative log probability~$O(m)$. Positive association gives negative log probability at most~$\ell(I_v(a)+\delta/3)+Cm$, and cost at most~$\ell(\mu(v)-a+\delta/4)+Cm$. The size assumption makes~$Cm\le\delta h/2$.
\end{proof}

\subsection{The two probabilities}\label{r:one}

Suppose~$(\mathsf I_K)$ holds. Fix~$0<a<K$ and choose a sufficiently small fixed~$\xi>0$. For large~$h$ set
\begin{equation}\label{r:choice}
 b=(\log h)^{-a}\,,\qquad L=h^\xi\,,\qquad
 \ell=\lceil L h\rceil\,.
\end{equation}
We will use the estimates for any sufficiently small~$\xi$, chosen after the fixed geometric constants. In particular~$h\ge L^{C_1}$ for as large a fixed~$C_1$ as is needed in the proof.

\begin{proposition}\label{r:onevstwo}
Fix~$M\ge1$. For each~$z$ with~$\mx{z}=\ell$ there is~$2M h\le S\le\mu(z)/2$ with both properties below.
\begin{enumerate}
\item With probability at least~$\exp(-1.1b h)$ there is a path from~$0$ to~$z$ in~$\mathcal T(z,h)$ of cost at most~$\mu(z)-S+h$.
\item With probability at most~$\exp(-1.7b h)$ there are two edge-disjoint paths, each between some~$u,w\in\mathcal T(z,h)$ and of cost at most~$\mu(w-u)-S+M h$. Their endpoints may differ and they may leave the tube.
\end{enumerate}
\end{proposition}

\begin{proof}
The two constants~$1.1,1.7$ leave room for errors between the exponents for one path and for two disjoint paths. Take~$s=\lfloor L^{1/4}\rfloor$ in~\eqref{r:flat}. By~\eqref{r:quad}, $I_v(1/s)>b h/\ell$ for large~$h$, whereas~$I_v(0)=0$. Thus for some~$\tau\in(0,1/s)$,
\begin{equation*}
 I_v(\tau)=\frac{b h}{\ell}\,,\qquad v=\frac z\ell\,.
\end{equation*}
Every secant slope on~$[0,\tau]$ is bounded by~$b/(100(M+C_2))$ for large~$h$, since~$a<K$ and~$\log s\asymp\log h$. Here~$C_2$ is a fixed constant for the norm comparison below. In particular~$S=\tau\ell\ge100(M+C_2)h$, while~$\tau\to0$. Lemma~\ref{r:tube} with~$\delta=b/(100L)$ gives the first assertion. Its size condition holds for small enough~$\xi$.

For the second, order the endpoints~$u,w$ by nearest points along the chord. With~$q=w-u$,
\begin{equation*}
 \mu(q)+\mu(z-q)\le\mu(z)+C_2 h
\end{equation*}
by homogeneity and the triangle inequality. If~$p_{u,w}$ is the probability of the indicated cheap path between these points, then
\begin{equation*}
 p_{u,w}\le\exp\left(-\ell I_v\left(\frac{S-(M+C_2)h}{\ell}\right)\right)
           \le \exp(-0.98b h)\,.
\end{equation*}
For the first inequality concatenate~$k$ translates of the event, with endpoints ordered as above, and an ordinary connection of displacement~$k(z-q)$ and cost at most~$k\mu(z-q)+k\epsilon$. The latter probability tends to one as~$k\to\infty$. Use positive association, then continuity as~$\epsilon\downarrow0$. The second inequality follows from the secant bound. The disjoint occurrence inequality and a sum over at most~$C\ell^8$ choices of endpoints give the result, since~$\log\ell=o(bh)$.
\end{proof}

\section{Locating a contact after a local change}\label{redraw}

\begin{proposition}\label{d:imp}
Under~\eqref{U}, $(\mathsf I_K)$ implies~$(\cts_a)$ for each~$0<a<K$.
\end{proposition}

This proposition and Proposition~\ref{r:initial} give Theorem~\ref{c:main}. As in~\cite[Sections~5 and~7]{G}, we count contacts by making an old contact recognizable near the last arrival time in a new field with the same law. Here the comparison of one fast crossing with two disjoint ones replaces the geometric choice of a side. At distance of order~$R$ along a minimizing tail we redraw a square. Success has conditional probability at least~$\exp(-1.2bh)$ and puts the contact on a list of total expected size~$O(R^4)$ after integration over the lag. Summing over the~$O(R^2)$ possible squares then gives~\eqref{d:goodcontrib}.

Keep~\eqref{r:choice}. We choose the geometric constants~$K_0,C_0,C_7$ first, then~$M$, then~$\xi$ small and~$h$ large. We need the old distances in the square within~$O(h)$ of the norm. Failure at a given square can be more likely than the saving we seek, so we search along a long piece of the tail.

\subsection{Where to make the change}

Suppose~$N\ge10\ell$. Put~$B_x=B(x,K_0\ell)$, $K_0\ge10$ large. Test all pairs~$u,w\in B_x$.
\begin{itemize}
\item On~$\mathcal U_x$ each pair has a path inside~$B_x$ of cost at most~$\mu(w-u)+C_0h$.
\item On~$\mathcal D_x$ every strip path between them costs at least~$\mu(w-u)-h$. Use the local lower test of~\eqref{c:coarse} inside~$B(x,K_1\ell)$ for sufficiently large~$K_1$, including the exclusion of cheap exits. For a set~$A$ of internal edges of~$B_x$, let~$\mathcal D_x^{\setminus A}$ use only paths avoiding~$A$ in these tests. It contains~$\mathcal D_x$ and is independent of the weights on~$A$.
\end{itemize}
We have
\begin{equation}\label{d:rare}
 \PP(\mathcal U_x^c)+\PP(\mathcal D_x^c)
 \le C\exp(-c_1 h/L^{C_2})\,.
\end{equation}
For the lower test use~\eqref{b:tail} and~\eqref{b:length}. For the upper, move endpoints inward by~$O(h)$ to secure margin~$h$ on all sides and divide the chord into~$O(L)$ steps of length~$\le c_2 h$, rounded to the lattice. Require free costs within~$h/L$ of the norm. Proposition~\ref{b:ordinary} gives~\eqref{d:rare} for small~$\xi$. For small~$c_2$ the paths stay inside except with exponentially small probability by~\eqref{b:length}. Rounding costs~$O(L)$ and prescribed end connections cost~$O(h)$ by~\eqref{b:pres}. Polynomial counts are absorbed.

Call~$x$ good if both tests pass and~$\PP(\mathcal D_x\mid\text{weights outside the internal edges of }B_x)\ge0.99$. This is local and~\eqref{d:rare} still bounds failure by Markov's inequality, with adjusted constants.

\begin{lemma}\label{d:find}
For~$R\ge100\ell$ the probability that~$B(p,2R)$ contains a path of diameter at least~$R/2$ on which no vertex is good is at most
\begin{equation}\label{d:avoid}
 C\exp(-c_1 R/L^{C_3})\,.
\end{equation}
This event can be tested using only edges internal to~$B(p,C_*R)$, increasing~$C_*$ by a fixed factor.
\end{lemma}

\begin{proof}
Mark each tile of side~$\ell$ containing a bad vertex. The path gives a simple chain of~$j\ge c_2R/\ell$ touching marked tiles. There are~$C(R/\ell)^2 8^j$ possible chains. A fixed fraction of the marks are independent by finite range, each with probability bounded by~\eqref{d:rare} times~$\ell^2$. Sum over~$j$.
\end{proof}

\subsection{The gain and the last arrival}\label{d:gain}

Take a large dyadic~$R$ with~$R/\ell$ sufficiently large. Consider a vertex~$p$ and a lag~$c$ for which the old field satisfies
\begin{equation}\label{d:old}
 \begin{gathered}
 E_p(h,c)\,,\qquad p\text{ regular from }R\,,\qquad N-p_1\ge4R\,,\\
 \text{the exceptional path in Lemma~\ref{d:find} is absent.}
 \end{gathered}
\end{equation}
On a minimizing tail from~$p$, between the last visit to radius~$R$ before first reaching~$2R$ and that first hit, choose a good~$x$. Take the next vertex~$y$ at distance~$\ell$ from~$x$ and put~$z=y-x$. Translate~$[x,y]$ horizontally by at most~$2h+3$ so its tube~$\mathcal H$ of radius~$h$ lies strictly inside the strip. Write~$\bar x,\bar y$ for the translates, $A$ for the internal edges of~$\mathcal H$, and take~$S$ from Proposition~\ref{r:onevstwo}. Redraw all edges internal to~$B_x$ independently, using primes for new quantities.

\begin{lemma}\label{d:activate}
Given the old field in~\eqref{d:old}, with probability at least~$\exp(-1.2b h)$ the following hold.
\begin{enumerate}
\item All distances change by at most~$C\ell$. We have~$D'(p)=D(p)$ and both strict witnesses at~$p$ remain within new distance~$h$ with the same strict types.
\item For a fixed~$C_7$,
\begin{equation}\label{d:gained}
 D'(p)+V'(p)\le U-S+C_7 h\,.
\end{equation}
\item If two minimizing prefixes of opposite strict types can each be continued to give a route of cost at most
\begin{equation}\label{d:threshold}
 U-S+(C_7+5)h\,,
\end{equation}
then at least one prefix ends by time~$D'(p)+C_8 R$.
\end{enumerate}
\end{lemma}

\begin{proof}
Require the fast crossing on~$A$ and the new tests~$\mathcal U_x,\mathcal D_x^{\setminus A}$. Given the crossing each test passes with probability at least~$0.99$, by positive association for the first and independence and goodness for the second. Exclude two disjoint crossings as in Proposition~\ref{r:onevstwo} \emph{entirely in~$B_x$}. These edges have all been redrawn, so this costs at most~$\exp(-1.7bh)$, leaving the asserted probability.

Replacing between first and last visits to~$B_x$ gives the distance comparison by both upper tests. Also~$D(x)\ge U-V(x)\ge D(p)+d(p,x)-h\ge D(p)+c_1 R$ by~\eqref{c:coarse}. Every first arrival at~$B_x$ thus costs at least~$D(p)+c_2 R$ in either field since~$R\gg\ell$. This preserves the arrivals, types and short connecting paths at~$p$ and its witnesses.

Between first and last visits~$u,w$ to~$B_x$ the tail costs at least~$\mu(x-u)+\mu(z)+\mu(w-y)-3h$ by~$\mathcal D_x$. Use the new fast crossing between~$\bar x,\bar y$ and~$\mathcal U_x$ for the two connections. This saves~$S-C h$ including translation, giving~\eqref{d:gained}.

Conversely, on any new subwalk avoiding~$A$ we can return to the old field at cost increase at most~$(C_0+1)h$ by the new lower and old upper tests between extreme visits to~$B_x$. Thus every route satisfying~\eqref{d:threshold} visits~$\mathcal H$ for large~$M$. Apply the comparison before its first and after its last visit~$v_1,v_2$, and connect those vertices in the old field. Since the old route costs at least~$U$, the new middle costs at most
\begin{equation}\label{d:middle}
 \mu(v_2-v_1)-S+(C_7+7+3C_0)h\le\mu(v_2-v_1)-S+M h\,.
\end{equation}
This is at most~$C_9\ell$ with~$C_9$ depending only on the norm. An exit from~$B_x$ after leaving the tube would cost at least~$(K_0-3)\ell\min_{\mx v=1}\mu(v)-h$ by~$\mathcal D_x^{\setminus A}$. Choose~$K_0$ to exclude this before choosing~$C_0,C_7,M$.

Every tube visit at~$v$ takes place by time~$U-V'(v)\le U-V(p)+C R\le D'(p)+C R$ by the distance comparison and~\eqref{c:coarse}. If both prefixes ended later, they would contain the two middle pieces. They are disjoint by strict types, contradicting the exclusion above.
\end{proof}

\subsection{Counting the possible locations}

The old minimum is unknown in the changed field. Use a list of levels~$m\ge h$, and write
\begin{equation*}
 \mathcal A_m=\{q:\ D(q)+V(q)\le U+m\,,\
     \text{both strict types within passage time }h\text{ of }q\}\,.
\end{equation*}
Thus only the allowance on the route varies with~$m$. A vertex~$p$ is marked at~$m,R$ if
\begin{equation}\label{d:marked}
 \begin{gathered}
 p\in\mathcal A_m\,,\qquad
 \max_{q\in\mathcal A_m} D(q)\le D(p)+C_{10}R\,,\\
 \{q:d(p,q)\le C_{11}R\}\subseteq B(p,C_{12}R)\,.
 \end{gathered}
\end{equation}
Take~$m=\lfloor U-S+(C_7+2)h-U'\rfloor$ on success. Then~$h\le m\le C_{13}\ell$ and~$p\in\mathcal A'_m$. For any~$q\in\mathcal A'_m$ its witnesses give routes of cost at most~$U'+m+2h$, so Lemma~\ref{d:activate} gives~$D'(q)\le D'(p)+C_8 R+h$. Take~$C_{10}>C_8+1$, $C_{11}>C_{10}+10C_{13}$, then~$C_{12}$ large. Regularity and the distance comparison give the ball inclusion, so~$p$ is marked in the new field.

At fixed~$m,R,c$ marked vertices have arrival times within~$C_{10}R$ and are contacts of allowance~$m$. By Lemma~\ref{c:order} and the ball inclusion there are at most~$C R^2$ of them. Use~\eqref{c:band} and sum over levels to get
\begin{equation}\label{d:marktotal}
 \int_\R\sum_p\sum_{h\le m\le C_{13}\ell}
    \PP(p\text{ marked at }m,R)\,\diff c\le C R^4\,.
\end{equation}
For fixed~$p,c$ on~\eqref{d:old} one of~$O(R^2)$ choices of~$x$ gives conditional probability at least~$\exp(-1.2bh)$ of marking~$p$. Sum over~$x$ and drop the old conditions. Each fixed redraw has the ordinary law, so the contribution to~$J(h)$ is at most
\begin{equation}\label{d:goodcontrib}
 C R^6 \exp(1.2b h)\,.
\end{equation}
For regular contacts within~$4R$ of the terminal face, $|V(p)-f_0(p_2)|\le C R$ by horizontal comparison, the lower tests and~\eqref{c:lip}. Thus for two such contacts,
\begin{equation*}
 (\mv-2\epsilon_*)|p_2-q_2|-CR\le d(p,q)
 \le |D(p)-D(q)|+10h\le(\mv-\kappa)|p_2-q_2|+CR\,.
\end{equation*}
Their contribution is~$O(hR^2)$, covering also~$N<4R$.

\begin{proof}[Proof of Proposition~\ref{d:imp}]
Choose a dyadic~$R\in[\exp(bh),2\exp(bh))$. Apply Lemma~\ref{c:erase} at the largest failing dyadic radius~$r\ge R$, or for regular centers at~$R$ with the local event of Lemma~\ref{d:find}. Together with the counts above,
\begin{equation}\label{d:rec}
 \begin{aligned}
 J(h)\le {}& \exp(C_{14} b h)
  +C\exp(-c_1 R/L^{C_3})\big(R^3+J(CR)\big)\\
 &+C\sum_{r\ge R\ {\rm dyadic}}\exp(-c_1 r)\big(r^3+J(Cr)\big)\,.
 \end{aligned}
\end{equation}
Set~$f(u)=\exp(D_0 u/(\log u)^a)$ with~$D_0>C_{14}+1$. Take~$\xi C_3<a/2$ so that~$L^{C_3}/(\log(CR))^a\to0$. Substituting~$f$ for~$J$ on the right makes the last two terms~$o(1)$. For fixed strip and offers~$\sup_{u\ge h_0}J(u)/f(u)$ is finite by~\eqref{c:apriori}. Dividing by~$f(h)$ and taking this supremum bounds it by one plus half itself for large fixed~$h_0$. Use monotonicity below~$h_0$.
\end{proof}

\section{How a second difference sets a scale}\label{u:scales}

Return to the balance in~\eqref{intro:units}. At length~$s$, shifting the endpoint by~$\pm w$ costs~$s\dd_t(w/s)$ on average in the norm. Theorem~\ref{c:stat} gives the scale~$\sqrt w$ for the random change. Neither estimate requires a tangent.

For real~$s\ge1$ define~$R(s,t)>0$ and, for fixed~$0<\rho<1/2$, its increasing majorant~$\Rbar(s,t)$ by
\begin{equation}\label{u:R}
 s\dd_t\left(\frac{R(s,t)^2}{s}\right)=R(s,t)\,,\qquad
 \Rbar(s,t)=\sup_{1\le m\le s}(s/m)^\rho R(m,t)\,.
\end{equation}
This weighted supremum and the choice of record lengths follow Basu, Sidoravicius and Sly~\cite[Sections~2 and~7]{BSS}. Here we take the supremum of a scale defined by the norm. The majorant gives a power decrease at shorter lengths. Section~\ref{q:natural} will remove it. Recall~$T_{n,t}=T(0,(n,\nearest{nt}))$.

\begin{theorem}\label{u:upper}
Under~\eqref{U}, uniformly on every bounded interval of slopes, for integer~$n\ge1$ and~$x\ge1$,
\begin{equation}\label{u:tail}
 \PP\big(|T_{n,t}-n g(t)|> C x^2 \Rbar(n,t)\big)\le \exp(-x)\,.
\end{equation}
The constant may depend on the interval and~$\rho$.
\end{theorem}

\paragraph{Strategy.}
If the bound fails, take~$Q$ much larger than~$R(n,t)$ and choose~$w$ by~$n\dd_t(w/n)=Q$. Then~$w\ll Q^2$, so moving the starts has small integrated expense in these units. Smooth penalties at both ends turn the comparison into an identity between two derivatives. This forces the limiting penalized cost to be deterministic. We first control shorter chords of nearby slopes. Section~\ref{u:short} rules out unbounded~$x$ and Section~\ref{u:pen} completes the proof.

\subsection{Comparison between lengths and directions}\label{u:comp}

For~$A\ge1$ introduce
\begin{equation}\label{u:RA}
 s\dd_t\left(\frac{R_A(s,t)^2}{A^2 s}\right)=R_A(s,t)>0\,,\qquad
 \Rbar_A(s,t)=\sup_{1\le m\le s}(s/m)^\rho R_A(m,t)\,.
\end{equation}
Thus~$R_1=R$ and~$\Rbar_1=\Rbar$. In this section comparisons are uniform on each fixed bounded slope interval. If the reciprocal of a slope also appears, both slopes must be in the interval.

\begin{lemma}\label{u:grow}
The scales are well defined. For~$r,b\ge1$,
\begin{align}
 cA^2\le R_A(s,t)&\le C(A^2+A\sqrt s)\,,\label{u:rough}\\
 R_A(s,t)\le R_A(r s,t)&\le\sqrt r\,R_A(s,t)\,,\label{u:timeR}\\
 r^\rho \Rbar_A(s,t)\le \Rbar_A(r s,t)&\le\sqrt r\,\Rbar_A(s,t)\,,\label{u:timeB}\\
 b \Rbar_A(s,t)\le \Rbar_{b A}(s,t)&\le b^2 \Rbar_A(s,t)\,.\label{u:ampl}
\end{align}
The last comparison holds also for~$R_A$. In particular
\begin{equation}\label{u:Rbound}
 \Rbar_A(s,t)\le C\big(A^2 s^\rho+A\sqrt s\big)\,,\qquad
 \Rbar(s,t)\le C s^\rho R(s,t)^{1-2\rho}\,.
\end{equation}
\end{lemma}

\begin{proof}
The even convex function~$\dd_t$ vanishes at zero, is bounded by~$Cu$ for~$u>0$ and bounded below by~$cu$ for large~$u$. Dividing the left side in~\eqref{u:RA} by the candidate value, dilation by~$b$ increases the ratio by a factor at least~$b$ once positive. This gives existence, uniqueness and~\eqref{u:rough}. Test~$R_A,\sqrt r R_A$ at length~$rs$ and~$bR_A,b^2R_A$ at parameter~$bA$, using convexity at zero. Taking suprema gives the assertions for~$\Rbar_A$, splitting at~$m=s$. For the last bound interpolate~$R(m,t)\le\min(R(s,t),C\sqrt m)$.
\end{proof}

\begin{lemma}\label{u:shift}
For~$\delta=|t'-t|$,
\begin{equation}\label{u:change}
 \Rbar_A(s,t')\le C\big(\Rbar_A(s,t)+A\sqrt{s \delta}\big)\,,\qquad
 \Rbar_A(s,t)\asymp \Rbar_A(s,1/t)\,.
\end{equation}
Both comparisons hold also for~$R_A$.
\end{lemma}

\begin{proof}
For~$u\ge5\delta$ one has
\begin{equation}\label{u:changed}
 \dd_{t'}(u)\ge\tfrac23\dd_t(u-\delta)\,.
\end{equation}
Subtract a support at~$t$ to leave a nonnegative remainder. The sum at~$t'\pm u$ is at least~$2\dd_t(u-\delta)$ and one term is at least six times the remainder at~$t'$ by convexity along the ray through~$t'$. This gives~\eqref{u:changed}. Test~$kR_A(s,t)=C_0(R_A(s,t)+A\sqrt{s\delta})$ in~\eqref{u:RA} at~$t'$. For large~$C_0$ the argument is at least~$5\delta$ and the left side at least~$(8/15)k^2 R_A(s,t)$.

For the reciprocal comparison take~$t>0$. If~$L$ supports~$g$ at~$t$, $vL(1/v)$ supports it at~$1/t$ since~$g(v)=v g(1/v)$ for~$v>0$. For small~$u$, the reciprocals of~$1/t\pm u$ lie on opposite sides of~$t$ at distances~$\ge cu$. By monotonicity of the remainders~$\dd_{1/t}(Cu)\ge c\dd_t(u)$. This extends to all~$u$ by enlarging~$C$ and using linear growth at infinity. Test fixed multiples of~$R_A$ in both directions. All comparisons pass to~$\Rbar_A$.
\end{proof}

\begin{corollary}\label{u:power}
Suppose~$\dd_{t_0}(u)\ge c_0 u^p$ for all sufficiently small~$u>0$, with~$p>1$. Write~$\chi=(p-1)/(2p-1)$. Under~\eqref{U}, for bounded~$t$,
\begin{align*}
 \Var[T_{n,t}]&\le C\big(n^{2\chi}+n|t-t_0|\big)\,,\\
 |\E[T_{n,t}]-n g(t)|&\le C\big(n^\chi+\sqrt{n|t-t_0|}\big)\,.
\end{align*}
Throughout~$|nt-nt_0|\le H n^{2\chi}$ these bounds are~$C_H n^{2\chi}$ and~$C_H n^\chi$, respectively.
\end{corollary}
\begin{proof}[Proof assuming Theorem~\ref{u:upper}]
Take~$0<\rho\le\chi$. Substitution in~\eqref{u:R} using the lower bound on~$\dd_{t_0}$ gives~$R(s,t_0)\le C s^\chi$, hence~$\Rbar(s,t_0)\le C s^\chi$. Apply~\eqref{u:change} and integrate~\eqref{u:tail}.
\end{proof}

\subsection{A sequence of counterexamples}\label{u:record}

At integer length~$s$ let~$A(s)$ be the infimum of the numbers~$a\ge1$ for which, for every~$|t|\le1$ with~$st\in\Z$ and every~$x\ge1$,
\begin{equation}\label{u:trial}
 \PP\big(|T_{s,t}-s g(t)|>\Rbar_{a x}(s,t)\big)\le \exp(-x)\,.
\end{equation}
Continuity in~\eqref{u:ampl} makes the infimum admissible. By Proposition~\ref{b:ordinary} and the length one term~$\Rbar_{ax}\ge c s^\rho(ax)^2$, we have~$A(s)\le C s^{1/4-\rho/2}\sqrt{\log(2+s)}$. Boundedness suffices by~\eqref{u:ampl} and~\eqref{u:change}, interchanging axes for steeper slopes and rounding~$st$ last.

Otherwise put~$\alpha=(1-\rho)/4$, $\gamma_0=1/2+2\alpha<1$. Choose records~$n$ with~$A=A(n)\to\infty$ and
\begin{equation}\label{u:reg}
 A(s)\le A\max(1,(s/n)^\alpha)\qquad(s\ge1)\,.
\end{equation}
Indeed, starting from any running maximum, maximize~$A(s)/s^\alpha$ at or beyond it, using decay at infinity. At such~$n$ take~$t,x$ witnessing failure with~$A/2$. Write
\begin{equation}\label{u:Z}
 Z=A x\,,\qquad Q=\Rbar_Z(n,t)\,.
\end{equation}
Since~$\Rbar_{Z/2}(n,t)\ge Q/4$, for~$c_0=1/4$ this gives
\begin{equation}\label{u:fail}
 \PP\big(|T_{n,t}-ng(t)|>c_0 Q\big)>\exp(-x)\,.
\end{equation}
Until the end of Section~\ref{u:pen} we work along these records. In particular~$Q$ in this argument is the enlarged scale in~\eqref{u:Z}, which can be much greater than~$R(n,t)$.

\subsection{A symmetric choice of width}\label{u:sym}

Choose~$u>0$ and~$p$ by
\begin{equation}\label{u:width}
 \dd_t(u)=Q/n\,,\qquad w=nu\,,\qquad p=\frac{g(t+u)-g(t-u)}{2u}\,.
\end{equation}
There is a unique~$u$ since~$\dd_t$ increases strictly once positive. We have
\begin{align}
 &x=o(n)\,,\qquad Q=o(n)\,,\qquad w=O(n)\,,\nonumber\\
 &c Z^2 n^\rho\le Q\,,\qquad c Q\le w\le Q^2/Z^2\,,\qquad
 |p|+Q/w\le\mv\,.\label{u:wbd}
\end{align}
Indeed~\eqref{u:fail} implies~$Q\le C(\sqrt{n\log(2+n)}+\sqrt{nx}+x)$, giving both little-oh estimates by the length one term. The secants~$p\pm Q/w$ are bounded by~$\mv$ in absolute value. Finally~$Q\ge R_Z(n,t)$ gives~$n\dd_t(Q^2/(Z^2 n))\ge Q$, as required.

In coordinates~$(r,y)$ a lattice site has physical coordinates
\begin{equation}\label{u:coord}
 (nr,tnr+w y)\,.
\end{equation}
For a displacement in these coordinates subtract the linear expression
\begin{equation}\label{u:linear}
 nr g(t)+p w y=\zeta\cdot(nr,tnr+w y)\,,\qquad
 \zeta=(g(t)-tp,p)
\end{equation}
from a cost and divide by~$Q$. Call the result its reduced cost. The deterministic reduced shape at~$(1,v)$ is
\begin{equation*}
 f(v)=\frac{n}{Q}(g(t+u v)-g(t)-p u v)\,.
\end{equation*}
Thus~$f(0)=0$, $f(\pm1)=1$ and, for any~$p_0\in\partial g(t)$,
\begin{equation}\label{u:coerc}
 |f(v)|\le |v|\quad(|v|\le1)\,,\qquad
 f(v)\ge |v|\quad(|v|\ge1)\,,\qquad
 |p-p_0|w/Q\le1\,.
\end{equation}
These follow by convexity and the slopes of the two secants. For~$r>0$ the reduced shape equals~$r f(y/r)$, always at least~$|y|-2r$. With~$p_0$ in place of~$p$ the reduced shape is nonnegative.

We will use a particular support~$\zeta_0=(g(t)-tp_0,p_0)$ satisfying
\begin{equation}\label{u:support}
 (\zeta_0)_1\ge |p_0|\,,\qquad (\zeta_0)_1\ge\mv/2\,.
\end{equation}
For~$0<t<1$ any support has nonnegative components by reflection. Comparing its value at~$(1,t)$ to that at~$(t,1)$ gives~$(1-t)((\zeta_0)_1-p_0)\ge0$. At zero choose~$p_0=0$, and at one average a support with its coordinate interchange. Now~$\mv\le g(t)\le 2(\zeta_0)_1$. Reflection covers negative~$t$.

\section{Joining endpoints at a record scale}\label{u:short}

Put~$\Psi(v)=\max(v,v^2)$ and let~$P_0(r)$ equal~$r^\rho$ for~$0<r\le1$ and~$r^{\gamma_0}$ for~$r>1$. For a displacement~$(r,y)$ in~\eqref{u:coord} with~$s=nr\ge1$ and bounded physical slope~$t'=t+u y/r$, the error of the free time from the norm, divided by~$Q$, is bounded in absolute value by
\begin{equation}\label{u:pair}
 C\Psi(v/x)P(r,y)\,,\qquad
 P(r,y)=P_0(r)+\max(1,r^\alpha)\sqrt{|y|}
\end{equation}
outside probability~$\exp(-v)$, $v\ge1$. To see this put~$Z'=Z\max(1,r^\alpha)$. By~\eqref{u:trial},~\eqref{u:reg} and~\eqref{u:ampl} the threshold can be taken to be~$C\Psi(v/x)\Rbar_{Z'}(s,t')/Q$. For~$|t'|>1$ swap axes first, then use~\eqref{u:change} and~\eqref{u:timeB} to return. Shift from~$t'$ to~$t$ by~\eqref{u:change}. Bound the term at~$t$ by~\eqref{u:timeB} and~\eqref{u:ampl}. For the other use
\begin{equation}\label{u:factor}
 Z\sqrt{s|t'-t|}=Z\sqrt{w|y|}\le Q\sqrt{|y|}
\end{equation}
by~\eqref{u:wbd}. Rounding physical positions adds at most~$C\max(1,r^\alpha)Z/Q$ to~$P$, with~$Z/Q\le C n^{-\rho}$. If~$w/n$ is bounded below, the bound~$C M^{\gamma_0}\Psi(v/x)$ holds in \emph{all} directions for distances at most~$Mn$, $M\ge1$. Indeed~$Q\ge c(Z\sqrt n+Z^2 n^\rho)$, so use~\eqref{u:Rbound} with the larger coordinate for length.

\subsection{Connections to a cell}\label{u:cell}

We use the construction of Armstrong and Bou-Rabee~\cite[Section~4]{AB} for joining a point to all endpoints of a cell. The widths here depend on direction. For earlier uniform estimates in an isotropic setting see Alexander~\cite[Theorem~1.3]{Alex}.

Fix~$0<a\le1$ as~$n\to\infty$ and round fixed points in~\eqref{u:coord} to nearest sites. The next bounds also hold on bounded ranges of~$a$ with constants depending on the range.

\begin{lemma}\label{u:connect}
Take a square of side~$\theta a$ centered at~$(r_0,y_0)$ and an anchor at~$(r_0-a,y_0)$, with~$\theta>0$ sufficiently small. Uniformly for all lattice sites in the square the reduced free cost from the anchor is at most
\begin{equation}\label{u:cap}
 C\theta a+C a^\rho\Psi(v/x)
\end{equation}
except with probability at most~$C\exp(-v)$, for~$v\ge1$ and large~$n$. The same holds for connections to a later anchor and with~$p_0$ in place of~$p$. The constants are independent of~$a,\theta$.
\end{lemma}
\begin{proof}
Subdivide dyadically in both variables. At depth~$j$ move the centers back by~$a2^{-j}$ in time, starting with the anchor. Join each to its children until~$na2^{-j}$ reaches a large fixed constant. Before rounding each step has time comparable to~$a2^{-j}$ and transverse displacement at most~$C\theta a2^{-j}$. Its reduced shape cost is at most~$C\theta a2^{-j}+O(1/Q)$ after rounding by~\eqref{u:coerc}, also for~$p_0$. Slopes stay bounded since~$w=O(n)$.

Apply~\eqref{u:pair} at~$v+C_1(j+1)$ to the~$4^{j+1}$ steps. Along any chain the errors sum to at most
\begin{equation*}
 C\Psi(v/x)\sum_{j\ge0}(j+1)^2(a2^{-j})^\rho\le C a^\rho\Psi(v/x)\,,
\end{equation*}
since~$n^{-\rho}\le (a2^{-j})^\rho$. The remaining bounded physical distances cost at most~$C(v+\log n)$ simultaneously by~\eqref{b:pres}, outside probability~$C\exp(-v)$. This and the rounding errors are absorbed since~$Q\Psi(v/x)\ge c n^\rho A^2 v$. Reverse for later anchors.
\end{proof}

For two cells of side at most~$\theta a$ with center displacement~$(r,y)$, extend to anchors~$a$ earlier and~$a$ later. If~$r+2a\ge c_1 a$ and the extended slope is bounded, subtracting~\eqref{u:cap} twice from the anchor cost in~\eqref{u:pair} bounds \emph{all} reduced free costs between the cells below by
\begin{equation}\label{u:extend}
 (r+2a) f\big(y/(r+2a)\big)-C\theta a
       - C\Psi(v/x)\big(a^\rho+P(r+2a,y)\big)-O(1/Q)
\end{equation}
outside probability~$C\exp(-v)$. For~$p_0$ replace the shape term by zero. The anchors only estimate probabilities. The cheap paths between cells themselves witness disjoint occurrence.

\subsection{Large deviations}\label{u:large}

\begin{lemma}\label{u:bounded}
On the sequence~\eqref{u:fail} the parameter~$x$ stays bounded.
\end{lemma}

\begin{proof}
Suppose~$x\to\infty$ and~$w/n$ converges along a subsequence. Fix a large integer~$k$. We use at most~$C_0 k$ tests with positive errors bounded by
\begin{equation}\label{u:unit}
 C k^{-\rho}\Psi(v/x)
\end{equation}
outside probability~$C\exp(-v)$ for~$v\ge1$. Suppose joint thresholds on any subset cost at most the product of the tail bounds to a fixed positive power. This holds for disjoint occurrence of cheap paths and, by H\"older, for a bounded number of classes independent within each class. For fixed~$d>0$, the probability of errors summing to at least~$d$ is then at most
\begin{equation}\label{u:sum}
 C_{k,C_0,d} \exp(-c(C_0,d) k^{\rho/2} x)
\end{equation}
for large~$n$ at fixed~$k$. Indeed truncate at~$d$ and round down strictly in multiples of~$d/(4C_0 k)$. The positive thresholds~$u_i$ still sum to at least~$d/2$. Inverting~\eqref{u:unit} gives exponents~$c x\min(k^\rho u_i,\sqrt{k^\rho u_i})$. Sum the linear terms if they account for at least~$d/4$ of the thresholds, and otherwise use subadditivity of the square root on the others. There are finitely many lists.

\step{Upper deviation}
Join~$k$ successive equal chords of the straight line after rounding, restricting to balls of radius~$C n/k$ about their starts. These costs are independent within a bounded number of classes. The restrictions fail to preserve the free costs with probability at most~$C k \exp(-cn/k)$ by~\eqref{b:length} and~\eqref{b:pres}. This is negligible in the marginal bounds at our finitely many thresholds since~$x=o(n)$. Thus~\eqref{u:pair} gives~\eqref{u:unit}, with total rounding error~$O(k/Q)$. By~\eqref{u:sum} the upper probability is~$o(\exp(-x))$ for large~$k$.

\step{Lower deviation}
Cut a geodesic in~\eqref{u:coord} whenever the maximum norm of its displacement from the last cut reaches~$1/k$. This controls both terms in~\eqref{u:pair}. The overshoot is~$o(1/k)$. Stop after~$M k$ full pieces, reserving the remainder, or at the endpoint, including a possible short piece. Take~$M$ large before~$k$. Put the cuts on a grid of cells of side~$\theta a$, $a=1/(20k)$. At fixed~$M,k,\theta$ the lists of cells are finite.

For a piece of displacement~$(r_i,y_i)$ before the remainder we claim the following bounds up to deficits satisfying~\eqref{u:unit} for each pair of cells. With~$\zeta_0$ subtracted the reduced cost is at least~$-C\theta/k$. With~$\zeta$ subtracted each full piece costs at least
\begin{equation}\label{u:pos}
 c_1/k-C_1 r_i\,,\qquad c_1=1/10\,,\quad C_1=12\,.
\end{equation}
If the center time difference~$r<-a$, reflect the first component of~$\zeta_0$. The norm exceeds the original support by at least~$2(\zeta_0)_1 n|r_i|$, and changing to~$\zeta$ loses at most~$Q|y_i|$. Both bounds then hold by~\eqref{u:support} and~\eqref{b:tail} outside probability~$C_{M,k} \exp(-c_k n)$ over all pairs. Otherwise~$a\le r+2a\le2/k$ and the transverse difference is at most~$2/k$, so~\eqref{u:extend} gives the first bound. For the second, if~$r_i\le1/(3k)$ then~$|y_i|\ge1/k$ and~\eqref{u:coerc} gives at least~$(1-C\theta)/k$ in shape cost, enough since~$r_i\ge-(1+\theta)a$. For larger~$r_i$, use~$f\ge-1$.

With fewer than~$M k$ full pieces sum the first bound, choosing~$\theta$ so the deterministic loss is below~$c_0/2$. A lower deviation requires deficits totaling at least~$c_0/2$. Joint thresholds along the path imply disjoint occurrence of paths between the specified cells with those deficits, so~\eqref{u:sum} applies even to repeated cells.

Otherwise let~$(r',y')$ be the remaining displacement, bounded by~$M+2$ in maximum norm. Sum~\eqref{u:pos} to obtain~$c_1M-C_1(1-r')$ before deficits. For~$r'<-1$ reflection as above makes the remaining reduced cost arbitrarily large. For~$r'\ge-1$ extend by one on each end with~$v=4x$. By~\eqref{u:extend} the remainder costs at least~$-(r'+3)-C(M+3)^{\gamma_0}$ outside probability~$C_{M,k,\theta}\exp(-4x)$. The constant~$C$ is independent of~$M$. If~$w/n\to0$, extended slopes stay bounded by two for large~$n$ at fixed~$M$. Otherwise use the all-direction estimate after~\eqref{u:factor}. Since~$\gamma_0<1$, the combined bound exceeds one for large~$M$.

Choose~$M$, then~$\theta$, then~$k$ so the rate in~\eqref{u:sum} exceeds two. The lower probability is also~$o(\exp(-x))$, contradicting~\eqref{u:fail}.
\end{proof}

\section{Balancing two endpoint penalties}\label{u:pen}

We are left with bounded~$x$ in~\eqref{u:fail}. To differentiate in a lattice endpoint we use it as the center of a smooth penalty. Penalizing both ends also lets us compare free paths with strip crossings.

\subsection{Choosing the faces}\label{u:adapt}

Pass to a subsequence with~$Q/w\to d_*\ge0$. The one-step comparison needs a transverse slope strictly smaller in absolute value than the transverse time constant. If necessary we tilt the faces.

Take~$\sigma=0$ if~$d_*>0$ or~$|p|\le7\mu(e_2)/8$. Otherwise take~$\sigma=\sign t$. Use the coordinates
\begin{equation}\label{u:orient}
 l=x_1+\sigma x_2\,,\qquad j=x_2\,,\qquad
 v=(-\sigma,1)\,,\qquad \Lambda=1+\sigma t\,.
\end{equation}
In these coordinates the transverse slope and time constant are~$p_v=\zeta\cdot v$ and~$\mv=\mu(v)$, respectively. We have~$1\le\Lambda\le2$ and for some fixed~$\kappa_0>0$,
\begin{equation}\label{u:strict}
 |p_v|\le\mv-\kappa_0
\end{equation}
for large~$n$. Indeed the ordinary case follows from~\eqref{u:wbd}. In the other case put~$m=\mu(e_2)$. Then~$|p-p_0|\le Q/w\le m/8$ by~\eqref{u:coerc}. Thus~$m\ge(\zeta_0)_1\ge|p_0|\ge3m/4$ by~\eqref{u:support}, so~$5m/8\le\zeta_1\le9m/8$. As~$p$ has the sign of~$t$, $|p_v|\le3m/8$ while~$\mv\ge m$.

Set~$w'=w/\Lambda$ and use scaled coordinates~$(r,Y)$ with
\begin{equation}\label{u:adapted}
 l=\Lambda nr\,,\qquad j=tnr+w'Y\,,\qquad
 (x_1,x_2)=nr(1,t)+w'Y v\,.
\end{equation}
In~\eqref{u:coord} this is~$(r-\sigma w'Y/n,Y)$. The form~$\zeta$ is unchanged.

\begin{lemma}\label{u:local}
Fix~$H<\infty$ and~$\epsilon>0$. There is~$c>0$ such that simultaneously for all pairs with~$-H\le r_1\le r_2\le H$ in~\eqref{u:adapted}, the reduced free cost from~$(r_1,Y_1)$ to~$(r_2,Y_2)$ is at least
\begin{equation}\label{u:global}
 c|Y_2-Y_1|-\epsilon(|Y_1|+|Y_2|)-J_n\,,
\end{equation}
where~$J_n\ge0$ has all fixed moments bounded uniformly in large~$n$.
\end{lemma}

\begin{proof}
First take~$w'|Y_2-Y_1|\le C_H n$ with~$C_H$ fixed large. Each unit band~$\lfloor Y_i\rfloor=d_i$ needs only boundedly many cells in~\eqref{u:coord}, since~$w'/n$ is bounded. Extend with~$a>C_H+2$ fixed as in Figure~\ref{fig:tilt}. The extended time lies between one and a fixed constant and physical slopes are bounded. By~\eqref{u:coerc} and~\eqref{u:extend} the reduced cost is at least
\begin{equation*}
 |Y_2-Y_1|-C-C v_0^2(1+|d_1-d_2|^{1/2})
\end{equation*}
outside probability~$C\exp(-v_0)$. Hence the chance that~\eqref{u:global} fails for~$J_n=b$ in these bands is at most~$C\exp(-c_\epsilon(b+|d_1|+|d_2|)^{1/4})$, summable with all powers of~$b$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=2.26cm,y=1.40cm,font=\small]
 \fill[window!68] (1.12,-1.4) -- (1.92,-1.4) -- (-.32,1.4) -- (-1.12,1.4) -- cycle;
 \draw[guide] (1.12,-1.4) -- (-1.12,1.4) node[above] {$r=r_1$};
 \draw[guide] (1.92,-1.4) -- (-.32,1.4) node[above] {$r=r_2$};
 \draw[flow,guide] (-1.93,0) -- (2.60,0) node[below left=2pt] {original time};
 \draw[flow,guide] (-1.75,-1.37) -- (-1.75,1.55) node[above] {$Y$};
 \draw[pathA] (.76,-.95) -- (.78,-.63) -- (.69,-.61) -- (.43,-.1) -- (.49,.14) -- (.22,.32) -- (.23,.58) -- (.04,.95);
 \draw[flow,saving] (-1.24,-.95) -- node[midway,below] {$a$} (.76,-.95);
 \draw[flow,saving] (.04,.95) -- node[midway,above] {$a$} (2.04,.95);
 \draw[trace] (-1.24,-.95) -- (2.04,.95);
 \node[markpoint,label=below left:{$(r_1,Y_1)$}] at (.76,-.95){};
 \node[markpoint,label=above right:{$(r_2,Y_2)$}] at (.04,.95){};
 \foreach \x/\y in {-1.24/-.95,2.04/.95}{\draw[fill=white] (\x,\y) circle [radius=1.8pt];}
\end{tikzpicture}
\caption{Extension in the original coordinates, drawn schematically. Labels on the faces use~\eqref{u:adapted}. The two endpoints can be in reverse order in the original time coordinate. Adding two connections of duration~$a$ gives a forward chord between the anchors, shown dashed.}\label{fig:tilt}
\end{figure}

Otherwise the norm exceeds~$\zeta$ by at least~$c_1 S$, $S=n+w'|Y_2-Y_1|$, by~\eqref{u:strict} and the triangle inequality. Since~$Q/w'\le C$, failure with~$c$ small requires a lower deviation of at least~$c_2 S+\epsilon Q(|Y_1|+|Y_2|)+bQ$. Sum~\eqref{b:tail} over individual pairs, using~$O_H(n^2)$ sites per band and~$Q\ge c n^\rho$.
\end{proof}

Here~$c$ is independent of~$\epsilon$. For bounded endpoints and bounded reduced cost, all visits between the endpoint faces are bounded in probability in transverse units. Cut at any visit and add~\eqref{u:global} for both pieces with~$\epsilon<c/2$.

\subsection{From free paths to strip crossings}

Take strips~$0\le l\le N$ with~$N/(\Lambda n)\to h\in(0,\infty)$. For integer heights~$i,j$ write
\begin{equation*}
 X=i/w'\,,\qquad Y=(j-t N/\Lambda)/w'\,,\qquad
 K_N(X,Y)=\frac{D_N(i,j)-\zeta\cdot(N-\sigma(j-i),j-i)}{Q}\,.
\end{equation*}
Thus~$K_N$ is the reduced cost for a crossing. For centers~$a,b\in\R$ put
\begin{equation}\label{u:penmin}
 U_N(a,b)=\inf_{X,Y}
 \left(K_N(X,Y)+\varphi_1(X-a)+\varphi_2(Y-b)\right)\,,
\end{equation}
over these two grids. Fix~$0<\lambda\le1$. If~$d_*=0$ take~$M\ge1$ and
\begin{equation}\label{u:sympen}
 \varphi_1(s)=\varphi_2(s)=M\sqrt{\lambda^2+s^2}\,.
\end{equation}
If~$d_*>0$ then~$\sigma=0$. Approximate the cost of connecting the desired endpoints to the chosen ones by transverse paths. Take~$0<\delta<d_*/4$ and
\begin{equation}\label{u:asympen}
 \varphi_1(s)=\frac{w}{Q}\left((\mv-\delta)\sqrt{\lambda^2+s^2}-p s\right)\,,\qquad
 \varphi_2(s)=\varphi_1(-s)\,.
\end{equation}
Both choices are strictly convex with uniformly bounded first and second derivatives for fixed parameters. By~\eqref{u:strict} or~$\mv-|p|\ge Q/w$, for some~$\kappa>0$ and all large~$n$,
\begin{align}
 &\varphi_i(s)\ge \tfrac12|s|\,,\qquad
   \varphi_1(0)=\varphi_2(0)=:\lambda_N\longrightarrow\lambda_\infty\,,\label{u:penlb}\\
 &\left|p_v+\tfrac{Q}{w'}\varphi'_1(s)\right|,\
   \left|-p_v+\tfrac{Q}{w'}\varphi'_2(s)\right|\le\mv-\kappa
   \qquad(s\in\R)\label{u:penlip}\,,
\end{align}
where~$\lambda_\infty\to0$ as~$\lambda\downarrow0$.

For any free walk between the faces with endpoints~$X,Y$,
\begin{equation}\label{u:trim}
 \text{reduced cost of the walk}
 +\varphi_1(X-a)+\varphi_2(Y-b)\ \ge\ U_N(a,b)-o_\PP(1)
\end{equation}
uniformly over walks in any polynomial-size box and all centers. Here~$o_\PP(1)$ denotes convergence to zero in probability. Keep the piece from the last visit to the initial face before the first hit of the terminal face, to that hit. It lies in the strip and uses no face edges. Each discarded piece with height change~$d$ costs at least~$(\mv-\kappa)|d|-C_\kappa(\log n)^2$ with high probability simultaneously by~\eqref{b:tail}. By~\eqref{u:penlip} this pays for moving both endpoints, including linear terms, up to~$O_\kappa((\log n)^2/Q)$. Free geodesics with polynomially bounded endpoints qualify by~\eqref{b:length} and~\eqref{b:pres}.

\begin{lemma}\label{u:tight}
The minima in~\eqref{u:penmin} are attained and integrable for large~$n$. The functions~$U_N$ are tight for local uniform convergence. For centers in compact windows the minimizing endpoints and all scaled transverse positions of their strip paths are bounded in probability.
\end{lemma}

\begin{proof}
Use~\eqref{u:global} with~$\epsilon=1/4$ and~\eqref{u:penlb} for attainment and an integrable lower bound. Test a free geodesic at~$X=0$, $j$ nearest to~$tN/\Lambda$. By~\eqref{u:pair} and~\eqref{u:trim},
\begin{equation*}
 U_N(0,0)\le 2\lambda_N+\|\varphi'_2\|_\infty/w'+O_\PP(1)\,.
\end{equation*}
With uniform Lipschitz bounds this gives tightness. Under~\eqref{u:sympen} we obtain for all minimizers at zero
\begin{equation}\label{u:collapse}
 (M-\tfrac14)(|X|+|Y|)\le 2M\lambda+M/w'+J_n'
\end{equation}
with~$J_n'$ bounded in probability independently of~$M,\lambda$, taking~$n\to\infty$ first. Under~\eqref{u:asympen} replace~$M-1/4$ by~$1/4$ and~$2M\lambda+M/w'$ by~$C\lambda+C/w'$ independently of~$\delta,\lambda$. Shifting centers by~$O(1/w')$ changes only rounding constants. On compact sets~\eqref{u:global} bounds the endpoints in probability and cutting at visits bounds all path positions.
\end{proof}

\subsection{Balance at the two ends}\label{u:bal}

\begin{proposition}\label{u:det}
Every subsequential limit of~$U_N$ is a deterministic convex function of~$b-a$.
\end{proposition}

\begin{proof}
Suppose~$U_N\Rightarrow U_\infty$ locally uniformly. Let~$M_0\ge1$ bound both penalty derivatives. At almost every~$(a,b)$ the limit is almost surely differentiable by Rademacher and Fubini. There put
\begin{equation*}
 P_1=-\partial_a U_\infty(a,b)\,,\qquad P_2=-\partial_b U_\infty(a,b)\,.
\end{equation*}
We will use two competing penalties at the first end to show
\begin{equation}\label{u:zero}
 \E[(P_1+P_2)(M_0+1-P_1)]=0\,.
\end{equation}
Reversing the strip gives a second identity. Their sum will be the negative of a square.

\step{Choosing one end by a lag}
Here we use the divergence of~$A(n)$. Since~$w'/Q^2\le Z^{-2}$ by~\eqref{u:wbd} and~$Z\ge A(n)$, we may take~$\xi\downarrow0$ with~$w'/(\xi Q^2)\to0$. Replace the first penalty by
\begin{equation}\label{u:two}
 \min\big(\varphi_1(X-a+\xi),\,\varphi_1(X-a-\xi)+2\xi \upsilon\big)\,,
 \qquad |\upsilon|\le M_0+1\,.
\end{equation}
For an independent uniform~$\upsilon$ in this interval let~$X_\upsilon,Y_\upsilon$ minimize and~$A_\upsilon$ denote a first-offer win. Jointly with the cost function and~$\upsilon$,
\begin{equation}\label{u:grad}
 \big(\varphi'_1(X_\upsilon-a),\varphi'_2(Y_\upsilon-b)\big)
 \ \Longrightarrow\ (P_1,P_2)\,.
\end{equation}
Indeed the chosen pair is within~$C\xi$ of minimizing the original objective. Testing it at~$(a+s,b+t')$ bounds the increment of~$U_N$ above by
\begin{equation*}
 -s\varphi'_1(X_\upsilon-a)-t'\varphi'_2(Y_\upsilon-b)+C(s^2+(t')^2)+C\xi\,.
\end{equation*}
In any joint subsequential limit pass this bound at rational~$s,t'$ and use differentiability. This identifies the limiting derivatives, independent of~$\upsilon$. The difference quotient in~\eqref{u:two} without the lag differs from~$\varphi'_1(X_\upsilon-a)$ by~$O(\xi)$, so jointly
\begin{equation}\label{u:wins}
 \one_{A_\upsilon}\ \Longrightarrow\ \one_{\{P_1<\upsilon\}}\,,
\end{equation}
as~$\PP(P_1=\upsilon)=0$.

\step{The one-step comparison}
In physical units take~$c=2\xi Q \upsilon$ and
\begin{align*}
 G_1(i)&=p_v i+Q\varphi_1(i/w'-a+\xi)\,,\\
 G_2(i)&=p_v i+Q\varphi_1(i/w'-a-\xi)\,,\\
 f_0(j)&=-p_v j+Q\varphi_2((j-tN/\Lambda)/w'-b)\,.
\end{align*}
Strict convexity makes~$G_1-G_2$ strictly increasing and~\eqref{u:penlip} gives~\eqref{c:lip}. Use Proposition~\ref{c:shift} with~$\epsilon=\pm1$ in place of its displacement~$\sigma$. The linear terms cancel, so the endpoint expense for a first-offer win is
\begin{equation*}
 \frac{\epsilon Q}{w'}\big(\varphi'_1(X_\upsilon-a+\xi)+\varphi'_2(Y_\upsilon-b)\big)
       +O(Q/(w')^2)\,.
\end{equation*}
With all integer starts available, the new minimum has the same law as the old one. To justify the comparison, truncate the old starts to~$[-L,L]$ and allow all starts in the new field. Subtract the truncated expectation from the new unrestricted one, integrate in~$\upsilon$ and send~$L\to\infty$ at fixed~$n$. The difference tends to zero by equality of laws and monotone convergence using Lemma~\ref{u:tight} and the bounded perturbation. Minimizers stabilize with a fixed tie rule. The integrated loss in~$c$ is bounded uniformly in~$L$ by~\eqref{c:integrable}. Changing to~$\upsilon$, dividing by~$Q/w'$ and using both signs gives
\begin{equation}\label{u:avg}
 \left|\int_{-M_0-1}^{M_0+1}\E\left[\one_{A_\upsilon}
   \big(\varphi'_1(X_\upsilon-a+\xi)+\varphi'_2(Y_\upsilon-b)\big)\right]\diff \upsilon\right|
 \le C\left(\frac{1}{w'}+\frac{w'}{\xi Q^2}\right)\,.
\end{equation}
Pass to the limit by~\eqref{u:grad} and~\eqref{u:wins} to obtain~\eqref{u:zero}.

\step{Reversal}
Rotate the strip by~$\pi$. The coordinates become~$-Y,-X$ up to a common~$O(1/w')$ shift by rounding. As~$\varphi_2(s)=\varphi_1(-s)$, at centers~$(-b,-a)$ the derivatives become~$-P_2,-P_1$ in this coupling. Add the two identities to get
\begin{equation*}
 0=\E[(P_1+P_2)(M_0+1-P_1)-(P_1+P_2)(M_0+1+P_2)]
 =-\E[(P_1+P_2)^2]\,.
\end{equation*}
By Fubini and absolute continuity on lines, first on almost every line and then by continuity,
\begin{equation}\label{u:inv}
 U_\infty(a+s,b+s)=U_\infty(a,b)
 \qquad(a,b,s\in\R)
\end{equation}
in the same realization.

\step{Determinism}
At fixed centers restrict endpoints and paths to~$|Y|\le L$ throughout. This changes the answer with probability tending to zero as~$L\to\infty$ after~$n\to\infty$ by Lemma~\ref{u:tight}. At centers shifted by~$\lceil4L w'\rceil/w'$ use the translated window. Restricted minima are independent. For a bounded strictly increasing continuous transform of the two unrestricted minima, say~$\arctan$, their limiting covariance thus tends to zero with~$L$. But by~\eqref{u:inv} it equals the variance at the original centers for every fixed~$L$. This proves determinism, simultaneously by continuity.

The penalties as functions of endpoint and center are Monge by convexity. Composition with~\eqref{b:monge} and passage to the limit preserve this property, which for a continuous function of~$b-a$ implies convexity by taking equal increments.
\end{proof}

\subsection{The cost at equal centers}\label{u:central}

Write the limit as~$H(b-a)$. We need only
\begin{equation}\label{u:value}
 H(0)\le 2\lambda_\infty\,.
\end{equation}
Take a free geodesic from zero to the site with~$l=kN$ and height nearest~$tkN/\Lambda$, for fixed~$k$ with~$kh\ge2$. Its reduced cost~$Y_k$ is uniformly integrable by~\eqref{u:pair} and
\begin{equation}\label{u:sublinear}
 \limsup_{n\to\infty}\E[Y_k]\le C(kh)^{\gamma_0}\,.
\end{equation}
Cut at successive first hits of the intermediate faces. The transverse positions~$X_j$ are tight by Lemma~\ref{u:local}, with~$X_0=0$ and~$X_k=o(1)$. Apply~\eqref{u:trim} to each piece with the centers at its ends. The strip functionals all converge locally uniformly in probability to the same deterministic limit, since translating the initial heights leaves only common grid shifts of order~$1/w'$. By convexity
\begin{align*}
 Y_k&\ge \sum_{j=1}^k H(X_j-X_{j-1})-2k\lambda_\infty-o_\PP(1)\\
    &\ge k H(X_k/k)-2k\lambda_\infty-o_\PP(1)\,.
\end{align*}
Thus~$k(H(0)-2\lambda_\infty)\le C(kh)^{\gamma_0}$ by~\eqref{u:sublinear}. Send~$k\to\infty$.

\begin{proof}[Proof of Theorem~\ref{u:upper}]
For~$d_*=0$ cut at longitudinal distance~$s=\lfloor\tau\Lambda n\rfloor$ from each end, $\tau$ small and fixed. Use~\eqref{u:sympen} in the middle strip with centers on the reference chord. By tightness and~\eqref{u:value} the selected crossing has reduced cost at most~$2M\lambda+o_\PP(1)$. By~\eqref{u:collapse} we can place both endpoints within~$c\theta\tau$ of the chord with arbitrarily high probability by taking~$M$ large then~$\lambda$ small. Since~$w'/n$ is bounded, for small fixed~$c$ both are in the cells of Lemma~\ref{u:connect} in the original coordinates with~$a=s/(\Lambda n)$. The two connections back to the prescribed endpoints cost at most~$C\theta\tau+C\tau^\rho\Psi(v_0/x)$ outside probability~$C\exp(-v_0)$. Choosing~$v_0$ large and then~$\tau$ small before~$M,\lambda$ gives
\begin{equation}\label{u:posvanish}
 Q^{-1}(T_{n,t}-ng(t))_+\longrightarrow0
 \qquad\text{in probability}\,.
\end{equation}

For~$d_*>0$ use~\eqref{u:asympen} in the full ordinary strip. Connect by free paths with displacements~$wX,-wY$ vertically. Since~$w=O(Q)$ and~$Q\ge c n^\rho$, Proposition~\ref{b:ordinary} bounds their combined reduced cost uniformly on bounded windows by
\begin{equation*}
 \varphi_1(X)+\varphi_2(Y)+(\delta w/Q)(|X|+|Y|)+o_\PP(1)\,.
\end{equation*}
Use~\eqref{u:value} and tightness of~$X,Y$ uniformly as~$\delta,\lambda$ decrease, taking~$n\to\infty$ first. Sending~$\delta,\lambda$ to zero gives~\eqref{u:posvanish}.

The variables~$(T_{n,t}-ng(t))/Q$ are uniformly integrable by~\eqref{u:trial} and~\eqref{u:ampl}. Their means are nonnegative by subadditivity, so~\eqref{u:posvanish} gives convergence to zero in~$L^1$. This contradicts~\eqref{u:fail} since~$x$ stays bounded by Lemma~\ref{u:bounded}. Hence~$A(n)$ is bounded.
\end{proof}

\section{The upper bound rules out corners}\label{u:smooth}

Where the shape bends sharply Theorem~\ref{u:upper} bounds the fluctuations tightly and confines geodesics to a narrow strip. Dependence on a small set of edges then forces a large variance.

\begin{theorem}\label{u:regshape}
Under~\eqref{U}, for each~$0<\rho<1/3$,
\begin{equation}\label{u:forces}
 n\le C R(n,t)\Rbar(n,t)^3\qquad (n\ge1,\ |t|\le1)\,.
\end{equation}
For each~$0<\epsilon<1/2$ we have
\begin{equation}\label{u:smoothness}
 \dd_t(u)\le C_\epsilon u^{3/2-\epsilon}
 \qquad(|t|\le1,\ 0<u\le1)\,.
\end{equation}
In particular the norm on the Euclidean unit circle is of class~$C^{1,1/2-\epsilon}$.
\end{theorem}

\begin{proof}
Take~$|t|\le1$ and set~$Q=\Rbar(n,t)$, $R=R(n,t)$, $n\dd_t(w/n)=Q$. Dilating the argument in~\eqref{u:R} by~$Q/R\ge1$ gives, with~\eqref{u:rough} and~\eqref{u:Rbound},
\begin{equation}\label{u:wactual}
 c Q\le w\le R Q\le Q^2\,,\qquad
 c n^\rho\le Q\le C\sqrt n\,.
\end{equation}
Repeat~\eqref{u:pair},~\eqref{u:cap} and~\eqref{u:extend} with~$x=Z=1$, using Theorem~\ref{u:upper} and~$\sqrt w\le Q$. Choose~$p$ by~\eqref{u:width}, $\sigma=0$ if~$|p|\le7\mu(e_2)/8$ and~$\sigma=\sign t$ otherwise. Then~\eqref{u:strict} holds uniformly. Lemma~\ref{u:local} and~\eqref{u:tail} thus place every visit between the faces of every geodesic to~$(n,\nearest{nt})$ in
\begin{equation}\label{u:tube}
 \{(l,j):0\le l\le n+\sigma\nearest{nt}\,,\ |j-tl/\Lambda|\le C_0 w\}
\end{equation}
with probability at least~$3/4$ for large~$C_0$ and~$n$.

We now use the argument of Newman and Piza~\cite[Sections~3 and~6]{NP} for the Wehr--Aizenman inequality~\cite{WA}. Fix a measurable geodesic~$\pi$. With probability at least~$1/2$ it has~$cn$ heavy edges there. Take the piece between the first hit of~$l=\lfloor3n/4\rfloor$ and the preceding last visit to~$l=\lfloor n/4\rfloor$. For all possible endpoints in the tube simultaneously, $T^+-T\ge cn$ with high probability by~\eqref{b:strictest} and Proposition~\ref{b:ordinary} for both laws. Apply Lemma~\ref{b:strict}.

For each edge~$e$,
\begin{equation}\label{u:cov}
 \Cov[T_{n,t},\one_{\{\tau_e\ge v_*\}}]
 \ge c\PP(e\in\pi,\ \tau_e\ge v_*)\,.
\end{equation}
Indeed condition on all other weights and use the two-sample covariance identity. The products of differences are nonnegative. On the event on the right, a second weight at most~$(\Tmin+v_*)/2$ decreases the cost by at least~$(v_*-\Tmin)/2$. Sum over the tube and square. By Cauchy--Schwarz and independence of the indicators,
\begin{equation*}
 c n^2\le C n w\,\Var[T_{n,t}]\le C n w\, Q^2\,.
\end{equation*}
Thus~$n\le C w Q^2\le C R Q^3$ as claimed.

By~\eqref{u:Rbound},~\eqref{u:forces} implies
\begin{equation*}
 R(n,t)\ge c n^\beta\,,\qquad \beta=\frac{1-3\rho}{4-6\rho}\,.
\end{equation*}
This passes to real lengths by~\eqref{u:timeR}. If~$\dd_t(u)>0$ take~$s=u/\dd_t(u)^2$, tending to infinity uniformly as~$u\downarrow0$ by the Lipschitz bound on~$g$. By~\eqref{u:R}, $R(s,t)=u/\dd_t(u)$, so
\begin{equation*}
 \dd_t(u)\le C u^{(1-\beta)/(1-2\beta)}= C u^{3/2-3\rho/2}\,.
\end{equation*}
Take~$\rho=2\epsilon/3$. The right and left secants differ by~$2\dd_t(u)/u$, giving differentiability. The common secant at~$t,t+u$ differs from either derivative by at most this bound at the respective point. Use the symmetries of the square to cover the circle.
\end{proof}

\paragraph{Conventions from Section~\ref{s:orient} on.}
We use ordinary strips, with~$\mv=\mu(e_2)$, and write
\begin{equation}\label{u:gradmu}
 \zeta(e)=\nabla\mu(e)\quad (e\ne0)\,,\qquad
 p=g'(t)\,,\qquad \ell_t(v)=g(t)v_1+p(v_2-tv_1)\,.
\end{equation}
Thus~$\ell_t$ is the supporting form~$\zeta(1,t)$ acting on~$v$. From here on~$p$ denotes this derivative whenever~$t$ is fixed, replacing the symmetric secant of~\eqref{u:width}. Uniformly for~$|t|\le1$,
\begin{equation}\label{u:vert}
 |g'(t)|\le \mv-4\kappa
\end{equation}
for some~$\kappa>0$. Indeed differentiability at the coordinate axes implies~$\mu(1,1)<2\mv$, since equality would give the support~$(\mv,\mv)$ at~$e_1$ as well as~$(\mv,0)$. By symmetry~$g'(1)=\mu(1,1)/2$. Since~$g'$ is nondecreasing and odd, this proves~\eqref{u:vert}.

\contentsgroup{The scale of the fluctuations}
\section{The direction of a path at a contact}\label{s:orient}

We now move the starts apart. The aim is to save time on edges left unused by the translation. A loss requires a route to double back near a contact. To rule this out we compare supporting vectors along the path. Directions with a common support may still differ, but they point into a common half-plane.

For unit vectors~$e,e'$,
\begin{equation}\label{s:dual}
 |\zeta(e)-\zeta(e')|
 \le C\big(\mu(e)-\zeta(e')\cdot e\big)^{1/5}\,.
\end{equation}
Indeed~$\mu-\zeta(e')\cdot(\,\cdot\,)$ is nonnegative and~$C^{1,1/4}$ on~$1/2\le |x|\le2$. Testing opposite its gradient at~$e$ bounds the gradient by~$(\mu(e)-\zeta(e')\cdot e)/s+C s^{1/4}$ for~$0<s\le1/2$. Optimize.

For~$|p|\le\mv-\kappa$, the solutions of~$g'(t)=p$ form a nonempty bounded interval, uniformly bounded at fixed~$\kappa$, since~$g'(\pm\infty)=\pm\mv$. For some~$\beta>0$,
\begin{equation}\label{s:forward}
 |e|=1\,,\quad |\zeta(e)-\zeta(1,t)|\le \beta\,,\quad |g'(t)|\le\mv-\kappa
 \quad\Longrightarrow\quad e_1\ge\beta\,.
\end{equation}
It suffices by compactness to check positivity when the supporting vectors coincide. The first entry of~$\zeta(1,t)$ is positive since~$g(t)\ge\mv |t|$ and~$|g'(t)|<\mv$. A negative~$e_1$ is impossible by reflection and~$e_1=0$ would require~$|p|=\mv$.

On a walk within three of optimal between its endpoints, compare two displacements of lengths comparable to~$r$, both incident to~$x$ and oriented in path order. Suppose the relevant distances differ from the norm by at most~$C\delta r$, $\delta r\ge1$. For nested pieces with the first inside the second,
\begin{equation}\label{s:angle}
 \mu(v_1)+\mu(v_2-v_1)-\mu(v_2)\le C\delta r+3\,.
\end{equation}
Subtracting the support at~$v_2$ gives~$|\zeta(v_1)-\zeta(v_2)|\le C\delta^{1/5}$ by~\eqref{s:dual}. For pieces on opposite sides compare both to the support of their sum, which cannot vanish in displacement for small~$\delta$.

\subsection{Local estimates in a strip}\label{s:tests}

Consider the ordinary strip of length~$n$. For large dyadic~$r$, a vertex~$x$, and~$r^{-1/10}\le\delta\le\delta_0$ with~$\delta_0$ small, we use the following tests within the square~$B(x,r)$.
\begin{enumerate}
\item Every pair~$u,v$ has~$d(u,v)\ge\mu(v-u)-C\delta r$ and a prescribed connection of length at most~$C(|v-u|+1)$ and cost at most~$C(|v-u|+\delta r)$.
\item If~$n\ge10\delta r$, every such pair has~$d(u,v)\le\mu(v-u)+C\delta r$.
\end{enumerate}
Include also the tests of~\eqref{c:coarse}. These requirements can be imposed on a local event determined within~$B(x,C_*r)$ with failure probability at most
\begin{equation}\label{s:fail}
 C\exp(-c_1\delta^4 r)\,.
\end{equation}
Test lower bounds locally by~\eqref{b:tail}, excluding cheap paths to the enlarged boundary by~\eqref{b:length}. Use~\eqref{b:pres} for prescribed connections. For upper bounds move endpoints inward by at most~$2\delta r+2$ to distance at least~$\delta r$ from the faces. Cut the chord into~$O(1/\delta)$ steps of length at most~$c_2\delta r$ and round. By Proposition~\ref{b:ordinary} and~\eqref{b:length}, for small~$c_2$ paths in the enlarged square and strip with errors at most~$\delta^2 r$ exist except with probability as in~\eqref{s:fail}, including polynomial union bounds. Add short connections and~$O(1/\delta)$ for rounding. In the plane the two-sided test holds without the width restriction.

For straightness on the lattice see Newman~\cite[Proposition~3.2]{New}. We adapt the strip comparison of Armstrong and Bou-Rabee~\cite[Lemmas~2.4--2.5]{AB}. At this stage we control changes in supporting vectors in place of changes in direction.

\begin{lemma}\label{s:strip}
For each pair on opposite faces with~$|g'((j-i)/n)|\le\mv-\kappa$, we have with overwhelming probability, uniformly in the pair,
\begin{equation}\label{s:stripbd}
 0\le D_n(i,j)-T(s_i,z_j)\le C(\log n)^C\,.
\end{equation}
\end{lemma}

\begin{proof}
Use full-plane tests about both endpoints at all dyadic radii above~$(\log n)^D$ with~$\delta=r^{-1/10}$, $D$ large. With overwhelming probability a free geodesic stays within~$C n$ by~\eqref{b:length} and~\eqref{b:pres}. Compare any displacement from an endpoint of length~$r$ above the cutoff to the full chord by doubling radii along the path up to~$n/3$ and then using the full chord. Orient in path order. The errors in supporting vectors by~\eqref{s:angle} sum to~$O(r^{-1/50})$. By~\eqref{s:forward} outside both endpoint balls of radius~$(\log n)^D$ the path stays in the open strip. Its last exit from the first ball precedes its first entrance to the other, since returning would violate the upper test between visits and the lower tests at order~$n$. Replace both ends by prescribed strip connections using~\eqref{b:pres}.
\end{proof}

\subsection{Tests at a random contact}

Assume~$(\cts_a)$ of~\eqref{c:bound} for some fixed~$a>0$. Put~$b_1=a/10$ and use
\begin{equation*}
 \delta_r=(\log r)^{-b_1}
\end{equation*}
in the local tests, starting at sufficiently large radii. Let~$\mathcal L_x(l)$ be the event that the tests hold at~$x$ and its strip neighbors at every dyadic radius~$r\ge l$. For large~$l$ and every fixed~$C_0$,
\begin{equation}\label{s:bad}
 \int_\R\sum_x\PP(E_x(C_0 l,c),\ \mathcal L_x(l)^c)\,\diff c
 \le C\exp\left(-\frac{c_1 l}{(\log l)^{4b_1}}\right)\,.
\end{equation}
Choose dyadic~$l_1\asymp(1+C_0)l$ above~$(1+C_0)l$. Apply Lemma~\ref{c:erase} at the largest failing radius above~$l_1$, or at~$l_1$ for the union of earlier failures. Its regularity hypothesis holds because the tests include~\eqref{c:coarse}. Multiply~\eqref{s:fail} at radius~$r$ by~$C(r^3+J(Cr))$, using the sum of the failure bounds from~$l$ to~$l_1$ at the first radius. The sum satisfies~\eqref{s:bad} by~$(\cts_a)$ since~$4b_1<a$.

Let~$H_x\ge1$ be a bounded constant plus the sum of the weights on a deterministic set of at most~$C_0 l$ edges within distance~$C_0 l$ of~$x$. For~$C_1$ sufficiently large,
\begin{equation}\label{s:big}
 \int_\R\sum_x\E[H_x\one_{\{H_x>C_1 l\}}\one_{E_x(H_x,c)}]\,\diff c
 \le C\exp\left(-\frac{c_1 l}{(\log l)^{4b_1}}\right)\,.
\end{equation}
For dyadic~$h$ and~$h/2<H_x\le h$, use allowance~$h$. On~$\mathcal L_x(h)^c$ apply~\eqref{s:bad}. Otherwise apply Lemma~\ref{c:erase} at~$h$ to~$H_x>h/2$, of probability at most~$C\exp(-c_1 h)$. Sum as in~\eqref{c:integrable}.

\subsection{The choice of translation distance}\label{s:m}

Use either of the two systems of starts in Section~\ref{c:def}, all within~$[-C_0 n,C_0 n]$, and terminal price
\begin{equation}\label{s:terminal}
 f_0(y)=-p y+f_1(y)\,,\qquad |p|\le\mv-2\kappa\,,\qquad \Lip f_1=o(1)\,.
\end{equation}
We will use two choices of an integer~$m$.
\begin{enumerate}
\item Assuming~$(\cts_a)$ for any fixed~$a>0$, take
\begin{equation}\label{s:firstm}
 m=\left\lceil\frac{\log n}{(\log\log n)^4}\right\rceil\,.
\end{equation}
\item Assuming~$(\cts_{200})$, take~$m$ a sufficiently large constant, independent of~$n$.
\end{enumerate}
Theorem~\ref{c:main} gives the first hypothesis. With~$m$ growing, Sections~\ref{s:separate}--\ref{f:flat} yield the weak bound~\eqref{f:initial}. This suffices for Proposition~\ref{f:allC}, which gives~$(\cts_a)$ for every~$a$. We then repeat the argument with constant~$m$. Unless specified, the estimates hold for either choice.

\begin{lemma}\label{s:orientlem}
For either choice there is an event~$\mathcal G_n$ of overwhelming probability on which the following holds for all large~$n$. Consider a route of cost at most~$U+3$ and a vertex~$x$ on it where the tests centered at~$x$ hold for every dyadic~$r\ge m/100$ with~$\delta=\delta_r$. Every displacement between~$x$ and another vertex on that route at distance at least~$m/4$, in route order, has first component at least~$\beta$ times its length. Here~$\beta>0$ is fixed, and in the second choice we take~$m$ sufficiently large.
\end{lemma}

\begin{proof}
As for~\eqref{c:apriori}, uniformly over these~$O(n)$ starts, routes within~$h$ of optimal for their own start stay within distance
\begin{equation}\label{s:radius}
 C(n+h+Y)
\end{equation}
of zero with~$\PP(Y>s)\le C\exp(-c_1 s)$. The factor~$O(n)$ is absorbed in the tail beyond~$Cn$. Include in~$\mathcal G_n$ confinement to~$[-C n,C n]^2$ for~$h=3$ and the local tests throughout this box at dyadic
\begin{equation*}
 r\ge r_0=(\log n)(\log\log n)^{10}\,,\qquad
 \delta=(\log n/r)^{1/10}\,.
\end{equation*}
This costs less than any inverse power by~\eqref{s:fail}. The width restriction holds up to radius~$C n$.

Take~$g'(t)=p$. Compare a route from~$s_i$ to one ending nearest~$i+nt$. The tests at order~$n$ and~$\Lip f_1=o(1)$ show that before prices the cost exceeds~$\ell_t$ of its displacement by at most~$o(n)$. Cut at~$x$ and any other visit. The three norm costs minus the support are nonnegative with sum~$o(n)$ by the lower tests. Thus all displacements at~$x$ of length at least~$n/3$ have supporting vector within~$o(1)$ of~$\zeta(1,t)$.

One side at~$x$ reaches~$n/2$. On this side double radii from~$r\ge m/4$ to~$n/3$, using a point at~$n/2$ for the last comparison if needed. The farther point may come first. Use~\eqref{s:angle} with the containing subwalk in either case. Compare shorter displacements on the other side at equal radii. Test on dyadic squares with radii between~$4r$ and~$8r$.

For constant~$m$ use the tests at~$x$ throughout, giving total error bounded by
\begin{equation*}
 \sum_{j\ge\log_2(m/100)} j^{-b_1/5}=o(1)\qquad(m\to\infty)\,,
\end{equation*}
since~$b_1=20$. For~\eqref{s:firstm}, above~$r_0$ use~$\mathcal G_n$, giving a sum of~$O((\log n/r_0)^{1/50})$. Between~$m/100$ and a fixed multiple of~$r_0$ the sum is at most
\begin{equation*}
 C\big(1+\log\log\log n\big)(\log\log n)^{-b_1/5}=o(1)\,.
\end{equation*}
In either case apply~\eqref{s:forward} to conclude.
\end{proof}

\section{A gain from separating the starts}\label{s:separate}

Under the assumptions of Section~\ref{s:m}, translate family~$1$ by~$-m e_2$ and leave family~$2$ fixed. The coupling in the proof of Proposition~\ref{c:shift} applies unchanged with~$\sigma=-m$. In the new field allow at least the transferred routes, with endpoint terms exceeding the old ones by at most~$\epsilon_{\rm end}\ge0$ in total. Denote the minimum by~$U'$. We will find a saving at a fixed scale and then make the expected expense of lost edges smaller by increasing~$m$.

\subsection{The transfer expense}\label{s:loss}

\begin{lemma}\label{s:losslem}
There is a nonnegative~$L_m(c)$ from the old field bounding the increase of edge costs on any subset of the traversals of a route of cost at most~$U+3$ that has its own strict type throughout and visits each vertex at most twice. In particular~$U'\le U+\epsilon_{\rm end}+L_m(c)$ for almost every lag, almost surely. For the growing choice of~$m$,
\begin{equation}\label{s:lossbd}
 \int_\R \E[L_m(c)]\,\diff c=o(1)\,.
\end{equation}
For the constant choice the upper limit as~$n\to\infty$ of this integral tends to zero as~$m\to\infty$.
\end{lemma}

\begin{proof}
The downward vertical ray from the end of a path from the upper start must meet any disjoint crossing from the lower start. Otherwise extending the path by this ray to the bottom of a large rectangle would give disjoint connections of alternating boundary points. Extend the starts and ends past the faces if necessary and erase loops. Rays here are geometric.

If an edge out of~$x$ on a route of type~$1$ loses its copy, an endpoint of the edge~$m$ below has a strict prefix of type~$2$. Its start is higher and the prefix disjoint from the route. The ray argument gives a vertex on the route within one of~$x_1$ horizontally and at least~$m-1$ below~$x_2$, contradicting Lemma~\ref{s:orientlem} under its tests. For type~$2$ use an upward ray.

Let~$H_x$ be ten plus the sum of strip weights incident to vertices within three horizontally and~$m+3$ vertically of~$x$. This bounds the conflicting weight and the distance in passage time to the opposite type, even at a face. Since~$D(x)+V(x)\le U+3$ we may take
\begin{equation}\label{s:lossdef}
 L_m(c)=2\sum_x H_x\one_{E_x(H_x,c)}
 \big(\one_{\mathcal L_x(m/100)^c}+\one_{\mathcal G_n^c}\big)\,.
\end{equation}
A winning path has its own strict type throughout. For~$H_x>C_1m$ use~\eqref{s:big}, and otherwise use~\eqref{s:bad} at~$l=m/100$. On~$\mathcal G_n^c$ apply Cauchy--Schwarz. Indeed the count of contacts at allowance~$C_1m$, integrated over~$c$, has polynomial second moment by~\eqref{c:band} and~\eqref{s:radius}, since each gives a route via~$x$ within~$3C_1m$ of optimal for its start.
\end{proof}

\subsection{A change of type}\label{s:switch}

Write~$\Delta=u_1-u_2$. For the saving we use the interval of lags
\begin{equation}\label{s:interval}
 \Delta+1<c<\Delta+2\,.
\end{equation}
Family~$1$ wins. Take a path~$\pi_2$ of family~$2$ to the right face at total cost at most~$U+3$, starting with strict type~$2$ and meeting strict type~$1$. Require every prefix to realize the arrival from family~$2$ alone. This holds for a family optimizer, or for a geodesic between its endpoints with a singleton start.

Along~$\pi_2$ the difference~$A_1-A_2$ is nonincreasing. For each field only countably many lags give ties between the two families, as each vertex excludes one lag. Omit those lags and let~$z$ be the last vertex of strict type~$2$, followed by~$z'$ of strict type~$1$. Follow a minimizing prefix of family~$1$ to~$z'$ and then~$\pi_2$, obtaining a walk~$\pi_1$ of strict type~$1$ and cost at most~$U+3$, visiting each vertex at most twice. In particular
\begin{equation}\label{s:contact}
 E_z(3+\tau_{\{z,z'\}},c)\quad\text{holds.}
\end{equation}
Write~$\mathcal S(c)$ for~\eqref{s:interval} with such a switch and starting heights separated by at least~$m\log n$.

\begin{proposition}[Saving at a switch]\label{s:save}
For each~$\epsilon>0$ there is~$p_*>0$ with the following property, for all sufficiently large~$n$ and, in the constant case, all sufficiently large fixed~$m$. There are events~$\mathcal S_0(c)\subseteq\mathcal S(c)$ in the old field with
\begin{equation}\label{s:except}
 \int_\R\PP(\mathcal S(c)\setminus\mathcal S_0(c))\,\diff c\le\epsilon\,.
\end{equation}
On~$\mathcal S_0(c)$, conditionally on the old field, with probability at least~$p_*$,
\begin{equation}\label{s:saving}
 U'\le U+\epsilon_{\rm end}+L_m(c)-2\,.
\end{equation}
The constant~$p_*$ is independent of~$m$ above the cutoff.
\end{proposition}

Choose paths measurably and fix a large integer~$S$. To impose~$\mathcal L_z(\sqrt S)$ use~\eqref{s:contact} with allowance~$H_z$ equal to three plus the sum of weights incident to~$z$. For~$H_z\le C_1\sqrt S$ use~\eqref{s:bad} with~$l=\sqrt S$, and above this cutoff use~\eqref{s:big}. Summing over~$z$, we lose~$o(1)$ in integrated probability as~$S\to\infty$. For~$\mathcal G_n$ the loss is~$o(1)$ as~$n\to\infty$ since the lag interval has length one.

For fixed~$D$ the switch lies more than~$DS$ from the initial face for large~$n$. Indeed one incoming displacement has length at least~$(m\log n-1)/2$. Apply Lemma~\ref{s:orientlem} at~$z$ or~$z'$, with~$m/100\ge\sqrt S$.

Take~$m$ a sufficiently large multiple of~$DS$ and a strip vertex~$y\in B(z,DS)$. The downward ray from~$y-me_2$ stays within~$DS+1$ horizontally of~$z'$ and at least~$m-DS-1$ below it. By Lemma~\ref{s:orientlem} it misses~$\pi_1$. The ray argument of Lemma~\ref{s:losslem} now forces~$y-me_2$ to have strict type~$1$. Thus each edge in the square, translated down by~$m$, receives either its own old weight or a fresh weight independent of the old field. The latter is certain when both original endpoints have strict type~$2$.

\subsection{The geometry near a switch}\label{s:cone}

The translated family~$1$ needs a path of type~$2$. We place it along an extreme direction of the incoming cone and use differentiability to reach it at small cost.

\begin{lemma}\label{s:detour}
There are constants~$D<\infty$ and~$c_*>0$ with the following property at a switch satisfying the preceding tests. For~$S$ large, then~$m$ sufficiently large depending on~$S$ and~$n$ sufficiently large, a portion of the prefix of~$\pi_1$ ending at~$z'$ has a replacement in~$B(z,D S)$ consisting of three paths. The middle path has strict type~$2$ throughout. Charging~$\Tmin$ per edge on this middle path and the old costs on the other two, the replacement saves at least~$c_* S$.
\end{lemma}

\begin{proof}
Scale about the switch by~$X=(x-z)/S$. If the assertion fails, take counterexamples with~$S\to\infty$, $m/S,n/m,z_1/S\to\infty$, taking~$m$ large after~$S$ in the constant case. On each bounded set strip distances divided by~$S$ differ from the norm by~$o(1)$ by~$\mathcal L_z(\sqrt S)$. We work along subsequences with uniform constants.

\step{A common supporting vector}
Set~$z^{(1)}=z'$ and~$z^{(2)}=z$ for the ends of the two incoming portions in this proof. There is a vector~$q$ supporting~$\mu$ such that all limits of bounded incoming displacements~$(z^{(i)}-x)/S$ along the two prefixes, and of bounded outgoing displacements~$(x-z)/S$ along the common continuation, belong to
\begin{equation}\label{s:coneform}
 \mathcal K=\{v:\mu(v)=q\cdot v\}\,.
\end{equation}
If~$(n-z_1)/S\to\infty$, take a point on the common suffix at distance~$S$ from~$z$ up to rounding, with limiting displacement~$e$. For either route, the subwalk from an incoming vertex to this point is within three of optimal. This gives equality in the limiting triangle inequality, so a support of the sum supports both summands and equals~$q=\zeta(e)$. Use in turn one unit incoming displacement to obtain the assertion for outgoing ones.

Otherwise take~$(n-z_1)/S$ bounded and~$q$ a limit of~$\zeta(1,t)$ with~$g'(t)=p$ in~\eqref{s:terminal}. From each vertex~$x$ in a fixed scaled ball the remainder is within three of optimal with terminal price. Its terminal height~$y$ satisfies~$|y-x_2|=O(S)$ by comparison with a horizontal exit, since the price saves at most~$(\mv-\kappa)|y-x_2|$ and the lower test at radius comparable to~$S+|y-x_2|$ has error~$o(S+|y-x_2|)$. Compare now to the rounded exit of slope~$t$. The local strip tests and~$\Lip f_1=o(1)$ bound the remaining cost before prices minus~$\ell_t$ by~$o(S)$. Split at the switch for earlier vertices, or start at the switch and split at a later vertex. Nonnegativity of the norm minus the support gives~\eqref{s:coneform}. Here~$q_1>0$ and~$e_1\ge\beta$ for unit~$e\in\mathcal K$ by~\eqref{s:forward}.

\step{Placing the middle path}
Let~$\mathbf n_q$ be the counterclockwise unit normal to~$q$, and use the positively oriented coordinates
\begin{equation*}
 \xi=q\cdot X\,,\qquad \eta=\mathbf n_q\cdot X\,.
\end{equation*}
Choose~$v$ minimizing~$\mathbf n_q\cdot v$ on the compact nonempty set~$\{\mu(v)=q\cdot v=1\}$. At~$\xi=-s<0$ every limiting incoming position has~$\eta\le-s\mathbf n_q\cdot v$. Thus, for small fixed~$\delta>0$, the band
\begin{equation}\label{s:band}
 X=-s v+d\mathbf n_q\,,\qquad 3/4\le s\le9/4\,,\quad \delta/2\le d\le 2\delta
\end{equation}
lies strictly above those positions. It misses the interpolated~$\pi_2$ for large indices by compactness, since outgoing limits have~$\xi\ge0$. Both faces recede or, near the terminal face, $v_1\ge\beta|v|$, so the band lies inside the strip for small~$\delta$. The lengths of~$v,q$ are uniformly bounded above and away from zero.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=2.55cm,y=1.62cm,font=\small]
 \fill[window] (0,0) -- (-2.82,-1.13) -- (-2.82,1.13) -- cycle;
 \draw[trace] (-2.82,1.13) -- (0,0) -- (-2.82,-1.13);
 \draw[guide,flow] (-2.91,0) -- (1.04,0) node[right] {$\xi$};
 \draw[guide,flow] (0,-1.3) -- (0,1.51) node[above] {$\eta$};
 \draw[pathA] (-2.82,-.81) -- (-2.36,-.72) -- (-2.12,-.38) -- (-1.64,-.33) -- (-1.26,-.37) -- (-.57,-.14) -- (-.25,-.055) -- (0,0);
 \draw[pathB] (-2.82,.48) -- (-2.26,.34) -- (-2.16,.52) -- (-1.60,.25) -- (-1.34,.34) -- (-.79,.15) -- (-.53,.115) -- (0,0);
 \draw[line width=1.05pt] (0,0)--(.29,.06)--(.43,.16)--(.94,.21);
 \draw[saving,line width=5.5pt,opacity=.19] (-2.25,1.14) -- (-.75,.54);
 \draw[saving,flow,line width=1.35pt] (-2,1.04) -- (-1,.64);
 \draw[guide,flow,densely dotted] (-1.5,-1.18) -- (-1.5,.84);
 \node[markpoint,label=below right:{$z$}] at (0,0){};
 \node[above,text=saving] at (-1.53,1.08) {$-s v+\delta\mathbf n_q$};
 \node[below] at (-2.33,-.96) {$-\mathcal K$};
 \node[text=lowerline,below] at (-.96,-.50) {$\pi_1$};
 \node[text=upperline,above] at (-2.50,.43) {$\pi_2$};
\end{tikzpicture}
\caption{A switch in scaled coordinates, schematically. The two incoming paths approach the shaded cone. The short directed segment lies beyond its upper edge. The dotted traversal has net crossing number one with~$\pi_2$, putting this segment on the left of the oriented path.}\label{fig:cone}
\end{figure}

\step{The side of~$\pi_2$}
Extend~$\pi_2$ horizontally beyond both faces to the boundary of a larger rectangle, separating it into two sides. The lower start is on the right in path orientation. To see the band is on the left, traverse a generic line~$\xi=\xi_0$ near~$-3/2$ upward from~$\eta=-B$ to~$X=\xi_0 v+\delta\mathbf n_q$ as in Figure~\ref{fig:cone}. Avoid projections of vertices. Take~$B$ uniformly large so~$-\mathcal K$ at this projection lies above~$-B+1$, possible since~$\mu(-X)=-\xi_0$ there. The extensions miss the segment. Near the terminal face the terminal projection has nonnegative limit and~$q_1>0$.

Consider the last approach of the prefix from distance~$AS$ to~$z$, with~$A\gg B$. No earlier part visits this segment since the approach alone costs~$cAS-o(S)$ whereas a direct strip path to~$z$ costs at most~$CBS+o(S)$. The approach stays within~$AS+1$ and starts at projection below~$-2$. By~\eqref{s:coneform} all its crossings of~$\xi=\xi_0$ occur on the segment for large indices, uniformly for~$\xi_0$ near~$-3/2$. No later portion meets the segment. The number of crossings in increasing~$\xi$ minus those in decreasing~$\xi$ is one by the endpoint projections. Each increasing crossing takes the upward traversal from right to left and each decreasing crossing does the reverse. The traversal thus ends on the left, as does the entire connected band.

\step{Reaching the band}
On each prefix choose~$a_i$ on its last approach from distance~$A S$ to~$z^{(i)}$, up to rounding. By~\eqref{s:coneform} and differentiability, $\zeta(z^{(i)}-a_i)\to q$. For~$x$ in the band we have, uniformly,
\begin{equation}\label{s:reach}
 d(a_i,x)\le d(a_i,z^{(i)})+q\cdot(x-z)+C A^{-1/4}S+o(S)\,.
\end{equation}
Expand~$\mu(x-a_i)$ about~$z^{(i)}-a_i$ by~$C^{1,1/4}$ regularity at unit scale, then use the local tests. The constant is independent of~$A$, the term~$o(S)$ for fixed~$A$.

For~$i=2$ this gives~$D(x)\le D(z)-S/2$ throughout the band if~$A$ is large. A strict prefix of type~$1$ to~$x$ would meet~$\pi_2$ by the side assertion. It cannot meet the strict prefix of type~$2$ or the suffix, where~$D\ge D(z)-3$ by the cost bound~$U+3$ and nonnegativity after~$z$. Thus the entire band has strict type~$2$.

\step{The replacement}
Join the sites nearest~$-2v+\delta\mathbf n_q$ and~$-v+\delta\mathbf n_q$ in scaled coordinates by a shortest path. Round along the larger coordinate, inserting single steps in the other. The path stays within bounded physical distance of the segment, hence in the band, and has~$S|v|_1+O(1)$ edges.

Join from~$a_1$ to its start and from its end to~$z'$ by minimizing strip paths. By~\eqref{s:reach} and~$\mu(v)=1$ these cost at most
\begin{equation*}
 d(a_1,z')-2S+C A^{-1/4}S+o(S)\,,\qquad S+C\delta S+o(S)
\end{equation*}
respectively. Both stay in~$B(z,DS)$ for~$D$ a large multiple of~$A$, by the lower test at order~$DS$. Since~$1-\Tmin|v|_1$ has a uniform positive lower bound by~\eqref{b:strictest}, choose~$\delta$ small and~$A$ large to obtain a uniform saving~$c_* S$, a contradiction.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{s:save}]
Choose~$S$ with exceptions below~$\epsilon$ and~$c_* S>6$, then~$m$ large. Use the replacement on the translated~$\pi_1$. Its middle path has unused destinations throughout. Require every fresh destination on the three paths to have value at most~$\Tmin+\eta_S$. There are at most~$C_D S^2$ traversals since the paths are simple. Choose~$\eta_S>0$ with~$C_D S^2\eta_S\le1$. Conditionally on the old field this costs probability at least~$\nu([\Tmin,\Tmin+\eta_S])^{C_D S^2}=:p_*>0$ and saves more than five, since on the connecting paths each fresh edge adds at most~$\eta_S$. The remaining traversals transfer at expense at most~$L_m(c)$ and~$\pi_1$ cost at most~$U+3$.
\end{proof}

\section{Pinning the destination}\label{s:pin}

To make two paths meet, give them a common preferred terminal height~$a$, the \emph{pin}. The penalty will be weak enough to move the pin and strong enough that an optimal terminal vertex for one path is nearly optimal for the other.

Fix~$c_0>0$ and~$C_0<\infty$. Use starts in~$[-l,l]$, an interval of terminal heights of the same radius about~$a_0$, and a slope~$p$ with
\begin{equation}\label{p:regime}
 \begin{gathered}
 n^{c_0}\le l\le C_0 n\,,\qquad |a_0|\le C_0 n\,,\qquad
 |p|\le\mv-2\kappa\,,\\
 \sup_{|y-a_0|\le3l}|g'(y/n)-p|\le(\log n)^{-40}\,.
 \end{gathered}
\end{equation}
For an arbitrary deterministic centering~$b_0$ let
\begin{equation}\label{p:pin}
 \widehat F_i(a)=\min_{y\in\Z}\{D_n(i,y)-p(y-i)+\lambda|y-a|\}-b_0\,,
 \qquad \lambda=(\log n)^{-3}\,.
\end{equation}

We integrate a truncated minimum over the lag to obtain a function of the two costs bounded by~$2H^2$. By Proposition~\ref{s:save}, each displacement by~$m$ lowers its expectation by a fixed amount, up to the cost of moving the pin. Averaging over the pin controls this error. We can then sum over order~$l/m$ displacements.

\begin{proposition}\label{p:small}
Use either choice of~$m$ in Section~\ref{s:m}, fixing one sufficiently large constant in the second choice. Suppose~$H\to\infty$, $H=o(l)$ and
\begin{equation}\label{p:hyp}
 \PP(|\widehat F_i(a)|\le H/4)\ge0.95
 \qquad\text{for all }|i|\le l\,,\quad |a-a_0|\le l
\end{equation}
with integer~$i,a$. Then for all sufficiently large~$n$,
\begin{equation}\label{p:concl}
 H^2\ge c l/m\,.
\end{equation}
The constant is uniform in~$l,a_0,p,b_0$ in the indicated ranges.
\end{proposition}

\begin{lemma}\label{p:same}
For any~$i<j$ in~$[-l,l]$ and~$|a-a_0|\le l$, with probability tending to one an optimal terminal vertex for~$\widehat F_i(a)$ can be used for~$\widehat F_j(a)$ at additional cost at most one. Convergence is uniform in the indicated indices.
\end{lemma}

\begin{proof}
\step{Two comparisons with flat costs}
For~$q=p\pm\lambda/2$ put
\begin{equation*}
 Z_q(y)=\min_{k\in\Z}\{D_n(k,y)+q(k-y)\}\,.
\end{equation*}
By rotation these have the law of~$F_{n,q}(-y)$ as processes in~$y$. For~$q=p-\lambda/2$, with probability tending to one every optimizing start~$k_+$ in~$Z_q(a)$ lies above~$j$. Indeed at~$s=(a-j)/n$ we have~$g'(s)\ge q+\lambda/3$. Thus~$g(v)-qv$ is increasing for~$v\ge s$, and moving to~$s-c_1\lambda^4$ decreases it by at least~$c_2\lambda^5$ by~$1/4$-H\"older continuity. The advantage~$c_2 n\lambda^5$ dominates rounding and the simultaneous errors from Proposition~\ref{b:ordinary} and~\eqref{s:stripbd} on bounded slope ranges. The strip upper bound is needed only at the competitor. Sum~\eqref{b:tail} to exclude larger slopes using~$|q|\le\mv-\kappa$. Similarly for~$q=p+\lambda/2$ the optimizer lies below~$i$.

For~$y>a$, use~$q=p-\lambda/2$. Planarity gives for~$k=i,j$
\begin{align*}
 D_n(k,y)-D_n(k,a)
 &\ge D_n(k_+,y)-D_n(k_+,a)\\
 &\ge Z_q(y)-Z_q(a)+q(y-a)\,.
\end{align*}
Thus the net deterministic increase after the linear subtraction and the penalty is~$\lambda(y-a)/2$. By Theorem~\ref{c:stat},
\begin{equation*}
 \left\|\max_{0\le h\le R}|Z_q(a+h)-Z_q(a)|\right\|_2
 \le C\sqrt R\log(2R)\qquad(R\ge1)\,.
\end{equation*}
Telescope on a dyadic grid. At each level the maximum increment is bounded in~$L^2$ by the square root of the sum of the second moments, at most~$C\sqrt R$. Summing over~$[2^j L,2^{j+1}L]$ thus excludes optimizers above~$a+L$ except with probability~$o(1)+C(\log L)^2/(\lambda^2 L)$. Reverse below~$a$ and take~$L=\lceil(\log n)^{16}\rceil$.

\step{Variation near the pin}
By~\eqref{b:monge}, $D_n(i,y)-D_n(j,y)$ is nondecreasing. By the same inequality at adjacent starts and translation invariance~$d_n(y)=\E[D_n(0,y)]$ is convex. We have
\begin{equation}\label{p:mean}
 |d_n(y)-ng(y/n)|\le C\sqrt n\log(2+n)
 \qquad\text{if }|g'(y/n)|\le\mv-\kappa
\end{equation}
by Proposition~\ref{b:ordinary},~\eqref{s:stripbd} and the prescribed path second moment. Where~$|g'(y/n)|\le\mv-3\kappa/2$ the adjacent difference is within~$C n^{-1/16}$ of~$g'(y/n)$ by testing secants of length~$\lceil n^{3/4}\rceil$ and using~$C^{1,1/4}$ regularity. Thus by~\eqref{p:regime} and monotonicity the expected oscillation of the random difference on~$[a-L,a+L]$ is at most~$C L(n^{-1/16}+(\log n)^{-40})=o(1)$. The terminal penalty cancels and starting adjustments are constant in~$y$.
\end{proof}

\subsection{Integration and summation by parts}

\begin{proof}[Proof of Proposition~\ref{p:small}]
Use starts~$-l/2\le i\le-l/4$ and zero with pin~$a$. In the new field take~$i-m$ and zero with pins~$a-m$ and~$a$. The endpoint terms on transferred routes are unchanged. Put~$\clip_H(s)=\max(-H,\min(s,H))$ and
\begin{equation*}
 K(u_1,u_2)=\int_{-H}^{H}\clip_H(\min(u_1,u_2+c))\,\diff c\,,
 \qquad |K(u_1,u_2)|\le 2H^2\,.
\end{equation*}
The event~$|\widehat F_i(a)|,|\widehat F_0(a)|\le H/4$ has probability at least~$0.9$. There~\eqref{s:interval} lies in~$[-H,H]$ with~$\Delta=\widehat F_i(a)-\widehat F_0(a)$. With probability tending to one the upper source starts at a strict vertex of type~$2$ for all these lags since~$d(s_i,s_0)\ge\mv|i|-o(l)$ by~\eqref{b:tail} and~$H=o(l)$. Use a geodesic from this source to the optimal terminal vertex of family~$1$ given by Lemma~\ref{p:same}. Its lagged cost is at most~$U+3$, and the terminal vertex has strict type~$1$. Thus the switch event with these bounds has integrated probability at least~$0.9-o(1)$.

Use Proposition~\ref{s:save} with~$\epsilon=1/10$. On the preceding event~$U=\widehat F_i(a)$ is at least two above the lower cutoff, so on success
\begin{equation*}
 \clip_H(U')\le\clip_H(U)+L_m(c)-2\,.
\end{equation*}
Elsewhere omit the saving term by Lemma~\ref{s:losslem}. With~$m$ large after fixing~$p_*$ in the constant case, integration gives, for some fixed~$b_*>0$,
\begin{equation}\label{p:clipgain}
 \E[K(\widehat F_{i-m}(a-m),\widehat F_0(a))]\le \E[K(\widehat F_i(a),\widehat F_0(a))]-b_*\,.
\end{equation}
Here each expectation uses a single ordinary strip field, by the coupling at each lag.

Write~$k=i-m$. We need the left side with the original pin~$a$. The change due to moving the pin from~$a$ to~$a-m$ in its first entry has the form, before expectation,
\begin{equation}\label{p:pinchange}
 \Lambda_a\big(\clip_H(\widehat F_k(a-m))-\clip_H(\widehat F_k(a))\big)+O(\lambda^2 m^2)\,,
 \qquad
 \Lambda_a=\int_{-H}^{H}\one_{\{\widehat F_k(a)\le \widehat F_0(a)+c\}}\,\diff c\,.
\end{equation}
Indeed~$|\widehat F_k(a-m)-\widehat F_k(a)|\le\lambda m$, so the formula is exact in the integrand except on a set of lags of length at most~$\lambda m$ where the error is at most~$2\lambda m$.

By~\eqref{b:monge} and convexity of the penalty, $\widehat F_k(a)-\widehat F_0(a)$ is nondecreasing. Thus~$\Lambda_a$ is monotone in~$[0,2H]$. Partial sums of the clipped difference over consecutive~$a$ are bounded by~$2mH$ by cancellation. Summation by parts therefore bounds the absolute average pin change over~$|a-a_0|\le l$ by~$C mH^2/l+2\lambda^2m^2$. Average~\eqref{p:clipgain} also over~$i$ in steps of~$-m$. The remaining differences telescope with average bounded by~$C mH^2/l$. Thus~$b_*\le C mH^2/l+2\lambda^2m^2$. Now use~$\lambda m\to0$.
\end{proof}

\section{How flat can the shape be?}\label{f:flat}

If the derivative is nearly constant on an interval and rises quickly just outside, Theorem~\ref{u:upper} gives small fluctuations at the extreme slopes. By joining two such chords we would get too much concentration throughout the interval for Proposition~\ref{p:small}.

\begin{theorem}\label{f:shape}
Under~\eqref{U}, for some~$2\le P<\infty$ and~$c>0$,
\begin{equation}\label{f:power}
 g(t+v)-g(t)-g'(t)v\ge c|v|^P
 \qquad(|t|\le1,\ |v|\le1)\,.
\end{equation}
In particular the unit ball of~$\mu$ is strictly convex, and~$\mu$ and its dual norm are both~$C^{1,\alpha}$ on the unit circle for some~$\alpha>0$.
\end{theorem}

We fix~$\rho=1/10$ in~\eqref{u:R} for the rest of the paper. We prove Theorem~\ref{f:shape} at the end of this section. The first choice of~$m$ in Section~\ref{s:m} will give a weaker bound on the variation of~$g'$. This suffices to improve the contact estimate and allows the second choice of~$m$.

\subsection{Using only the extreme slopes}\label{f:extremes}

Suppose~$n^{c_0}\le w\le C_0 n$, with~$c_0>0$ fixed. For a bounded slope~$t$ take
\begin{equation}\label{f:interval}
 t_\pm=t\pm\frac{w}{2n}\,,\qquad p=g'(t)\,,\qquad
 |p|\le\mv-2\kappa\,,\qquad
 \max_\pm |g'(t_\pm)-p|\le(\log n)^{-40}\,.
\end{equation}
Set
\begin{equation}\label{f:H}
 \Theta=n\max_\pm\big(g(t_\pm)-g(t)-p(t_\pm-t)\big)\,,\qquad
 H_0=\Theta+\Rbar(n,t_-)+\Rbar(n,t_+)\,.
\end{equation}

\begin{lemma}\label{f:obst}
Under~\eqref{f:interval}, for either choice in Section~\ref{s:m}, with one sufficiently large constant~$m$ in the second choice,
\begin{equation}\label{f:obstruction}
 H_0^2\ge c w/m
\end{equation}
for all sufficiently large~$n$. The constant is uniform over the indicated parameters for fixed~$c_0,C_0,\kappa$ and slope bound.
\end{lemma}

\begin{proof}
We may take~$H_0\le\sqrt w$. Use~\eqref{p:pin} with~$a_0=nt$, $l=w/8$, $b_0=n(g(t)-pt)$, decreasing~$c_0$ in~\eqref{p:regime} if necessary. For each~$|i|\le l$, $|a-nt|\le l$,
\begin{equation}\label{f:two}
 X=D_n(i,a)-\ell_t(z_a-s_i)
 \qquad\text{satisfies}\qquad \E[|X|]\le C H_0\,.
\end{equation}
Indeed~$(a-i)/n$ is a convex combination of~$t_\pm$ with coefficients in~$[1/4,3/4]$. Join successive chords of those slopes with the corresponding lengths, rounding the intermediate vertex. The sum of the norms minus~$\ell_t$ is at most~$\Theta+C$. The positive parts of the free errors have expectations bounded by~$C H_0$ by Theorem~\ref{u:upper},~\eqref{u:timeB} and~\eqref{u:change}. Restricting to the two substrips costs~$C(\log n)^C=o(H_0)$ in expectation by~\eqref{s:stripbd} and the prescribed path second moment. This bounds~$\E[X_+]$, and~$\E[X]\ge0$ by subadditivity.

The proof of Lemma~\ref{p:same} confines the optimizer to within~$L=\lceil(\log n)^{16}\rceil$ of~$a$. Prescribed connections there give~$X-CL\le \widehat F_i(a)\le X$ with probability tending to one uniformly in the chosen pair. Thus~\eqref{p:hyp} holds by Markov's inequality at~$H=C_1H_0$, $C_1$ large. Apply Proposition~\ref{p:small}.
\end{proof}

\subsection{Intervals cut out by the derivative}\label{f:widths}

Choose~$q=g'(s_0)$ for~$|s_0|\le1$. For real~$l\ge l_0$ let
\begin{equation}\label{f:West}
 \begin{aligned}
 [t_-(l),t_+(l)]&=\{s:|g'(s)-q|\le \exp(-l)\}\,,\\
 U_q(l)&=t_+(l)-t_-(l)\,,\qquad
 V_q(l)=\sup_{l_0\le j\le l}\exp(j-l) U_q(j)\,.
 \end{aligned}
\end{equation}
Take~$l_0$ large. By~\eqref{u:vert} the slopes are uniformly bounded with~$|g'|\le\mv-3\kappa$. Continuity gives~$g'(t_\pm(l))=q\pm \exp(-l)$. Both widths are nonincreasing, and by~$C^{1,1/4}$ regularity
\begin{equation}\label{f:widthbd}
 c \exp(-4l)\le U_q(l)\le C\,.
\end{equation}

\begin{lemma}\label{f:shrink}
For some~$\epsilon>0$ and all sufficiently large~$l$, uniformly in~$q$,
\begin{equation}\label{f:shrinkbd}
 U_q(l)\le (1-\epsilon/M(l))V_q(l-L(l))
\end{equation}
with the following choices.
\begin{enumerate}
\item Assuming~$(\cts_a)$ for any fixed~$a>0$, take~$M(l)=l/(\log l)^4$ and~$L(l)=10\log l$.
\item Assuming~$(\cts_{200})$, take~$M(l)=1$ and~$L(l)$ a sufficiently large fixed constant.
\end{enumerate}
\end{lemma}

\begin{figure}[htb]
\centering
\begin{tikzpicture}[x=1.08cm,y=.78cm,font=\small]
 \fill[window!45] (0,-1.65) rectangle (9.5,1.65);
 \fill[window] (0,-.52) rectangle (9.5,.52);
 \fill[upperline!16] (1.55,-1.65) rectangle (2.25,1.65);
 \fill[upperline!16] (7.25,-1.65) rectangle (7.95,1.65);
 \foreach \y/\h in {1.65/{q+\exp(L-l)},.52/{q+\exp(-l)},0/q,-.52/{q-\exp(-l)},-1.65/{q-\exp(L-l)}}{
  \draw[thin,guide] (0,\y)--(9.5,\y);
  \node[left=3pt] at (0,\y) {$\h$};}
 \draw[pathA] (1.12,-2.14) .. controls (1.34,-1.94) and (1.45,-1.8) .. (1.55,-1.65)
  .. controls (1.85,-1.20) and (1.95,-.75) .. (2.25,-.52)
  .. controls (2.93,0) and (3.85,-.16) .. (4.72,0)
  .. controls (5.42,.13) and (6.59,.04) .. (7.25,.52)
  .. controls (7.56,.75) and (7.65,1.20) .. (7.95,1.65)
  .. controls (8.05,1.8) and (8.16,1.94) .. (8.38,2.14)
  node[right,lowerline] {$g'$};
 \foreach \a/\b/\v in {1.55/-1.65/-3.03,2.25/-.52/-2.27,7.25/.52/-2.27,7.95/1.65/-3.03}{
  \draw[trace] (\a,\b)--(\a,\v);
  \node[markpoint] at (\a,\b){};}
 \foreach \a/\b/\y/\n in {2.25/7.25/-2.27/{U_q(l)},1.55/7.95/-3.03/{U_q(l-L)}}{
  \draw[<->,>=Stealth,guide] (\a,\y)--(\b,\y) node[midway,fill=white,inner sep=2pt] {$\n$};}
\end{tikzpicture}
\caption{The widths in~\eqref{f:West}. If~$U_q(l-L)$ is barely larger than~$U_q(l)$, the two shaded vertical strips are narrow. In each,~$g'$ traverses a range of size~$\exp(L-l)-\exp(-l)$. This forces a large second difference at both ends of the smaller interval.}\label{fig:widths}
\end{figure}

\begin{proof}
Write~$L=L(l)$, $M=M(l)$ and~$u=U_q(l)$. Suppose~\eqref{f:shrinkbd} fails at arbitrarily large~$l$, with~$\epsilon\in(0,1/10)$ to be chosen. Then for~$\eta=2\epsilon/M$,
\begin{equation}\label{f:early}
 U_q(l-L)-u\le\eta u\,,\qquad
 U_q(j)\le 2\exp(l-L-j) u\quad (l_0\le j\le l-L)\,.
\end{equation}
The first bound confines the rise of~$g'$ to the two narrow intervals in Figure~\ref{fig:widths}. The second controls the earlier levels that enter~$\Rbar$. Take~$L\ge2$. At either slope~$s=t_\pm(l)$ and for~$v\ge 2\eta u$,
\begin{equation}\label{f:rise}
 \dd_s(v)/v\ge c \exp(-l+L)\,.
\end{equation}
Indeed the derivative on the outward side changes by at least~$\exp(-l+L)-\exp(-l)$ within distance~$\eta u$. Integrate the remaining part, using nonnegativity of the tangent remainder on the other side. Likewise for~$l_0\le j\le l-L$, $v\ge 2U_q(j)$ gives~$\dd_s(v)/v\ge c \exp(-j)$.

Choose
\begin{equation}\label{f:select}
 n=\left\lceil \exp(2l-L)/u\right\rceil\,,\qquad
 w=nu\,,\qquad Q=\sqrt w\,,\qquad t=\tfrac12(t_+(l)+t_-(l))\,.
\end{equation}
Then~$l\le\log n\le7l$ and~$n^{1/8}\le w\le Cn$ by~\eqref{f:widthbd}. The endpoints in~\eqref{f:interval} are~$t_\pm(l)$ and their derivatives differ by~$2\exp(-l)$. Thus~\eqref{f:interval} holds and~$\Theta\le 2nu\exp(-l)\le C Q \exp(-L/2)$.

We bound~$\Rbar(n,s)$ at each of these two slopes. At any length~$1\le r\le n$, let~$v=R(r,s)^2/r$, so
\begin{equation}\label{f:rv}
 R(r,s)=\frac{v}{\dd_s(v)}\,,\qquad
 (n/r)^\rho R(r,s)=(nv)^\rho R(r,s)^{1-2\rho}\,.
\end{equation}
If~$v\le2\eta u$, the left side in the second identity is at most~$\sqrt{2\eta}\,Q$, since~$R(r,s)=\sqrt{rv}$. For~$2\eta u<v\le4u$,~\eqref{f:rise} bounds it by~$C(nu)^\rho \exp((l-L)(1-2\rho))$.

For~$v>4u$ take
\begin{equation*}
 j=\max\{l_0,\,l-L+\log(4u/v)\}\,.
\end{equation*}
Then~$j\le l-L$ and~$2U_q(j)\le v$ by~\eqref{f:early}. Thus
\begin{equation*}
 R(r,s)\le C\exp(j)\le C\exp(l-L) u/v\,.
\end{equation*}
The last bound holds also at the cutoff since~$v\le C$ by~\eqref{u:rough} and~$\exp(l-L)u\ge c$ by~\eqref{f:early} and~\eqref{f:widthbd} at~$l_0$. Thus~\eqref{f:rv} gives the bound for~$2\eta u<v\le4u$ times~$(u/v)^{1-3\rho}\le1$.

Taking the supremum and recalling~$Q\asymp \exp(l-L/2)$ gives
\begin{equation}\label{f:smallB}
 H_0/Q\le C\big(\sqrt\eta+\exp(-(1-2\rho)L/2)\big)\,.
\end{equation}
In the first case~$m\le C M$ and~$M \exp(-(1-2\rho)L)\to0$, contradicting~\eqref{f:obstruction} for small~$\epsilon$. In the second fix~$m$ first, then take~$\epsilon$ small and~$L$ large for the same contradiction.
\end{proof}

\begin{corollary}\label{f:firstwidth}
Under~\eqref{U}, uniformly in~$q$ as above,
\begin{equation}\label{f:initial}
 U_q(l)\le C\exp\big(-c(\log l)^3\big)\,.
\end{equation}
Under~$(\cts_{200})$ we have, for some~$\alpha>0$,
\begin{equation}\label{f:finalW}
 U_q(l)\le C\exp(-\alpha l)\,.
\end{equation}
\end{corollary}

\begin{proof}
By Theorem~\ref{c:main} the first choice in Lemma~\ref{f:shrink} is available. In either case
\begin{equation*}
 V_q(l+1)\le\max(\exp(-1)V_q(l),U_q(l))
 \le(1-\epsilon/M(l))V_q(l-L(l))
\end{equation*}
for large~$l$. In the first case iterate at arguments between~$l/2$ and~$l$. There are at least~$c l/\log l$ factors, each bounded by~$1-c(\log l)^4/l$. This proves~\eqref{f:initial}. In the second case the factors and step lengths are constant, giving~\eqref{f:finalW}.
\end{proof}

In particular the unit ball is strictly convex, since a segment would make~$g'$ constant on an interval after lattice symmetries. For fixed~$\gamma,K>0$ and unit vectors~$e,e'$, for large~$s$,
\begin{equation}\label{f:angle}
 \mu(e)-\zeta(e')\cdot e\le s^{-\gamma}
 \quad\Longrightarrow\quad
 |e-e'|\le(\log s)^{-K}\,.
\end{equation}
Indeed~\eqref{s:dual} gives supports within~$C s^{-\gamma/5}$. By strict convexity~$\zeta$ on the circle has a uniformly continuous inverse. By symmetry put~$e'$ in the chart~$|s_0|\le1$. Then~$e$ has slope of absolute value below~$3/2$. Apply~\eqref{f:initial} with~$l=(\gamma/6)\log s$.

\subsection{Improving the estimate for contacts}\label{f:rate}

\begin{proposition}\label{f:allC}
Under~\eqref{U}, $(\mathsf I_K)$ holds for every fixed~$K>0$. Consequently~$(\cts_a)$ holds for every fixed~$a>0$.
\end{proposition}

\begin{proof}
Fix the target exponent~$K>0$ in~\eqref{r:flat}. Choose~$J>K+2$, $M>2J$ and~$K'>M+2$, in that order. Take~$N=s^5$ and~$z$ nearest~$Nv$, using physical Euclidean lengths in either chart of Section~\ref{b:strips}. With probability at least~$1/2$ a geodesic to~$z$ has the properties in Lemma~\ref{r:tilt} and all distances in the ball of radius~$CN$ between points at most~$4s$ apart differ from the norm by at most~$s^{3/4}$, by Proposition~\ref{b:ordinary}, Lemma~\ref{b:strict} and~\eqref{b:length}.

Cut the geodesic when it first reaches distance~$s$ from the previous cut, up to rounding. Each nonfinal piece stays within~$s/(\log s)^M$ of its chord. Indeed, at any intermediate vertex the triangle excess in~$\mu$ is at most~$3s^{3/4}$. It is the sum of the two nonnegative excesses over the supporting form of the chord. For a displacement from the first cut of length at least~$s^{9/10}$, its excess per unit length is therefore at most~$3s^{-3/20}\le s^{-1/10}$. By~\eqref{f:angle} with exponents~$1/10$ and~$K'$, its direction differs from the chord direction by at most~$(\log s)^{-K'}$. The first exit rule bounds its length by~$s+1$, so it is in the asserted tube. Shorter displacements already lie in the tube.

The~$O(N/s)$ cuts have at most~$\exp(C (N/s)\log s)$ lists by specifying displacements. Cover by the indicated tubes thickened by two and a ball of radius~$2s$ for the last piece. Some deterministic cover thus satisfies Lemma~\ref{r:tilt} with
\begin{equation*}
 H\le C (N/s)\log s\,,\qquad V\le C N s/(\log s)^M\,,
\end{equation*}
since the~$O(s^2)$ edges for the last piece are absorbed. Use Lemma~\ref{r:tilt} with replacement probability~$\varepsilon_s=(\log s)^J/s$. We have~$V\varepsilon_s^2\le C N/s$, hence~$I_v(c_3\varepsilon_s)\le C(\log s)/s$. As in the proof of Proposition~\ref{r:initial}, every secant on~$[0,1/s]$ has slope at most~$C(\log s)^{1-J}$. This proves~\eqref{r:flat}. Proposition~\ref{d:imp} gives the second assertion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{f:shape}]
We have proved~\eqref{f:initial} using only Theorem~\ref{c:main}. Now Proposition~\ref{f:allC} gives~$(\cts_{200})$, so~\eqref{f:finalW} holds. Thus for~$|t|\le1$ and~$|v|\le1$,
\begin{equation*}
 |g'(t+v)-g'(t)|\ge c |v|^{1/\alpha}\,.
\end{equation*}
Indeed for small positive derivative difference take~$\exp(-l)$ equal to it in~\eqref{f:West} with~$q=g'(t)$. Decrease~$\alpha$ to at most one. Integration gives~\eqref{f:power} with~$P=1+1/\alpha$.

The chart argument for~\eqref{f:angle} now gives a H\"older inverse to~$\zeta$ on the circle. For~$q\ne0$ strict convexity gives a unique maximizer~$\nabla\mu^*(q)$ in~$\mu^*(q)=\sup_{\mu(v)\le1}q\cdot v$. Its direction is~$\zeta^{-1}(q/\mu^*(q))$. Normalizing in~$\mu$ preserves H\"older continuity.
\end{proof}

\paragraph{Consequences for the scales.}
Substitution in~\eqref{u:R} now gives
\begin{equation}\label{f:rough}
 c n^{1/6}\le R(n,t)\le \Rbar(n,t)\le C n^{1/2-\xi}\,,
 \qquad \xi=\frac1{4P-2}\,,\quad |t|\le1\,.
\end{equation}
The lower bound uses only~\eqref{u:smoothness} with~$\epsilon=1/4$. The upper bound uses~\eqref{f:power}. Both extend to bounded slopes by~\eqref{u:change} and symmetry. By strict convexity, on each such interval~$|g'|\le\mv-\kappa$ for some~$\kappa>0$. Thus~\eqref{s:stripbd} is available throughout the interval.

\section{Fluctuations at the scale of a single second difference}\label{w:intrinsic}

The bound in Theorem~\ref{u:upper} uses an entire interval of lengths. We now show that the length at which the cost is measured suffices, and obtain a matching lower bound. We keep~$\rho=1/10$ and~$|t|\le1$.

\begin{theorem}\label{w:natural}
Under~\eqref{U}, uniformly for~$n\ge1$,
\begin{equation}\label{w:eqv}
 \Var[T_{n,t}]\asymp R(n,t)^2\asymp\Rbar(n,t)^2\,.
\end{equation}
For some~$\eta>0$ and all sufficiently large~$n$,
\begin{equation}\label{w:neg}
 \PP\big(T_{n,t}<ng(t)-\eta R(n,t)\big)\ge\eta\,.
\end{equation}
For all real~$s\ge r\ge1$,
\begin{equation}\label{w:growth}
 c(s/r)^\rho\le R(s,t)/R(r,t)\le\sqrt{s/r}\,,\qquad R(s,t)\ge c s^{1/4}\,.
\end{equation}
The norm on the unit circle is of class~$C^{1,1/2}$.
\end{theorem}

We prove the theorem in Section~\ref{q:natural}. In particular~$\Var[T_{n,t}]\asymp n^{2/3}$ at a slope exactly when~$\dd_t(u)\asymp u^2$ there. Indeed, to recover the second difference from the variance, put~$s=u/\dd_t(u)^2$. Then~$R(s,t)=u/\dd_t(u)$ and~\eqref{w:growth} allows us to round~$s$.

\begin{proposition}\label{w:cheap}
Fix~$C_*<\infty$. Along any sequence~$n\to\infty$, $|t|\le1$ with~$\Rbar(n,t)\le C_*R(n,t)$, there are a further subsequence, a fixed rational~$h>0$ and~$\eta>0$ such that
\begin{equation}\label{w:cheapbd}
 \PP\big(T_{\nearest{hn},t}<\nearest{hn}g(t)-\eta R(n,t)\big)\ge\eta\,.
\end{equation}
\end{proposition}

Sections~\ref{n:negative} and~\ref{z:zero} prove the proposition by contradiction. If a central crossing could never beat the time constant in the limit, all limiting costs would lie above one linear function. After subtracting it, long paths of small cost would require zero-cost crossings that join up in consecutive strips. We show that the zeros are either too sparse for this or so numerous as to violate Proposition~\ref{p:small}. Then we use cheap crossings to rule out slow growth of~$\Rbar$ over long ranges, which would be necessary if~$\Rbar/R$ were unbounded.

\subsection{Coordinates and centering}\label{w:coord}

It will be convenient to have estimates also at lengths where~$\Rbar/R$ may be large. Suppose
\begin{equation}\label{w:regime}
 R(n,t)\le Q\,,\qquad C_*^{-1}\Rbar(n,t)\le Q\le C_*\Rbar(n,t)\,.
\end{equation}
Use the symmetric choice
\begin{equation}\label{w:sec}
 n\dd_t(w/n)=Q\,,\qquad
 \widetilde p=\frac{g(t+w/n)-g(t-w/n)}{2w/n}\,,\qquad
 \widetilde\ell(v)=g(t)v_1+\widetilde p\,P(v)\,,
\end{equation}
where~$P(v)=v_2-tv_1$. As in~\eqref{u:wactual},
\begin{equation}\label{w:bounds}
 R(n,t)^2\le w\le Q R(n,t)\le Q^2\,,\qquad
 |\widetilde p-g'(t)|\le Q/w\,.
\end{equation}
By~\eqref{f:rough}, $w/n$ decays at a power rate, hence so does~$Q/w=\dd_t(w/n)/(w/n)\le C(w/n)^{1/4}$.

Use~$(r,x)$ for~$(nr,tnr+w x)$. Through Section~\ref{q:natural}, reduce costs by subtracting~$\widetilde\ell$ on the displacement and dividing by~$Q$. The reduced norm is~$r f(x/r)$ for~$r>0$, with~$f$ as in~\eqref{u:coerc}. Thus
\begin{equation}\label{w:f}
 |f(v)|\le |v|\quad(|v|\le1)\,,\qquad
 f(v)\ge |v|\quad(|v|\ge1)\,,\qquad r f(x/r)\ge|x|-2r\,.
\end{equation}
Write~$\COST^n_h(x,y)$ for the reduced cost in a strip of length~$N=\nearest{hn}$ from transverse position~$x$ on the first face to~$y$ on the last. The heights are~$wx$ and~$tN+wy$, required to be integers. Other arguments are assigned value~$+\infty$.

At fixed~$h>0$, bounded changes of~$N$ or of rounded physical heights change costs on bounded transverse windows by~$o_\PP(1)$ uniformly, by~\eqref{s:stripbd}, free comparison and~\eqref{b:pres} for polynomially many short connections. Consecutive strips use one line of slope~$t$ for centering and independent fields. Comparing laws by integer translation leaves a common phase shift of~$O(1/w)$.

\subsection{Estimates on cells}\label{w:cell}

By~\eqref{u:tail},~\eqref{u:timeB} and~\eqref{u:change}, the error from the norm of the free cost for a fixed displacement~$(r,x)$ with bounded physical slope, in units of~$Q$, is at most
\begin{equation}\label{w:pair}
 C v^2\big(\widehat P_0(r)+\sqrt{|x|}\big)\,,\qquad
 \widehat P_0(r)=\begin{cases}r^\rho&0<r\le1\,,\\ \sqrt r&r\ge1\,,\end{cases}
\end{equation}
outside probability~$\exp(-v)$, $v\ge1$. Indeed~$\sqrt{w|x|}\le Q\sqrt{|x|}$ and bounded rounding contributes at most~$C v^2/Q$.

\begin{lemma}\label{w:caps}
From an anchor to a square of side~$\theta a$ centered directly ahead of it at time~$a$, $0<a\le1$, the free reduced costs to all lattice vertices of that square are at most
\begin{equation}\label{w:cap}
 C a^\rho v^2
\end{equation}
outside probability~$C\exp(-v)$ for~$v\ge1$ and~$n$ sufficiently large depending on~$a$. Here~$\theta>0$ is fixed and small. This holds also in reverse, and for endpoints on opposite strip faces at distance~$\nearest{an}$ it holds for strip costs up to a further event of probability tending to zero.
\end{lemma}

\begin{proof}
Use Lemma~\ref{u:connect} with~\eqref{w:pair}, absorbing rounding by~$Q\ge c n^\rho$, then~\eqref{s:stripbd}.
\end{proof}

\begin{lemma}\label{w:cells}
Fix~$h>0$. For any~$i,j\in\Z$, for all endpoints with~$x\in[i,i+1]$, $y\in[j,j+1]$ the free reduced costs across this strip satisfy
\begin{equation}\label{w:low}
 \text{cost}\ge c_1|i-j|-Z_i\,,\qquad
 \PP(Z_i>v)\le C_h \exp(-c_h v^\omega)\quad(v\ge1)\,.
\end{equation}
Here~$\omega>0$ and the same~$Z_i\ge1$ works for every~$j$, also if the second face varies between times~$0$ and~$h$. This holds in reverse. For fixed faces and strip costs we can take~$Z_i$ measurable in the strip.
\end{lemma}

\begin{proof}
As in Lemma~\ref{u:local}, for~$w|i-j|\le C'_h n$ cover each band by boundedly many cells and extend by one on each end using Lemma~\ref{w:caps}. By~\eqref{w:f} and~\eqref{w:pair} the lower bound is
\begin{equation*}
 |i-j|-C_h-C_h v^2(1+\sqrt{|i-j|})
\end{equation*}
except with probability~$C_h \exp(-v)$. Take~$v$ a small multiple of~$(D+|i-j|)^{1/4}$ for allowance~$D$ large and sum over~$j$. Otherwise for large~$C'_h$, $|\widetilde p|\le\mv-\kappa$ gives an excess of at least~$c(n+w|i-j|)$ over~$\widetilde\ell$. Sum~\eqref{b:tail} over individual pairs. The constants are uniform on compact intervals of positive~$h$. In a strip take the actual largest shortfall, with minimum one.
\end{proof}

\begin{corollary}\label{w:loc}
For endpoints on the two faces at fixed positive time difference in bounded transverse windows, all visits between the faces by walks of bounded above reduced cost stay in a bounded window with arbitrarily high probability as the window grows. This includes free walks.
\end{corollary}
\begin{proof}
Cut at any such visit and apply Lemma~\ref{w:cells} in both orientations, using the bounded windows for the outer endpoints.
\end{proof}

\section{If no central crossing is cheap}\label{n:negative}

If Proposition~\ref{w:cheap} fails, there is a sequence with~$\Rbar(n,t)\le C_*R(n,t)$ along which, for every fixed rational~$h>0$ and every~$\eta>0$, the probability in~\eqref{w:cheapbd} tends to zero. Set
\begin{equation}\label{n:scale}
 Q=R(n,t)\,,\qquad W=Q^2\,.
\end{equation}
Use the coordinates and centering of~\eqref{w:sec}, now with~$w=W$. In particular~$|\widetilde p-g'(t)|\le 1/Q$. We will study the limiting costs on this scale.

\subsection{Limiting crossing costs}\label{n:epi}

Central costs are tight but other displacements may be prohibitively expensive. We allow the endpoints to move with the costs by taking limits of epigraphs. This will give convergence of localized minima without requiring pointwise convergence of the costs. For every rational~$h>0$ take
\begin{equation*}
 \epi\COST^n_h=\{(x,y,z):\COST^n_h(x,y)\le z\}\,.
\end{equation*}
Adjoin infinity in the one-point compactification of~$\R^3$. By compactness for the Hausdorff metric take a subsequence giving convergence in law for every such~$h$. In a Skorokhod realization every finite limit of points belongs to the limiting set and each finite point of the latter is approximable.

Omitting infinity, the limit is upward closed in cost. It defines a lower semicontinuous extended cost~$\COST_h$ with finite lower bounds on compact windows by Lemma~\ref{w:cells}. Indeed~\eqref{w:low} passes to the limit by enlarging cells by one for the approximating points. Conversely at a prescribed pair the limiting cost is at most any joint subsequential limit of rounded costs there. Thus~$\COST_1(0,y)$ has finite moments for~$|y|\le1$ by~\eqref{w:f},~\eqref{w:pair} and~\eqref{s:stripbd}.

Vanishing mesh gives invariance in law under simultaneous translations, and rotation gives invariance under~$(x,y)\mapsto(-y,-x)$. Consecutive strips have independent limits by Section~\ref{w:coord}. Events of hitting compact sets are positively associated, as are events of missing them. Indeed the distance from the epigraph to a compact set is continuous and increasing in the weights before taking limits. Approximate the distance tests by continuous monotone functions. This applies also after linear subtraction and to costs unbounded below by exhaustion. We use disjoint occurrence only before taking limits.

\subsection{A common linear lower bound}

\begin{lemma}\label{n:support}
There is a single deterministic~$q_0\in[-1,1]$ such that for every rational~$h>0$,
\begin{equation}\label{n:nonneg}
 \mathcal A_h(x,y):=\COST_h(x,y)-q_0(y-x)\ge0
 \qquad\text{for all }x,y,\quad\text{almost surely.}
\end{equation}
\end{lemma}

\begin{proof}
For each~$h$ record~$(d,z)=(y-x,z)$ from every finite point of every epigraph in the support of its law. Every open neighborhood is hit with positive probability. By translation invariance and weak convergence, discrete strips have connections between arbitrarily small fixed neighborhoods of~$0,d$ at cost at most~$z+\epsilon$ with probability bounded below as~$n\to\infty$.

Suppose a positive combination of finitely many recorded pairs equals~$(0,-b)$, $b>0$. Round down~$k$ times the coefficients~$\alpha_i$ to integers. The residual displacement is bounded by~$\sum_i |d_i|$ and the target cost is~$-kb+O(1)$. Choose the per-piece error small compared with~$b/(1+\sum_i\alpha_i)$.

Make each piece point-to-point by adding two free connections of small fixed rational duration~$a$ to prescribed points on the lines of slope~$t$ through the intended endpoints. By Lemma~\ref{w:caps} the cost is below the allotted error with probability at least~$1/2$ for small~$a$, choosing the neighborhoods afterwards. The uniform bounds on the endpoint cells and existence of the cheap crossings are decreasing events. Positive association gives a positive lower bound for their joint probability, even for overlapping regions.

Concatenate the pieces and correct the residual displacement with fixed integral duration exceeding~$2(1+\sum_i|d_i|)$. This costs a bounded amount with probability at least~$1/2$ by~\eqref{w:pair} and~\eqref{w:f}. Round cumulative intended positions, absorbing bounded rounding of durations in the end pieces and correction so the total duration is rounded once. The linear forms telescope up to~$O(1/Q)$ at the central endpoint. Taking~$k$ large but fixed contradicts our assumption at this rational total duration.

Thus every recorded pair with zero displacement has nonnegative cost, and
\begin{equation*}
 \sup_{d<0} z/d\ \le\ \inf_{d>0} z/d
\end{equation*}
over the recorded pairs. For large integer~$h$ and displacements~$\pm h$ the reduced norm is~$h$. By~\eqref{w:pair} and~\eqref{s:stripbd} the limiting epigraph contains a point at either prescribed displacement of cost at most~$h+C\sqrt h$ with positive probability, separately. Sending~$h\to\infty$ shows that the interval meets~$[-1,1]$. Choose~$q_0$ there and use almost sure membership in the support.
\end{proof}

\subsection{Separation at small costs}\label{n:soft}

Write~$\mathcal A^n_h(x,y)=\COST^n_h(x,y)-q_0(y-x)$. This last subtraction in physical units changes the vertical coefficient to~$p'=\widetilde p+q_0/Q$, using~$W=Q^2$. The new coefficient remains within~$2/Q$ of~$g'(t)$, and~$|p'|\le\mv-2\kappa$ for all large~$n$. We work at~$h=1$.

Fix nonempty compact intervals~$I,J,Y$ in the scaled coordinates with~$\max I<\min J$, allowing singletons. Take~$M\ge10$ and consider the minimum
\begin{equation}\label{n:pen}
 S^n(I,Y)=\min_{x,y}\big\{\mathcal A^n_1(x,y)+M\dist(x,I)+M\dist(y,Y)+n^{-4}i/Q\big\}\,,
\end{equation}
where the start has height~$i=W x$ with~$|i|\le n$. For~$J$ take the same minimum with the sign of~$n^{-4}i$ reversed. This small perturbation orders the offers strictly. Choose one minimizing path for each problem by any fixed measurable rule.

\begin{lemma}\label{n:nomeet}
Consider the event on which the two minima lie in~$[-\delta,\delta]$ and both paths start within distance~$(\min J-\max I)/8$ of their respective intervals. The upper limit as~$n\to\infty$ of the probability of this event together with an intersection of the paths tends to zero as~$\delta\downarrow0$.
\end{lemma}

\begin{proof}
In physical units take first offer~$p'i+M Q\dist(i/W,I)+n^{-4}i$ and similarly for~$J$ with opposite perturbation. Their difference is strictly increasing. The terminal price is~$-p'j+M Q\dist((j-tn)/W,Y)$. The extra slopes are at most~$M/Q+n^{-4}$, giving~\eqref{c:lip} and~\eqref{s:terminal}.

Use fixed large~$m$ in the outward comparison, allowing both new starts in~$[-n-m,n+m]$ with unchanged offers. In the ordinary field this enlargement changes expected minima by less than any inverse power, uniformly for~$|c|\le 3\delta Q$, $0<\delta\le1$. Indeed on unit cells of indices~$i_1,i_2$ a reduced lower bound including lag is
\begin{equation}\label{n:coerc}
 (M-|q_0|)(|i_1|+|i_2|)-C_{I,J,Y,M}-Z_{i_1}
\end{equation}
by~\eqref{w:low}. Summing tails bounds~$\sup_{i_1}(Z_{i_1}-|i_1|)$ in every fixed moment. A central test pair gives the same control above by~\eqref{w:pair},~\eqref{s:stripbd} and prescribed path moments. Added starts have~$|i_1|\ge n/W-1\ge c n^{2\xi}-1$ by~\eqref{f:rough}. Apply Markov and Cauchy--Schwarz.

On the specified event the physical difference~$\Delta$ satisfies~$|\Delta|\le2\delta Q$, so~\eqref{s:interval} lies in~$[-3\delta Q,3\delta Q]$ for large~$n$. At the second start the first offer exceeds the second by~$c_1 Q$ or more for small~$\delta$. By~\eqref{b:tail}, simultaneously along the initial face in this range distances exceed~$(\mv-\kappa/2)$ times separation minus~$C(\log n)^2$ with high probability. Thus changing starts saves at most this logarithmic error by~\eqref{c:lip}. The second start has strict type~$2$. Every optimal strict prefix of family~$1$ starts at least~$c_2 W$ lower by comparing offers at its start. Intersection therefore gives a separated switch since the winning path has strict type~$1$ throughout.

Endpoint terms change by at most~$2Mm/Q+m n^{-4}$ as linear terms cancel. Suppose the probability including intersection exceeds~$\epsilon>0$ for arbitrarily small fixed~$\delta$ along subsequences. Apply Proposition~\ref{s:save} with exceptional integral~$\epsilon/4$. The lag interval has length one per favorable field. Thus for all sufficiently large fixed~$m$, by Lemma~\ref{s:losslem}, for some~$c_\epsilon>0$ independent of~$m$,
\begin{equation*}
 \int_{-3\delta Q}^{3\delta Q}\E[U'-U]\,\diff c
 \le -c_\epsilon+C M m\delta+\int_\R\E[L_m(c)]\,\diff c+o(1)\,.
\end{equation*}
The left side tends to zero by the domain comparison and equality of the field laws for each lag. Choose~$m$ large after~$c_\epsilon$ is fixed, then~$\delta$ small after~$m$. This contradiction proves the assertion.
\end{proof}

\subsection{The projection of the set of zeros}\label{n:projection}

For a compact interval~$Y$ let
\begin{equation*}
 \mathcal Z_Y=\{x:\mathcal A_1(x,y)=0\text{ for some }y\in Y\}\,.
\end{equation*}
This set is closed by~\eqref{n:nonneg} and compactness of~$Y$.

\begin{lemma}\label{n:ind}
For two separated compact intervals~$I,J$ the events of~$\mathcal Z_Y$ hitting~$I,J$, respectively, are independent.
\end{lemma}

\begin{proof}
The minima in~\eqref{n:pen} converge jointly in law to
\begin{equation*}
 S(I,Y)=\min_{x,y}\big\{\mathcal A_1(x,y)+M\dist(x,I)+M\dist(y,Y)\big\}
\end{equation*}
and its counterpart for~$J$. Indeed~\eqref{n:coerc} gives tightness of minimizing endpoints. In a realization of closed-set convergence every limit of optimizers is optimal by the two approximation properties and continuity of penalties. By~\eqref{n:nonneg} the minimum vanishes exactly on a hit.

Take~$\delta\downarrow0$ through common continuity levels. On the event that both discrete minima are at most~$\delta$, up to probability vanishing as~$n\to\infty$ then~$\delta\downarrow0$, both are at least~$-\delta$ and their starts are in the neighborhoods of Lemma~\ref{n:nomeet}, by nonnegativity in the limit and the penalties. By that lemma the paths are disjoint up to another vanishing probability. They witness disjoint occurrence, so
\begin{equation*}
 \PP(S(I,Y)=S(J,Y)=0)\le\PP(S(I,Y)=0)\PP(S(J,Y)=0)\,.
\end{equation*}
Positive association gives the reverse inequality.
\end{proof}

\begin{lemma}\label{n:finite}
If there is no deterministic pair~$(x,y)$ with~$\mathcal A_1(x,y)=0$ almost surely, then~$\mathcal Z_Y$ is locally finite almost surely and contains no fixed point with positive probability. The same holds for the projection on the terminal face with a bounded closed starting interval.
\end{lemma}

\begin{proof}
Each~$x$ is missed with positive probability. Indeed for any~$y\in Y$ the cost at~$(x,y)$ has positive probability of being positive, hence so does its infimum on some compact neighborhood by lower semicontinuity. Use a finite cover and positive association of misses.

If some fixed~$x$ is hit with probability~$p_0>0$, enlarge~$Y$ to~$Y+[-1,1]$. By translation invariance any sequence of distinct points tending to~$x$ then has hitting probabilities at least~$p_0$ eventually. Pairwise independence by Lemma~\ref{n:ind} and a second moment bound give hits arbitrarily close almost surely. Closedness forces a hit at~$x$ almost surely for the enlarged interval, a contradiction.

Each point thus has a closed neighborhood~$I_0$ with positive probability of being missed. Count by~$N_k$ the hits among its~$2^k$ equal subintervals. The indicators are pairwise independent by shrinking slightly and taking limits since fixed endpoints are missed almost surely. If~$\E[N_k]>0$, Chebyshev gives
\begin{equation*}
 0<\PP(\mathcal Z_Y\cap I_0=\varnothing)\le 1/\E[N_k]\,.
\end{equation*}
The counts increase almost surely to the number of points, hence it is finite almost surely. Cover compact sets by finitely many such neighborhoods and rotate to interchange faces.
\end{proof}

\section{Zero costs in consecutive strips}\label{z:zero}

Two independent locally finite sets without fixed atoms cannot meet. Yet a long geodesic must join many nearly zero costs in consecutive strips. First control the total transverse motion.

\subsection{A counting estimate for large errors}\label{z:sparse}

For sums along paths through independent arrays, Basu, Sidoravicius and Sly~\cite[Corollary~4.2]{BSS} penalize total variation. Armstrong and Bou-Rabee~\cite[Lemma~2.4]{ABI} penalize squared increments. We follow the latter proof in counting the visits at which the error is large.

\begin{lemma}\label{z:count}
Suppose~$Z_j(i)\ge0$, $i\in\Z$, are independent across~$j=1,\ldots,k$ and satisfy~$\PP(Z_j(i)>v)\le C\exp(-c_1 v^\omega)$ for~$v\ge1$. Given~$\epsilon>0$, with probability tending to one as~$k\to\infty$ every integer sequence starting at~$i_0=0$ satisfies
\begin{equation}\label{z:sparsebd}
 \sum_{j=1}^k Z_j(i_{j-1})
 \le C_\epsilon k+\epsilon\sum_{j=1}^k|i_j-i_{j-1}|\,.
\end{equation}
The bounds depend only on the tail constants and~$\epsilon$.
\end{lemma}

\begin{proof}
For a dyadic bound~$D$ on~$k+\sum|i_j-i_{j-1}|$, choose~$l$ visits by specifying their times, signs and displacement magnitudes of total at most~$D$. By independence across strips, the chance of~$l$ values above~$v$ along any such list is at most
\begin{equation*}
 (C D/l)^{C l}\exp(-c_1 l v^\omega)
\end{equation*}
for large~$v$. Take dyadic~$v\ge v_0$ and~$l=\lceil D/v^3\rceil$, omitting~$l>k$. For large~$v_0$ the bound is at most~$\exp(-c_2 l v^\omega)$. Reducing~$\omega$ to at most one and splitting at~$v=D^{1/3}$ gives a sum at most~$C\log(2D)\exp(-c_3 D^{\omega/3})$, summable over dyadic~$D\ge k$. Off these events take the least admissible~$D$. The sum is bounded by~$v_0 k+\sum_{v\ge v_0}2vD/v^3$ with dyadic summation. Increase~$v_0$ depending on~$\epsilon$.
\end{proof}

\subsection{A deterministic line of zeros}

\begin{proposition}\label{z:fixed}
Under the assumption at the start of Section~\ref{n:negative} there is a deterministic~$v\in\R$ such that almost surely
\begin{equation}\label{z:detzero}
 \mathcal A_1(x,x+v)=0\qquad\text{for all }x\in\R\,.
\end{equation}
\end{proposition}

\begin{proof}
Let~$k$ be a large even integer and let~$\COST_1^{(j)}$ be independent copies of the limit for~$j=1,\dots,k$. Put~$\mathcal A_1^{(j)}(x,y)=\COST_1^{(j)}(x,y)-q_0(y-x)$. With probability at least~$3/4$ there is a sequence of real numbers~$x_0,\dots,x_k$, $x_0=x_k=0$, with
\begin{equation}\label{z:chain}
 \sum_{j=1}^k\mathcal A_1^{(j)}(x_{j-1},x_j)\le C\sqrt k
\end{equation}
for a constant independent of~$k$.

Indeed cut a central free geodesic at length~$kn$ on its first visits to intermediate faces. By~\eqref{w:pair} its reduced cost is at most~$C\sqrt k$ with probability at least~$0.95$. For fixed~$k$ restrict cut positions to a compact window losing less than~$0.05$ by Corollary~\ref{w:loc}. Even if pieces leave their strips they cost at least the free distances between cuts, hence at least the strip costs minus~$o_\PP(1)$ uniformly by~\eqref{s:stripbd}. The~$q_0$ terms telescope to~$o(1)$. By Lemma~\ref{w:cells} and the bound on the sum, restrict individual costs to a compact interval losing less than~$0.05$ more. Existence of this chain passes to the independent epigraph limits by compactness, giving~\eqref{z:chain}.

By~\eqref{w:low} for the limiting costs, with probability tending to one as~$k\to\infty$ every such sequence satisfies
\begin{equation*}
 \sum_{j=1}^k |i_j-i_{j-1}|\le C_0 k\,,\qquad i_j=\lfloor x_j\rfloor\,.
\end{equation*}
Indeed the total~$q_0$ term vanishes, and one applies Lemma~\ref{z:count} with~$\epsilon<c_1/2$ for the coefficient in~\eqref{w:low}. The number of these integer lists is at most~$C_1^k$ by counting signs and compositions. At least~$k/3$ of the pairs of steps~$(2j-1,2j)$ have both step sizes in the integer list bounded by~$12C_0+1$.

If no deterministic zero pair exists, two consecutive independent strips almost surely have no common position at which one zero ends and another starts. Condition on the locally finite terminal projection in Lemma~\ref{n:finite} and use its singleton assertion for the second strip, exhausting both outer faces by compact intervals. Thus among three given compact unit cells the probability of a two-step connection with both costs at most~$\delta$ tends to zero with~$\delta$ by lower semicontinuity and nonnegativity. This is uniform for bounded step sizes by translation invariance.

Take~$\delta$ small so this probability is below~$\eta$ with~$2C_1\eta^{1/4}<1$. In~\eqref{z:chain} at most~$C\sqrt k/\delta$ steps exceed~$\delta$, leaving at least~$k/4$ disjoint pairs with bounded displacements and both costs at most~$\delta$. By independence this costs probability at most~$C_1^k2^k\eta^{k/4}$ over lists and subsets, a contradiction. Translate the resulting deterministic zero pair by rational shifts and use lower semicontinuity for~\eqref{z:detzero}.
\end{proof}

\subsection{Superadditivity along the line}\label{z:diagonal}

In each strip we have the planar inequality for increasing starting and ending locations. In particular for the limiting costs
\begin{equation}\label{z:monge}
 \mathcal A_1(x,y)+\mathcal A_1(x',y')
 \le\mathcal A_1(x,y')+\mathcal A_1(x',y)
 \qquad(x<x',\ y<y')\,.
\end{equation}
For finite right side approximate both pairs by points of the discrete epigraphs, preserving order. Apply~\eqref{b:monge} and pass to the limit. On each compact endpoint window costs are eventually bounded below almost surely in this realization. Otherwise upward closure would give every finite cost at some limiting pair.

Define~$\Phi(x,y)=\mathcal A_1(x,y+v)$ with~$v$ from Proposition~\ref{z:fixed}. Then~$\Phi(x,x)=0$ and~$\Phi\ge0$. By~\eqref{z:monge}, whenever~$x\le y\le z$ or~$x\ge y\ge z$,
\begin{equation}\label{z:space}
 \Phi(x,z)\ge \Phi(x,y)+\Phi(y,z)\,.
\end{equation}
Choose~$b$ equal to one of~$1/2,-1/2$ with~$d_0=|b-v|\ge1/2$. The expectation of~$\mathcal A_1(0,b)$ is finite by Section~\ref{n:epi}. Write~$\sigma=\sign(b-v)$. Partition an interval of length~$d_0$ into steps of length~$r$ and a possible remainder. By translation invariance and~\eqref{z:space},
\begin{equation}\label{z:small}
 \E[\mathcal A_1(x,x+v+\sigma r)]\le C r\qquad (0<r<d_0/2)\,.
\end{equation}
This linear bound is too small for Proposition~\ref{p:small}.

\begin{proof}[Conclusion of the proof of Proposition~\ref{w:cheap}]
Fix a small~$r>0$ and set~$v_0=v+4\sigma r$. Choose a positive rational~$\tau<1/4$ sufficiently small depending on~$r$, and use the pinned problem~\eqref{p:pin} at length~$N=\nearest{(1+2\tau)n}$ with
\begin{equation*}
 p'=\widetilde p+q_0/Q\,,\qquad
 b_0=N(g(t)-p't)\,,\qquad
 a_0=tN+v_0 W\,,\qquad l=rW\,.
\end{equation*}
With linear coefficient~$p'$ and~$\lambda=(\log N)^{-3}$,~\eqref{p:regime} holds with~$c_0=1/4$ independently of small fixed~$r,\tau$ for large~$n$. Indeed~$|p'-g'(t)|\le2/Q$ and the derivative varies by~$O((W/n)^{1/4})$, a power decay by~\eqref{f:rough}.

We claim that for a constant~$C_2$ independent of~$r$ and for all large~$n$,
\begin{equation}\label{z:pinclaim}
 \PP(|\widehat F_i(a)|\le C_2 r Q)\ge0.95
 \qquad(|i|\le r W,\quad |a-tN-v_0 W|\le rW)\,.
\end{equation}
For uniformity consider any choice of these indices, taking a subsequence so that their transverse locations converge to~$x,y$. The displacement belongs to~$v+\sigma[2r,6r]$. By~\eqref{z:small} and Markov's inequality,~$\mathcal A_1(x,y)\le C_3 r$ with probability at least~$0.995$, taking a fixed large~$C_3$.

Use a middle strip of length~$n$. By epigraph approximation and the phase observation, with lower limiting probability at least~$0.995$ it has a pair within~$\theta\tau/8$ of the desired positions and cost at most~$(C_3+1)r$ after both subtractions. Connect to the actual endpoints by the two short strips of lengths~$\tau n$ up to rounding. By Lemma~\ref{w:caps} these cost at most~$C\tau^\rho$ outside probability~$0.01$, including the~$O(\tau)$ extra linear costs. Choose~$\tau$ with~$C\tau^\rho\le r$. The endpoint incurs no penalty.

Conversely any candidate below~$-rQ$ must with high probability have terminal position in a fixed bounded scaled window. Indeed~\eqref{w:low} and the extra subtraction lose at most a linear function of absolute displacement plus a tight error, while pinning costs~$\lambda Q\to\infty$ per scaled unit. On compact windows a negative cost bounded away from zero contradicts~\eqref{n:nonneg} for~$h=1+2\tau$. This proves~\eqref{z:pinclaim}.

Take~$H=4C_2 r Q$. By Proposition~\ref{f:allC} we may use the constant choice of~$m$ in Proposition~\ref{p:small}. It gives~$16 C_2^2 r^2 W\ge c r W$ with~$c$ independent of~$r$. This is impossible for~$r$ small enough, proving Proposition~\ref{w:cheap}.
\end{proof}

\section{Removing the supremum over shorter lengths}\label{q:natural}

We prove
\begin{equation}\label{q:compare}
 \Rbar(s,t)\le C R(s,t) \qquad(|t|\le1,\ s\ge1)\,.
\end{equation}
Suppose this fails along~$(s,t)$ with~$\Rbar(s,t)/R(s,t)\to\infty$. Take a maximizing real~$m$ in~\eqref{u:R}, which exists by continuity of the positive root. Then
\begin{equation*}
 \Rbar(r,t)=(r/m)^\rho R(m,t)\quad(m\le r\le s)\,,\qquad s/m\to\infty\,.
\end{equation*}
Also~$m\to\infty$, since~$R(r,t)\ge c r^{1/6}$ uniformly and~$\rho=1/10$. Set~$n=\lceil m\rceil$, $Q=R(n,t)$ and~$W=Q^2$. Thus
\begin{equation}\label{q:interval}
 Q\le \Rbar(n,t)\le2Q\,,\qquad
 \Rbar(k n,t)=k^\rho \Rbar(n,t)
\end{equation}
for each fixed real~$k\ge1$ and all sufficiently large terms of the sequence, depending on~$k$.

By Proposition~\ref{w:cheap} take a subsequence and fixed~$h,\eta>0$ giving~\eqref{w:cheapbd}. By~\eqref{s:stripbd} and Corollary~\ref{w:loc} we may require the crossing to stay in its strip within a fixed transverse window in units~$W$, decreasing~$\eta$ if needed. This is a decreasing event. Bounded height rounding costs~$o_\PP(Q)$ by free comparison and~\eqref{s:stripbd}.

By repeating the cheap crossing we can make a whole cell of endpoints favorable. The variance test of Section~\ref{u:smooth}, with cells in place of edges, will then force growth at least as~$k^{1/2-\rho}$ in~\eqref{q:interval}.

\subsection{Steps on a longer fixed scale}\label{q:steps}

Let~$L$ be a large fixed integer to be chosen and put
\begin{equation*}
 N=L n\,,\qquad Q^{(L)}=\Rbar(N,t)\,,\qquad N\dd_t(w^{(L)}/N)=Q^{(L)}\,.
\end{equation*}
Define~$\widetilde p^{(L)},\widetilde\ell^{(L)}$ as in~\eqref{w:sec} at~$N,Q^{(L)},w^{(L)}$. We have
\begin{equation}\label{q:WL}
 L^\rho Q\le Q^{(L)}\le2 L^\rho Q\,,\qquad
 L^\rho W\le w^{(L)}\le4 L^{2\rho} W\,,\qquad
 |\widetilde p^{(L)}-\widetilde p|\le C/Q\,.
\end{equation}
Test~$L^\rho W$ in the width equation using convexity at zero. The upper bound follows from~\eqref{w:bounds} at~$N$, and the slopes differ by at most~$Q/W+Q^{(L)}/w^{(L)}$. Section~\ref{w:cell} applies in these units uniformly in~$L$. Use half-open unit cells along each face.

Consider~$k$ successive strips of length~$N$ and the free passage time~$T_*=T_{kN,t}$, taking~$n\to\infty$ first at fixed~$L,k$. Cut a selected geodesic at first visits to the successive intermediate faces. Write~$x_j$ for the transverse positions of the cuts including the endpoints. Write~$T_j$ for the cost of the~$j$th piece and~$v_j$ for its displacement.

\begin{lemma}\label{q:typ}
With probability at least~$1/2$ for all large~$k$ and then all large~$n$,
\begin{align}
 &\max_{0\le j\le k}|x_j|\le C_L k^{2\rho}\,,\label{q:cutbound}\\
 &|x_j-x_{j-1}|\le C_1\quad\text{and}\quad
 T_j-\widetilde\ell^{(L)}(v_j)\ge-C_1 Q^{(L)}\quad\text{for at least }k/2\text{ indices }j\,.\label{q:many}
\end{align}
The constant~$C_1$ is independent of~$L,k$.
\end{lemma}

\begin{proof}
Apply Corollary~\ref{w:loc} at length~$kN$ with cost scale~$\Rbar(kN,t)=k^\rho Q^{(L)}$ by~\eqref{q:interval}. By~\eqref{u:tail} the total reduced cost is bounded in probability. The width is at most~$4 k^{2\rho}L^\rho w^{(L)}$ by~\eqref{w:bounds} and~\eqref{q:WL}. Thus~\eqref{q:cutbound} holds with probability at least~$0.9$.

In units~$Q^{(L)}$ with centering~$\widetilde\ell^{(L)}$, total cost is at most~$C\sqrt k$ with probability at least~$0.95$ by~\eqref{u:tail} and~\eqref{u:timeB}. On the window in~\eqref{q:cutbound},~\eqref{s:stripbd} and~\eqref{w:low} give for~$i_j=\lfloor x_j\rfloor$
\begin{equation*}
 \frac{T_j-\widetilde\ell^{(L)}(v_j)}{Q^{(L)}}\ge c_1|i_j-i_{j-1}|-Z_j(i_{j-1})-o_\PP(1)\,,
\end{equation*}
with errors~$Z_j$ measurable in the respective independent strips. Summing and applying Lemma~\ref{z:count} with~$\epsilon<c_1/2$ bounds the total variation and the sum of errors by~$C k$ with the indicated probability. This gives~\eqref{q:many}.
\end{proof}

\begin{lemma}\label{q:event}
For each of these strips and each entrance cell~$i$ there is a decreasing event of probability at least~$b_L>0$ on which all pairs with first endpoint in~$i$ and second endpoint within~$C_1$ of it have a path across the strip of cost at most
\begin{equation}\label{q:verylow}
 \widetilde\ell^{(L)}(\text{displacement})-(C_1+2)Q^{(L)}\,.
\end{equation}
The event uses only strip weights in a window of width~$C'_L w^{(L)}$ centered along the slope~$t$ from the entrance cell. This holds for~$L$ sufficiently large and fixed, then~$n$ sufficiently large.
\end{lemma}

\begin{proof}
Use units~$n,Q,W$. Both endpoint intervals are within~$C L^{2\rho}$ of the reference line through the entrance cell center by~\eqref{q:WL}. Reserve duration~$A L^{2\rho}$ at each end, $A$ large depending on~$C_1$. Fill the middle with consecutive copies of the central cheap crossing of length~$\nearest{hn}$, absorbing the leftover of at most~$2h+2$ at the last end. Join on the reference line with rounded heights. There are at least~$c_h L$ copies, each saving~$\eta Q$ after subtracting~$\widetilde\ell$, decreasing~$\eta$ for rounding.

At each end cover the outer interval by~$O(1+L^{2\rho})$ cells of small fixed width. Connect each to the point one time unit inside at its center height by Lemma~\ref{w:caps}. Join to the reference line by a chord of duration comparable to~$A L^{2\rho}$ and transverse displacement at most~$C L^{2\rho}$. Take~$A$ large so the scaled slope is at most~$1/2$ in absolute value. By~\eqref{w:f},~\eqref{w:pair} and~\eqref{s:stripbd} its reduced cost is at most~$C L^{2\rho}+C_A L^\rho$ with probability at least~$1/2$.

For fixed~$L$ impose bounded transverse windows on these end connections with probability still at least~$1/4$ per test by Corollary~\ref{w:loc}. Existence of all indicated connections in their windows is decreasing, so positive association gives a positive lower bound depending on~$L$. The change to~$\widetilde\ell^{(L)}$ costs at most~$C L^{2\rho} Q$ by~\eqref{q:WL}. Since~$2\rho<1$, the saving of order~$LQ$ gives~\eqref{q:verylow} for large~$L$.
\end{proof}

\subsection{The covariance test}\label{q:test}

We use the covariance argument from Section~\ref{u:smooth} with a favorable crossing in place of a single edge. Compare the block argument of Basu, Sidoravicius and Sly~\cite[Section~10]{BSS}.

Write~$G_{ji}$ for the events in Lemma~\ref{q:event} for the~$j$th strip and~$i$th entrance cell, and put
\begin{equation*}
 X=\sum_{1\le j\le k}\ \sum_{|i|\le C_L k^{2\rho}+2}
   \left(\frac{\one_{G_{ji}}}{\PP(G_{ji})}-1\right)\,.
\end{equation*}
The bounded overlap of the windows within each strip and independence across strips give~$\E[X^2]\le C''_L k^{1+2\rho}$.

For each summand the negative covariance with~$T_*$ is its mean drop on conditioning on~$G_{ji}$. Couple the conditioned weights below the original ones. Sample successively with the same uniforms, keeping the exterior fixed. Given each partial history the density relative to the original law in the next coordinate is proportional to the conditional probability of the decreasing event, a nonincreasing function. The conditional quantile is therefore no larger, also for atoms.

If an old step in~\eqref{q:many} starts in the specified cell, the cost decreases by at least~$2Q^{(L)}$ using~\eqref{q:verylow} between its ends. Keep the rest even if it reenters the strip or creates loops. Summing by Lemma~\ref{q:typ},
\begin{equation*}
 c k Q^{(L)}\le -\Cov[T_*,X]
    \le\sqrt{\E[X^2]\,\Var[T_*]}\le C_L k^{1/2+\rho}\sqrt{\Var[T_*]}\,.
\end{equation*}
On the other hand~\eqref{u:tail} gives~$\Var[T_*]\le C k^{2\rho} (Q^{(L)})^2$ by~\eqref{q:interval}. Taking~$k$ arbitrarily large, with~$n$ sufficiently large for each fixed~$k$, contradicts~$1/2+2\rho<1$. This proves~\eqref{q:compare}.

\begin{proof}[Proof of Theorem~\ref{w:natural}]
The upper bound follows from~\eqref{q:compare} and~\eqref{u:tail}. Now Proposition~\ref{w:cheap} applies uniformly. Some finite list of positive rationals~$h_i$ and a common~$\eta>0$ suffice in~\eqref{w:cheapbd}, with at least one successful duration at each large~$n$ and slope. Otherwise enumerate the rationals and take~$n_j\ge j$ and slopes failing for the first~$j$ with~$\eta=1/j$, a contradiction.

At prescribed length~$N$ use~$n=\lfloor N/M\rfloor$ with~$M$ large and fixed. For a successful~$h$ concatenate~$k=\lfloor N/\nearest{hn}\rfloor$ central cheap pieces and a central remainder. Round heights at cumulative lengths. Each saving of~$\eta Q/2$, $Q=R(n,t)$, has probability at least~$\eta/2$ by~\eqref{b:pres} for bounded corrections. The remainder exceeds its shape value by at most~$C_{\{h_i\}}Q$ with probability at least~$1/2$ by~\eqref{u:tail},~\eqref{u:timeB} and~\eqref{q:compare}. By positive association their intersection has probability at least~$(\eta/2)^k/2$. Fix~$M$ large so the net saving is at least~$Q$ in every case. Since~$k$ is bounded and~$R(N,t)\le\sqrt{2M}\,Q$, this proves~\eqref{w:neg}.

Since~$\E[T_{N,t}]\ge N g(t)-O(1)$ by subadditivity, the event in~\eqref{w:neg} gives the lower bound on the variance in~\eqref{w:eqv} for large~$N$. For bounded lengths each nonzero endpoint has nonconstant cost. Compare requiring a shortest coordinate path to have low weights with requiring every edge in the~$\ell^1$ ball of radius~$|z|_1$ to have strictly higher weights.

The ratios in~\eqref{w:growth} follow from~\eqref{q:compare},~\eqref{u:R} and~\eqref{u:timeR}. By~\eqref{u:forces} and monotonicity~$R(s,t)\ge c s^{1/4}$ for real lengths. Substituting~$s=u/\dd_t(u)^2$ gives
\begin{equation*}
 \frac u{\dd_t(u)}\ge c\left(\frac{u}{\dd_t(u)^2}\right)^{1/4}
 \qquad\Longrightarrow\qquad \dd_t(u)\le C u^{3/2}\,.
\end{equation*}
The common secants in Theorem~\ref{u:regshape} now give~$1/2$-H\"older continuity.
\end{proof}

This identifies the fluctuation scale in terms of~$\dd_t$. It remains to show that~$\dd_t(u)$ is comparable to~$u^2$ uniformly in~$t$.

\contentsgroup{Geometry of nearly optimal paths}
\section{Adjacent intervals of slopes}\label{d:sec}

We need to pass from a symmetric second difference to a one-sided estimate. The key is that even with a free endpoint a properly centered crossing cannot have negative mean.

\paragraph{Conventions for Parts III--V.}
Theorem~\ref{w:natural} extends to fixed bounded slopes. For~$1<|t|\le C_0$, reflect and interchange axes, taking length~$\nearest{n|t|}$ and slope~$1/|t|$. Bounded rounding costs~$O(1)$ in the centering. Use~\eqref{u:timeR} and~\eqref{u:change} for the scales and~\eqref{b:pres} to transfer~\eqref{w:neg}, decreasing~$\eta$. Write
\begin{equation}\label{d:units}
 Q_s=R(s,t)\,,\qquad W_s=Q_s^2\,,\qquad u_s=W_s/s\,,
 \qquad s\dd_t(u_s)=Q_s\,.
\end{equation}
Unless otherwise specified,~$|t|\le1$. Constants may depend on the slope interval when it is enlarged. With~$P(v)=v_2-tv_1$, write
\begin{equation}\label{d:tangent}
 p=g'(t)\,,\qquad \ell_t(v)=g(t)v_1+p P(v)\,,\qquad
 e_t(u)=g(t+u)-g(t)-pu\,.
\end{equation}
The reduced cost of a walk of displacement~$z$ is
\begin{equation}\label{d:red}
 A(\pi)=T(\pi)-\ell_t(z)\,.
\end{equation}
Thus~$A$ is in the original cost units. We use \emph{time} for the first coordinate, including on a walk which visits some columns more than once. We write~$\varsigma=\diff g'$ for the second derivative measure.

\begin{theorem}\label{d:doubling}
The measure~$\varsigma$ gives comparable masses to any two adjacent intervals of equal length in a fixed bounded interval. In particular it is doubling there.
\end{theorem}

\subsection{Comparison with a free endpoint}

By strict convexity,~$|p|\le\mv-\kappa$ for some~$\kappa>0$ uniformly on the chosen interval. For integral~$s\ge2$ write
\begin{equation}\label{d:flat}
 X_s=\min_j\{D_s(0,j)-\ell_t(s,j)\}
     =F_{s,p}(0)-s(g(t)-pt)\,.
\end{equation}
Rotation and reversal preserve the forward displacement, so freeing the start instead gives the same law.

\begin{lemma}\label{d:nonnegative}
For~$s\ge2$ we have
\begin{equation}\label{d:mean0}
 0\le \E[X_s]\,,\qquad \E[(X_s)_+]\le C Q_s\,.
\end{equation}
\end{lemma}

\begin{proof}
The minimizing height has all moments by~\eqref{b:tail},~\eqref{b:pres} and~$\mv-|p|\ge\kappa$. Concatenate optimal crossings in consecutive independent strips, translating the selection rule to start at each previous endpoint. Reduced costs and displacements form independent, identically distributed pairs. After~$k$ crossings the endpoint divided by~$k$ converges almost surely to a vector~$v$. Free costs from zero to all sites within distance~$C_0 k$ are at least the norm minus~$o(k)$ almost surely by~\eqref{b:tail} for each fixed~$C_0$. Thus~$\E[X_s]\ge\mu(v)-\ell_t(v)\ge0$. For the upper bound test~$\nearest{st}$ using~\eqref{u:tail},~\eqref{w:eqv},~\eqref{s:stripbd} and prescribed path moments on exceptions.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{d:doubling}]
For small~$u>0$ put~$t'=t+u/2$. Choose a small~$\delta>0$ and take
\begin{equation*}
 n=\left\lceil\frac{\delta^2 u}{e_t(u)^2}\right\rceil\,,\qquad H=\sqrt{nu}\,.
\end{equation*}
Both tend uniformly to infinity by strict convexity and uniform differentiability. Since~$e_t\ge0$, we have~$\dd_{t'}(u/2)\le e_t(u)/2$. Hence
\begin{equation*}
 n\dd_{t'}(u/2)\le n e_t(u)/2\le\delta H\,,
 \qquad R(n,t')\ge H/\sqrt2\,,
\end{equation*}
by testing~$H/\sqrt2$ in~\eqref{u:R}. Use~\eqref{w:neg} at~$t'$ and transfer to the strip by~\eqref{s:stripbd}. With probability bounded below,
\begin{equation*}
 X_n\le n e_t(u/2)-c R(n,t')+O(1)\le -c_1H
\end{equation*}
for~$\delta$ small enough. The first estimate in~\eqref{d:mean0} forces the positive part of~$X_n$ to compensate for this. The second gives~$R(n,t)\ge c_2 H$.

Test~$\sqrt a H$ in~\eqref{u:R} at~$t$, with~$a>0$ fixed sufficiently small. We find
\begin{equation*}
 e_t(-a u)\le 2\dd_t(a u)\le 2\sqrt a H/n\le C e_t(u)\,.
\end{equation*}
The left side is at least~$(a u/2)\varsigma([t-au/2,t])$ and the right at most~$C u\varsigma([t,t+u])$. Move the common endpoint left by~$au/2$ and repeat. Each right interval is covered by the preceding two, so~$\lceil2/a\rceil$ steps cover~$[t-u,t]$ at bounded cost. Reflect for the reverse. For lengths bounded below use compactness, since~$\varsigma$ has no atoms and charges every open interval.
\end{proof}

\begin{corollary}\label{d:scale}
There are~$1<\alpha_-\le \alpha_+<\infty$, $0<\beta_-\le\beta_+<1/2$ and~$u_0>0$ such that
\begin{align}
 e_t(\pm u)&\asymp \dd_t(u)\asymp u\,\varsigma([t-u,t+u])\qquad (0<u\le u_0)\,,\label{d:both}\\
 c(v/u)^{\alpha_-}\le \dd_t(v)/\dd_t(u)&\le C(v/u)^{\alpha_+}\qquad (0<u\le v\le u_0)\,,\label{d:power}\\
 c(s/r)^{\beta_-}\le Q_s/Q_r&\le C(s/r)^{\beta_+}\qquad(1\le r\le s)\,.\label{d:ratio}
\end{align}
One can take~$\beta_-\ge1/10$.
\end{corollary}

\begin{proof}
For the lower bound in~\eqref{d:both} integrate over the inner half on the given side. By Theorem~\ref{d:doubling} the mass there is at least a constant times the mass of the full interval. When the radius is doubled, the latter mass increases by a factor bounded above and bounded away from one. Iteration proves~\eqref{d:power}. By~\eqref{w:growth}, $u_s\le u_r$ for~$s\ge r$. Apply~\eqref{d:power} to
\begin{equation*}
 \frac{\dd_t(u_r)}{\dd_t(u_s)}=\frac{sQ_r}{rQ_s}\,,
 \qquad \frac{u_r}{u_s}=\frac{s Q_r^2}{r Q_s^2}\,.
\end{equation*}
For sufficiently large~$r$, this gives~\eqref{d:ratio} with exponents~$(\alpha_\pm-1)/(2\alpha_\pm-1)$. Use~\eqref{w:growth} also for the stated lower exponent and enlarge constants for bounded smaller lengths.
\end{proof}

\subsection{A bound for all walks from a cell}\label{d:all}

Write~$z_\pm=\max\{\pm z,0\}$.

\begin{proposition}\label{d:allwalk}
Fix~$m\ge1$ and a rectangle of side lengths~$m,W_m$ in coordinates~$(v_1,P(v))$. For each~$v\ge1$, outside probability~$C\exp(-c v)$ every walk starting in that rectangle, with displacement~$z$, satisfies
\begin{equation}\label{d:amp}
 A(\pi)\ge c\,\frac{|P(z)|}{Q_m}
       +c\,\frac{(z_1)_-}{m}Q_m-C\left(v+\frac{(z_1)_+}{m}\right)Q_m\,.
\end{equation}
One can instead prescribe the rectangle containing the final point, with the same forward displacement in the estimate.
\end{proposition}

\begin{proof}
We first treat large integral~$m$. Use coordinates~$(r,x)=(z_1/m,P(z)/W_m)$ for displacements and divide reduced costs by~$Q_m$. The reduced norm for~$r>0$ in these units is
\begin{equation}\label{d:price}
 \frac{mr}{Q_m}e_t(xu_m/r)\,.
\end{equation}
It is bounded by~$2r$ for~$|x|\le r$ by convexity and~\eqref{d:units}. For~$1\le r\le 10$, $|x|\ge10$, $|x|u_m/r\le u_0$, it is at least~$c|x|^{\alpha_-}$ by~\eqref{d:both}--\eqref{d:power}.

\step{One piece}
Fix~$D$ large and~$a=D^{4/5}$. Partition the scaled plane into squares of small fixed side. From a given square all reduced free costs for~$|r|\le1$, $|x|\le D+1$ are at least~$-a/2$, and at least~$20a$ if~$|x|\ge D$ or~$r=-1$. This holds outside probability~$C\exp(-cD^\omega)$, $\omega>0$, for large~$m$ depending on~$D$.

Indeed cover the second points by~$O(D)$ squares. Extend at both ends by two units using Lemma~\ref{w:caps} at length~$2m$, allowing~$O(1)$ for changing to the tangent by~\eqref{w:bounds}. Anchor displacements are~$(r+4+O(1),x+O(1))$ with time between two and six. By~\eqref{w:pair} at parameter~$D^{1/10}$ we lose at most~$C D^{1/5}(1+\sqrt D)=o(a)$ from the anchor norm, outside probability~$C\exp(-D^{1/10})$ per pair. For~$m$ large the reduced norm is nonnegative, at least~$c D^{\alpha_-}$ if~$|x|\ge D$. For~$r=-1$ nonnegativity of weights gives~$(mg(t)-C(D+1)W_m)/Q_m\to\infty$.

\step{Stopping}
Erase loops. From each cut stop when~$|r|=1$, $|x|\ge D$, the reduced cost reaches or falls below~$-a$, or the path ends, all measured since that cut. The cost cannot decrease by more than~$C/Q_m$ per edge. Each piece thus costs at least~$-2a$ and has~$|x|\le D+1$.

Call a piece bad if it costs at most~$-a$ or exits transversely or at~$r=-1$ for less than~$10a$. From its starting square, existence of a path with the specified endpoint and cost bounds, omitting restrictions on earlier partial costs, is decreasing and has probability at most~$C\exp(-c D^\omega)$ by the preceding estimate.

Write~$j$ for the number of pieces, $b$ for the bad pieces and~$l$ for the good transverse or backward exits. All remaining pieces except possibly the last advance by one unit of time. Since all advance by at least~$-1$,
\begin{equation*}
 j\le z_1/m+2l+2b+2\,,\qquad
 A(\pi)/Q_m\ge 10a l-2a(j-l)\,,\qquad
 |P(z)|\le j(D+1)W_m\,.
\end{equation*}
If~$b\le(j+v)/100$, substitution gives
\begin{equation*}
 A(\pi)/Q_m\ge 3a j-6a z_1/m-C a v\,,
\end{equation*}
which yields~\eqref{d:amp}. There are a bounded number of first squares, at most~$C D$ choices of each subsequent square, and at most~$2^j$ lists of the bad indices. Their witnesses are disjoint. By the product inequality of Section~\ref{b:product} the probability of an exception for any~$j$ is at most
\begin{equation*}
 C\sum_{j\ge1}(C D)^j\big(C\exp(-cD^\omega)\big)^{(j+v)/100}
 \le C'\exp(-c'v)
\end{equation*}
by fixing~$D$ sufficiently large and then taking~$m\ge m_0(D)$.

For any real~$m\ge1$ apply the result at length~$\max\{m_0,\lceil m\rceil\}$ and use~\eqref{w:growth} to adjust the constants. Rotation and reversal prove the other orientation.
\end{proof}

The following consequences also apply to walks confined to strips. For measurability there take the actual largest shortfall over such walks.

\begin{corollary}\label{d:region}
Suppose~$s\ge1$, $k,D,v\ge1$. In a fixed region of side lengths~$ks,DkW_s$ in coordinates~$(v_1,P)$, except with probability~$C(1+D)k^2\exp(-c v k)$, every walk in the region satisfies
\begin{equation}\label{d:span}
 A(\pi)\ge c\,\frac{\operatorname{span}_P(\pi)}{Q_s}-C v k Q_s\,,
\end{equation}
where the span is the range of~$P$ on the vertices of~$\pi$.
\end{corollary}

\begin{proof}
Cover by~$C(1+D)k^2$ rectangles as in Proposition~\ref{d:allwalk} and take parameter~$v k$. Cut any walk at two visits attaining the extremes of~$P$, in path order. Apply~\eqref{d:amp} to the three pieces, retaining the displacement term on the middle one.
\end{proof}

\begin{corollary}\label{d:many}
Take a specified interval of length~$W_s$ on the initial face of a strip of length~$s$. For~$1\le k\le s$, outside probability~$C\exp(-c k)$ every walk in the plane from this interval to the opposite face, of displacement~$z$, satisfies
\begin{equation}\label{d:fast}
 A(\pi)\ge c\,\frac{|P(z)|}{Q_{s/k}}-C k Q_{s/k}\,.
\end{equation}
For~$v\ge1$ the bound~$A(\pi)\ge c|P(z)|/Q_s-C v Q_s$ holds except with probability~$C\exp(-c v)$.
\end{corollary}

\begin{proof}
Apply~\eqref{d:amp} at~$s/k$ with parameter~$k$. At most~$C(1+W_s/W_{s/k})\le C(1+k)$ cells cover the starting interval. For the last statement take~$m=s$ directly.
\end{proof}

\subsection{Positive mean even with a free endpoint}

The next estimate gives the mean correction in~\eqref{main:size} once the fluctuation scale is known. For nondegenerate laws of finite mean, Nakajima~\cite[Theorem~1.8]{Nak} bounded~$\E[T(0,z)]-\mu(z)$ below by a positive constant for all~$z\ne0$. Hassler~\cite[Main Theorem]{Has} obtained a lower bound of order~$\sqrt{\log |z|}$ for absolutely continuous laws satisfying his condition~\textup{(A1)} or~\textup{(A2)}. For a comparison with the standard deviation in rotationally invariant models see~\cite[Theorem~3]{BSS}.

The argument follows an observation of Auffinger, Damron and Hanson~\cite[Section~4]{ADHm}. If the mean correction were too small, the variance would grow nearly linearly under concatenation. Here we can use a fixed number of independent crossings.

\begin{proposition}\label{d:positive}
For all sufficiently large~$s$,
\begin{equation}\label{d:mean}
 \E[X_s]\ge c Q_s\,,\qquad \Var[X_s]\ge c Q_s^2\,,
 \qquad \E[|X_s|^l]\le C_l Q_s^l\quad(l\ge1)\,.
\end{equation}
Moreover~$\E[T(0,z)]-\mu(z)\asymp \sqrt{\Var[T(0,z)]}$ for every nonzero lattice vector~$z$.
\end{proposition}

\begin{proof}
Corollary~\ref{d:many} gives all negative-part moments. For the positive part use the proof of Lemma~\ref{d:nonnegative} with higher moments. By~\eqref{w:neg} and~\eqref{s:stripbd}, $X_s\le-c Q_s$ with probability bounded below. Together with~\eqref{d:mean0} this gives the variance lower bound.

Suppose~$\E[X_s]/Q_s\to0$ along a sequence with~$s\to\infty$. Concatenate~$k$ greedy crossings as in Lemma~\ref{d:nonnegative}. The total reduced cost~$H$ is a sum of~$k$ independent copies of~$X_s$. For each fixed integer~$k$,
\begin{equation*}
 H-X_{ks}\ge0\,,\qquad
 \E[H-X_{ks}]\le k\E[X_s]=o(Q_s)\,.
\end{equation*}
By the fourth moment bounds and~\eqref{d:ratio}, $(H-X_{ks})/Q_s$ has bounded fourth moment for fixed~$k$, hence tends to zero in~$L^2$. Consequently
\begin{equation*}
 c k\le\liminf\frac{\Var[X_{ks}]}{Q_s^2}\le C k^{2\beta_+}\,.
\end{equation*}
This is impossible for large~$k$ since~$2\beta_+<1$.

For large~$z$ use its larger absolute coordinate as time and its actual slope after reflection. The reduced strip cost dominates~$X_s$. Transfer its mean bound to the free cost by~\eqref{s:stripbd} and prescribed path moments with error~$o(Q_s)$. Use~\eqref{u:tail} and~\eqref{w:eqv} for the reverse. For fixed~$z\ne0$, positivity of mean excess at a large multiple implies it at~$z$ by subadditivity.
\end{proof}

\section{Costs and paths near one end of a long crossing}\label{g:profiles}

Fix a bounded slope interval. Even on a much longer path, the first~$s$ columns have transverse and cost scales~$W_s,Q_s$. We use this to bound the effect of moving the start by~$w$ sites by~$C_l\sqrt w$ in every~$L^l$.

\subsection{Uniform comparison with the norm}

Set
\begin{equation}\label{g:shape}
 K(l,y)=l e_t(y/l)\,,\qquad E_s(B)=s\dd_t(Bu_s)\qquad(l>0,\ B\ge1)\,.
\end{equation}
Thus~$K(l,y)$ is the reduced norm for time~$l$ and transverse displacement~$y$. In Part~V we distinguish it from the random layer costs~$K^{(i)}$. We record three deterministic consequences of Corollary~\ref{d:scale}.

By~\eqref{w:growth}, $u_{s'}\le u_s$ and~$\dd_t(u_{s'})/\dd_t(u_s)\le1/\sqrt2$ for~$s'\ge2s$. The derivative of~$\dd_t$ on~$[0,u_s]$ is bounded by~$\dd_t(2u_s)/u_s\le C\dd_t(u_s)/u_s$. Hence for some~$\rho_1<1$ and large~$s$,
\begin{equation}\label{g:shrink}
 u_{s'}/u_s\le\rho_1\quad (s'\ge2s)\,.
\end{equation}
Also
\begin{align}
 c B^{\alpha_-}Q_s\le E_s(B)&\le C B^{\alpha_+}Q_s\qquad(Bu_s\le u_0)\,,\label{g:power}\\
 0\le K(s,y)&\le C(1+|y|/W_s)^{\alpha_+}Q_s\qquad(y\in\R)\,.\label{g:upper}
\end{align}
For~$|y|/s>u_0$ use~$K(s,y)\le C|y|$ and~$Q_s\le C u_s^{1-\alpha_+}$ by~\eqref{d:power} and~$\dd_t(u_s)=u_s/Q_s$. Finally let~$s/2\le l\le5s$, $|y|\le C_0 B W_s$ with~$B u_s$ small depending on~$C_0$. Changing~$l,y$ by at most~$a s,a B W_s$, respectively, $0<a<1/10$, changes~$K(l,y)$ by at most
\begin{equation}\label{g:lip}
 C_{C_0}a E_s(B)\,.
\end{equation}
Indeed on the enlarged slope interval~$|e_t'|$ is bounded by~$C_{C_0}\dd_t(B u_s)/(B u_s)$, by the secant estimate just used and~\eqref{d:both}--\eqref{d:power}.

A uniform stretched exponential tail means~$\PP(Z>v)\le C\exp(-c v^\omega)$ for~$v\ge1$ and fixed~$C,c,\omega>0$. We may decrease~$\omega$ at different uses. Write~$D(a,b)$ for the strip cost between~$a,b$ on opposite faces, $l=b_1-a_1\ge2$.

\begin{lemma}\label{g:strip}
Uniformly over pairs with bounded physical slope, the difference~$D(a,b)-T(a,b)$ has a uniform stretched exponential tail.
\end{lemma}

\begin{proof}
For~$l\ge C_1 v$ repeat Lemma~\ref{s:strip} from radius~$v$ at both ends. Sum~\eqref{s:fail} over dyadic~$r\ge c v$ at~$\delta=r^{-1/10}$. A return across distance~$l-2v$ would violate the upper bound~$O(v)$ between visits to the same ball for large~$C_1$. Prescribed end connections cost~$O(v)$ by~\eqref{b:pres} summed over~$O(v^2)$ vertices. For~$l<C_1 v$ use a prescribed path throughout.
\end{proof}

Fix a reference line of slope~$t$ and denote by~$Y(x)$ the vertical offset of a site~$x$ from the line. In particular~$Y(y)-Y(x)=P(y-x)$. For~$s\ge2$ set
\begin{equation}\label{g:H}
 H^{(s)}(x,y)=2+(|Y(x)|+|Y(y)|)/W_s\,.
\end{equation}

\begin{lemma}\label{g:cost}
Fix~$\epsilon>0$ and a time interval of length~$8s$. There is~$Z\ge1$ with a uniform stretched exponential tail such that for every pair~$x,y$ there with~$s\le l=y_1-x_1\le4s$, $w=P(y-x)$, one has
\begin{align}
 T(x,y)-\ell_t(y-x)&\ge(1-\epsilon)K(l,w)-E\,,\label{g:below}\\
 D(x,y)-\ell_t(y-x)&\le(1+\epsilon)K(l,w)+E\quad (|w|\le u_* l)\,,\label{g:above}\\
 E&=C_\epsilon\big(Z+\log H^{(s)}(x,y)\big)^{C_\epsilon}Q_s\,.\nonumber
\end{align}
Here~$u_*>0$ is fixed and sufficiently small. The upper bound holds also for free costs.
\end{lemma}

\begin{proof}
For~$|w|\le u_* l$ and large~$s$, group pairs by~$i=\lfloor Y(x)/W_s\rfloor$ and the least dyadic~$B\ge1$ with~$|w|\le B W_s$. Then~$Bu_s\le8u_*+u_s$ and~$K(l,w)\ge c E_s(B)$ for~$B>1$ by~\eqref{d:both}--\eqref{d:power}.

In units~$s,W_s$ cover both regions by squares of side~$\theta a$, giving~$O_a((1+B)^2)$ pairs. Place anchors at times~$a$ before and after each center at the same transverse coordinate, rounding to sites. Use Lemma~\ref{w:caps} for connections to the squares, changing to the tangent by~\eqref{w:bounds}. For nonintegral~$s$ use~$\lceil s\rceil$ with slightly smaller~$\theta$. For the upper estimate connect through the inner anchors, for the lower extend to the outer anchors. Applying~\eqref{w:pair} between anchors and~\eqref{g:lip} gives error from~$K$ at most
\begin{equation*}
 C a E_s(B)+C_a v^2\sqrt B\,Q_s
\end{equation*}
outside probability~$C_a \exp(-v)$ per pair. For~$B>1$ take~$a$ small depending on~$\epsilon$ and use~\eqref{g:power} with~$\alpha_->1$ to bound this by~$\epsilon K+C_\epsilon v^{C_\epsilon} Q_s$, the latter term sufficient at~$B=1$. Sum with~$v=z+C_1\log(2+|i|+B)$, using~$2+|i|+B\le C H^{(s)}(x,y)$.

For the strip upper bound apply Lemma~\ref{g:strip} at each pair with allowance~$C v^C Q_s$. The factor~$Q_s\ge c s^{1/4}$ absorbs the polynomial count per group since~$BW_s\le C s$. For bounded~$s$ use prescribed paths.

For~$|w|>u_* l$, strict convexity gives~$K(l,w)\ge c|x-y|$. Failure of the lower estimate costs probability~$C_\epsilon \exp(-c_\epsilon |x-y|)$ by~\eqref{b:tail} and requires~$C|x-y|\ge C_\epsilon(z+\log H^{(s)}) Q_s$ by nonnegativity. Use half the exponent to sum over cells and the other half for polynomially many pairs per two cells, as~$|x-y|\ge s$. Take~$Z$ the first positive integer~$z$ for which all tests hold.
\end{proof}

The estimates extend to compact ranges of~$l/s>0$ by finitely many comparable scales. For fixed~$B$ and integral~$s\ge2$,
\begin{equation}\label{g:compact}
 \sup_{\substack{|Y(x)|,|Y(y)|\le B W_s\\ x_1=0,\ y_1=s}}
 \frac{|D(x,y)-\ell_t(y-x)|+|T(x,y)-\ell_t(y-x)|}{Q_s}
\end{equation}
has a uniform stretched exponential tail. Indeed apply~\eqref{g:upper} and Lemma~\ref{g:cost} for large~$s$, using~$u_s\to0$, then prescribed paths for bounded~$s$. Moreover between rounded sites on the reference line, for all sufficiently large~$s$,
\begin{equation}\label{g:trial}
 \PP\big(D(x,y)-\ell_t(y-x)<-c Q_s\big)\ge c
\end{equation}
by~\eqref{w:neg} and Lemma~\ref{g:strip}. A bounded change in rounding costs a bounded amount in probability for the free metrics by~\eqref{b:pres}.

\subsection{Uniformity in the remaining length}

For~$|p|<\mv$ write
\begin{equation}\label{g:dual}
 \psi(p)=\min_{t\in\R}(g(t)-pt)\,,\qquad g'(t_p)=p\,,\qquad \psi'(p)=-t_p\,.
\end{equation}
The derivative follows by testing at neighboring minimizers. Let~$t=t_p$. Consider minimizing paths from zero for~$F_{N,p}(0)$ in the strip, or geodesics to~$(N,\nearest{Nt})$ in the strip or the full plane. In the fixed endpoint strip problem take~$N\ge2$.

We bound transverse fluctuations near one endpoint by comparing successive dyadic distances. See Basu, Sarkar and Sly~\cite[Theorem~3]{BSS3} for last-passage percolation and Basu, Sidoravicius and Sly~\cite[Lemma~8.2 and Corollary~8.3]{BSS} for the rotationally invariant case. We use~\eqref{g:shrink} to detect a change of slope between successive scales.

\begin{proposition}\label{g:root}
Uniformly in~$N$ and~$1\le s\le N$, for~$B\ge1$,
\begin{equation}\label{g:hits}
 \PP\left(
 \begin{array}{c}
 \text{some such path visits a site }z\text{ with}\\
 s\le z_1\le\min(2s,N)\,,\quad |P(z)|>B W_s
 \end{array}\right)\le C\exp(-c B^\omega)\,.
\end{equation}
All visits are included. Also
\begin{equation}\label{g:flat}
 \PP\big(|F_{N,p}(0)-N\psi(p)|>B Q_N\big)\le C\exp(-c B^\omega)\,.
\end{equation}
\end{proposition}

\begin{proof}
For~\eqref{g:flat} use~\eqref{g:compact} at the central endpoint and Corollary~\ref{d:many}. At~$N=1$ the tilted cost is the horizontal weight.

\step{Fixed angular tolerance}
A visit with~$|z|\ge r$ and angle to~$(1,t)$ above~$\delta>0$ costs probability at most~$C_\delta \exp(-c_\delta r^\omega)$. Indeed lengths are at most~$C_0 N+v$ outside probability~$C\exp(-c(N+v))$ by~\eqref{b:length} and~\eqref{b:pres}. For tilted paths first bound the terminal height by~$C_1 N+c_1 v$ in absolute value with the same type of error using~$\mv-|p|\ge\kappa$ as in Lemma~\ref{d:nonnegative}. Take~$c_1$ small so the resulting bound on raw cost suffices.

This proves the claim for~$r>2C_0N$. Otherwise impose the tests of Section~\ref{s:tests} at zero at each dyadic radius~$s\in[c_2 r,C_3 N]$, with tolerance~$s^{-1/10}$. Choose~$C_3$ so that the last ball contains the paths. The width restriction holds and errors sum as required. For tilted paths the terminal norm minus support is at most~$C N^{9/10}$ by comparison with the rounded central chord. Thus the terminal direction approaches that of~$(1,t)$ uniformly by strict convexity. Compare to the whole chord by doubling radii from any visit as in Lemma~\ref{s:strip}. The errors of supporting vectors sum to~$O(r^{-1/50})$. Their map on the circle has uniformly continuous inverse.

\step{A large displacement forces a change of slope}
First apply Proposition~\ref{d:allwalk} at length~$N$ from zero and from each cell of transverse index~$i$ and time range~$[0,N]$, with parameters~$b$ and~$b+C_4\log(2+|i|)$, $b\ge1$. Outside probability~$C\exp(-c b)$ cutting at any visit~$z$ between the faces gives total reduced cost at least~$c|P(z)|/Q_N-C b Q_N$, absorbing the logarithm in half the displacement term. By~\eqref{g:compact} the central competitor then gives~$|P(z)|\le C b W_N$ with stretched exponential error. This handles~$s\ge N/4$ and the terminal point.

For~$s<N/4$ start at any violating visit in column~$l_0$. Double columns until the last step, taking successive first hits after this visit and always the true endpoint at~$N$, so
\begin{equation*}
 l_0<l_1<\cdots<l_k=N\,,\qquad 2\le l_{j+1}/l_j\le4\,,
\end{equation*}
with heights~$y_j$. Choose~$\lambda>1$ with~$\lambda\rho_1<1$, and take the last~$j$ with
\begin{equation*}
 |y_j-t l_j|>\tfrac12 B\lambda^j W_{l_j}\,.
\end{equation*}
Such an index exists by~\eqref{w:growth}. The case~$j=k$ is covered by the terminal estimate just proved at parameter~$cB$. Otherwise put~$l=l_j$, $l'=l_{j+1}$, and choose~$b=2^i B\lambda^j/2$, $i\ge0$, such that
\begin{equation*}
 b W_l<|y_j-tl|\le2b W_l\,.
\end{equation*}
We can take~$B$ large. If~$b u_l>c_0$ for a small fixed~$c_0$, the displacement has length at least~$c b W_l\ge c' b$ and the angle exceeds a fixed tolerance. Apply the angular assertion with this lower length bound. Otherwise~$l$ is sufficiently large, and by~\eqref{g:shrink}
\begin{equation*}
 \left|y_{j+1}/l'-t\right|\le \rho_1\lambda b u_l\,.
\end{equation*}
Thus the consecutive chord slopes~$a_1=y_j/l$ and~$a_2=(y_{j+1}-y_j)/(l'-l)$ differ by at least~$(1-\lambda\rho_1)b u_l$, with both within~$C b u_l$ of~$t$. Consequently
\begin{equation}\label{g:jensen}
 l g(a_1)+(l'-l)g(a_2)-l'g(y_{j+1}/l')\ge c_1 E_l(b)\,.
\end{equation}
After division by~$l'$ the difference is the integral against~$\varsigma$ of a triangular function between~$a_1,a_2$ with vertex at the weighted average. It has height at least~$c b u_l$ on the middle third. Use Theorem~\ref{d:doubling} there and~\eqref{d:both}.

The two successive pieces cost at least the sum of their free times and at most the strip cost to~$(l',y_{j+1})$ by substitution. For fixed~$j<k$, $2^j s\le l\le2^{j+1}s$, so Lemma~\ref{g:cost} applies on boundedly many time intervals and scales. All three reduced norms are at most~$C E_l(b)$ by~\eqref{d:power}, offsets~$O(b W_l)$. Choose~$c_0$ small for~\eqref{g:above}, then~$\epsilon$ small compared with~$c_1$ in~\eqref{g:jensen}. Each additive error is at most~$c_1 E_l(b)/10$ if the corresponding~$Z\le b^\delta$, $\delta>0$ small, by~\eqref{g:power} for large~$B$. This contradicts~\eqref{g:jensen}. Sum the bounds~$C\exp(-c b^\omega)$ over~$i,j\ge0$.
\end{proof}

\subsection{The profile as the start varies}

Extend~$F_{N,p}$ by linear interpolation. We strengthen the second moment bound of Theorem~\ref{c:stat} to a stretched exponential tail.

\begin{theorem}\label{g:rough}
Uniformly for~$N\ge1$, for all~$x\ne y$ and~$v\ge1$,
\begin{equation}\label{g:rootinc}
 \PP\big(|F_{N,p}(x)-F_{N,p}(y)|>v\sqrt{|x-y|}\big)
 \le C\exp(-c v^\omega)\,.
\end{equation}
For~$0<\alpha<1/2$ and any interval~$I$ of length~$w>0$ the variable
\begin{equation}\label{g:holder}
 w^{\alpha-1/2}\sup_{\substack{x,y\in I\\x\ne y}}
 \frac{|F_{N,p}(x)-F_{N,p}(y)|}{|x-y|^\alpha}
\end{equation}
has a uniform stretched exponential tail.
\end{theorem}

\begin{proof}
Take integer starts~$0,w$, $w>0$. For~$w\ge W_N$ use~\eqref{g:flat} twice. Also replacing the first edge by an edge from the other site and traveling vertically in the first interior column gives in both directions
\begin{equation}\label{g:detour}
 \PP\big(|F_{N,p}(w)-F_{N,p}(0)|>C(w+v)\big)\le C\exp(-c v)
\end{equation}
by~\eqref{b:pres}. For~$N=1$ the two values are horizontal weights.

For large~$w<W_N$ choose integer~$s\le N$ with~$W_s\asymp w$ by~\eqref{w:growth}. By Proposition~\ref{g:root} the first hits of column~$s$ lie within~$B W_s$ of the reference line for~$B=C_0 v$, outside probability~$C\exp(-c v^\omega)$. From either start join by a strip crossing to the hit of the other path and follow its suffix. Use the free lower bound for the old prefix. Linear terms cancel. If~$B u_s$ is small, Lemma~\ref{g:cost} and~\eqref{g:upper} give
\begin{equation*}
 |F_{N,p}(w)-F_{N,p}(0)|\le C v^C Q_s\le C' v^C \sqrt w
\end{equation*}
with the same kind of exception. Otherwise~$v\ge c_1 s^{2\xi}$ by~\eqref{f:rough}, so~\eqref{g:detour} gives the claim with a changed power. This last estimate also deals with bounded~$w$. Changing the tail exponent yields~\eqref{g:rootinc}.

Linear interpolation preserves the increment estimate up to constants, since on an interval of length below one lattice mesh the increment is a sum of at most two fractions of unit increments. On the dyadic grid at level~$j$ of~$I$, bound adjacent increments by~$v\sqrt w\,2^{-j\alpha}$. Apply~\eqref{g:rootinc} and sum over~$2^j$ intervals and all~$j\ge0$. Since~$\alpha<1/2$ the exceptions sum to at most~$C_\alpha \exp(-c_\alpha v^\omega)$. Decomposing any subinterval into dyadic intervals, at most two of each length, gives~\eqref{g:holder}.
\end{proof}

The same proof of~\eqref{g:holder} applies to bounded multiples of standard Brownian motion. These bounds are unchanged under horizontal rescaling by~$w$ and vertical rescaling by~$\sqrt w$.

\section{How many disjoint crossings can be cheap?}\label{k:many}

Cut~$k$ disjoint crossings into pieces at columns about~$s/k$ apart. Each piece must be long enough to cost a positive amount even after the initial point varies, yet short enough to give many tests. The order of the~$k$ heights at every cut makes both possible.

\begin{theorem}\label{k:crowd}
For a specified interval~$I$ of heights of length~$W_s$ on the initial face of a strip of length~$s$, and integers~$k_0\le k\le\epsilon s$,
\begin{equation}\label{k:sum}
 \PP\left(
 \begin{array}{c}
 \text{there are }k\text{ vertex-disjoint strip crossings }\pi_i\text{ from }I\\
 \text{with }\sum_{i=1}^k A(\pi_i)\le c k^2 Q_{s/k}
 \end{array}\right)\le \exp(-c k^2)
\end{equation}
for some~$c,\epsilon>0$ and~$k_0<\infty$. The terminal points are arbitrary.
\end{theorem}
Alexander~\cite[Section~6]{AC} studies crowded geodesics under curvature and fluctuation hypotheses. At~$Q_s\asymp s^{1/3}$ the total cost scale is~$k^{5/3}s^{1/3}$. The same powers occur in the bounds of Basu, Ganguly, Hammond and Hegde~\cite{BGHH} for disjoint upright paths in last-passage percolation under their curvature and tail hypotheses. We will use the theorem before knowing the exponent.

\begin{lemma}\label{k:positive}
There are~$\delta,\eta,\lambda,b>0$ such that for any sufficiently large~$l$, any~$l'\in\{l,l+1\}$ and a specified interval of initial heights of length~$\delta W_l$,
\begin{equation}\label{k:pos}
 \E\left[\exp\left(-\lambda\inf_\pi
     \left\{\frac{A(\pi)}{Q_l}-\eta\frac{|P(z)|}{W_l}\right\}\right)\right]\le \exp(-b)\,.
\end{equation}
The infimum uses paths in the full plane with the given starts, ending~$l'$ columns to the right, with arbitrary terminal height and displacement~$z$. The estimate holds also on decreasing~$\delta$.
\end{lemma}

\begin{proof}
In the strip at~$\eta=0$ the mean from one start in units~$Q_l$ exceeds~$c_1>0$ by Proposition~\ref{d:positive}. Minimizing over the interval loses at most~$C\sqrt\delta$ by~\eqref{g:holder}. Fix~$\delta$ small enough to leave~$c_1/2$, omitting empty intervals.

For small~$\eta\ge0$ the free expression inside braces is at least~$c_2|P(z)|/W_l-V$ with~$V$ of uniform exponential tail by Proposition~\ref{d:allwalk}. Let~$Z_\eta$ be its minimum. The positive parts of strip and free minima have bounded second moments by~\eqref{g:compact} at a central competitor. Thus~$|P(z)|/W_l\le C((Z_\eta)_++V)$ at the minimizer is tight. On bounded windows in these units Lemma~\ref{g:strip} holds simultaneously with error~$o_\PP(Q_l)$ by a polynomial union bound. Hence~$Z_0$ and the strip minimum differ by~$o(1)$ in mean by uniform integrability.

Thus~$\E[Z_\eta]\ge\E[Z_0]-C\eta$ stays positive for small~$\eta$. Use
\begin{equation*}
 \exp(-\lambda u)\le1-\lambda u+\tfrac12\lambda^2 u^2\exp(\lambda(-u)_+)
\end{equation*}
with the negative exponential moment and positive second moment to choose~$\lambda>0$ small. Reducing the interval only increases the infimum.
\end{proof}

In the functional disjoint occurrence inequality of Goldstein and Rinott~\cite[Theorem~1.3]{GR}, take the edges of a walk as its set of coordinates. For finitely many deterministic families~$\mathcal A_i$ of walks and nonnegative~$f_i(\pi)$ nonincreasing in cost for each walk,
\begin{equation}\label{k:prod}
 \E\Big[\sup_{\substack{\pi_i\in\mathcal A_i\\\text{edge-disjoint}}}\prod_i f_i(\pi_i)\Big]
 \le\prod_i\E\Big[\sup_{\pi\in\mathcal A_i} f_i(\pi)\Big]\,,
\end{equation}
with empty supremum zero. Write the product as the integral of the indicator of~$f_i(\pi_i)>u_i$ for all~$i$ over the positive orthant. Move the supremum inside and apply disjoint occurrence, first to finite lists of walks and then by exhaustion.

\begin{proof}[Proof of Theorem~\ref{k:crowd}]
Take~$m=\lfloor\gamma k\rfloor\ge\gamma k/2$ with~$\gamma$ small, $k_0$ large. Put~$l=\lfloor s/m\rfloor$ and cut at columns~$0=L_0<\cdots<L_m=s$ with spacings~$l,l+1$, choosing~$\epsilon$ small for Lemma~\ref{k:positive}. Order the paths by their starts. First visits at each cut remain strictly ordered by planarity applied to the prefixes. Between first visits paths can backtrack, hence the free costs in Lemma~\ref{k:positive}.

Let~$y_0$ be the center of~$I$ and~$y_{ij}$ the height of crossing~$i$ at cut~$L_j$. Record
\begin{equation*}
 h_{ij}=\left\lfloor\frac{y_{ij}-y_0-tL_j}{\delta W_l}\right\rfloor
 \quad(1\le i\le k,\ 0\le j\le m)\,,\qquad
 V(h)=\sum_{j=1}^m\sum_{i=1}^k|h_{ij}-h_{i,j-1}|\,.
\end{equation*}
Each column of the array is nondecreasing. Initially~$|h_{i0}|\le C_\delta m$ by~\eqref{w:growth}. For fixed~$h$ the starting cells of all pieces are fixed. The product of the exponentials in~\eqref{k:pos} for the actual pieces is at least
\begin{equation*}
 \exp\left(-\lambda\frac{\sum_i A(\pi_i)}{Q_l}
            +\lambda\eta\delta(V(h)-km)\right)
\end{equation*}
since~$|P(z)|/W_l\ge\delta(|h_{ij}-h_{i,j-1}|-1)$. By~\eqref{k:prod} and~\eqref{k:pos} the expected supremum over disjoint pieces with the given starts, dropping terminal restrictions, is at most~$\exp(-bkm)$.

Take~$\delta$ small enough that~$a=\lambda\eta\delta<b/4$. For total cost at most~$b km Q_l/(4\lambda)$, Markov's inequality bounds the probability for this array by
\begin{equation}\label{k:array}
 \exp(-bkm/2-a V(h))\,.
\end{equation}
When~$V(h)>Bkm$ forget the ordering. The initial entries have at most~$(C_\delta m)^k$ choices. Summing over all increments gives the bound
\begin{equation*}
 \exp(-bkm/2)(C_\delta m)^k
 \exp(-a Bkm/2)
 \left(\sum_{q\in\Z}\exp(-a|q|/2)\right)^{km}\,.
\end{equation*}
Take~$B$ sufficiently large. This is at most~$\exp(-bkm/2)$ uniformly.

For~$V(h)\le Bkm$ each ordered list has sum of absolute values at most~$H=(C_\delta+B)km$. Positive and negative entries separately give partitions, determining also the zeros. At~$u=H^{-1/2}$ the number of lists is bounded by
\begin{equation*}
 \exp(uH)\prod_{i\ge1}(1-\exp(-ui))^{-2}
 \le\exp\left(uH+2\sum_{j\ge1}1/(u j^2)\right)
\end{equation*}
by expanding the logarithm. Thus the log count of arrays is at most~$C_{B,\delta}(m+1)\sqrt{km}\le bkm/4$ on choosing~$\gamma$ small. Sum~\eqref{k:array} and use~$m\asymp k$, $l\ge s/k$.
\end{proof}

\subsection{Covering the whole family}\label{k:cover}

We need to count paths through a middle region by observing only their early and late crossings. Fractional covers let us use a bound on disjoint crossings twice, once on either side, and charge each path to pairs of vertices.

A fractional vertex cover of a family of paths in a finite graph consists of nonnegative weights~$a(x)$ at the vertices such that~$\sum_{x\in\pi}a(x)\ge1$ for every path~$\pi$ in the family. Its mass is~$\sum_x a(x)$.

\begin{lemma}\label{k:dual}
In any finite subgraph of a strip consider crossings from a specified subset of the initial face and with arbitrary terminal point on the other face. Suppose no~$k$ vertex-disjoint such crossings have total reduced cost at most~$kH$. Then those of reduced cost at most~$H$ admit a fractional vertex cover of mass below~$k$.
\end{lemma}

\begin{proof}
By finite linear programming duality the least mass equals the greatest total weight of a packing of cheap paths with total weight through each vertex at most one. A packing of weight at least~$k$, scaled to weight~$k$, gives a flow of value~$k$ and cost at most~$kH$. Join allowed starts to a source and ends to a sink. Split vertices with unit capacity and zero cost. Give other arcs capacity~$k$, with cost~$\tau_e-\ell_t(y-x)$ for each directed lattice step~$x$ to~$y$ and zero otherwise.

Nonintegral arcs contain an undirected cycle by integer divergence, allowing parallel arcs. Perturb around it in a direction of nonincreasing cost until one more arc becomes integral. Repeat, remove cycles of nonnegative cost and decompose into~$k$ paths. These are vertex-disjoint by unit capacities with total cost at most~$kH$, a contradiction.
\end{proof}

\begin{corollary}\label{k:mass}
Fix a deterministic interval of initial heights of length~$H W_s$, $H\ge1$. For strip crossings starting there, of reduced cost at most~$H Q_s$, the minimum fractional cover mass~$M$ in any finite subgraph satisfies
\begin{equation}\label{k:mom}
 \E\big[(\sup M)^d\big]\le C_d(1+H)^{3d}\qquad(1\le d<\infty)\,,
\end{equation}
where the supremum is over finite subgraphs.
\end{corollary}

\begin{proof}
For starts in an interval of length~$W_s$, $k Q_{s/k}\ge\sqrt k Q_s$ by~\eqref{w:growth}. Thus for~$C(1+H)^2\le k\le\epsilon s$ a subgraph needing mass at least~$k$ implies~\eqref{k:sum} by Lemma~\ref{k:dual}. Covering the starts always costs at most~$W_s+1<\epsilon s$ for large~$s$. This bounds the supremum in~$L^d$ by~$C_d(1+H)^2$, covering bounded~$s$ by increasing constants. Add covers for at most~$2+H$ such intervals.
\end{proof}

\begin{lemma}\label{k:pairs}
Consider a family of geodesics selected with common secondary weights in the same graph. On each take two disjoint pieces in path order, with fractional covers~$a,b$ of the two families of pieces. If every visit to a given region occurs between these pieces, then
\begin{equation}\label{k:product}
 \#\{\text{distinct ordered lists of visits to the middle region}\}
 \le\left(\sum_x a(x)\right)\left(\sum_y b(y)\right)\,.
\end{equation}
\end{lemma}
\begin{proof}
Take one path per list. The ordered pairs of vertices on its two pieces carry mass at least one under~$a\otimes b$. Two paths sharing a pair have the same selected subpath between its vertices, hence the same list. Sum over the disjoint sets of pairs.
\end{proof}

\subsection{A bound on the variation at successive cuts}

For one path we will use a second counting argument which allows an initial interval wider than~$W_s$. Let~$m$ be a large integer with~$l=\lfloor s/m\rfloor\ge2$. Here we allow any prescribed integer lengths~$s/(2m)\le l_j\le2s/m$ with sum~$s$, using the corresponding column locations~$L_j$. For a crossing~$\pi$ write~$x_j$ for its first visit to column~$L_j$, $\pi_j$ for the piece from~$x_{j-1}$ to~$x_j$, and~$h_j=\lfloor P(x_j)/W_l\rfloor$. The reference line for these heights can be translated vertically.

\begin{lemma}\label{k:variation}
Outside probability~$C\exp(-c m)$, simultaneously for every simple crossing~$\pi$ with~$|P(x_0)|\le m^{1/4} W_s$ and~$A(\pi)\le m^{1/4} Q_s$,
\begin{equation}\label{k:var}
 \sum_{j=1}^m\left(|h_j-h_{j-1}|+
       \frac{(-A(\pi_j))_+}{Q_l}\right)\le B_0 m
\end{equation}
for a fixed~$B_0$. One may test this assertion just for crossings in any deterministic subgraph, using only the weights there.
\end{lemma}

\begin{proof}
For a full-plane path segment~$\pi'$ of displacement~$z$ between columns at one of the distances~$l_j$, set
\begin{equation*}
 V(\pi')=-A(\pi')/Q_l+b|P(z)|/W_l
\end{equation*}
with~$b>0$ small. By Proposition~\ref{d:allwalk}, the supremum of~$\exp(\lambda V(\pi')_+)$ over segments from any given initial cell of length~$W_l$ has expectation bounded by a fixed constant for small~$\lambda>0$. For fixed~$h$ the expected supremum of the product over~$m$ disjoint pieces with the specified initial cells is at most~$C^m$ by~\eqref{k:prod}.

Write~$V_h=\sum_j|h_j-h_{j-1}|$ and~$N_\pi=\sum_j(-A(\pi_j))_+/Q_l$. For the actual pieces, which are edge-disjoint,
\begin{equation*}
 \sum_j V(\pi_j)_+\ge N_\pi\,,\qquad
 \sum_j V(\pi_j)_+\ge b(V_h-m)-C m^{3/4}\,.
\end{equation*}
The last bound uses~$Q_s/Q_l\le C\sqrt m$. Thus if~$V_h+N_\pi>B_0m$ then this sum is at least~$c_1 B_0 m+c_1 V_h-C_1 m$. The probability for this array is at most~$\exp(C_2m-c_2B_0m-c_2 V_h)$. There are at most~$C m^2$ choices for~$h_0$. Summing over the increments using~$\sum_{i\in\Z}\exp(-c_2|i|)<\infty$ proves the assertion with large~$B_0$.
\end{proof}

In particular at least half the pieces satisfy
\begin{equation}\label{k:typ}
 |P(x_j)-P(x_{j-1})|\le B W_l\,,\qquad A(\pi_j)\ge-B Q_l
\end{equation}
for a sufficiently large fixed~$B$. This is the only use we will make of the negative-cost term in~\eqref{k:var}.

\section{Small intervals and nearly optimal paths}\label{a:sec}

Since the weights may have atoms, we measure concentration on intervals relative to the fluctuation scale. To rule out widely separated nearly optimal paths we change weights in a small fraction of boxes. For close paths sharing no edge we compare to two independent fields.

Fix~$D\ge1$ and put~$Q=Q_n$, $W=W_n$. The ambient graph can be the strip of length~$n\ge2$ or the full lattice. Allow starting sites~$a$ on column zero and terminal sites~$b$ on column~$n$ with~$|P(a)|,|P(b)|\le D W$, allowing a common vertical translation of the reference line. Give each pair a deterministic price~$f(a,b)\in\R\cup\{+\infty\}$, finite for at least one pair. Put
\begin{equation}\label{a:problem}
 U=\min_{a,b,\,\pi:a\to b}\{f(a,b)+A(\pi)\}\,,\qquad
 \mathcal P_\epsilon=\{\pi:a\to b,\ f(a,b)+A(\pi)\le U+\epsilon Q\}\,.
\end{equation}
We call the amount by which a value exceeds its minimum the \emph{slack}. Write~$S_i(\pi)$ for the set of heights visited in column~$i$, counting all visits. Constants in the next theorem may depend on~$D$ and the law, uniformly over the prices.

\begin{theorem}\label{a:main}
For~$0\le\epsilon\le1$,
\begin{equation}\label{a:small}
 \sup_{u\in\R}\PP\big(U\in[u,u+\epsilon Q]\big)
 \le C(\epsilon+n^{-1})^c\,.
\end{equation}
Fix~$0<u<v<1$. With probability at least~$1-C_{u,v}(\epsilon+n^{-1})^c$, every pair~$\pi,\pi'\in\mathcal P_\epsilon$ has an edge in common in the slab~$[un,vn]$ and satisfies
\begin{equation}\label{a:diam}
 \diam\big(S_i(\pi)\cup S_i(\pi')\big)
  \le C_{u,v}(\epsilon+n^{-1})^c W
 \quad\text{for every }un\le i\le vn\,.
\end{equation}
The exponent may depend on~$u,v$.
\end{theorem}

For one endpoint pair~\eqref{a:small} gives a power bound on the mass of intervals of length one. For earlier results on small intervals see Pemantle and Peres~\cite{PP} for exponential weights and Elboim~\cite[Theorem~1.1]{Elb} for the bound of order~$(\log n)^{-1/2}$ under absolute continuity. For coalescence of geodesics with nearby endpoints see Dembin, Elboim and Peled~\cite[Theorem~1.1]{DEP}, under absolute continuity, an exponential moment and a lower bound on the number of extreme points of the limit shape.

\subsection{Control of all visits}

We first give an estimate for walks with endpoints~$a,b$ anywhere between columns~$0,n$, in the plane. For~$H\ge1$ require
\begin{equation}\label{a:basic}
 |P(a)|,|P(b)|\le H W\,,\qquad A(\pi)\le H Q\,.
\end{equation}

\begin{lemma}\label{a:control}
For~$2\le M\le n$, outside probability~$C\exp(-c H)$ the following hold for every such walk. All visits~$z$ between the columns satisfy~$|P(z)|\le C H W$. Every subwalk between two such visits has reduced cost at most~$C H Q$. If~$|z_1-z_1'|\le 2n/M$ then
\begin{equation}\label{a:mod}
 |P(z)-P(z')|\le C H M^{-\rho}W\,.
\end{equation}
\end{lemma}

\begin{proof}
Apply~\eqref{d:amp} at length~$n$ from the initial and to the final windows with~$O(H)$ rectangles and parameter~$H$. The cost up to~$z$ and the remaining cost are each at least~$c|P(z)|/Q-C H Q$. Add to bound the position or subtract the two outer parts to bound any subwalk.

Cover the resulting region by polynomially many rectangles in~$H,M$ at~$s=n/M$ by~\eqref{w:growth}. Apply~\eqref{d:amp} with parameter~$C_1(H+\log M)$. Comparing to the subwalk bound gives
\begin{equation*}
 |P(z)-P(z')|\le C H Q Q_s+C(H+\log M)W_s\,.
\end{equation*}
Use~\eqref{w:growth} and boundedness of~$M^{-\rho}\log M$.
\end{proof}

\subsection{A sparse change of weights}\label{a:sparse}

Choose~$\eta>0$ with~$2\beta_+\le1-\eta$ in~\eqref{d:ratio}, decreasing it so that~$\eta<1/2$. Then
\begin{equation}\label{a:ratio}
 W_s/W_l\le C(s/l)^{1-\eta}\qquad(s\ge l\ge1)\,.
\end{equation}
Take~$B$ from~\eqref{k:typ}. We first describe a change available in a single short strip.

\begin{lemma}\label{a:box}
There are~$L_0>B+3$ and~$p_*>0$ with the following property. For~$l$ large and length~$l'$ between~$l/2$ and~$3l$, with probability at least~$p_*$ every pair on opposite faces within transverse distance~$(B+2)W_l$ of a specified line of slope~$t$ has a strip crossing of reduced cost at most~$-(B+1)Q_l$ staying within~$L_0 W_l$ of that line.
\end{lemma}

\begin{proof}
Reserve a quarter at each end for connections from the allowed sites to a rounded central anchor. Each requirement at reduced cost~$\le C_B Q_l$ has probability at least~$3/4$ by~\eqref{g:compact}. Divide the middle into~$k$ nearly equal lengths. Between rounded central points require~\eqref{g:trial} on each. For large fixed~$k$ the saving~$c\sqrt k Q_l$ by~\eqref{w:growth} suffices. Positive association gives a fixed positive probability for the intersection. Use Lemma~\ref{a:control} at the respective lengths to confine all connections by taking~$L_0$ large.
\end{proof}

Consider a band from column~$d$ to column~$d+s$. Let~$P_*(z)=P(z)-y_*$ for a fixed center~$y_*$. Call
\begin{equation*}
 \mathcal Q=\{d\le z_1\le d+s\,,\ |P_*(z)|\le2R W_s\}
\end{equation*}
the box. Condition outside its internal edges, omitting vertical edges on its end columns. Let~$U$ be a finite attained minimum of path costs plus endpoint prices, possibly including linear subtractions. The graph and prices can depend on the conditioning but stay fixed inside. Require that crossings in the box can replace old portions between the same endpoints, allowing loop erasure.

Our comparison uses a perturbation of the weights, in the spirit of Chatterjee~\cite{Ch2} and Elboim~\cite{Elb}. For a perturbation inside a tube in a coalescence problem with absolutely continuous weights see Dembin, Elboim and Peled~\cite[Lemma~2.4 and Section~2.3]{DEP}. See also~\cite{BC,DHHX} for fluctuation lower bounds for general laws. Here we adapt the change of law of Lemma~\ref{r:tilt} to entire boxes, conditioning each marked box on a favorable crossing.

\begin{proposition}\label{a:compare}
Set~$\gamma=\eta/10$. For~$m$ sufficiently large suppose
\begin{equation*}
 s\ge C_0 m\,,\qquad 1\le R\le m^\gamma\,,\qquad
 0<d_0\le Q_s/(20\sqrt m)\,.
\end{equation*}
For any real~$Z$ measurable outside the box the conditional probability of the following event is at most~$C m^{-\gamma}$.
\begin{enumerate}
\item $|U-Z|\le d_0$.
\item A path of value at most~$U+d_0$ contains a simple crossing of the band from left to right with~$|P_*|\le R W_s$ and reduced cost at most~$R Q_s$.
\end{enumerate}
\end{proposition}

\begin{proof}
Divide into~$m$ parts as in Lemma~\ref{k:variation}, $l=\lfloor s/m\rfloor$. Test~\eqref{k:var} on crossings in~$|P_*|\le R W_s$. Conditional failure costs at most~$C\exp(-c m)$ by independent extension. On success choose a witness if one exists, before any changes. Its crossing has at least~$m/2$ good pieces as in~\eqref{k:typ}.

Independently in each part shift a grid of transverse centers of spacing~$4L_0W_l$ uniformly over one spacing. Retain the boxes of Lemma~\ref{a:box} that fit in~$\mathcal Q$. They use disjoint edges, including between successive parts. Their number is bounded by
\begin{equation}\label{a:count}
 N_0=C m R W_s/W_l\le C' R m^{2-\eta}
\end{equation}
by~\eqref{a:ratio}. For each good piece there is probability at least~$c>0$ over its grid that its initial point lies within~$W_l$ of a retained center. Indeed~$W_s/W_l\ge c m^{2\rho}$ by~\eqref{w:growth}. Its endpoints then meet the requirements of Lemma~\ref{a:box}.

Independently mark each retained box with probability~$\theta=m^{-\gamma}/\sqrt{N_0}$. In marked boxes condition on the decreasing event~$E$ in Lemma~\ref{a:box}, coupling weights downwards as in Section~\ref{q:test}. Given the grids and averaging over marks, each density is~$1+\theta(\one_E/\PP(E)-1)$. The product has second moment at most~$(1+\theta^2/p_*)^{N_0}\le\exp(m^{-2\gamma}/p_*)$. Thus conditional total variation is at most~$C m^{-\gamma}$, also after averaging the grids.

Given the old field on the witness event with a successful test, the chance that no good piece has a suitable marked box is at most
\begin{equation*}
 (1-c\theta)^{m/2}\le\exp(-c_1 m^{\eta/2-3\gamma/2})\,.
\end{equation*}
Otherwise substitute the cheap crossing on that piece. The rest can only become cheaper. Since~$Q_l\ge Q_s/\sqrt{2m}$ the new minimum satisfies~$U'<Z-d_0$. Always~$U'\le U$, so the probability of crossing this threshold downwards is at most the total variation distance.
\end{proof}

This proof also allows restrictions in the small boxes provided Lemma~\ref{a:box} holds for permitted crossings and substitution remains possible. The witness need only project to an ordinary simple crossing for the variation bound.

\begin{proof}[Proof of~\eqref{a:small}]
Take the full band, $R=m^\gamma$ and~$y_*=0$. By~\eqref{g:compact} at a pair minimizing~$f$, every optimizer has reduced cost at most~$H Q$, $H$ a small multiple of~$m^\gamma$, outside probability~$C\exp(-c m^\omega)$. Apply Lemma~\ref{a:control} with this~$H>D$. The piece from the last visit to column zero before first hitting~$n$, to that hit, gives the required crossing even in the plane.

Take~$m$ the integer part of a small multiple of~$(\epsilon+n^{-1})^{-1}$, the claim trivial for bounded~$m$. Then~$n\ge C_0 m$ and~$\epsilon\le1/(20\sqrt m)$. Use Proposition~\ref{a:compare} at the left endpoint~$Z$ with~$d_0=Q/(20\sqrt m)$.
\end{proof}

\subsection{Separation in a middle slab}

Minimize in the strip or plane between sites in the first and last quarters, with arbitrary pair prices measurable in the information~$\mathcal G$ outside the middle half, leaving independent internal weights. Suppose the minimum is finite and attained. Fix a closed interval~$J\subset(1/4,3/4)$ of positive length.

\begin{lemma}\label{a:separate}
Given~$d_1>0$, take~$H$ large, $n\ge H^{L}$ and~$0\le\lambda\le H^{-L}$ for a sufficiently large fixed~$L$. On the event in Lemma~\ref{a:control} for~$H$ and~$M=\lceil H^{40}\rceil$, except on an event of conditional probability at most~$H^{-d_1}$ given~$\mathcal G$, the following holds. Among paths with slack at most~$\lambda Q$ and satisfying~\eqref{a:basic}, the union of their visits in each column~$i\in nJ$ has diameter at most~$W/H$.
\end{lemma}

The conditional bound is on failure intersected with the common control event. Any smaller fixed end margins and corresponding larger independent region work.

\begin{proof}
Cover~$nJ$ by~$O(M)$ bands of lengths~$s\asymp n/M$ within the middle half and at most~$2n/M$ long. In a band containing a failure, by~\eqref{a:mod} all visits of each offending path lie within~$CH M^{-\rho}W\le W/(100H)$ transversely of its specified visit. Choose a transverse center within this distance of the first visit on a grid of spacing~$W/(100H)$. Only~$O(H^2)$ choices are needed. Take~$R W_s=W/(10H)$, so by~\eqref{w:growth}
\begin{equation*}
 1\le R\le C M\,,\qquad R Q_s=Q^2/(10H Q_s)\ge C_1 H Q\,,
\end{equation*}
with~$C_1$ exceeding the subwalk constant since~$Q/Q_s\ge c M^\rho$. The first path has a qualifying crossing up to its first hit of the right column, starting from the preceding last visit to the left. The other avoids the box.

Take~$Z$ the best value avoiding internal edges, zero if impossible. It is determined outside, with~$U\le Z\le U+\lambda Q$ here. Apply Proposition~\ref{a:compare} with~$m=\lceil H^{D_1}\rceil$, $D_1$ large for~$R\le m^\gamma$ and summability over bands and centers with error below~$H^{-d_1}$. Choose~$L$ large for~$s\ge C_0 m$ and~$\lambda Q\le d_0=Q_s/(20\sqrt m)$ by~\eqref{w:growth}. Condition back on~$\mathcal G$ and sum.
\end{proof}

\begin{proof}[Proof of~\eqref{a:diam}]
For~\eqref{a:problem} use the region strictly between~$un/2$ and~$(1+v)n/2$ in place of the middle half in Lemma~\ref{a:separate}. As in the proof of~\eqref{a:small}, outside probability~$C_D \exp(-c_D H^\omega)$, all paths in~$\mathcal P_\epsilon$ satisfy~\eqref{a:basic} for large~$H$. Indeed a fixed pair minimizing~$f$ has a crossing with reduced cost at most~$(H-1)Q$ with that exception. Set~$H=(\epsilon+n^{-1})^{-1/(2L)}$ and use Lemmas~\ref{a:control} and~\ref{a:separate}. Bounded~$H$ require only an increase of the constant.
\end{proof}

\subsection{All endpoint pairs at once}\label{a:all}

In a strip let~$\mathcal Y_n(D,\lambda)$ be all heights visited in column~$\lfloor n/2\rfloor$ by paths with endpoints in~$|P|\le D W$ on the faces and slack at most~$\lambda Q$ \emph{for their own endpoints}.

\begin{lemma}\label{a:net}
For every~$\delta>0$ there is an integer~$K_0=K_0(D,\delta)$ such that for every~$r>0$, all sufficiently large~$n$ and sufficiently small~$\lambda\ge0$, with probability at least~$1-\delta$, the set~$\mathcal Y_n(D,\lambda)$ is covered by~$K_0$ intervals of length~$r W$.
\end{lemma}

\begin{figure}[tb]
\centering
\begin{tikzpicture}[x=1.03cm,y=.94cm,font=\small]
 \foreach \a/\b in {1.5/2.4,9.6/10.5}{
  \fill[window] (\a,-1.45) rectangle (\b,1.45);
  \draw[trace] (\a,-1.45)--(\a,1.45) (\b,-1.45)--(\b,1.45);}
 \draw[guide] (0,-1.45)--(0,1.45) (12,-1.45)--(12,1.45);
 \draw[guide,densely dotted] (6,-1.45)--(6,1.45);
 \draw[guide,thin] (3,-1.6)--(3,-1.78)--(9,-1.78)--(9,-1.6);
 \node[below] at (6,-1.78) {independent middle half};
 \draw[pathA] (0,-1.18)--(.45,-1.12)--(.85,-.7)--(1.43,-.86)--(1.95,-.34)--(2.35,.04)--(2.77,.12)--(3.38,.83)--(3.9,.65)--(4.7,1.14)--(5.15,.85)--(5.58,.89)--(6,1.12)--(6.6,.79)--(7.21,1)--(7.78,.53)--(8.61,.71)--(9.37,.33)--(10.03,.22)--(10.4,.74)--(11,.68)--(11.45,1.08)--(12,.85);
 \draw[pathB] (0,.87)--(.65,.55)--(1.18,.67)--(1.49,.18)--(1.95,-.34)--(2.61,-.58)--(3.15,-.44)--(3.4,-.78)--(4.03,-.7)--(4.51,-1)--(5.1,-.77)--(5.65,-1.11)--(6,-.92)--(6.55,-1.22)--(7.3,-.88)--(7.9,-1.08)--(8.4,-.79)--(8.83,-.75)--(9.5,-.32)--(10.03,.22)--(10.71,-.36)--(11.24,-.41)--(12,-.91);
 \node[markpoint,label=below:$x$] at (1.95,-.34) {};
 \node[markpoint,label=above:$y$] at (10.03,.22) {};
 \draw[<->,>=Stealth,thin] (6,-.90)--(6,1.10) node[midway,right,fill=white,inner sep=2pt] {$>W/H$};
 \node[above] at (1.95,1.47) {early cover};
 \node[above] at (10.05,1.47) {late cover};
 \node[above] at (6,1.47) {middle column};
\end{tikzpicture}
\caption{A pair charged by both paths. The bracket marks the middle half of the original strip, independent of both covers. If the two middle visits are far apart, the common pair~$(x,y)$ is exceptional for the problem from~$x$ to~$y$.}\label{fig:pairs}
\end{figure}

\begin{proof}
Use early and late bands with columns nearest~$n/8,n/5$ and~$4n/5,7n/8$. Take the early crossing as above. For the late crossing go from the last visit to its left column to the next visit to its right column. All middle visits lie between these crossings.

By~\eqref{g:compact} and Lemma~\ref{a:control}, outside probability~$\delta/4$ every path considered for~$\lambda\le1$ stays within~$|P|\le C_*W$ with all subpaths of reduced cost at most~$C_* Q$, $C_*$ depending on~$D,\delta$. On these finite bands of lengths comparable to~$n$ use Corollary~\ref{k:mass}, adjusting constants by~\eqref{w:growth}. Choose minimum covers~$a,b$ measurably using only the respective band weights. Outside another~$\delta/4$ the product mass is at most an integer~$K=K(D,\delta)$.

For each pair~$x,y$ in the two bands apply Lemma~\ref{a:separate} to the problem between them in the original strip, with~$1/2$ interior to~$J$. Subpaths considered have slack at most~$\lambda Q$ by substitution and satisfy~\eqref{a:basic} for~$H\ge C_*$. The common control event fails with probability below~$\delta/4$ for large~$H$. Call a pair exceptional if its diameter bound fails on this event. Given~$\mathcal G$ the expected~$a\otimes b$ mass of exceptional pairs is at most~$K H^{-d_1}$ when the product mass is at most~$K$, since the covers are~$\mathcal G$-measurable. Take~$2K H^{-d_1}<\delta/4$, $2/H<r$, then~$n$ large and~$\lambda$ small. Off the stated exceptions the exceptional mass is below~$1/2$.

Use the argument of Lemma~\ref{k:pairs} with an exceptional set of pairs. Take representatives at a maximal set of middle heights separated by more than~$W/H$. The product of the two pieces of each path has mass at least one. Any pair common to two products is exceptional as in Figure~\ref{fig:pairs}. The remainders are disjoint with mass at least~$1/2$ each. Thus~$2K$ intervals suffice.
\end{proof}

\begin{corollary}\label{a:ind}
Take the sets~$\mathcal Y_n^1,\mathcal Y_n^2$ in two independent strips of the same length and with the same parameters~$D,\lambda$. For every fixed~$D$ the probability of finding two heights, one from each, within~$r W$ of one another tends to zero as~$n\to\infty$ and~$\lambda,r\to0$, uniformly in the direction and the common reference line.
\end{corollary}

\begin{proof}
The chance of hitting any specified interval of length~$3rW$ tends to zero uniformly. Average over integer translates of the problem and interval by~$0\le j\le W$. On one sample all problems use endpoints allowed by~$D+1$. On the event of Lemma~\ref{a:net} for~$D+1$, at most~$K_0(4rW+2)$ translates can hit their interval. The bound is~$\delta+C K_0(r+1/W)$, valid also for smaller radii by inclusion. Fix~$\delta$, then take~$r$ small, $n$ large and~$\lambda$ small.

Cover the first random set by Lemma~\ref{a:net}, choosing leftmost uncovered points successively. Enlarge each interval by~$rW$ on each side. Given the first set, sum the uniform bound for the second over at most~$K_0(D,\delta)$ intervals, then let~$\delta$ decrease.
\end{proof}

\subsection{Two disjoint paths confined together}

\begin{proposition}\label{a:twin}
For integers~$m$ sufficiently large and~$n\ge C m^2$, consider strip crossings with
\begin{equation*}
 |P(a)|,|P(b)|\le m^\gamma W_n\,,\qquad A(\pi)\le m^\gamma Q_n
\end{equation*}
with~$\gamma=\eta/10$. The probability that two such crossings are edge-disjoint and satisfy
\begin{equation}\label{a:close}
 \diam\big(S_i(\pi)\cup S_i(\pi')\big)
         \le m^{-2} W_n\qquad(0\le i\le n)
\end{equation}
is at most~$C\exp(-c m^c)$.
\end{proposition}

The closeness condition involves the two paths jointly. For a finite list the next comparison follows from Goldstein and Rinott~\cite[Corollary~4.1]{GR}. Use the indicator for each pair and replace the weights on its second path. We give the edge-by-edge argument of Armstrong and Bou-Rabee~\cite[Part~I, proof of (6.1)]{ABG}, keeping the restriction on the pair throughout.

\begin{lemma}\label{a:decouple}
Consider any deterministic collection of ordered pairs of edge-disjoint finite paths. The probability that some pair has both costs below given thresholds in a common independent edge environment is at most the probability of the same event with the two costs taken in independent environments. The thresholds can depend on the pair, and weak inequalities are permitted.
\end{lemma}

\begin{proof}
For finitely many pairs separate the two copies of each edge weight one edge at a time. Given other variables each pair uses the edge in at most one path. The union event is membership of the first or second copy in respective lower intervals, possibly empty or full. With a common variable its probability is the larger of the two, at most the independent union probability. Exhaust the collection.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{a:twin}]
By Lemma~\ref{a:decouple} for pairs satisfying~\eqref{a:close}, work in independent fields, dropping disjointness. Cut both paths at first hits as in Lemma~\ref{k:variation}, $l=\lfloor n/m\rfloor$, $l_j\in\{l,l+1\}$. Outside probability~$C\exp(-c m)$ their arrays in units~$W_l$ satisfy~\eqref{k:var}. The first has at most~$\exp(C_3 m)$ possibilities by summing the exponential of minus total variation and using polynomially many starts. On at least~$9m/10$ indices,
\begin{equation}\label{a:good}
 |h_j^1-h_{j-1}^1|\le 10 B_0\,.
\end{equation}
Take both crossings from last left visit before first right hit, to that hit. All four endpoints lie in windows of fixed parameter~$D_0$ at length~$l_j$ about~$P=h_{j-1}^1 W_l$, by~\eqref{a:close} including repeated visits and~$m^{-2}W\le2W_l/m$. Middle visits are within~$2W_l/m$ too.

In each full strip every crossing from the allowed initial window costs at least~$-C m^\gamma Q$ after reduction, outside probability~$C\exp(-c m^\gamma)$ by Corollary~\ref{d:many} and covering. Replacing all chosen short pieces simultaneously by optimal ones leaves a walk in this strip. Thus their slacks sum to at most~$C' m^\gamma Q$ on either path. For large~$C_4$ at least~$m/2$ indices satisfying~\eqref{a:good} have both slacks at most
\begin{equation*}
 C_4 m^{\gamma-1} Q\le C_5 m^{\gamma-1/2} Q_{l_j}\,.
\end{equation*}

For fixed first array these indices require the event in Corollary~\ref{a:ind} at~$D_0$, $\lambda=C_5 m^{\gamma-1/2}$ and~$r=2/m$. Its probability is bounded by~$p_m\to0$ uniformly since~$n\ge C m^2$. The events use only short strips at their indices, hence are independent before any paths are chosen. The bound is~$\exp(C_3 m)2^m p_m^{m/2}\le \exp(-m)$ besides the earlier exceptions.
\end{proof}

\begin{proof}[Completion of Theorem~\ref{a:main}]
Let~$\theta=\epsilon+n^{-1}$ be small and~$m\asymp\theta^{-\kappa}$ for small fixed~$\kappa>0$. Extract crossings of the band from~$\lceil un\rceil$ to~$\lfloor vn\rfloor$ of length~$s\asymp n$, so~$s\ge C m^2$. Except with probability~$C\exp(-c m^c)$ their reduced costs are at most~$m^\gamma Q_s$ and endpoint offsets at most~$m^\gamma W_s$ by~\eqref{g:compact} at a pair minimizing~$f$ and Lemma~\ref{a:control} with~$H$ a small multiple of~$m^\gamma$. Apply~\eqref{a:diam} on this interval. Outside probability~$C\theta^{c_1}$ it gives~\eqref{a:close} since~$C\theta^{c_1}W_n\le m^{-2} W_s$ for small~$\kappa$. Proposition~\ref{a:twin} excludes an edge-disjoint pair.
\end{proof}

\contentsgroup{From the response formula to curvature}
\section{The response to separating two groups of starts}\label{h:sec}

Return to the integrated comparison of Section~\ref{contacts}. Insert a function of the lag and move a whole group of points at once. We will see that, to leading order, the expected minimum changes as if a single Gaussian increment had been added to the prices of that group.

\subsection{Layers and tilts}

Fix~$|t|\le1$ and~$p=g'(t)$, with the notation of~\eqref{d:units},~\eqref{d:tangent} and~\eqref{g:dual}. For large integers~$k$ and a fixed~$\zeta_*\in(0,1/100)$ we use the lengths, displacement and tilts
\begin{align}
 n&=k^{20}\,,\qquad L=k^{19}\,,\qquad Q=Q_n\,,\qquad W=W_n\,,\qquad d=\lfloor W_L\rfloor\,,\label{h:sizes}\\
 N&=mL\,,\qquad M=\lceil n^{1+\zeta_*}/L\rceil\,,\qquad M\le m<2M\,,\label{h:long}\\
 q&=p+x/Q\,,\qquad |x|\le1\,.\label{h:window}
\end{align}
The choice of powers makes the layers short enough that~$d/W$ tends to zero at a power rate, yet long enough to make the cost of joining layers negligible compared with~$Q$.

We write~$Q_s(t')=R(s,t')$, $W_s(t')=Q_s(t')^2$ when the slope differs from~$t$. Uniformly for these tilts, for large~$n$,
\begin{equation}\label{h:tilts}
 |t_q-t|\le C u_n\,,\qquad
 Q_s(t_q)\asymp Q_s\quad(1\le s\le n)\,,\qquad
 Q_s(t_q)\le C\sqrt{s/n}\,Q\quad(s\ge n)\,.
\end{equation}
Indeed on each side of~$t$ an interval of length~$u_n$ has~$\varsigma$ mass comparable to~$1/Q$ by~\eqref{d:both}. Doubling increases it by a factor bounded away from one by Theorem~\ref{d:doubling}. Thus~$|t_q-t|\le C u_n$, so~$|t_q|\le5/4$. For~$s\le n$, $u_s\ge u_n$, hence the masses at radius~$u_s$ around~$t,t_q$ are comparable. For large~$s$ this gives~$s\dd_{t_q}(u_s)\asymp Q_s$ and the middle estimate follows by convexity at zero. Use compactness at bounded lengths and~\eqref{u:timeR} above~$n$.

Divide the strip into~$m$ independent strips of length~$L$, called layers. Each joining column has two copies with vertical edges omitted. Allow a directed transition of cost zero from each exit to the entrance at the same height in the next layer. Ordinary edges are undirected. Call joining columns and exterior faces \emph{cuts}. Walks between cuts use just the intervening layers. Omitting transitions projects a walk to an ordinary lattice walk preserving cost and displacement.

Write~$D_L^{(i)}$ for the distance across layer~$i$, $0\le i<m$. The layered profile is
\begin{equation}\label{h:layer}
 F(y)=\min_{y_0=y,\,y_1,\ldots,y_m}
 \ \sum_{i=0}^{m-1}\big(D_L^{(i)}(y_i,y_{i+1})-q(y_{i+1}-y_i)\big)\,.
\end{equation}
The heights are integers. Both~$F$ and~$F_{N,q}$ are stationary. They are bounded above by a prescribed horizontal path and below by the free minimum with this tilt. For fixed~$C_0$ an exit at vertical distance above~$CN+v$ with tilted cost at most~$C_0N+c_2v$ has probability at most~$C\exp(-c_3(N+v))$ for large~$C$ and small~$c_2$ by~\eqref{b:tail} and~$\mv-|q|\ge c_1$. Thus minima are attained with all cost moments by~\eqref{b:length} and~\eqref{b:pres}.

\subsection{The comparison}

Take an exponent~$a>0$, two nonempty subsets~$I_A,I_B$ of the integers in~$[-n^aW,n^aW]$ with
\begin{equation}\label{h:spacing}
 \min I_B-\max I_A\ge n^{-a}W\,,
\end{equation}
and any real prices~$f_A,f_B$ on these sets. Put
\begin{align}
 U_A&=\min_{y\in I_A}\{f_A(y)+F(y)\}\,,&
 U_B&=\min_{y\in I_B}\{f_B(y)+F(y)\}\,,\label{h:U}\\
 U_A^d&=\min_{y\in I_A}\{f_A(y)+F(y-d)\}\,,&
 \Delta&=U_A-U_B\,.\nonumber
\end{align}
Thus~$U_A^d$ uses the same prices after moving the lower group down by~$d$. For a real lag~$c$ define
\begin{equation*}
 V_0(c)=\E[\min(U_A,U_B+c)]\,,\qquad V_d(c)=\E[\min(U_A^d,U_B+c)]\,.
\end{equation*}
The expectations are at fixed length~$N$ (Figure~\ref{fig:layers}). Define the response for~$\phi:\R\to\R$ with~$|\phi|\le1$ and~$\Lip\phi\le1$ by
\begin{equation}\label{h:resp}
 \mathcal R(\phi)=\frac1d\int_\R \phi(c/Q)\big(V_0(c)-V_d(c)\big)\,\diff c\,.
\end{equation}

\begin{theorem}[Response]\label{h:response}
Under~\eqref{U} there are~$\zeta_*\in(0,1/100)$ and~$a,\theta>0$ such that for every sufficiently large~$n=k^{20}$ and every~$|t|\le1$ there is a number~$\Gamma_{n,t}\in\R$ satisfying
\begin{equation}\label{R}
 \left|\mathcal R(\phi)-\Gamma_{n,t}\E[\phi(\Delta/Q)]\right|\le C n^{-\theta}
\end{equation}
uniformly in~$t$, the two groups, their prices, the test~$\phi$, and all~$N,q$ in~\eqref{h:long}--\eqref{h:window}.
\end{theorem}

\begin{figure}[htb]
\centering
\begin{tikzpicture}[x=1.02cm,y=.90cm,font=\small]
 \fill[guide!7] (-3.35,-1.92) rectangle (0,1.92);
 \foreach \x in {0,3.4,6.8}{\fill[window!70] (\x,-1.92) rectangle +(1.7,3.84);}
 \draw[thin,guide] (-3.35,-1.92) rectangle (8.5,1.92);
 \foreach \x in {0,1.7,3.4,5.1,6.8}{\draw[guide] (\x,-1.92)--(\x,1.92);}
 \foreach \a/\b/\n in {-3.35/0/n,0/8.5/N}{
  \draw[<->,>=Stealth,guide] (\a,2.30)--(\b,2.30) node[midway,fill=white,inner sep=2pt] {$\n$};}
 \node[markpoint] at (-3.35,0) {};
 \draw[trace] (-3.35,0)--(-2.87,.17)--(-2.17,.03)--(-1.72,.38)--(-.87,.21)--(0,1.11);
 \draw[trace] (-3.35,0)--(-2.9,-.31)--(-2.32,-.2)--(-1.9,-.4)--(-.82,-.26)--(0,-.31);
 \foreach \y in {.85,1.11,1.37}{\node[circle,inner sep=1.6pt,fill=upperline] at (0,\y) {};}
 \foreach \y in {-.57,-.31,-.05}{
  \node[circle,inner sep=1.6pt,fill=lowerline] at (0,\y) {};
  \node[circle,inner sep=1.35pt,draw=lowerline,fill=white] at (0,\y-1.04) {};}
 \draw[flow,lowerline] (-.40,-.40)--(-.40,-1.36) node[midway,left] {$d$};
 \node[left,upperline] at (-.03,1.35) {$B$};
 \node[above,upperline] at (.85,1.12) {$f_B+c$};
 \node[left,lowerline] at (-.03,-.03) {$A$};
 \node[above,lowerline] at (.85,-.24) {$f_A$};
 \node[right,lowerline] at (.08,-1.33) {$A-d$};
 \draw[pathB] (0,1.11)--(.62,.85)--(1.05,1.02)--(1.7,.76)--(2.15,1.13)--(2.7,.74)--(3.4,.95)--(4.09,.77)--(4.47,.40);
 \draw[pathA] (0,-.31)--(.32,-.48)--(1,-.38)--(1.7,-.85)--(2.13,-.33)--(2.60,-.41)--(3.4,-.14)--(4.08,.38)--(4.47,.40);
 \draw[saving,line width=1.45pt] (4.47,.40)--(5.1,.55)--(5.76,.18)--(6.51,.50)--(6.8,.31)--(7.23,.54)--(7.8,.27)--(8.5,.71);
 \node[markpoint] at (8.5,.71){};
 \node[right] at (8.5,.71) {tilt $q$};
 \draw[<->,>=Stealth,guide] (3.4,-1.35)--(5.1,-1.35) node[midway,fill=white,inner sep=2pt] {$L$};
 \node[below] at (-1.68,-2) {joining strip};
 \node[below] at (4.25,-2) {independent layers};
\end{tikzpicture}
\caption{The experiment in Theorem~\ref{h:response} takes place to the right of the two groups. We delay~$B$ by~$c$ and compare the filled starts of~$A$ with the open starts below, carrying their prices with them. Each path receives credit~$q$ per unit of net height gained. The strip on the left supplies the prices in Section~\ref{j:sec}.}\label{fig:layers}
\end{figure}

One coefficient works for all tilts in~\eqref{h:window}. Section~\ref{j:sec} deduces Theorem~\ref{th:main} from~\eqref{R}. Sections~\ref{i:sec}--\ref{x:sec} prove Theorem~\ref{h:response}. We assume neither a value nor a sign for~$\Gamma_{n,t}$.

Normalize~$\min f_A=\min f_B=0$ by translating the lag and test with matching translation in~$\Delta$. Then
\begin{equation}\label{h:crude}
 \|U_A\|_{L^r}+\|U_A^d\|_{L^r}+\|U_B\|_{L^r}\le C_r N\qquad(1\le r<\infty)\,,
\end{equation}
by testing sites of price zero and using the remote exit bound over polynomially many starts. Write~$\Delta_d=U_A^d-U_B$. It has the same mean as~$\Delta$. Thus~$V_0(c)-V_d(c)$ equals~$\E[(\Delta_d-c)_+-(\Delta-c)_+]$ for~$c\ge0$ and~$\E[(c-\Delta_d)_+-(c-\Delta)_+]$ for~$c<0$. This gives absolute convergence and
\begin{equation}\label{h:constant}
 \mathcal R(1)=\frac{\E[\Delta_d^2]-\E[\Delta^2]}{2d}\,.
\end{equation}
For normalized data the absolute integral over~$|c|>n^4/2$ in~\eqref{h:resp} is bounded by~$C_D n^{-D}$ for any fixed~$D>0$, by~\eqref{h:crude}.

\subsection{The cost of imposing cuts}\label{h:cuts}

Write~$N_*=4 n^{1.01}$ and allow as many consecutive layers as needed. For fixed sites on two cuts let~$S(x,y)$ be their minimum reduced cost in the layers with tangent at~$t$. Use the common field for layered, ordinary strip and free costs.

\begin{lemma}\label{h:repair}
For two cuts at distance~$s\le16 N_*$ and a pair of sites~$x,y$ of absolute chord slope at most two,
\begin{equation}\label{h:pinned}
 0\le S(x,y)+\ell_t(y-x)-T(x,y)\le C(s/L)L^{1/64}
\end{equation}
except with probability~$C\exp(-c n^\omega)$. At length~$N$ as in~\eqref{h:long}, for every fixed~$B>0$, $1\le r<\infty$,
\begin{equation}\label{h:join}
 \left\|\max_{|y|\le n^B}|F(y)-F_{N,q}(y)|\right\|_{L^r}
       \le C_{B,r} m L^{1/64}\le C_{B,r} n^{1/12}\,.
\end{equation}
\end{lemma}

\begin{proof}
Cut a free geodesic at first hits of the successive intermediate columns. Except with stretched exponentially small probability its length is at most~$Cs$ and all free distances in the resulting ball differ from their norms by at most~$C s^{3/4}$, by~\eqref{b:length},~\eqref{b:pres} and Proposition~\ref{b:ordinary}. The factor~$16$ allows for the enlarged intervals of Section~\ref{l:sec}, with~$(16N_*)^{3/4}=o(L)$. Subtract the support for the whole chord. Using a piece and both complementary parts, each piece's norm exceeds the support by at most~$C's^{3/4}=o(L)$. Thus each has absolute slope at most three by strict convexity. Apply Lemma~\ref{g:strip} with allowance~$L^{1/64}$ over polynomially many endpoints. Concatenate and use projection for the reverse bound.

For~\eqref{h:join} cut a minimizing ordinary path in the ball of radius~$CN$ given by Proposition~\ref{g:root} and its proof. Subtract~$\psi(q)z_1+q z_2$. Testing the rounded endpoint of slope~$t_q$ gives total cost at most~$C N^{3/4}$ after subtraction by Proposition~\ref{b:ordinary} and Lemma~\ref{g:strip}. Repeat the argument over polynomially many starts. On exceptions use~\eqref{h:layer} and its moment bounds. Finally~$m L^{1/64}\le C n^{1/20+\zeta_*+19/1280}$.
\end{proof}

\subsection{Exchanging distance for Gaussian variance}\label{h:exchange}

Assume~\eqref{R} and put
\begin{equation}\label{h:beta}
 a_0=\min(a,\theta,1/200)\,,\qquad s_*=\lceil W n^{-a_0}\rceil\,,
 \qquad\beta=a_0/20\,.
\end{equation}
By~\eqref{w:growth}, $d/W\le C n^{-1/100}$, so~$d=o(s_*)$.

\begin{lemma}\label{h:kappa}
Uniformly in~$n,t$ we have~$-C n^{-a_0}\le\Gamma_{n,t}\le C$.
\end{lemma}

\begin{proof}
Take two zero-price singletons at distance~$s=s_*+jd$, $j\ge0$. By~\eqref{h:constant},~\eqref{R} gives
\begin{equation*}
 G(s+d)-G(s)=d(\Gamma_{n,t}+O(n^{-\theta}))\,,\qquad
 G(s)=\tfrac12\E[(F(s)-F(0))^2]\,.
\end{equation*}
By~\eqref{g:rootinc} and~\eqref{h:join}, $0\le G(s)\le C(s+n^{1/6})$ for~$s\le W$. Sum up to the last grid point below~$W$, using~$W\ge c n^{1/2}$.
\end{proof}

Set~$\Gamma=\max(0,\Gamma_{n,t})$, changing the error in~\eqref{R} to~$C n^{-a_0}$. Let~$\Bw$ be standard two-sided Brownian motion.

\begin{proposition}\label{h:gauss}
Take~$j\le n^\beta$ integer sites~$y_1<\cdots<y_j$ in~$[-n^\beta W,n^\beta W]$ with successive spacings at least~$s_*$. For arbitrary real prices~$u_i$,
\begin{multline}\label{h:minima}
 \left|\E\big[\min_i\{u_i+F(y_i)-F(0)\}\big]
   -\E\big[\min_i\{u_i+\sqrt{2\Gamma}\,\Bw(y_i)\}\big]\right|\\
 \le C n^{-\beta}Q\,.
\end{multline}
This holds also for the ordinary profile~$F_{N,q}$ in place of~$F$.
\end{proposition}

\begin{proof}
For each successive interval add an independent centered normal of variance~$\epsilon^2 Q^2$, $\epsilon=n^{-3\beta}$, to all prices on its right. This costs at most~$C j\epsilon Q$ in either expectation. Keep each noise attached to its interval.

\step{One move}
Shorten an interval by~$d$ by moving the sites on its left up by~$d$, keeping length at least~$s_*$. Add a fresh centered normal of variance~$2\Gamma d$ to all prices on its right. All noises are independent of the strip. Condition on the existing noises except the original one on this interval, of density~$\varrho$. With conditioned prices the two groups give~$U_A,U_B$ at the new positions, $U_A^d,U_B$ before the move. The spatial change alone is
\begin{equation}\label{h:move}
 \int_\R\varrho(c)(V_0(c)-V_d(c))\,\diff c
   =d\Gamma\,\E[\varrho(\Delta)]
          +O\big(d Q^{-1}\epsilon^{-2}n^{-a_0}\big)\,,
\end{equation}
by~\eqref{R}, since~$Q\varrho(Q\,\cdot)$ has supremum and Lipschitz norms bounded by~$C\epsilon^{-2}$.

The distributional second derivative of~$V_0$ is~$-\operatorname{Law}(\Delta)$. Thus~$V_0*\varrho$ has second derivative~$-\E[\varrho(\,\cdot-\Delta)]$ and fourth derivative bounded by~$\|\varrho''\|_\infty\le C(\epsilon Q)^{-3}$. Evaluate at the fresh normal instead of zero. Taylor expansion through order three and symmetry give the change
\begin{equation}\label{h:noise}
 -d\Gamma\,\E[\varrho(\Delta)]+O\big(d^2(\epsilon Q)^{-3}\big)\,.
\end{equation}

\step{Accumulating the increments}
The leading terms in~\eqref{h:move} and~\eqref{h:noise} cancel. Shorten every interval until its length is below~$s_*+d$. This takes at most~$2 n^\beta W/d$ moves. The total error divided by~$Q$ is at most
\begin{equation*}
 C n^\beta\big(\epsilon^{-2} n^{-a_0}+\epsilon^{-3}d/W\big)\le C n^{-\beta}\,,
\end{equation*}
using~\eqref{h:beta} and~$d/W\le C n^{-1/100}$. On the whole remaining span we can replace the profile by its value at one site with expected error at most
\begin{equation*}
 C\big(\sqrt{j(s_*+d)}+n^{1/12}\big)\le C n^{-\beta}Q
\end{equation*}
by~\eqref{g:holder} and~\eqref{h:join}. The remaining common value minus~$F(0)$ has mean zero.

The accumulated normals have independent increments with variance~$2\Gamma$ times the removed lengths. Completing the residual lengths costs at most~$C j\sqrt{s_*+d}\le C n^{-\beta}Q$. These are the Brownian increments in~\eqref{h:minima}. Subtracting the value at the first site preserves expectation. Remove the original noises and use~\eqref{h:join} once more for the ordinary profile.
\end{proof}

\section{Brownian boundary data and the second derivative}\label{j:sec}

A strip of length~$n$ produces random costs to a joining column. Independently, the remaining strip produces a price as a function of height there. When that price is Brownian, changing the tilt shifts a single Gaussian variable. This makes the expectation smooth even for discrete weights.

On~$\mathcal G_W=W^{-1}\Z$ define
\begin{equation}\label{j:cost}
 \mathcal K(Y)=\frac{D_n(0,z)-n\psi(p)-p z}{Q}\,,\qquad z=\nearest{nt}+WY\,.
\end{equation}
For a continuous process~$B$ independent of the strip, with~$B(0)=0$, put, whenever the minimum is attained and integrable,
\begin{align}
 J_R(x,B)&=-\E\Big[\min_{Y\in\mathcal G_W,\ |Y|\le R}
           \big\{\mathcal K(Y)-xY+B(Y)\big\}\Big]\,,\qquad 1\le R\le\infty\,,\label{j:value}\\
 \mathcal H_n(x)&=\frac nQ\left(\psi(p)-\psi(p+x/Q)-\frac{t x}{Q}\right)\,.\label{j:dual}
\end{align}
Write~$J(x,B)=J_\infty(x,B)$. The function~$\mathcal H_n$ is convex, with value and derivative zero at zero. We use both the deterministic length~$N$ and the length averaged uniformly over~\eqref{h:long}. For the process
\begin{equation}\label{j:profile}
 B_q(Y)=Q^{-1}\big(F_{N,q}(WY)-F_{N,q}(0)\big)
\end{equation}
use an independent strip, interpolating linearly between heights.

\begin{lemma}\label{j:loc}
Let~$B=B_q$ or~$B=\sigma\Bw$ for~$0\le\sigma\le C_*$, or more generally let~$B(0)=0$ and assume the tail bound in~\eqref{g:holder} with fixed constants. Write~$V(Y)=\mathcal K(Y)-xY+B(Y)$ and~$V_R=\min_{\mathcal G_W\cap[-R,R]} V$. Uniformly for~$|x|\le2$, large~$n$, $1\le R<\infty$ and~$1\le r<\infty$,
\begin{align}
 \|\mathcal K(0)\|_{L^r}+\|V_R\|_{L^r}&\le C_r\,,\label{j:bound}\\
 \|V_R-V_\infty\|_{L^r}
 +\PP\big(\text{some minimizer lies outside }[-R,R]\big)
 &\le C_r \exp(-c_r R^\omega)\,.\label{j:out}
\end{align}
\end{lemma}

\begin{proof}
By~\eqref{g:compact} the central cost has a uniform stretched exponential tail. By~\eqref{g:below}, for all~$Y$ simultaneously,
\begin{equation*}
 \mathcal K(Y)\ge \frac1{2Q}K(n,WY+\nearest{nt}-nt)
       -C(Z+\log(2+|Y|))^C
\end{equation*}
where~$Z$ also has such a tail. For~$D\le|Y|\le2D$ with~$D$ large, the first term is at least~$c D\min\{D^{\alpha_--1},Q\}$. This follows from~\eqref{d:both}--\eqref{d:power} when~$D u_n\le u_0/3$ and from strict convexity, giving~$K\ge c D W$, otherwise. Thus the first term exceeds~$8D$ for large~$D,n$. The supremum of~$|B|/\sqrt D$ on this annulus has a uniform stretched exponential tail. Outside probability~$C\exp(-c D^\omega)$ we have~$\mathcal K(0)<2D$ and the two errors from~$Z$ and~$B$ total less than~$2D$. Even after subtracting~$xY$, the infimum of~$V$ there exceeds~$2D$. Its negative part has~$L^{2r}$ norm at most~$C_r(1+D)$ by dropping the shape term. Sum over dyadic annuli, using Cauchy--Schwarz on the exceptions and the same bounds on the central region. This gives existence and~\eqref{j:bound}--\eqref{j:out}.
\end{proof}

\subsection{The cost at one joining column}

Put~$m_s(q)=\E[F_{s,q}(0)]$ at deterministic lengths. By~\eqref{g:flat},
\begin{equation}\label{j:mean}
 |m_s(q)-s \psi(q)|\le C Q_s(t_q)\,.
\end{equation}

\begin{lemma}\label{j:join}
For a length~$n$ strip followed by an independent length~$N$ strip, put
\begin{equation*}
 V_N^*=\min_{z\in\Z}\big\{D_n(0,z)-q z+F_{N,q}(z)\big\}\,.
\end{equation*}
At every such deterministic~$N$,
\begin{equation}\label{j:single}
 m_{n+N}(q)\le \E[V_N^*]\le m_{n+N}(q)+ C n^{1/16}\,.
\end{equation}
\end{lemma}

\begin{proof}
The full strip permits additional paths. Cut an ordinary minimizer of tilt~$q$ at its first hit of column~$n$. By Proposition~\ref{g:root} this height is within~$n/8$ of~$nt_q$ and the endpoint within~$(n+N)/8$ of~$(n+N)t_q$, outside probability~$C\exp(-c n^\omega)$ since~$W_s(t_q)/s$ decays at a power rate. Both chord slopes are bounded. Compare both pieces to free costs, then apply Lemma~\ref{g:strip} with allowance~$n^{1/16}$ uniformly over the possible pairs. On exceptions use the full minimum from below and test~$z=0$ from above, using~\eqref{g:flat} and prescribed path moments.
\end{proof}

We average over the terminal column. Compare the computation of the mean Busemann function by Damron and Hanson~\cite[(3.12)]{DH} and the earlier averaging arguments of Garet and Marchand~\cite[proof of Theorem~3.1]{GM}, Hoffman~\cite[Lemma~4.4]{Hoff} and Gou\'er\'e~\cite[Lemma~2.6]{Gou}. Here we need a quantitative estimate at finite lengths.

Take~$N$ uniform over~\eqref{h:long}. Then
\begin{equation}\label{j:match}
 |\mathcal H_n(x)-J(x,B_q)|\le C(n^{-\zeta_*/2}+n^{-1/8})\qquad(|x|\le1)\,.
\end{equation}
Indeed, with~$j_*=n/L$, telescoping gives
\begin{align*}
 \E_N[m_{n+N}(q)-m_N(q)]
 &=\frac1M\sum_{j=0}^{j_*-1}\big(m_{(2M+j)L}(q)-m_{(M+j)L}(q)\big)\\
 &=n\psi(q)+O\big(\sqrt{n/(M L)}\,Q\big)
\end{align*}
by~\eqref{j:mean} and~\eqref{h:tilts}. On the other hand subtracting~$F_{N,q}(\nearest{nt})$ inside the minimum and using stationarity gives
\begin{equation*}
 \E[V_N^*-F_{N,q}(\nearest{nt})]=n\psi(p)-x\nearest{nt}/Q-Q J(x,B_q)\,.
\end{equation*}
Combine these identities with~\eqref{j:single} and divide by~$Q\ge c n^{1/4}$. Rounding contributes at most~$C/Q^2$. This proves~\eqref{j:match}. Averaging the length avoids assuming an infinite-strip limit.

\subsection{A common Brownian comparison}

\begin{proposition}\label{j:BM}
Assume Theorem~\ref{h:response}. For some~$\chi>0$ and all sufficiently large~$n$, uniformly in~$|t|,|x|\le1$, we have
\begin{equation}\label{j:compare}
 \left|\mathcal H_n(x)-J(x,\sqrt{2\Gamma}\,\Bw)\right|\le C n^{-\chi}\,.
\end{equation}
Moreover~$0<c\le\Gamma\le C$ uniformly in~$n,t$.
\end{proposition}

\begin{proof}
Use~\eqref{j:match}. For either process restrict to~$|Y|\le R=(\log n)^D$ with expected error~$O(n^{-1})$ by~\eqref{j:out} for~$D$ large. Recall the upper bound on~$\Gamma$ in Lemma~\ref{h:kappa}.

Round each~$WY$ down to the grid of spacing~$\lceil n^{-\beta/2}W\rceil$ based at zero. At each occupied point keep the least price~$\mathcal K(Y)-xY$ among the assigned sites. Only the profile evaluation moves, with expected error at most~$C(1+R)^{1/4}n^{-\beta/8}$ by~\eqref{g:holder}. There are at most~$n^\beta$ occupied points with spacing at least~$s_*$. Condition on prices and~$N$, multiply prices by~$Q$ and apply Proposition~\ref{h:gauss}. Brownian scaling gives the approximation since~$\Gamma$ is common over~$N,q$.

\step{Why the variance is bounded away from zero}
Without the Brownian input the flat crossing has a strictly positive mean excess. At~$x=0$ the function~$\mathcal H_n$ vanishes, whereas
\begin{equation*}
 J(0,0)=-\frac{\E[F_{n,p}(0)]-n\psi(p)}Q\le -c_1
\end{equation*}
by~\eqref{d:mean}. Choose~$R_0$ large enough that truncation of both minima at~$R_0$ costs at most~$c_1/4$ in total using~\eqref{j:out}. On this fixed interval the change upon adding the Brownian input is bounded by~$C\sqrt{\Gamma R_0}$. The approximation at zero now gives a uniform positive lower bound on~$\Gamma$.
\end{proof}

\subsection{Smoothing with a single normal coordinate}

Pimentel~\cite[Theorems~1--2 and Lemma~2]{Pim} recovers the expected location of a maximum by differentiating its expected value under a linear tilt. On our finite grid we differentiate once more and use the Brownian increments on~$[-1,1]$ to bound the second derivative from below.

\begin{proposition}\label{j:CM}
Fix~$0<c_*<C_*<\infty$ and set~$J(x)=J(x,\sigma\Bw)$ with~$\sigma\in[c_*,C_*]$. Uniformly for sufficiently large~$n$, $|t|\le1$ and~$|x|\le1$,
\begin{equation}\label{j:curv}
 0<c\le J''(x)\le C\,,\qquad |J'''(x)|\le C\,.
\end{equation}
\end{proposition}

\begin{proof}
First work on~$[-R,R]$, $R\ge2$, and write~$J_R(x)=J_R(x,\sigma\Bw)$. Put
\begin{equation*}
 Z_R=-\frac{\Bw(R)-\Bw(-R)}{\sigma}\,,\qquad
 M_R(x)=\max_{Y\in\mathcal G_W\cap[-R,R]}
    \{xY-\mathcal K(Y)-\sigma\Bw(Y)\}\,.
\end{equation*}
The elementary Gaussian shift formula gives
\begin{equation}\label{j:shift}
 J_R(x+b)=\E[M_R(x)\exp(b Z_R-b^2 R/\sigma^2)]\,.
\end{equation}
Indeed~$\Var[Z_R]=2R/\sigma^2$ and~$\Cov[-\sigma\Bw(Y),Z_R]=Y$ on the interval. A shift of this one normal coordinate with the orthogonal variables held fixed adds~$bY$ to the objective. Conditioning on~$\mathcal K$ is permitted by independence.

At order~$j$ differentiation multiplies~$M_R$ by a polynomial in~$Z_R$ of~$L^2$ norm at most~$C_j R^{j/2}$. The formula with~$Z_{2R}$ applies at both radii. Thus by~\eqref{j:out} the derivatives up to order three of~$J_{2R}-J_R$ are bounded on~$[-2,2]$ by~$C(1+R)^{3/2}\exp(-c_1 R^\omega)$. Sum over dyadic radii starting at two for the upper bounds.

The maximizing location~$Y^*$ in~$M_R(x)$ is almost surely unique at fixed~$x$ since the grid is finite and Brownian differences are continuous in law and independent of~$\mathcal K$. Thus~$J_R'(x)=\E[Y^*]$ by bounded convergence and~$J_R''(x)=\E[Y^* Z_R]$ by the same shift.

Split~$[-R,R]$ into~$[-1,1]$ and its complement. For either part~$I$ write~$G_I$ for the negative sum of Brownian increments on its intervals divided by~$\sqrt{|I|}$. These are standard normal and~$Z_R$ is their sum with coefficients~$\sqrt{|I|}/\sigma$. With orthogonal coordinates fixed,~$G_I$ enters with coefficient
\begin{equation*}
 \frac{\sigma}{\sqrt{|I|}}\int_0^Y \one_I(s)\,\diff s\,.
\end{equation*}
This coefficient is nondecreasing in~$Y$. Taking the largest maximizer in ties,~$Y^*$ is nondecreasing in~$G_I$ by comparison of the two optimizers. With the other variables fixed, let~$G_I'$ be an independent copy and~$Y^{*\prime}$ its maximizer. In this conditional law
\begin{equation*}
 \Cov[Y^*,G_I]=\tfrac12\E[(Y^*-Y^{*\prime})(G_I-G_I')]\ge0\,.
\end{equation*}

For~$I=[-1,1]$ the coefficient equals~$\sigma\max(-1,\min(Y,1))/\sqrt2$. Remove this term times~$G_I$ from the objective and denote the remainder by~$\widetilde V(Y)$. With probability at least~$1/2$ over the remaining variables, uniformly in all parameters, one has
\begin{equation*}
 \sup_{\mathcal G_W\cap[-R,R]} \widetilde V\le C_0\,,\qquad
 \widetilde V(Y_+),\,\widetilde V(Y_-)\ge-C_0\,,
\end{equation*}
where~$Y_\pm$ are nearest to~$\pm1$ on the grid. Use~\eqref{j:bound} and bounded moments of the removed term for the upper bound,~\eqref{g:compact} and Gaussian moments below. For large~$n$, $\pm Y_\pm\ge3/4$. Thus on this event~$Y^*>1/2$ for~$G_I\ge M_0$ and~$Y^*<-1/2$ for~$G_I\le-M_0$, with~$M_0$ fixed large. On~$\{G_I\ge M_0,\,G_I'\le-M_0\}$ the product in the covariance formula is at least~$2M_0$. This event has fixed positive probability. Averaging over the remaining variables and using the coefficient~$\sqrt2/\sigma$ yields~$J_R''(x)\ge c$. Send~$R$ to infinity through dyadics.
\end{proof}

\subsection{Comparison on successive tilt intervals}\label{j:iterate}

\begin{proof}[Proof of Theorem~\ref{th:main} given Theorem~\ref{h:response}]
For~$p=g'(t)$, $|t|\le1$ and small~$\lambda>0$, set
\begin{equation*}
 a_\lambda(p)=
 \frac{2\psi(p)-\psi(p-\lambda)-\psi(p+\lambda)}{\lambda^2}\,.
\end{equation*}
This is positive by strict concavity. By Propositions~\ref{j:BM} and~\ref{j:CM} we have~\eqref{j:curv} and
\begin{equation}\label{j:error}
 \sup_{|x|\le1}|\mathcal H_n(x)-J(x)|\le\epsilon_n=C n^{-\chi}\,.
\end{equation}
For~$0<u<1/8$ with~$u/\lambda$ large, choose the least~$n=k^{20}$ with~$Q_n\ge u/\lambda$. Then
\begin{equation*}
 u\le w:=Q_n\lambda\le2u\,,\qquad n\ge c_1 (u/\lambda)^2
\end{equation*}
by~\eqref{w:growth} applied also to consecutive twentieth powers. Keep this length fixed for~$1\le r\le2$. The linear term in~\eqref{j:dual} drops out of the second difference. Since~$rw/Q=r\lambda$, we obtain from~\eqref{j:error} and Taylor's formula
\begin{align}
 \frac{n}{Q^3}\,a_{r\lambda}(p)
 &=\frac{\mathcal H_n(-r w)+\mathcal H_n(r w)-2\mathcal H_n(0)}{(r w)^2}\nonumber\\
 &=J''(0)+O(u+\epsilon_n u^{-2})\,.\label{j:dyadic}
\end{align}
The important point is that the two scales use the \emph{same} second derivative and normalization. By the positive lower bound in~\eqref{j:curv}, whenever the error is small enough,
\begin{equation}\label{j:log}
 \left|\log\frac{a_{r\lambda}(p)}{a_\lambda(p)}\right|
       \le C(u+\epsilon_n u^{-2})\qquad(1\le r\le2)\,.
\end{equation}
Take~$b_0=\min(1/4,\chi/4)$ and~$u=\lambda^{b_0}$. Then~\eqref{j:log} is bounded by~$C\lambda^{b_0}$ since~$n\ge c_1(u/\lambda)^2$.

By compactness~$a_\lambda$ is bounded above and away from zero on a fixed sufficiently small range~$\lambda_0/2\le\lambda\le\lambda_0$. Sum~\eqref{j:log} along doublings including the final factor in~$[1,2]$. This bounds the logarithms and makes them uniformly Cauchy as the scale decreases. Thus
\begin{equation*}
 |a_\lambda(p)-a_0(p)|\le C\lambda^{b_0}\,,\qquad
 0<c_2\le a_0(p)\le C\,.
\end{equation*}
The map~$p\mapsto a_\lambda(p)$ has Lipschitz constant at most~$C\lambda^{-2}$ since~$\psi'$ is bounded on the larger chart. Balancing the two errors with~$\lambda=|p-p'|^{1/(2+b_0)}$ proves that~$a_0$ is H\"older continuous of exponent~$\gamma=b_0/(2+b_0)$.

Transfer the second differences to smooth compactly supported tests in the interior to obtain~$-\psi''=a_0$ in distributions. Integrating gives the classical identity with one-sided derivatives at the endpoints. Since~$-\psi'=(g')^{-1}$ and~$a_0$ is bounded above and away from zero, inversion gives
\begin{equation}\label{main:shape}
 g''(t)=\frac{1}{a_0(g'(t))}\,,\qquad 0<c\le g''(t)\le C\quad (|t|\le 1)\,.
\end{equation}
In particular~$g'$ is Lipschitz, so~$g''$ is H\"older continuous of exponent~$\gamma$. At~$t=1$ the charts agree to second order since~$g(t)=t g(1/t)$ gives~$g''(t)=t^{-3}g''(1/t)$ for~$t>1$. Reflect at~$t=-1$. Parametrize the boundary of the limit shape by~$z(t)=(1,t)/g(t)$. Then
\begin{equation*}
 |\det(z'(t),z''(t))|=\frac{g''(t)}{g(t)^3}\,.
\end{equation*}
The speed is bounded above and away from zero on each compact chart. The curvature is therefore bounded below by a positive constant and is H\"older continuous, including at the chart boundaries.

It follows that~$\dd_t(v)\asymp v^2$ for uniformly small~$v$. Since~$u_s\to0$ uniformly, the equation~$s\dd_t(u_s)=Q_s$ gives
\begin{equation}\label{j:third}
 Q_s\asymp s^{1/3}\,,\qquad W_s\asymp s^{2/3}\,.
\end{equation}
By lattice symmetry, Theorem~\ref{w:natural}, Proposition~\ref{d:positive} and~\eqref{u:tail} give~\eqref{main:size}--\eqref{main:tail}.
\end{proof}

\paragraph{Inputs to Part V.} We prove Theorem~\ref{h:response} with the variable scales~$Q_s,W_s$ of Parts II and III. We do not use~\eqref{main:shape} or~\eqref{j:third}.

\contentsgroup{Proof of the response formula}
\section{Moving the displacement through the layers}\label{i:sec}

We compare two experiments. Move the groups apart and express the change in expected cost as a signed sum over layers. Or leave them fixed and record where the optimizers first agree at a cut. In the second experiment at most one layer contributes. We index the signed changes~$X_o$ and the indicators~$Y_o$ of first agreement by the same sites~$o$. Their absolute contributions are bounded by~$\Lambda_o$. Our aim is to exchange two regions of independent environments so that both quantities follow the region, unchanged. Definition~\ref{i:options} lists the walks to compare.

We retain the setting of Section~\ref{h:sec}. Normalize~$\min f_A=\min f_B=0$. We will choose~$h_0\in(0,10^{-4})$ sufficiently small depending only on the law, and take
\begin{equation}\label{i:choice}
 \zeta_*=h_0/100\,,\qquad 0<a<\zeta_*/100\,.
\end{equation}
All estimates are uniform for the data of Theorem~\ref{h:response} with these fixed exponents. We write \emph{polylogarithmic} for bounds of the form~$C(\log n)^C$. When only this property matters we use~$\mathcal L_n$ for such a factor, which can increase between uses.

\subsection{Arrivals and continuations}

Use the support at~$t$ for \emph{every} tilt in~\eqref{h:window}. Put~$\delta=q-p$ and
\begin{equation}\label{i:K}
 K^{(i)}(y,w)=D_L^{(i)}(y,w)-L\psi(p)-p(w-y)\,,\qquad 0\le i<m\,.
\end{equation}
The random costs~$K^{(i)}$ are independent from layer to layer. We put the entire effect of~$\delta$ at the two ends. For~$J=A,B$ define arrivals and continuations by
\begin{align}
 D_0^J(y)&=f_J(y)+\delta y\quad(y\in I_J)\,,&
 D_{i+1}^J(w)&=\min_y\{D_i^J(y)+K^{(i)}(y,w)\}\,,\label{i:D}\\
 H_m(y)&=-\delta y\,,&
 H_i(y)&=\min_w\{K^{(i)}(y,w)+H_{i+1}(w)\}\,.\label{i:H}
\end{align}
Use~$+\infty$ at missing initial sites. Thus
\begin{equation}\label{i:level}
 M_J=\min_y(D_i^J(y)+H_i(y))=U_J-N\psi(p)\,,\qquad
 \Delta=M_A-M_B\,.
\end{equation}
The arrivals~$D_i^J$ use only layers before the cut and the continuation~$H_i$ only layers after it. We record the facts about minimization that we will also need after changing fields.

\begin{lemma}[Choice of walks]\label{i:choicewalk}
The finite values in~\eqref{i:D}--\eqref{i:level} are attained and have moments of every order at fixed sites. Give each ordinary edge an independent secondary weight, uniform on~$[1,2]$ and independent of the primary weights. Transitions and end prices have secondary cost zero. Almost surely the lexicographic minima are attained and unique. Two selected walks with the same terminal problem continue together from any common vertex in the same layer copy.
\end{lemma}

\begin{proof}
\step{Escape to infinity}
Put~$s=(m-i)L$. Since~$\mv-|q|\ge c_0>0$, for each fixed entrance~$y$ and~$u\ge0$, with probability at least~$1-C\exp(-cu)$ every layered walk from~$y$ to any exit~$w$ satisfies
\begin{equation}\label{i:escape}
 T(\pi)-q(w-y)-s\psi(p)\ge c|w-y|-Cs-u\,.
\end{equation}
Indeed project onto the lattice and use~$\mu(s,w-y)\ge\mv|w-y|$. If~$|w-y|\le c_1(s+u)$, with~$c_1$ small, nonnegativity suffices after increasing~$C$. Otherwise a violation requires a downward deviation of order~$s+u+|w-y|$ by~\eqref{b:tail}, summable over~$w$. The same estimate holds in any consecutive layers.

Apply~\eqref{i:escape} from each of the finitely many starts. It bounds~$D_i^J(y)-\delta y$ below by a positive linear function of~$|y|$ minus a random constant with all moments. Applied from~$y$ with~$u$ increased by~$C_1\log(2+|y|)$, and summed over~$y$, it bounds~$H_i(y)+\delta y$ below by
\begin{equation*}
 -Cs-C_1\log(2+|y|)-U\,,\qquad \PP(U>u)\le C\exp(-cu)\,.
\end{equation*}
Thus only finitely many heights can compete at a given cost. For fixed ends, erase cycles in each layer. The resulting paths project to simple paths since each cut vertex has degree one in its layer. By~\eqref{b:length} only finitely many such paths have bounded cost. Prescribed paths give the upper moment bounds by~\eqref{b:pres}.

\step{Selection}
Erasure strictly decreases secondary cost. Among primary minimizers it suffices to look at walks no longer than the secondary cost of any one such minimizer. There are finitely many from the permitted starts. For a simple crossing the set of ordinary edges determines the walk. In each layer it is a path oriented from the left face to the right, and the transitions are prescribed. Distinct finite edge sets have different secondary sums almost surely, by conditioning on one edge in the difference and taking a countable union. This works even when the primary law has atoms.

A suffix of a selected walk must minimize the pair of costs for its own start and terminal problem, since it can be replaced there. This comparison applies at a vertex within a layer as well. Two such minimizing suffixes have the same edges and hence coincide, with the direction now fixed by the common start.
\end{proof}

All these assertions concern countably many sites and finite walks. A minimum and its choice are measurable by enumerating the walks, taking the infimum of primary costs, then the infimum of secondary sums on the attaining set and the first attaining index. Use fixed defaults on exceptional sets. The conclusions persist under any countable list of changes whose output laws are absolutely continuous with respect to the product law.

We use~$b$ for the lag in these coordinates. When we move the starts of~$A$ down by~$d$, the term~$\delta y$ in~$D_0^A$ changes by~$-\delta d$, so the lag~$c$ of Section~\ref{h:sec} corresponds to~$b=c+\delta d$. Put
\begin{equation}\label{i:C}
 \begin{split}
 V(b)&=\min(M_A,M_B+b)\,,\\
 D_i(y)&=\min(D_i^A(y),D_i^B(y)+b)\,,\qquad
 \alpha_i(y)=\one_{\{D_i^A(y)<D_i^B(y)+b\}}\,.
 \end{split}
\end{equation}
For~$i\ge1$ the sites with label one form a lower interval. Indeed the cost between cuts~$0$ and~$i$ satisfies~\eqref{b:monge} by composition. For~$y<y'$ take minimizing starts for~$D_i^B(y)$ and~$D_i^A(y')$. The latter lies strictly below the former by~\eqref{h:spacing}. Uncrossing keeps the sum of the initial prices and gives
\begin{equation*}
 D_i^A(y)+D_i^B(y')\le D_i^B(y)+D_i^A(y')\,.
\end{equation*}
Thus~$D_i^A-D_i^B$ is nondecreasing. Write~$z_i(b)$ for the last height with label one, allowing~$\pm\infty$. At~$i=0$ extend labels to missing sites by cutting off halfway between~$\max I_A$ and~$\min I_B$ rounded down.

\subsection{Neighboring cuts}

At cut~$i$ move the sites with label one down by~$d$. Charge nothing for this displacement and make no linear subtraction on it. The minimum becomes
\begin{equation*}
 P_i(b)=\min_y\{D_i(y)+H_i(y-d\alpha_i(y))\}\,.
\end{equation*}
To compare with~$P_{i+1}$ change only layer~$i$. For a cutoff~$z$ translate down by~$d$ the old edges with midpoint~$(iL+u,v)$ satisfying~$v-tu\le z+1/2$. Leave the others in place and fill vacancies from an independent auxiliary field, common to all cutoffs for the layer. Denote the reduced kernel by~$\widetilde K^{(i)}_z$. In this coupling alone replace~$|z|>n^3$ by the corresponding infinity, translating everything or nothing.

Let~$\theta_e=v-tu$ at an \emph{output} edge~$e$, and let~$e^\uparrow$ denote its translate up by~$d$. At a finite cutoff the output weight is
\begin{equation}\label{i:fill}
 \widetilde\tau_{e,z}=
 \begin{cases}
  \tau_{e^\uparrow}&\theta_e\le z+1/2-d\,,\\
  \tau_e^{\mathrm{aux}}&z+1/2-d<\theta_e\le z+1/2\,,\\
  \tau_e&\theta_e>z+1/2\,.
 \end{cases}
\end{equation}
All the input coordinates used here are distinct. Thus each fixed change preserves the product law, including either infinite cutoff. The same holds for any fixed displacement on translating all the subsequent layers to undo it. In this translation only the terminal price changes, by at most~$|\delta|d$. In particular Lemma~\ref{i:choicewalk} applies to these problems, using secondary weights transported by the same rule if needed. No independence between different choices is required.

Given the other layers, the cutoff~$z_i(b)$ is determined by the past, so the changed layer still has its original law. With~$z=z_i(b)$ compare
\begin{align}
 V_i^+(b)&=P_{i+1}(b)
   =\min_w\{D_{i+1}(w)+H_{i+1}(w-d\alpha_{i+1}(w))\}\,,\label{i:plus}\\
 V_i^-(b)&=\min_{y,w}\{D_i(y)+
       \widetilde K^{(i)}_z(y-d\alpha_i(y),w)+H_{i+1}(w)\}\,,\label{i:minus}\\
 V_i^*(b)&=V_i^+(b)-V_i^-(b)\,.\label{i:star}
\end{align}
The first uses the original layer in~$D_{i+1}$. The second has the same expectation as~$P_i(b)$, by the conditional distribution just described.
See Figure~\ref{fig:jump}.

\begin{figure}[tb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
 \foreach \x/\titletext in {0/{Displacement at cut $i$},7.4/{Displacement at cut $i+1$}}{
  \begin{scope}[xshift=\x cm]
   \node at (2.35,1.22) {\titletext};
   \draw[thin,guide] (0,-2.35)--(0,.82) (4.7,-2.35)--(4.7,.82);
   \draw[trace] (-.15,0)--(4.85,0);
   \node[above right,inner sep=2pt] at (0,0) {$z+\tfrac12$};
   \node[markpoint] at (0,-1.23) {};
   \node[markpoint] at (4.7,-1.82) {};
   \node[left] at (0,-1.23) {$y$};
   \node[right] at (4.7,-1.82) {$w-d$};
  \end{scope}}
 \fill[window] (.015,-.86) rectangle (4.685,-.02);
 \draw[guide,densely dotted] (0,-.87)--(4.7,-.87);
 \node at (2.35,-.43) {auxiliary weights};
 \draw[flow,upperline] (0,-1.3)--(0,-2.08);
 \draw[flow,upperline] (12.1,-.99)--(12.1,-1.78);
 \node[markpoint] at (0,-2.1) {};
 \node[left] at (0,-2.1) {$y-d$};
 \node[markpoint] at (12.1,-.95) {};
 \node[right] at (12.1,-.95) {$w$};
 \foreach \x/\y in {0/-.87,7.4/0}{
  \begin{scope}[xshift=\x cm,yshift=\y cm]
   \draw[pathA] (0,-1.23)--(.5,-1.33)--(.87,-1.06)--(1.42,-1.1)--(1.34,-.81)--(1.9,-.6)--(2.4,-.78)--(2.9,-.49)--(3.55,-.77)--(3.96,-.63)--(4.32,-1)--(4.7,-.95);
  \end{scope}}
\end{tikzpicture}
\caption{The same piece in the two layers, drawn after subtracting the slope~$t$. If both labels are one and the original piece stays below the cutoff line, the modified piece on the left has exactly its old cost. The two exterior walks can be kept.}\label{fig:jump}
\end{figure}

\begin{proposition}\label{i:tel}
For each fixed~$D>0$,
\begin{equation}\label{i:sum}
 \left|\mathcal R(\phi)-\frac1d\sum_{i=0}^{m-1}
 \E\Big[\int_{-n^4}^{n^4}\phi((b-\delta d)/Q)V_i^*(b)\,\diff b\Big]\right|
 \le C d/W+C_D n^{-D}\,.
\end{equation}
\end{proposition}

\begin{proof}
Set~$c=b-\delta d$. At the initial column
\begin{equation*}
 P_0(b)+N\psi(p)-\delta d=\min(U_A^d,U_B+c)\,.
\end{equation*}
At the last cut the same correction chooses at each height the cheaper class at lag~$b$ and charges at lag~$c$. The excess over~$\min(U_A,U_B+c)$ is between zero and~$|\delta|d$. It vanishes when~$|c-\Delta|>|\delta|d$, since the winning class is then cheaper at its optimizing height at both lags. The integrated error divided by~$d$ is at most~$2\delta^2d\le2d/W$.

The truncation of the cutoff costs nothing in this expectation calculation. For each value of the past, both possible constructions in~\eqref{i:minus}, with and without truncation, have the conditional law of~$P_i(b)$. We will later show directly that truncated cutoffs give no contribution with overwhelming probability.

For~$|b|\le n^4$ the terms have polynomially bounded moments, uniformly in the prices. Test a prescribed path from a price-zero start, with continuations for either shift. Below, drop the class constraint on the shift and minimize over both choices. Translate the future for each as above and apply~\eqref{h:crude}. The conditional law gives the same bounds for~\eqref{i:minus}.

The values are jointly measurable in the weights and~$b$. The labels compare measurable functions, each cutoff has countable range, and for each choice the costs are infima over countably many walks. Thus Fubini applies on the stated interval. Summing~$\E[V_i^*(b)]=\E[P_{i+1}(b)]-\E[P_i(b)]$ leaves the two endpoint terms just compared. Use the tail estimate after~\eqref{h:constant} since~$|b|>n^4$ implies~$|c|>n^4/2$.
\end{proof}

\subsection{Two quantities at a site}

Put~$b_L=(\log n)^{B_0}Q_L$ for a large fixed exponent~$B_0$. Index possible contributions by sites~$o=(iL,jd)$ with integer~$i,j$, and write~$J_o=[jd,(j+1)d)\cap\Z$. For now allow~$1\le i<m$ and~$|jd|\le n^3/2$. We will eventually keep only
\begin{equation}\label{i:sites}
 \mathcal O=\{o=(iL,jd):n^{1-h_0/16}\le iL<N/2,\ |jd|\le n^3/2\}\,.
\end{equation}

Assign~\eqref{i:star} to the site containing the cutoff, keeping only comparisons near both minima. For~$|v|\le b_L$ set~$b=\Delta+v$. Require
\begin{enumerate}
\item The cutoff~$z=z_i(b)$ lies in~$J_o$, with all comparisons at cuts~$i,i+1$ strict.
\item Both~$|V_i^\pm(b)-V(b)|$ are at most~$b_L$.
\item The ordinary costs through the two sites on opposite sides of the cutoff satisfy
\begin{equation}\label{i:near}
 D_i^A(z)+H_i(z)\le M_A+b_L\,,\qquad
 D_i^B(z+1)+H_i(z+1)\le M_B+b_L\,.
\end{equation}
\end{enumerate}
Write~$R_o(v)=V_i^*(b)$ if these conditions hold, and zero otherwise. For each realization the exceptional lags for strictness lie in the countable set
\begin{equation}\label{i:ties}
 \{D_j^A(w)-D_j^B(w):1\le j\le m,\ w\in\Z\}\,.
\end{equation}
Its translate by~$-\Delta$ is null in~$v$, including for atomic primary laws. We use strict comparisons only outside these sets, whose graphs are measurable by countable union. Put
\begin{equation}\label{i:X}
 X_o=d^{-1}\int_{-b_L}^{b_L}R_o(v)\,\diff v\,,\qquad
 X_o^{\rm abs}=d^{-1}\int_{-b_L}^{b_L}|R_o(v)|\,\diff v\,.
\end{equation}

For the second quantity choose the two ordinary lexicographic optimizers for~$A,B$ with common secondary weights as in Lemma~\ref{i:choicewalk}. Record their transition heights at cuts~$1,\ldots,m-1$ and their final heights at cut~$m$. A common cut is one at which these heights agree. Let its first index be~$+\infty$ if the heights never agree. Define
\begin{equation}\label{i:Y}
 Y_o=\one_{\left\{
 \begin{array}{c}
 \text{the first common cut is }i+1\,,\\
 \text{the selected }A\text{ walk has height in }J_o\text{ at cut }i
 \end{array}\right\}}\,,\qquad
 \Lambda_o=X_o^{\rm abs}+Y_o\,.
\end{equation}
By Lemma~\ref{i:choicewalk}, agreement at one cut implies agreement at every later cut. Thus the first condition is equivalent to disagreement at~$i$ and agreement at~$i+1$, even for~$i+1=m$. At each lag there is just one cutoff. Consequently for every layer
\begin{equation}\label{i:det}
 \sum_{o:\,o_1=iL}\Lambda_o\le1+4b_L^2/d\le C(\log n)^C\,.
\end{equation}

\subsection{Exact agreement after a change of exterior data}\label{i:match}

To compare prefixes we must let a rival use the same suffix even if it would carry a different label.

\begin{definition}\label{i:options}
An \emph{option} at~$o$ for class~$J$ is one of the following, ignoring labels and lag.
\begin{enumerate}
\item Use the ordinary layered walks.
\item Use a displacement of~$-d$ at cut~$i+1$.
\item Use the modified layer~$\widetilde K^{(i)}_z$ for any~$z\in J_o$ with or without a displacement of~$-d$ at cut~$i$.
\end{enumerate}
Here ordinary means with the original weights and no displacement. The displacements cost zero. Use~$A$ on actual walk pieces and prices~$D_0^J,H_m$ at the two ends.
\end{definition}

The walks to be tested at~$o$ will be all these options with priced cost
\begin{equation}\label{i:short}
 \text{value}\le M_J+4 b_L\,,\qquad J=A,B\,.
\end{equation}

We give a local criterion for two instances to have identical contributions. They have common~$n,t$ but may have different tilts, lengths, initial sets and prices. Denote the second instance by bars. Translate by~$\bar o-o$, identifying cut~$i+l$ with cut~$\bar i+l$ and cell~$J_o$ with~$J_{\bar o}$.

\begin{definition}[Matching conditions]\label{i:conditions}
Choose two cuts~$0<i_-<i<i+1<i_+\le m$ with corresponding cuts in the second instance. Choose the same nonempty finite windows of transition heights~$\mathcal W_-,\mathcal W_+$ on the corresponding cuts after translation. Specify a common region of ordinary vertices and edges in the intervening layers, keeping both copies of internal cuts. Require the following.
\begin{enumerate}
\item In both instances every walk in~\eqref{i:short} uses the windows at the two transitions and stays in the region between them. Include both ends of a displacement and use the final height if the later cut is terminal.
\item In the region the ordinary primary and secondary weights agree. For each~$z\in J_o$ the outputs of~\eqref{i:fill} agree on its edges of layer~$i$ for corresponding cutoffs. This includes the auxiliary weights used in vacancies.
\item On the windows, after identifying heights by translation,
\begin{equation}\label{i:windows}
 \bar D^{J}_{\bar i_-}=D^J_{i_-}+a_J\quad\text{on }\mathcal W_-\,,\qquad
 \bar H_{\bar i_+}=H_{i_+}+a_H\quad\text{on }\mathcal W_+\,.
\end{equation}
The secondary minima among the corresponding primary minimizers also differ by constants on these windows, one per class on the left and one common constant on the right.
\end{enumerate}
\end{definition}

The part of a walk between the cuts begins in the entrance copy at~$i_-$ and ends in the exit copy at~$i_+$. Record its two endpoints, its edges, its option and the heights immediately before and after each internal transition. The option fixes the displacement independently of any label. A constraint on such a part can thus be imposed before we decide which class supplies the prefix (Figure~\ref{fig:rivals}).

\begin{figure}[tb]
\centering
\begin{tikzpicture}[x=1.03cm,y=1cm,font=\small]
 \fill[window!45] (0,-1.26) rectangle (9.55,1.26);
 \fill[window] (4.05,-1.26) rectangle (5.9,1.26);
 \foreach \x/\n in {0/i_-,4.05/i,5.9/i+1,9.55/i_+}{
  \draw[thin,guide] (\x,-1.26)--(\x,1.26);
  \node[above] at (\x,1.27) {$\n$};}
 \draw[line width=1.5pt] (0,-.8)--(0,.99) (9.55,-.84)--(9.55,.58);
 \node[below] at (0,-1.28) {$\mathcal W_-$};
 \node[below] at (9.55,-1.28) {$\mathcal W_+$};
 \draw[pathB] (-1.84,1.06)--(-1.04,.96)--(-.63,.65)--(0,.77)--(.84,.68)--(1.34,.83)--(2.07,.52)--(2.85,.64)--(3.47,.37)--(4.05,.41);
 \draw[pathA] (-1.84,-1.03)--(-1.36,-.87)--(-.85,-.95)--(0,-.62)--(.59,-.44)--(1.12,-.55)--(1.74,-.08)--(2.37,-.21)--(3.23,.09)--(4.05,.41);
 \node[lowerline,below] at (1.7,-.64) {$D_i^A(w)$};
 \node[upperline,above] at (2.12,.69) {$D_i^B(w)+b$};
 \draw[flow] (4.05,.4)--(4.05,-.56);
 \draw[saving,line width=1.25pt] (4.05,-.58)--(4.65,-.79)--(5.3,-.42)--(5.9,-.51)--(6.39,-.31)--(6.84,-.43)--(7.67,.08)--(8.42,-.01)--(9.08,-.32)--(9.55,-.16)--(10.24,.15)--(11.25,.04);
 \node[markpoint] at (4.05,.41) {};
 \node[markpoint] at (4.05,-.58) {};
 \node[above right,inner sep=2pt] at (4.05,.41) {$w$};
 \node[below left,inner sep=2.4pt] at (4.05,-.58) {$w-d$};
 \node at (5.04,.02) {$\widetilde K^{(i)}_z$};
 \node[saving,above] at (7.55,.18) {common suffix};
\end{tikzpicture}
\caption{Testing the label at~$w$ in~\eqref{i:minus}. Give both prefixes the displacement and the same continuation through the modified layer. The dashed prefix may win this comparison even though the displacement would then be disallowed. This is why Definition~\ref{i:options} tests both classes with each displacement.}\label{fig:rivals}
\end{figure}

\begin{lemma}[Transfer in both directions]\label{i:transfer}
Assume the matching conditions and attainment as in Lemma~\ref{i:choicewalk}. For class~$J$ let~$F_J$ be the minimum priced cost subject to a constraint on the intervening part, identical under translation. Assume these constrained minima are attained when finite. Use~$+\infty$ for an empty class. Then~$\bar M_J=M_J+a_J+a_H$. If either~$F_J-M_J$ or~$\bar F_J-\bar M_J$ is at most~$4b_L$, then
\begin{equation}\label{i:shift}
 \bar F_J-\bar M_J=F_J-M_J\,.
\end{equation}
\end{lemma}

\begin{proof}
First restrict to parts inside the region with both endpoints in the windows. For a fixed part~$\pi$ from height~$x$ to height~$y$, minimize over the exterior pieces. This gives
\begin{equation}\label{i:part}
 D^J_{i_-}(x)+A(\pi)+H_{i_+}(y)\,.
\end{equation}
The middle term is unchanged by translation, even for the modified layer. The linear subtraction uses the same~$t$ for all tilts and omits the displacement. Thus every such sum increases by~$a_J+a_H$. The lexicographic sums for ordinary parts translate in both coordinates, since the two exterior minima can be taken separately.

Each ordinary minimum in either instance occurs among these restricted parts by item~1. This gives the identity for~$M_J$ and identifies the ordinary minimizing parts in lexicographic order. Now if~$F_J\le M_J+4b_L$, a minimizing part lies in the restriction. It gives
\begin{equation*}
 \bar F_J\le F_J+a_J+a_H\le\bar M_J+4b_L\,.
\end{equation*}
Consequently a minimizer on the second side also belongs to the restriction. Transferring it back proves equality. The argument starts on either side and uses no lower bound on~$F_J-M_J$.
\end{proof}

\begin{proposition}\label{i:equal}
Assume Definition~\ref{i:conditions} and the conclusions of Lemma~\ref{i:choicewalk} in both instances. Assume also that the minima for fixed options through any prescribed height at cut~$i$ or~$i+1$ are attained when finite. Then
\begin{equation}\label{i:invariance}
 \bar M_J=M_J+a_J+a_H\,,\qquad
 (\bar X_{\bar o},\bar X_{\bar o}^{\rm abs},\bar Y_{\bar o})
             =(X_o,X_o^{\rm abs},Y_o)\,.
\end{equation}
\end{proposition}

\begin{proof}
The lexicographic comparison in Lemma~\ref{i:transfer} identifies the two selected parts, hence the heights at the two cuts needed to decide~$Y_o$. This proves the assertion for~$Y_o$. Match lags by taking~$b=\Delta+v$ and~$\bar b=\bar\Delta+v$ with~$|v|\le b_L$, omitting the two null sets in~\eqref{i:ties}. Then
\begin{equation*}
 \bar b=b+a_A-a_B\,,\qquad \bar V(\bar b)=V(b)+a_A+a_H\,.
\end{equation*}

\step{Locating the cutoff}
Suppose that the strict cutoff~$z$ belongs to~$J_o$ and that~\eqref{i:near} holds at~$z,z+1$. For a cut~$j$ and height~$w$ the ordinary constrained minimum is~$D_j^J(w)+H_j(w)$. The two near values therefore transfer by~\eqref{i:shift}. At~$z$ add the same continuation to either prefix. If the rival class~$B$ ties or beats~$A$ in the second instance, its uncharged constrained minimum is at most
\begin{equation*}
 \bar M_A+b_L-\bar b=\bar M_B+b_L-v\le\bar M_B+2b_L\,.
\end{equation*}
It transfers back, contradicting the original strict comparison. At~$z+1$ the corresponding allowance for~$A$ is~$b_L+v$. Thus both labels persist. Monotonicity then identifies the cutoff. The same implication from the second instance to the first proves equivalence of the cutoff and near-value tests together.

\step{Testing a displacement}
Keep this cutoff fixed. For each comparison, let~$j$ be the cut of displacement, $w$ the height immediately before it, and~$e\in\{0,1\}$ the choice of displacement~$-de$. The continuation cost at this height, including the displacement, is
\begin{equation*}
 B_e(w)=
 \begin{cases}
 H_{i+1}(w-de)&\text{in~\eqref{i:plus}, }j=i+1\,,\\
 \min_{w'}\{\widetilde K_z^{(i)}(w-de,w')+H_{i+1}(w')\}
     &\text{in~\eqref{i:minus}, }j=i\,.
 \end{cases}
\end{equation*}
Before imposing labels, each~$F_J=D_j^J(w)+B_e(w)$ is exactly a constrained option value from Lemma~\ref{i:transfer}. The minimum in~\eqref{i:plus} or~\eqref{i:minus} selects the smaller of~$F_A,F_B+b$ at~$w$, allowing~$e=1$ only for a win by~$A$ and~$e=0$ only for a win by~$B$. This is precisely the label rule because~$B_e(w)$ is common to both classes.

Any charged candidate of value at most~$V(b)+b_L$ has~$F_J\le M_J+b_L$ in its own class. Its value transfers with shift~$a_A+a_H$ after charging. Any rival that changes its eligibility in the second instance also lies below the corresponding threshold there and transfers back. Hence the eligible charged values up to this level agree in both directions after the shift. This detects a minimum below~$V(b)-b_L$ as well as one inside the required interval. It follows that~$\bar R_{\bar o}(v)=R_o(v)$ for almost every~$v$. Integrating with and without absolute values proves the assertion.
\end{proof}

\subsection{Two estimates for the response}\label{i:goal}

First we will show for some~$c_1>0$ that
\begin{align}
 \mathcal R(\phi)&=\sum_{o\in\mathcal O}\E[X_o\phi(\Delta/Q)]+O(n^{-c_1})\,,\label{i:sumX}\\
 \E[\phi(\Delta/Q)]&=\sum_{o\in\mathcal O}\E[Y_o\phi(\Delta/Q)]+O(n^{-c_1})\,,\label{i:sumY}\\
 \sum_{o\in\mathcal O}\E[\Lambda_o]&\le C_\epsilon n^\epsilon\qquad\text{for every }\epsilon>0\,.\label{i:mass}
\end{align}
Only one~$Y_o$ can be nonzero but many sites can contribute to~\eqref{i:X}.

The second task is to compare with a fixed reference problem. Use independent weights in the reference sample, with~$q=p$, $m=M$, two singletons~$0,\lfloor W\rfloor$ of price zero, and the same definitions above. Use bars for this second sample. We will prove, for some~$c_2>0$,
\begin{equation}\label{i:exchange}
 \left|\sum_{o\in\mathcal O,\,\bar o\in\bar{\mathcal O}}
 \E\left[\phi(\Delta/Q)
        \big(X_o\bar Y_{\bar o}-Y_o\bar X_{\bar o}\big)\right]\right|
       \le C n^{-c_2}\,.
\end{equation}
Indeed, assuming these estimates, set
\begin{equation}\label{i:coefficient}
 \Gamma_{n,t}=\sum_{\bar o\in\bar{\mathcal O}}\E[\bar X_{\bar o}]\,.
\end{equation}
The reference problem satisfies~\eqref{h:spacing} for large~$n$. Thus~\eqref{i:sumY} with test~$1$ gives~$\sum_{\bar o}\E[\bar Y_{\bar o}]=1+O(n^{-c_1})$, and~\eqref{i:mass} bounds both~$|\Gamma_{n,t}|$ and~$\sum_o\E[|X_o|]$ by~$C_\epsilon n^\epsilon$. By independence the signed sum inside~\eqref{i:exchange} is
\begin{equation*}
 \bigg(\sum_o\E[X_o\phi(\Delta/Q)]\bigg)\sum_{\bar o}\E[\bar Y_{\bar o}]
 -\Gamma_{n,t}\sum_o\E[Y_o\phi(\Delta/Q)]\,.
\end{equation*}
Apply~\eqref{i:sumX} and~\eqref{i:sumY} to the unbarred sums. The total error is~$O(n^{-c_1+\epsilon})$, giving~\eqref{R} with~$\epsilon<c_1/2$.

An exchange satisfying Proposition~\ref{i:equal} for each region and its new copy reverses the sign of the parentheses in~\eqref{i:exchange}. Sections~\ref{l:sec}--\ref{m:sec} control exceptions with weight~$\Lambda_o\bar\Lambda_{\bar o}$ and prove~\eqref{i:sumX}--\eqref{i:mass}. Sections~\ref{v:sec} and~\ref{y:sec} construct the matching regions. Section~\ref{x:sec} chooses the exchange so as to preserve the law and control the change in~$\Delta/Q$.

\section{Geometry on many nested intervals}\label{l:sec}

An estimate with small failure probability at any fixed site may fail at a site chosen by the paths. Instead we will obtain bounds with a fixed constant at most radii, simultaneously at every site. We first test independent intervals on either side of a cut, then join them, allowing larger errors very close to the cut and far from it.

\subsection{One interval of layers}

Extend past the end cuts by independent layers as needed. Fix~$|t|\le5/4$ and a line of slope~$t$ through~$o$. Recall that~$K(l,w)=l e_t(w/l)$, $Y(x)=P(x-o)$ and
\begin{equation*}
 H^{(l)}(x,y)=2+(|Y(x)|+|Y(y)|)/W_l\,.
\end{equation*}
Write~$S(x,y)$ for the minimum reduced cost between cuts. On an interval~$I$ of whole layers of total length~$h_I\le2N_*$ use three estimates for small fixed~$\epsilon>0$.
\begin{enumerate}
\item For every walk from~$x$ to~$y$ staying in a subinterval of~$I$ of length~$l\ge L$, including portions of layers, require
\begin{equation}\label{l:lin}
 A(\pi)\ge c_1 |P(y-x)|/Q_l-E\,.
\end{equation}
The endpoints need not be in increasing time order.
\item For all cut pairs in~$I$ with~$l=y_1-x_1\ge L$, $w=P(y-x)$, require
\begin{equation}\label{l:shape}
 S(x,y)\ge (1-\epsilon)K(l,w)-E\,.
\end{equation}
\item For the same pairs with~$|w|\le u_* l$ require
\begin{equation}\label{l:up}
 S(x,y)\le (1+\epsilon)K(l,w)+E\,.
\end{equation}
\end{enumerate}
Here~$u_*$ is as in~\eqref{g:above}, taken at most~$1/4$.

\begin{lemma}\label{l:one}
One can take in~\eqref{l:lin}--\eqref{l:up} the common error
\begin{equation}\label{l:sub}
 E=C_\epsilon\left(Z_I+\log(2+h_I/l)+\log H^{(l)}(x,y)\right)^{C_\epsilon} Q_l
\end{equation}
with a variable~$Z_I=Z_I(o,t)\ge1$ measurable using only the ordinary weights in~$I$. Its stretched exponential tail bound is uniform in~$o,t$ and~$I$.
\end{lemma}

\begin{proof}
First test on time intervals of length at most~$8s$, $L\le s\le2N_*$. For~\eqref{l:lin} use units at~$s$ for all walks therein. Apply~\eqref{d:amp} to their projections from cells of sides~$s,W_s$ at parameter~$z+C_1\log(2+|i|)$ for transverse index~$i$. Sum over cells. For~\eqref{l:shape}--\eqref{l:up} take~$s\le l\le4s$ and apply the free bounds of Lemma~\ref{g:cost}. Use a free extension only to bound probabilities.

For the layered upper bound we have per pair
\begin{equation}\label{l:price}
 \PP\big(S(x,y)+\ell_t(y-x)-T(x,y)>v Q_s\big)
       \le C\exp(-c(n+v)^\omega)\qquad(v\ge1)\,.
\end{equation}
For~$v\le n$ use~\eqref{h:pinned}, valid up to~$16N_*$ with error~$O(n^{1/12})=o(Q_L)$. For~$v>n$ prescribe a walk of length~$O(s)$ along the chord rounded at the cuts and use~$n Q_L\gg N_*$. Test at~$v=C(z+\log(2+|i|))^C$ and sum over polynomially many pairs per initial cell and all~$i$.

Thus at scale~$s$ the error is~$C_\epsilon(z+\log H^{(s)})^{C_\epsilon} Q_s$ outside probability~$C_\epsilon \exp(-c_\epsilon z^\omega)$. For~$s=2^j L$ cover~$I$ by intervals of step~$s$ and length~$8s$ truncated to~$I$. Every subinterval of length in~$[s,2s]$ is covered with comparable units. Increase parameters by~$C\log^{2/\omega}(2+h_I/s)$ and sum. Take~$Z_I$ the first positive integer passing the layered tests on these covering intervals, expressed in the units at their dyadic scales. They concern only countably many finite walks and endpoint pairs in~$I$. Hence this choice is measurable and uses no weight of the free extension.
\end{proof}

\subsection{Joining the intervals at a cut}

Fix a cut site~$o$ and use~$Y(x)=P_o(x)=P(x-o)$. On either side of its time cut take independent intervals of layers at time distances
\begin{equation}\label{l:shell}
 [0,L]\,,\quad [L,2L]\,,\quad[2L,4L]\,,\quad \ldots
\end{equation}
stopping after covering distances~$N_*$. Put
\begin{equation}\label{l:weight}
 \chi(s,r)=\max(s/r,r/s)\,,\qquad
 Z_r=\max_I Z_I\,\chi(h_I,r)^{-\lambda}\,,
\end{equation}
where~$\lambda>0$ is fixed and small, $r$ a radius about~$o$ and~$I$ as in~\eqref{l:shell}. Summation gives a uniform stretched exponential tail for~$L\le r\le N_*$.

\begin{lemma}\label{l:joined}
Fix~$0<\gamma<\rho/4$, $0<\epsilon<1/10$ and use a sufficiently small relative tolerance in Lemma~\ref{l:one}. There is~$\lambda>0$ such that~\eqref{l:lin}--\eqref{l:up} hold within time distance~$s$ of~$o$, for~$L\le s\le N_*$ and~$L\le l\le 2s$, with error
\begin{equation}\label{l:joint}
 E_*(x,y)=C(Z_r+\log H^{(s)}(x,y))^C
      \chi(s,r)^\gamma(1+s/l)^\gamma Q_l\,.
\end{equation}
Use whole layers inside the range and replace~$u_*$ by~$u_*/2$ for the upper estimate.
\end{lemma}

\begin{proof}
Cut at the boundaries of~\eqref{l:shell}. Write~$b_i$ for the lengths used in~$I_i$, counting all layers occupied for portions with ends inside layers, at most~$l+2L$ in all. Directed transitions prevent returns. Only two end intervals can be partial, so for every~$\theta>0$,
\begin{equation}\label{l:geom}
 \sum_i (b_i/l)^\theta\le C_\theta\,.
\end{equation}

Write~$w_i$ for the transverse increments, $T_0=\sum_i |w_i|/W_l$ and~$H=H^{(s)}(x,y)$. Every cut offset divided by~$W_s$ is at most~$H+2 T_0$, since~$l\le2s$. Also~$W_s/W_{b_i}\le s/b_i$ and~$b_i\le h_{I_i}\le s$ for every contributing interval. Thus
\begin{equation*}
 Z_{I_i}\le Z_r\big(\chi(s,r)s/b_i\big)^\lambda\,.
\end{equation*}
Write~$V=\chi(s,r)^\gamma(1+s/l)^\gamma$. It follows from~\eqref{l:sub} that the sum of errors is at most
\begin{equation}\label{l:errors}
 C (Z_r+\log(H+T_0))^C V^{1/3} Q_l\,.
\end{equation}
Indeed choose~$\lambda$ so the powers of~$\chi(s,r)s/b_i$ after~\eqref{l:sub}, including logarithms, are at most~$\gamma/3$. Use~$Q_{b_i}\le C(b_i/l)^\rho Q_l$ for~$b_i\le3l$ by~\eqref{w:growth} and sum by~\eqref{l:geom}. Bounding powers of~$\log(2+T_0)$ by~$C(1+\sqrt{T_0})$ gives, for any~$\theta>0$, an upper bound
\begin{equation*}
 \theta T_0 Q_l+C_\theta(Z_r+\log H)^{C_\theta} V Q_l\,.
\end{equation*}

In~\eqref{l:lin} the linear terms sum to at least~$c_2 T_0 Q_l$, absorbing the first error. For~\eqref{l:shape} use
\begin{equation*}
 \sum_i K(b_i,w_i)\ge K(l,w)\,,\qquad
 \sum_i K(b_i,w_i)\ge c_3 T_0 Q_l-C Q_l\,.
\end{equation*}
The first follows by convexity. For the second, $e_t(v)\ge c_3|v|/Q_l$ for~$|v|\ge u_l$ by~\eqref{d:both} and convexity. Smaller slopes contribute at most~$W_l$ to absolute increments. Use a small fraction of the second bound to absorb~$\theta T_0 Q_l$, starting with relative tolerance below~$\epsilon/4$.

For~\eqref{l:up} round the chord at each cut. Slopes obey the upper test and the sum of reduced norms changes by~$O(1)$ per cut, absorbed by~\eqref{l:geom} and~\eqref{w:growth}. In~\eqref{l:errors} use~$H+2$ in place of~$H+T_0$ and concatenate.
\end{proof}

For fixed~$0<\lambda_1<\lambda_2<1/20$ consider the set
\begin{equation}\label{l:radii}
 \mathcal D(\lambda_1,\lambda_2)=
 \{r=2^j L:n^{1-\lambda_2}\le r\le n^{1-\lambda_1}\}
\end{equation}
of radii with integer indices. In particular~$r/L$ grows at a power rate.

\begin{lemma}\label{l:freq}
Given~$\delta_0,D>0$, there is~$Z$ such that outside probability~$C n^{-D}$ every cut site~$o$ in~$[-n^3,n^3]^2$ has~$Z_r\le Z$ on at least a fraction~$1-\delta_0$ of~\eqref{l:radii}.
\end{lemma}

\begin{proof}
A single interval~$I$ can contribute at most
\begin{equation*}
 V_I=\one_{\{Z_I>Z\}}\big(2+2\lambda^{-1}\log_2(Z_I/Z)\big)
\end{equation*}
to the number of exceptional radii. For every fixed~$a>0$, $\E[\exp(aV_I)]\to1$ uniformly as~$Z\to\infty$ by the tail bound. There are~$O(\log n)$ independent intervals and at least~$c(\lambda_1,\lambda_2)\log n$ radii. Apply the exponential moment bound, choosing~$a$ large then~$Z$, and sum over sites.
\end{proof}

\subsection{Contraction from one length to half that length}\label{l:contract}

For three visits to cuts with consecutive time increments~$l,l$ denote the transverse increments by~$w_1,w_2$. Set
\begin{equation*}
 X=|w_1|/W_l\,,\qquad X'=|w_1+w_2|/W_{2l}\,.
\end{equation*}
Assume~$|w_j|/l\le u_{**}$ for a fixed sufficiently small~$u_{**}<u_*/2$. Take
\begin{equation*}
 \rho_1<\rho_2<\rho_3<1
\end{equation*}
with~$\rho_1$ from~\eqref{g:shrink}. If~$X\ge1$ and~$X\ge\rho_2 X'$, then
\begin{equation}\label{l:jensen}
 K(l,w_1)+K(l,w_2)-K(2l,w_1+w_2)\ge c_4 E_l(X)\,.
\end{equation}
The average relative slope has absolute value at most~$(\rho_1/\rho_2)X u_l$, the first one~$X u_l$. Thus the ordered chord slopes~$a_1\le a_2$ differ by at least~$2(1-\rho_1/\rho_2)X u_l$ and lie within~$3X u_l$ of~$t$. Here is the integration in~\eqref{g:jensen} for these equal lengths. The linear terms cancel and the difference on the left of~\eqref{l:jensen} is
\begin{equation*}
 l\int_{a_1}^{a_2}\min(v-a_1,a_2-v)\,\varsigma(\diff v)\,.
\end{equation*}
On the middle third the integrand is at least~$c X u_l$. By doubling, this third has mass comparable to that of~$[t-X u_l,t+X u_l]$. Apply~\eqref{d:both} to obtain~$c l\dd_t(X u_l)=c E_l(X)$. All three costs are at most~$C E_l(X)$ by~\eqref{d:power}, so small~$\epsilon$ costs at most half this gain.

Each portion between cuts inherits the slack~$b$ for the walk's endpoints by replacement. Comparing lower tests on the parts to an upper test on the whole gives
\begin{equation}\label{l:iterate}
 X\le \rho_2 X'+C\big(1+(b+E_1+E_2+E_3)/Q_l\big)\,,
\end{equation}
where~$E_i$ are the three additive errors. In the case of~\eqref{l:jensen} use~$E_l(X)\ge c X Q_l$ and in the remaining cases the bound holds directly. We may instead take~$X=|w_2|/W_l$, which handles the reverse direction of travel from a specified visit. Fix~$\gamma$ for Lemma~\ref{l:joined} so small that
\begin{equation}\label{l:gamma}
 0<\gamma<\frac{\rho}{10(\alpha_++2)}\,,\qquad 2^{2\gamma}\rho_3<1\,,
\end{equation}
and then fix~$\lambda$ in~\eqref{l:weight}. These choices use just the law and the slope range.

\subsection{Motion and continuity at one radius}

For a cut site~$o$ write
\begin{equation}\label{l:coords}
 u(x)=(x_1-o_1)/r\,,\qquad y(x)=P_o(x)/W_r\,.
\end{equation}
Use cost unit~$Q_r$. For~$B\ge2$ set~$C_B^*=C_B(1+Z_r)^{C_B}$ and~$\alpha=\rho/2$.

\begin{proposition}\label{l:compact}
For~$L\le r\le N_*/(2B)$ the following hold in~$[-B,B]^2$ at scale~$r$.
\begin{enumerate}
\item Minimum costs between cuts at time separation at least~$1/B$ are bounded in absolute value by~$C_B^*$. Moving one endpoint transversely by at most~$v\le1$ within the square changes the minimum by at most~$C_B^*(v+L/r)^\alpha$.
\item For walks with endpoints in the square and cost at most~$B$, all heights and subwalk costs are bounded in absolute value by~$C_B^*$. Visits within time~$v\le1$ of each other differ in height by at most~$C_B^*(v+L/r)^\alpha$.
\end{enumerate}
\end{proposition}

\begin{proof}
Below, $C_B^*$ may increase as a polynomial in~$1+Z_r$. Increase the time range by~$L$ to include full layers if necessary. Lemma~\ref{l:joined} and~\eqref{g:upper} give the first absolute cost bound as slopes are small for large~$n$. In the second assertion allow any fixed polynomial in~$1+Z_r$ as cost bound.

Split at maximum absolute scaled height~$M_0$. By~\eqref{l:lin} and~\eqref{l:joint} at lengths comparable to~$B r$ the cost is at least
\begin{equation*}
 c_B M_0-C_B(Z_r+\log(2+M_0))^{C_B}\,.
\end{equation*}
Thus~$M_0\le C_B^*$. Lower tests on any subwalk and both complementary parts bound its absolute cost. Between visits within time~$vr$ the subwalk stays in layers of total length~$L\le l\le vr+2L$. By~\eqref{l:lin} and~\eqref{w:growth} physical transverse change is at most
\begin{equation*}
 C_B^*\big(Q_r Q_l+(1+r/l)^\gamma W_l\big)\le C_B^* W_r(v+L/r)^\rho\,.
\end{equation*}

For endpoint changes assume~$1+Z_r\le n^{c_*}$ with~$c_*$ small depending on~$B$, since otherwise the absolute cost bounds suffice upon increasing the polynomial as~$r/L\le n$. Every cut portion of a minimizer has relative slope at most~$u_{**}$. Otherwise~\eqref{l:shape} gives cost at least~$c l$ less the additive error by strict convexity, while both error and cost are bounded by~$C_B^*(1+r/l)^\gamma Q_r=o(L)$.

For the displacement~$w_l$ from the initial endpoint to a cut at distance~$l$, iterate~\eqref{l:iterate} at~$l,2l,\ldots$ until reaching half the total length, where the walk bound applies. Use~\eqref{l:joint} with time radius~$(B+1)r$. The additive terms divided by their~$Q_l$ are at most~$C_B^*(1+r/l)^\gamma$. Summing gives
\begin{equation}\label{l:speed}
 |w_l|\le C_B(1+Z_r)^{C_B}(1+r/l)^\gamma W_l\,.
\end{equation}
The same holds from the terminal endpoint.

Take~$v+L/r<1/(4B)$, otherwise use absolute bounds. For the first positive multiple~$l$ of~$L$ at least~$vr$ we have~$v W_r\le W_l$. Change the start by at most~$v W_r$ and replace the piece to the same site at time~$l$. Its relative slope is at most~$u_{**}+u_l\le u_*/2$. Lemma~\ref{l:joined},~\eqref{l:speed} and~\eqref{g:upper} bound the increase in physical reduced cost by
\begin{equation*}
 C_B(1+Z_r)^{C_B}(1+r/l)^{\gamma \alpha_+}Q_l
 \le C'_B(1+Z_r)^{C'_B} Q_r(v+L/r)^{\rho/2}\,.
\end{equation*}
Use the reverse comparison and repeat at the other end.
\end{proof}

For later use the same lower tests give a scaled bound~$-C_B^*$ on any walk between sites of the square. For scaled time difference at most~$v\le1$ it improves to
\begin{equation}\label{l:short}
 -C_B^*(v+L/r)^\alpha
\end{equation}
by~\eqref{l:lin} with~$L\le l\le vr+2L$. Between cuts at equal transverse position up to rounding~\eqref{l:up} gives the corresponding positive upper bound.

For modified layers take the larger~$Z_r$ for the two fields. The walk bounds and~\eqref{l:short} allow the displacement of Definition~\ref{i:options}. Split at the displacement and include both heights in the maximum. The linear terms still control that maximum up to an additive constant since~$d/W_r\le C(L/r)^{2\rho}$, also absorbed in the motion bound. For~\eqref{l:short} first assume nonpositive cost to bound height at the split. Changes outside the interval leave these bounds intact.

\subsection{Connections inside a layer}\label{l:ends}

With overwhelming probability every site in~$[-n^4,n^4]^2$ in either layer copy admits connections from the initial and to the final face at the rounded heights on its line of slope~$t$, with reduced cost at most~$\mathcal L_n Q_L$ and offset at most~$\mathcal L_n W_L$. This includes any polynomial list of fixed modifications.

At time differences~$l\ge2$ use~\eqref{g:compact} in the shorter strip, for~$l=1$ a horizontal edge and a bounded vertical piece in the interior column, for~$l=0$ the empty connection. Split at maximum offset and use~\eqref{l:lin} and~\eqref{l:sub} at length~$L$, absorbing the logarithm. Sum over sites and modifications, each with the original law. Thus at~\eqref{l:radii} these connections have upper cost and motion~$o(1)$ in scaled units. In a bounded square with bounded~$Z_r$ we can join even sites inside layers at fixed positive scaled time separation with cost and transverse range bounded, using Proposition~\ref{l:compact} between the resulting cuts.

\subsection{Walks with a tilted free terminal}

Use now the tilt~$q$ of~\eqref{h:window}, and set~$t'=t_q$. Denote the quantities defined using~$t'$ by primes. On any interval of whole layers in~$[0,N]$ consider the problem with fixed start at the initial cut and any height at the terminal cut, minimizing~$A'$. This is equivalent to using the terminal price in~\eqref{i:H} and minimizing~$A$, up to an additive constant at each start.

\begin{proposition}\label{l:whole}
Fix~$A_0>0$. With overwhelming probability the following holds for all such intervals, starting heights in~$[-n^3,n^3]$ and~$L\le s_0\le N$. On a walk of slack at most~$(\log n)^{A_0}Q'_{s_0}$ every portion~$\pi$ between cuts at time distance~$s\ge s_0$, with displacement~$w$, satisfies
\begin{equation}\label{l:all}
 |P'(w)|\le \mathcal L_n W_s'\,,\qquad |A'(\pi)|\le \mathcal L_n Q_s'\,.
\end{equation}
For~$s_0=L$ the walk in each layer stays within transverse distance~$\mathcal L_n W_L'$ of the line of slope~$t'$ from its starting site. For lengths at most~$n$ these bounds also hold in unprimed units.
\end{proposition}

\begin{proof}
Use~\eqref{l:sub} in primed units on~$[0,N]$ with line through the start, summing over starts with polylogarithmic parameters. At full length~$l$ the central competitor costs at most~$\mathcal L_nQ_l'$ by~\eqref{l:up}, hence so does the walk. Thus~\eqref{l:lin} controls terminal displacement up to~$\mathcal L_n W_l'$, absorbing the logarithm. Splitting at visits gives position and absolute subwalk cost bounds at this scale. By~\eqref{l:shape} all cut portions have slopes within~$u_{**}$ of~$t'$ since~$\mathcal L_n Q_N'=o(L)$.

Double the specified portion by adjoining an equal length on either side while possible. At stopping it occupies at least a third of the whole length. Apply~\eqref{l:iterate} in reverse order. Errors in~\eqref{l:sub} in the corresponding units are polylogarithmic since locations are polynomially bounded. So is slack by monotonicity of~$Q'_s$. This proves the displacement bound. Use~\eqref{l:shape},~\eqref{l:up} and replacement for cost. Split in a layer for visits when~$s_0=L$.

Finally use~\eqref{h:tilts} and~$u_n\le u_s$ for~$s\le n$. The additional displacement is at most~$Cs u_n\le C W_s$, and the change in the linear form on the displacement is at most
\begin{equation*}
 s e_t(t'-t)+|q-p|\,|P'(w)|\le \mathcal L_n Q_s
\end{equation*}
by~\eqref{g:upper}. This proves the last assertion.
\end{proof}

The probability bounds are uniform for each fixed tilt~$q$ in~\eqref{h:window}. They hold simultaneously for any prescribed polynomial list of such tilts and fields with the layered product law, by a union bound. There are only finitely many lengths~$s$ between cuts. For each, the largest tolerance needed for~$s_0\le s$ is the one at~$s_0=s$ by monotonicity of~$Q_s'$. For an option at fixed start undo its displacement by translating its independent future with the fixed modified layer when required. For each fixed choice this preserves the law and shifts terminal price by a constant. Restoring the displacement adds at most~$d$ to transverse errors and costs zero.

\subsection{A walk passing near the center}\label{l:local}

We remove the logarithms near a specified visit. Fix~$B\ge2$ and~$Z,R,A_0$. Take~$r$ in~\eqref{l:radii}, $0<\upsilon<\lambda_1/2$ and~$s_*=r n^\upsilon$.

\begin{lemma}\label{l:center}
Suppose~$Z_r\le Z$ at~$o$. An ordinary walk with slack at most~$B Q_r$ for its endpoints visits a cut at~$o'$ with~$|u(o')|\le1$, $|y(o')|\le R$. Consider either side of~$o'$ on which the walk extends at least~$2s_*$ and its transverse displacement from~$o'$ at cut distances~$s\in[s_*,2s_*]$ is at most~$(\log n)^{A_0}W_s$.
 
On each such side up to distance~$B r$ the scaled heights and subwalk costs are bounded in absolute value by~$C$. The motion over scaled times at most~$v\le1$ is bounded by
\begin{equation}\label{l:motion}
 C(v+L/r)^\alpha\,.
\end{equation}
For large~$n$ the constant depends only on~$B,Z,R$ and the law.
\end{lemma}

\begin{proof}
Double a multiple~$l$ of~$L$ in~$[r,2Br]$ up to the first~$s\in[s_*,2s_*]$, always starting from~$o'$, say forward. The assumed displacement gives relative slope~$o(1)$ by~\eqref{f:rough}. Use Lemma~\ref{l:joined} with time radius~$2s$. By~\eqref{g:upper},~\eqref{l:up} and slack the whole portion costs at most~$C \mathcal L_n (s/r)^\gamma Q_s$. Split at maximum offset and apply~\eqref{l:lin}. The offset in units~$W_s$ is bounded by~$C \mathcal L_n (s/r)^\gamma$ times a fixed power of the logarithm of two plus itself, hence is polynomially bounded. Lower bounds on both complementary pieces now bound each cut portion's cost above by~$C \mathcal L_n (s/r)^\gamma Q_s$. These costs and all additive errors in~\eqref{l:shape} are bounded by
\begin{equation*}
 C \mathcal L_n(N_*/L)^{2\gamma} Q_{N_*}=o(L)\,.
\end{equation*}
Thus all cut portions have relative slope at most~$u_{**}$, as desired.

At a step of length~$j$ to~$2j$ write~$X_j$ for the absolute displacement divided by~$W_j$. Use the actual time radius~$3j$ in~\eqref{l:joint}. The initial offset is at most~$R W_j$, so the logarithm has argument bounded by~$C_R(2+X_j+X_{2j})$. The slack divided by~$Q_j$ is at most~$B$. By~\eqref{l:iterate},
\begin{equation*}
 X_j\le\rho_2 X_{2j}+C (j/r)^\gamma
                 (1+\log(2+X_j+X_{2j}))^C\,.
\end{equation*}
Absorb a sufficiently small multiple of~$X_j+X_{2j}$ from the last term as in~\eqref{l:errors}. This gives
\begin{equation*}
 X_j\le \rho_3 X_{2j}+C (j/r)^{2\gamma}\,.
\end{equation*}
Summing gives bounded~$X_l$ by~\eqref{l:gamma}, since the last factor~$(\log n)^{A_0}$ is multiplied by a negative power of~$n$. Use a cut just beyond distance~$Br$ and~\eqref{l:up} with replacement to bound cost to this cut. Apply Proposition~\ref{l:compact}. Reverse using the second choice in~\eqref{l:iterate}.
\end{proof}

For centers at distance at least~$3r n^\upsilon$ from either end with~$Z_r\le Z$, the conclusion holds with overwhelming probability simultaneously for all ordinary walks of priced slack~$Q_r$ in either problem of Section~\ref{i:sec} with such a visit. Indeed the same slack holds at their prescribed start. Use Proposition~\ref{l:whole} with~$s_0=r$ and~\eqref{h:tilts}. The constant for~$R=1$ is independent of any larger range where the lemma is also applied.

\section{How many places can two paths approach?}\label{e:sec}

As the lag and layer in~\eqref{i:X} vary, we count places where \emph{some} nearly optimal pair can approach. A local change forces all such pairs to meet in a short strip while keeping the disjoint prefixes of one pair. This leaves only boundedly many possible strips.

For this section and the next take two layered problems of the form
\begin{equation}\label{e:value}
 U_J^*=\inf_{\pi:a\to b}\{f_J(a)+A(\pi)+g_J(b)\}\,,\qquad J=1,2\,.
\end{equation}
Prices at the two exterior faces are separate, real or~$+\infty$, with both infima finite almost surely. Measure slack from the respective infimum.

Let~$r\le N_*$ be a multiple of~$L$ with~$r/L$ large. Take a finite family~$\mathcal Z$ of sites~$z=(u,y)$ on cuts at least~$20r$ from either end. Require at most~$D_*$ per rectangle of sides~$r,W_r$ in coordinates~$(v_1,P(v))$. Put
\begin{equation}\label{e:box}
 \mathcal Q_z=\{v:u\le v_1\le u+r,\ |P_z(v)|\le4 W_r\}\,,\qquad
 P_z(v)=P(v-z)\,.
\end{equation}
Use just the indicated layers and edges with both endpoints in the box. A segment may start and end at arbitrary sites in the appropriate layer copies. Intersections below mean common ordinary edges.

Fix~$C_0\ge10$. Let~$E_z(C_0)$ require two walks, one for each problem, as follows.
\begin{enumerate}
\item They have slack at most~$C_0 Q_r$. They have no common ordinary edge before the cut at~$u-4r$.
\item In the layers of~$[u-20r,u+20r]$ both walks lie in~$|P_z|\le C_0 W_r$.
\item On either walk write~$a_J,b_J$ for its sites at cuts~$u-2r,u+2r$. The part between them has reduced cost at least~$-C_0 Q_r$. There are walks from~$a_J$ to every site~$v$ of~$\mathcal Q_z$ and from~$v$ to~$b_J$, each of reduced cost at most~$C_0 Q_r$ and staying in~$|P_z|\le C_0 W_r$.
\end{enumerate}

We may fix arbitrary nonnegative weights outside the union of the boxes, and prices given these outside data. Use independent weights of law~$\nu$ on the union of the boxes, requiring finiteness of the two infima under this law.

\begin{proposition}\label{e:moment}
For every integer~$j\ge1$ and~$\epsilon>0$ there are events~$G_z$, each using only the ordinary weights of~$\mathcal Q_z$, such that
\begin{equation}\label{e:mom}
 \PP(G_z)\ge1-\epsilon\,,\qquad
 \E\left[\left(\sum_{z\in\mathcal Z}\one_{E_z(C_0)\cap G_z}\right)^j\right]\le C\,.
\end{equation}
The tests can be specified without using the prices, the choice of other boxes or the fixed data. The bound and the lower thresholds for~$n,r/L$ depend only on~$C_0,D_*,j,\epsilon$ and the law.
\end{proposition}

\subsection{Decreasing weights in a finite set}

We use the coupling of Section~\ref{q:test} several times. It will be important to keep the original input, try several changes on it and test each output. We give the construction by successive conditional quantiles, using the randomized version of the Rosenblatt transformation~\cite{Ros,Brock} to accommodate atoms.

\begin{lemma}\label{e:sampler}
Let~$G$ be a decreasing event of positive probability on a finite set of edges. There is a measurable function of their weights and fresh independent uniforms which decreases weights coordinatewise and leaves all other edges fixed. On product input the output has the law conditioned on~$G$. For a fixed collection of disjoint sets the simultaneous change with separate uniforms has density bounded by the product of the reciprocal probabilities.
\end{lemma}

\begin{proof}
Order the edges. Write~$F$ for the distribution function of one weight. For each input~$x$ and its fresh uniform~$v$ form
\begin{equation*}
 u=F(x-)+v\big(F(x)-F(x-)\big)\,.
\end{equation*}
On product input these are independent uniforms, with~$x=F^{-1}(u)$ almost surely for the left quantile. Indeed an atom spreads its mass uniformly over its quantile interval and the remaining levels are given by~$F$ itself.

Given the already generated output coordinates, let~$g(y)$ be the probability of~$G$ with those coordinates and next value~$y$ fixed, integrating the remaining coordinates with the original law. Use the quantile at~$u$ of
\begin{equation*}
 \frac{g(y)\,\nu(\diff y)}{\int g\,\diff\nu}\,.
\end{equation*}
The function~$g$ is nonincreasing, so this quantile is at most~$F^{-1}(u)$. The distribution functions are measurable in the preceding coordinates and rational levels suffice to take the inverses. Successive conditioning gives the claimed output law. On exceptional inputs or histories where the rule is undefined or would increase a weight, keep the input there. This affects a null set. The density on the given set is~$\one_G/\PP(G)$, and for disjoint sets the densities multiply.
\end{proof}

\subsection{One saving in a short strip}

A segment's saving is~$-A(\pi)$. For~$L\le l\le N_*$ a multiple of~$L$, with probability at least~$c_1>0$ there is a layered crossing between given sites within one vertical unit of a line of slope~$t$ satisfying
\begin{equation}\label{e:trial}
 A(\pi)\le -c_1 Q_l\,,\qquad \text{vertical distance from the line}\le C_1 W_l\,.
\end{equation}
Use~\eqref{g:trial} and~\eqref{h:pinned} with error~$o(Q_l)$. For the range split at an extreme visit and use~\eqref{l:lin},~\eqref{l:sub} in the crossing interval, taking~$C_1$ large.

Use a band of whole layers starting at~$u$ with length at most~$r/2$, to be specified. Within this band put
\begin{equation}\label{e:bands}
 \mathcal N_0=\{|P_z|\le W_r\}\,,\qquad \mathcal N_1=\{|P_z|\le3 W_r\}\,.
\end{equation}
The next lemma is the analogue of Proposition~\ref{r:onevstwo} at the fluctuation scale. A choice among finitely many thresholds takes the place of the rate function. The input to the test is the full field in~$\mathcal N_1$. We change only~$\mathcal N_0$, using its own weights and fresh uniforms as in Lemma~\ref{e:sampler}. The surrounding weights in~$\mathcal N_1$ enter the test unchanged. Here all constants may depend on~$M_0,\xi$ and the law.

\begin{lemma}\label{e:make}
Given~$M_0\ge1$ and~$\xi>0$, one can choose such a band and change, a constant~$H_{\max}$ and a deterministic~$h\in[2M_0 Q_r,H_{\max} Q_r]$ as follows. On an input event~$G_z^*$ in~$\mathcal N_1$ of probability at least~$1-\xi$, the output satisfies all three conditions with conditional probability at least~$1/2$.
\begin{enumerate}
\item Some segment in~$\mathcal N_0$ has saving at least~$h$. Every segment in~$\mathcal N_1$ has saving at most~$H_{\max} Q_r$.
\item No two edge-disjoint segments in~$\mathcal N_1$ both have saving at least~$h-M_0 Q_r$.
\item In~$\mathcal N_1$ a segment joining~$\mathcal N_0$ to~$|P_z|\ge3W_r-2$ in either order has reduced cost at least~$4H_{\max} Q_r$.
\end{enumerate}
\end{lemma}

\begin{proof}
Choose~$B,D\ge2$ in that order, then a large integer~$k_1$. For a fixed integer~$J$ specified below take the largest multiple~$s$ of~$JL$ satisfying the first inequality in
\begin{equation}\label{e:pick}
 D k_1 W_s\le W_r\le 2D k_1 W_s\,.
\end{equation}
By~\eqref{w:growth}, $s\le r/(D k_1)$ while some small fixed multiple of~$r$ qualifies. For large~$r/L$, $s\ge JL$ and~$W_{s+JL}/W_s\le1+JL/s$ gives the other inequality. Use band length~$k_1 s$. Then
\begin{equation}\label{e:gain}
 \sqrt{k_1/(2D)}\le k_1 Q_s/Q_r\le\sqrt{k_1/D}\,.
\end{equation}

Write~$F(a)$ for the probability of a segment in~$\mathcal N_0$ of saving at least~$a k_1 Q_s$. For~$B\le a\le2B$,
\begin{equation}\label{e:F}
 \exp(-C_B k_1)\le F(a)\le \exp(-c_2 k_1)
\end{equation}
with~$C_B,c_2$ independent of~$D$. Indeed for large~$B$ use~\eqref{d:span} with~$v=1$ on projected walks, taking~$k_1$ large to absorb~$O(D k_1^2)$. Conversely concatenate~$k_1 J$ independent trials~\eqref{e:trial} at length~$s/J$ on the given line with common rounding. They save at least~$c_1 k_1\sqrt J\, Q_s$. Fix~$J$ large depending on~$B$. By~\eqref{e:pick} they fit inside~$\mathcal N_0$.

Apply~\eqref{d:span} with larger fixed~$v$ in~$\mathcal N_1$. Outside probability~$\exp(-3 C_B k_1)$ every segment costs at least~$-B_1 k_1 Q_s$ for~$B_1\ge2B$ depending only on the law and~$B$. Choose~$D$ large after~$B_1$ so all segments of span at least~$W_r/2$ then cost at least~$8B_1 k_1 Q_s$, by~\eqref{e:pick}. Consequently
\begin{equation}\label{e:wider}
 \PP(\text{a segment in }\mathcal N_1\text{ has saving at least }a k_1 Q_s)
        \le C F(a)+\exp(-3 C_B k_1)\qquad(B\le a\le2B)\,,
\end{equation}
since every shorter transverse range fits in one of boundedly many integer translates of~$\mathcal N_0$ spaced by~$\lfloor W_r/2\rfloor$.

There exist~$\theta>0$ depending only on~$B,C_B,c_2$ and some~$a\in[B+\theta,2B]$ such that
\begin{equation}\label{e:choose}
 F(a-\theta)^2\le \exp(-c_2 k_1/2) F(a)\,.
\end{equation}
Subdivide~$[B,2B]$ into sufficiently many equal intervals of length~$\theta$. Some increase of~$-\log F$ between consecutive endpoints is at most~$c_2 k_1/2$ by~\eqref{e:F}. Use the right endpoint for~$a$ and~$-\log F(a-\theta)\ge c_2 k_1$. In particular we need no continuity of~$F$ at the chosen threshold.

Take~$h=a k_1 Q_s$, $H_{\max}=B_1\sqrt{k_1/D}$ and~$k_1$ large for~$\theta k_1 Q_s\ge M_0 Q_r$, $h\ge2M_0 Q_r$ by~\eqref{e:gain}. Condition on the event in~$\mathcal N_0$ defining~$F(a)$. The preceding span and cost bounds fail with probability at most~$\exp(-2 C_B k_1)$, giving items 1 and 3 since~$8B_1 k_1 Q_s\ge4H_{\max} Q_r$. Failure of item 2 witnesses disjoint occurrence in~\eqref{e:wider} at~$a-\theta$. By~\eqref{e:choose} its conditional probability is at most
\begin{equation*}
 \frac{(C F(a-\theta)+\exp(-3 C_B k_1))^2}{F(a)}\le C'\exp(-c_3 k_1)\,.
\end{equation*}
Take~$k_1$ to make total failure below~$\xi/2$. Apply Lemma~\ref{e:sampler} to the event defining~$F(a)$. The output density is bounded by~$1/F(a)\le \exp(C_B k_1)$. For given weights~$x$ throughout~$\mathcal N_1$ let~$p(x)$ be the integral over the fresh uniforms of the indicator of items 1--3. These tests are measurable by enumeration of finite walks. Since~$\E[1-p]\le\xi/2$, the input event~$G_z^*=\{p\ge1/2\}$ has probability at least~$1-\xi$.
\end{proof}

\subsection{Forcing an intersection while keeping the prefixes}

Apply Lemma~\ref{e:make} with~$M_0=100 C_0$. Let~$F_z(C_0)$ require both of the following.
\begin{enumerate}
\item Some pair of walks, one for each problem, has slack at most~$8 C_0 Q_r$, has no common ordinary edge before~$u-4r$ and satisfies the location bound of item~2 of~$E_z(C_0)$.
\item Any two walks, one per problem, of slack at most~$8 C_0 Q_r$ share an ordinary edge in~$\mathcal Q_z$.
\end{enumerate}
The advantage of this event is the deterministic bound
\begin{equation}\label{e:mult}
 \sum_{z\in\mathcal Z}\one_{F_z(C_0)}\le C(C_0,D_*)\,.
\end{equation}
Indeed two such sites with times~$u\le u'$ must have~$u'-u\le5r$. Otherwise the disjoint pair for the later site must meet in the earlier box too soon. The earlier pair uses an edge of the later box within its location bound, so the transverse difference is at most~$(C_0+4)W_r$. Use the packing assumption.

\begin{lemma}\label{e:effect}
Suppose~$E_z(C_0)$ holds before the change and all three conclusions of Lemma~\ref{e:make} hold after it. Then~$F_z(C_0)$ holds after the change. The drop of either infimum is at most~$(H_{\max}+4C_0) Q_r$. Moreover every old event~$E_w(C_0)$ implies the new event~$E_w(C'_0)$ with~$C'_0=H_{\max}+10 C_0$.
\end{lemma}

\begin{figure}[tb]
\centering
\begin{tikzpicture}[x=1.85cm,y=.334cm,font=\small]
 \fill[window!45] (0,-4) rectangle (1,4);
 \draw[thin,guide] (0,-4) rectangle (1,4);
 \fill[window] (0,-3) rectangle (.5,3);
 \draw[thin,guide,dotted] (0,-3) rectangle (.5,3);
 \fill[saving!18] (0,-1) rectangle (.5,1);
 \draw[thin,guide] (0,-1) rectangle (.5,1);
 \node at (.75,2.54) {$\mathcal Q_z$};
 \node at (.24,2.14) {$\mathcal N_1$};
 \node at (.75,-2.14) {$\mathcal N_0$};
 \draw[thin,guide] (.65,-1.69)--(.24,-.69);
 \foreach \a/\h in {-4/{u-4r},-2/{u-2r},0/u,1/{u+r},2/{u+2r}}{
   \draw[trace] (\a,-5.2)--(\a,-4) (\a,4)--(\a,5);
   \node[below] at (\a,-5.2){$\h$};}
 \foreach \a in {-4,-2,2}{\draw[trace] (\a,-4)--(\a,4);}
 \draw[guide,densely dotted,thick] (-2,-2.6)--(-1.32,-2.42)--(-.6,-3.23)--(.74,-3.61)--(1.46,-2.17)--(2,-2.85);
 \draw[guide,densely dotted,thick] (-2,2.74)--(-1.46,3.27)--(-.67,2.74)--(.77,3.67)--(1.35,2.16)--(2,2.98);
 \draw[pathA] (-4.55,-4.18)--(-3.74,-3.42)--(-3.14,-3.82)--(-2.51,-3.02)--(-2,-2.6)--(-1.4,-1.22)--(-.86,-1.53)--(-.27,-.55)--(.048,-.24) (.453,.33)--(.77,-.73)--(1.12,-.38)--(1.61,-2)--(2,-2.85)--(2.42,-3.42);
 \draw[pathB] (-4.55,3.15)--(-3.62,4.17)--(-3.07,2.62)--(-2.65,3.36)--(-2,2.74)--(-1.58,1.71)--(-1,1.83)--(-.48,.57)--(-.26,.94)--(.048,-.24) (.453,.33)--(.86,1.51)--(1.31,1.28)--(1.62,2.47)--(2,2.98)--(2.42,3.76);
 \draw[saving,line width=2pt,line join=round] (.048,-.24)--(.13,.21)--(.23,.05)--(.29,.52)--(.36,.14)--(.453,.33);
 \foreach \a/\b/\Name in {-2/-2.6/a_1,-2/2.74/a_2,2/-2.85/b_1,2/2.98/b_2}{
    \node[markpoint] at (\a,\b) {};
    \ifdim\b pt<0pt \node[below,fill=white,inner sep=1.5pt] at (\a,\b-.35) {$\Name$};
    \else \node[above,fill=white,inner sep=1.5pt] at (\a,\b+.35) {$\Name$};\fi}
 \draw[flow,guide] (1.14,.33)--(.46,.33);
 \node[right] at (1.08,.33) {saving $H$};
\end{tikzpicture}
\caption{A pair witnessing the first condition of~$F_z(C_0)$. The dotted parts of the old walks can be replaced by connections through the same segment of saving~$H$. Other nearly optimal walks may use different segments. The second condition follows because two disjoint large savings are excluded in~$\mathcal N_1$.}\label{fig:forcing}
\end{figure}

\begin{proof}
Write~$B_0=C_0 Q_r$, $U_J,U'_J$ for old and new infima. For each old witness let~$l_J,r_J$ be its costs up to~$a_J$ and from~$b_J$ including the respective prices. By the intervening lower bound
\begin{equation}\label{e:outside}
 l_J+r_J\le U_J+2 B_0\,.
\end{equation}
Any old prefix ending in~$\mathcal Q_z$ costs at least~$U_J-r_J-B_0$ by connecting to~$b_J$. Any old suffix starting there costs at least~$U_J-l_J-B_0$. Their sum is at least~$U_J-4B_0$, using separate prices. Inserting a segment between two box sites between the given connections likewise shows its old reduced cost is at least~$-4B_0$ even if it leaves the box.

Let~$H$ be the greatest saving after the change among segments from~$\mathcal N_0$ to~$\mathcal N_0$ in~$\mathcal N_1$. This maximum exists by erasing loops, and
\begin{equation}\label{e:H}
 200 B_0\le h\le H\le H_{\max} Q_r\,.
\end{equation}
Any segment between~$\mathcal N_0$ sites in the band leaving~$\mathcal N_1$ has nonnegative new cost. Indeed among successive visits to~$\mathcal N_0$ mark each excursion leaving~$\mathcal N_1$. Up to the vertex before first exit and from the vertex after last return the pieces each cost at least~$4H_{\max}Q_r$ by item 3 since~$|P_z|\ge3W_r-2$ at the side. The middle uses no changed edge and costs at least~$-4B_0$. For~$j\ge1$ excursions the remainder consists of at most~$j+1$ segments in~$\mathcal N_1$, each costing at least~$-H_{\max}Q_r$.

A new walk through~$\mathcal N_0$ has unchanged prefix to first visit and suffix from last. Between them it stays in the band by layer order, with cost at least~$-H$. Conversely keep the old witnesses up to~$a_J$ and from~$b_J$, connecting through a segment attaining~$H$ as in Figure~\ref{fig:forcing}. Connections cost at most~$B_0$ by monotonicity. Thus
\begin{equation}\label{e:cost}
 U_J-4 B_0-H\le U'_J\le U_J+4 B_0-H\,.
\end{equation}
The upper witnesses have slack at most~$8B_0$ with the required disjointness and location. Every walk of this slack must visit~$\mathcal N_0$ and save at least~$H-16B_0\ge h-M_0 Q_r$ between first and last visits. It stays in~$\mathcal N_1$ there by the excursion bound. Item 2 forces intersection.

Keep the witnesses at~$w$. By monotonicity and~\eqref{e:cost} their slack and cost drop are each at most~$(H_{\max}+5C_0)Q_r$. Each part loses at most that amount. This gives the lower bound with~$C'_0$, and the old upper connections remain available.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{e:moment}]
Induct on~$j$, counting the zeroth moment as one with no test. Fix~$C_0$ and use Lemma~\ref{e:make} with~$M_0=100 C_0$, $\xi=\epsilon/2$. Apply the induction hypothesis for moment~$j-1$ with~$C'_0$ of Lemma~\ref{e:effect} and exceptional probability~$\epsilon/2$. Write its tests as~$G_z^-$. Take
\begin{equation*}
 G_z=G_z^*\cap G_z^-\,,\qquad
 Z=\sum_z\one_{E_z(C_0)\cap G_z}\,,\qquad
 Z^-=\sum_z\one_{E_z(C'_0)\cap G_z^-}\,.
\end{equation*}
Apply the change separately to the original input for each~$z$. A change at~$z$ touches only~$\mathcal Q_z$. If~$\mathcal Q_w$ meets it, the two time coordinates differ by at most~$r$ and the transverse coordinates by at most~$8W_r$. This rectangle can be covered by a fixed number of translates of the packing rectangle, so there are at most~$C_4=C D_*$ such~$w$. For every other~$w$ counted in~$Z$, the test~$G_w^-$ is unchanged. On success at~$z$, Lemma~\ref{e:effect} gives the new~$E_w(C'_0)$ at all these sites, even if the old witnesses visited~$\mathcal Q_z$. Thus on~$E_z(C_0)\cap G_z$, with probability at least~$1/2$ over the fresh uniforms, the output satisfies
\begin{equation*}
 F_z(C_0)\,,\qquad C_4+Z^-\ge Z\ \text{of the input}\,.
\end{equation*}
Integrate first over the uniforms, then use the density bound to return to the original law. By~\eqref{e:mult} and induction,
\begin{align*}
 \E[Z^j]
 &=\sum_z\E\big[\one_{E_z(C_0)\cap G_z} Z^{j-1}\big]\\
 &\le C \sum_z \E\big[\one_{F_z(C_0)}(C_4+Z^-)^{j-1}\big]\\
 &\le C'\E[(C_4+Z^-)^{j-1}]\le C''\,.
\end{align*}
\end{proof}

Here is the conditional consequence we will use. Let~$\mathcal F$ represent exterior data as in the proposition, and suppose~$\mathcal F_z\supset\mathcal F$. For an event~$B$ and a fixed~$\theta>0$ put
\begin{equation*}
 D_z=\{\PP(E_z(C_0)\cap G_z\cap B\mid\mathcal F_z)\ge\theta\}\,.
\end{equation*}
Then
\begin{equation}\label{e:project}
 \sum_z\PP(D_z\mid\mathcal F)
 \le C\theta^{-1} \PP(B\mid\mathcal F)^{1/2}\,.
\end{equation}
The sum is at most~$\theta^{-1}\E[Z\one_B\mid\mathcal F]$. Apply Cauchy--Schwarz and~\eqref{e:mom} at~$j=2$.

\section{Encounters at a fine cut}\label{o:sec}

We pass from boxes of width~$W_r$ to a single layer and a window of width~$W_L$. Two uses of Proposition~\ref{e:moment} will be needed. We first shift the boxes in time to make the tests independent at successive radii. Then we count inside a larger box, conditionally on its exterior.

Take the two problems of~\eqref{e:value} with deterministic prices, $N\le3 n^{1.01}$ a multiple of~$L$, and all the weights independent with law~$\nu$. Use~$\mathcal D=\mathcal D(\lambda_1,\lambda_2)$ of~\eqref{l:radii} and take
\begin{equation}\label{o:scale}
 0<\upsilon<\lambda_1/2\,,\qquad R_*=2 n^{1-\lambda_1+\upsilon}\,,\qquad
 P_n^*=(\log n)^{A_0}\,,\quad A_0\ge1\,.
\end{equation}
Consider fine locations~$o=(iL,jd)$ with integer~$i,j$, $|jd|\le n^3$ and time distance at least~$R_*$ from the two ends. We call such an~$o$ an \emph{encounter} if there are walks, one for each problem, with all the following properties.
\begin{enumerate}
\item They have slack at most~$P_n^* Q_L$ and share no ordinary edge up to the cut at~$o_1$.
\item Their sites at this cut have~$|P_o|\le P_n^* W_L$.
\item At each cut at time distance~$s\in[L,R_*]$ from~$o_1$, both have~$|P_o|\le P_n^* W_s$.
\end{enumerate}
Write~$\mathcal E$ for this set. The last condition replaces the control from a terminal tilt.

Fix an integer~$R_0\ge4$, $D_0\ge1$ and~$0<\eta_0<1/4$. For a location~$o$, $r\in\mathcal D$, consider all walks of a given problem with
\begin{equation}\label{o:walks}
 \text{slack at most }\sigma Q_r\,,\qquad
 |P_o|\le D_0 W_r\quad\text{in the layers with }|v_1-o_1|\le(R_0+4)r\,.
\end{equation}
Here~$\sigma>0$ is a fixed small number to be chosen. Say that~$r$ \emph{passes} at~$o$ if for each problem separately the following hold in~$[o_1-R_0r,o_1+R_0r]$.
\begin{enumerate}
\item At each cut in this interval the diameter of the heights of these walks is at most~$\eta_0 W_r$.
\item Every pair of these walks shares an ordinary edge in every subinterval of whole layers of length at least~$\eta_0 r$ in this interval.
\end{enumerate}
Disjoint prefixes belong to different problems. Each comparison here is within one problem.

\begin{theorem}\label{o:count}
Uniformly over the prices, for every fixed integer~$j\ge1$ and~$\epsilon>0$,
\begin{equation}\label{o:total}
 \E[|\mathcal E|^j]\le C_{j,\epsilon} n^\epsilon\,.
\end{equation}
Given any~$\delta>0$, there exist~$\sigma,c_1>0$ such that
\begin{equation}\label{o:many}
 \E\big[\#\{o\in\mathcal E:\text{more than }\delta|\mathcal D|\text{ radii fail at }o\}\big]
       \le C n^{-c_1}\,.
\end{equation}
\end{theorem}

In particular by Cauchy--Schwarz, for any event~$B$ of probability at most~$C n^{-b}$ with fixed~$b>0$,
\begin{equation}\label{o:rare}
 \E\left[|\mathcal E|\one_B\right]\le C_b n^{-b/4}\,.
\end{equation}

\subsection{Shifting the test boxes}

\begin{proof}[Proof of~\eqref{o:total}]
Take an arbitrarily small exponent~$\theta>0$ and use a further set of dyadic radii
\begin{equation}\label{o:fine}
 \mathcal D_*=\{2^a L:n^{19/20+\theta/10}\le 2^a L
                                  \le n^{19/20+\theta/5}\}\,,
\end{equation}
with~$\theta$ small enough to stay below~$n^{1-\lambda_2}$ by a power. At~$r\in\mathcal D_*$ associate to~$o$ the grid point~$z=(u,y)$ with
\begin{equation}\label{o:move}
 u=r\lceil o_1/r\rceil+2r\,,\qquad
 y\ \text{a nearest multiple of }\lfloor W_r\rfloor
             \text{ to }o_2+t(u-o_1)\,.
\end{equation}
The packing bound in Proposition~\ref{e:moment} holds and the ends are farther than~$20r$.

For any~$D'>0$ impose Section~\ref{l:ends} and Lemma~\ref{l:freq} simultaneously for all fine locations, with~$Z_r\le Z$ on at least three quarters of~$\mathcal D_*$, except with probability~$C n^{-D'}$. At each such radius an encounter gives~$E_z(C_0)$ for fixed~$C_0$. Indeed the prefixes are disjoint to~$u-4r\le o_1$. Slack is~$o(Q_r)$ and offsets at~$o_1$ are~$o(W_r)$ by~\eqref{w:growth}. The displacement bound through~$2r n^\upsilon$ in Lemma~\ref{l:center} follows from the encounter conditions, increasing the logarithmic exponent by one. This controls heights and costs through~$u\pm20r$. Section~\ref{l:ends} and Proposition~\ref{l:compact} give the connections at~$u\pm2r$.

\begin{figure}[tb]
\centering
\begin{tikzpicture}[x=.60cm,y=.94cm,font=\small]
 \draw[thin,guide] (0,-.52)--(0,2.52);
 \node[above] at (0,2.52) {$o_1$};
 \foreach \x in {2,4,8,16}{
   \draw[trace] (\x,-.58)--(\x,2.5);
   \node[below] at (\x,-.60) {$\x r$};}
 \node[below] at (0,-.60) {$0$};
 \foreach \y/\s/\u/\rad in {2/1/2.375/r,1/2/5.375/2r,0/4/11.375/4r}{
   \node[left] at (-5.25,\y) {$\rad$};
   \draw[guide,thin] (-5.15,\y)--(16.1,\y);
   \draw[pathA] (-5.15,\y)--({\u-4*\s},\y);
   \node[markpoint] at ({\u-4*\s},\y) {};
   \filldraw[fill=window,draw=lowerline] (\u,{\y-.18}) rectangle ({\u+\s},{\y+.18});
   \node[above] at (\u,{\y+.19}) {$u$};}
 \node[above] at (-2.28,2.06) {$u-4r$};
\end{tikzpicture}
\caption{Three radii in~\eqref{o:move}, with~$r$ the smallest. Time is measured from the encounter. For a row of radius~$s$, the disjoint prefixes end at the dot at time~$u-4s$. The shaded intervals used to test the weights are disjoint, even for consecutive dyadic radii.}\label{fig:offset}
\end{figure}

Choose the tests~$G_z$ for moment~$j$ with failure probability~$\xi$. For fixed~$o$ they are independent over~$r$, using disjoint layers between~$o_1+2r$ and~$o_1+4r$ (Figure~\ref{fig:offset}). Failure on half or more costs at most~$(2\sqrt{\xi})^{|\mathcal D_*|}\le n^{-D'-6}$ for small fixed~$\xi$, since~$|\mathcal D_*|\ge c_\theta\log n$. Thus except with probability~$C n^{-D'}$ each encounter among at most~$n^5$ locations gives~$E_z(C_0)\cap G_z$ somewhere.

At fixed~$r$ a grid point accounts for at most
\begin{equation}\label{o:number}
 C(1+r/L)(1+W_r/W_L)\le C n^{2\theta/5}
\end{equation}
locations by~\eqref{w:growth}. Integrate~\eqref{e:mom} over the exterior and sum in~$L^j$ over radii to get
\begin{equation*}
 \left(\E[|\mathcal E|^j]\right)^{1/j}
       \le C n^{2\theta/5}\log n+C n^{5-D'/j}\,.
\end{equation*}
Choose~$\theta$ small and~$D'$ large depending on~$j,\epsilon$.
\end{proof}

\subsection{Comparison inside a cylinder}

In a time interval~$[0,s]$ of whole layers, $s\le N_*$, take~$|Y|\le D W_s$ where~$Y$ is the signed vertical offset from a line of slope~$t$, $|t|\le5/4$. Use the internal edges as in~\eqref{e:box}, allowing~$D=\infty$. Minimize between time faces with any deterministic price on the endpoint pair. We assume the prices give a finite attained minimum almost surely whenever crossings are available. Test all walks within~$v Q_s$ of this minimum satisfying
\begin{equation}\label{o:inside}
 |Y|\le \min(H,D-H^{-1})W_s\quad\text{throughout}\,,\qquad A(\pi)\le H Q_s\,.
\end{equation}

\begin{lemma}\label{o:cylinder}
There is a fixed~$\Gamma_0$ such that for~$H$ sufficiently large, $s/L\ge H^{\Gamma_0}$ and~$0\le v\le H^{-\Gamma_0}$, the following hold with probability at least~$1-C/H$ in~$[s/H,s-s/H]$.
\begin{enumerate}
\item The diameter of the heights of these walks at every cut is at most~$W_s/H$.
\item Each pair shares an ordinary edge in every interval of whole layers there of length at least~$s/H$.
\end{enumerate}
The bound is uniform in the prices, also conditional on exterior weights determining them.
\end{lemma}

\begin{proof}
Erase loops within layers. Face vertices have degree one there, so the projection is a simple strip crossing with the same cut heights, no greater cost and no new edges. For estimates extend the weights independently to the plane.

The sparse comparison of Proposition~\ref{a:compare} holds for the restricted problem in a band of whole layers of length~$l$, with its box inside the cylinder, provided~$l/L\ge C_0 m$. Indeed divide into~$m$ parts of lengths within~$L$ of~$l/m$ between cuts. First visits are the layer transitions, so Lemma~\ref{k:variation} gives~\eqref{k:typ} for half the parts with the same exceptional probability. In Lemma~\ref{a:box} round subdivisions to cuts. Use Proposition~\ref{l:compact} for end connections bounded in cost and range, and~\eqref{e:trial} in the middle. These decreasing events still have probabilities bounded below. Replacements at the cuts stay inside the box. The density argument therefore applies conditionally on its exterior.

Choose a large constant~$G>4/\gamma$ with~$\gamma$ from Proposition~\ref{a:compare} and set
\begin{equation*}
 m_2=\lceil H^G\rceil\,,\qquad J=H^{2G+3}\,,\qquad
 M_1=\lceil J^{40}\rceil\,.
\end{equation*}
Use Lemma~\ref{a:control} at length~$s$ with parameter~$H$. Except with probability~$C\exp(-cH)$ the motion over~$2s/M_1$ is at most~$C H M_1^{-\rho}W_s<W_s/(100J)$ and subwalk costs are at most~$C H Q_s$.

Cover the indicated interval by~$O(M_1)$ bands between cuts of lengths~$l\in[s/(2M_1),2s/M_1]$. A separation greater than~$W_s/J$ at \emph{any column} of the erased paths puts one crossing in the inner part of a box with~$R W_l=W_s/(10J)$, the other outside, as in Lemma~\ref{a:separate}. Use~$O(HJ)$ centers at spacing~$W_s/(100J)$. The box fits by the margin in~\eqref{o:inside}, and by~\eqref{w:growth}
\begin{equation*}
 1\le R\le C M_1\,,\qquad R Q_l=\frac{Q_s}{10J Q_l} Q_s
                 \ge c J^3 Q_s\gg H Q_s\,.
\end{equation*}
Compare to the avoiding infimum, finite here. Take~$m=\lceil J^{C_1}\rceil$ with~$C_1$ large enough for~$R\le m^\gamma$ and total error below~$H^{-1}$. Choose~$\Gamma_0$ for~$l/L\ge C_0 m$ and~$v Q_s\le Q_l/(20\sqrt m)$ using~$Q_s/Q_l\le C\sqrt{M_1}$.

Use now~$O(H)$ subintervals between cuts of lengths~$l\asymp s/H$ so each interval in item~2 contains one. Two erased paths without a shared edge give edge-disjoint crossings there. Costs in units~$Q_l$ are at most~$C H^{3/2}$ and endpoint offsets in units~$W_l$ at most~$C H^2$, both below~$m_2^\gamma$. Since~$W_s/J\le C H W_l/J\le m_2^{-2} W_l$ and we may require~$l\ge C m_2^2$, Proposition~\ref{a:twin} costs at most~$C H\exp(-c m_2^c)$ in all.
\end{proof}

\subsection{Resampling a smaller cylinder}\label{o:resample}

A failure at a large radius is still visible on one side of a much smaller cylinder. We will resample the latter so as to retain this failure and obtain a counted approach.

Take~$\overline R_0=R_0+2$. For~$r\in\mathcal D$ use the same grid as before but round to the nearest point~$z=z_r(o)=(u,y)$ in sheared coordinates, so
\begin{equation}\label{o:grid}
 |u-o_1|\le r/2\,,\qquad |P_z(o)|\le W_r\,.
\end{equation}
Only the sites obtained from fine locations in this way are used. Set
\begin{equation}\label{o:box}
 \mathcal C_z=\{v:|v_1-u|\le \overline R_0 r,\ |P_z(v)|\le D W_r\}
\end{equation}
in these layers, with~$D>10\overline R_0$ fixed below. Use~$E_z(C_0)\cap G_z$ at length~$\overline R_0 r$. Its box lies inside~$\mathcal C_z$ by~$W_{\overline R_0 r}\le \overline R_0 W_r$. Packing and end distances hold in the new units. Denote the exterior information by~$\mathcal F_z$.

Here and below we use the following specific version of conditioning. For a fixed set~$C$ of coordinates with exterior information~$\mathcal F_C$, write~$\tau_{C^c}\oplus x$ for the field with interior~$x$. For nonnegative measurable~$f$ put
\begin{equation}\label{o:integral}
 \E[f\mid\mathcal F_C](\tau)
   =\int f(\tau_{C^c}\oplus x)\,\nu^{\otimes C}(\diff x)\,.
\end{equation}
Use the corresponding product law when there are several fields. This is a function of the exterior defined at every input. For nested sets, integration over the smaller one followed by the larger gives the integral over the larger by Fubini. All the tests below are measurable, since infima over walks and assertions about pairs of walks involve countable sets. In particular we can evaluate~\eqref{o:integral} at a sample selected by the behavior of walks \emph{inside}~$C$.

\step{Old weights}
Except with probability~$C n^{-20}$ the following hold at every fine location on all but an arbitrarily small fixed fraction of~$\mathcal D$. Impose Lemma~\ref{l:freq} and Section~\ref{l:ends}.
\begin{enumerate}
\item On~$[u-30\overline R_0 r,u+30\overline R_0 r]$ encounter witnesses have~$|P_z|\le C W_r$ and absolute subwalk costs at most~$C Q_r$ by Lemma~\ref{l:center}.
\item On~$[u-\overline R_0 r,u+\overline R_0 r]$ walks in~\eqref{o:walks} with~$\sigma\le1$ have~$|P_z|\le(D_0+2)W_r$, absolute subwalk costs at most~$C Q_r$ and motion between cuts at time distances~$v r\le r$ at most~$C(v+L/r)^\alpha W_r$. Use Proposition~\ref{l:compact} first for the minimum with those endpoints, then for the walk by slack.
\end{enumerate}
Take~$D$ larger than ten times both transverse constants. The same estimates on fixed enlargements give connections from any site at~$u-2\overline R_0 r$ in the range of item~1 to any site of~$\mathcal C_z$, and thence to any such site at~$u+2\overline R_0 r$, of cost at most~$C_D Q_r$ and range~$C_D W_r$. Use Section~\ref{l:ends} inside a layer.

\step{Replacement}
At all but a small fraction of radii we may also require the following with probability at least~$9/10$ over resampling~$\mathcal C_z$.
\begin{enumerate}
\item[(C1)] The same upper connection and range bounds between the two indicated cuts and all sites of~$\mathcal C_z$ hold for the new weights.
\item[(C2)] Every segment in the layers of~$[u-\overline R_0 r,u+\overline R_0 r]$ between two sites in~$\mathcal C_z$ has reduced cost at least~$-C_D Q_r$, even if it leaves and returns. The same lower bound holds for segments between~$u-2\overline R_0 r$ and~$u+2\overline R_0 r$ with endpoint offsets at most~$C W_r$.
\end{enumerate}

Indeed use one independent field to supply all replacements. At fixed~$o$ write~$\tau^{(r)}$ for the field after replacement at~$z_r(o)$. For~$I$ in~\eqref{l:shell} put
\begin{equation*}
 V_I=\max_{r\in\mathcal D}\chi(h_I,r)^{-\lambda/2} Z_I(\tau^{(r)})\,.
\end{equation*}
These variables have uniform stretched exponential tails by summation and are independent across~$I$. Apply Lemma~\ref{l:freq}'s proof with exponent~$\lambda/2$, since~$Z_r(\tau^{(r)})\le\max_I \chi(h_I,r)^{-\lambda/2} V_I$. The end estimates hold by polynomial unions. Proposition~\ref{l:compact} and~\eqref{l:short} give (C1)--(C2) jointly at all but the prescribed fraction, with overwhelming probability.

If conditional failure probabilities exceed~$1/10$ on a fraction~$\delta_1$ of radii, the expected fraction of failures exceeds~$\delta_1/10$ given the old sample. Thus with conditional probability at least~$\delta_1/20$ their fraction exceeds~$\delta_1/20$. Use the joint bound at this smaller fraction and sum over~$o$. Call radii with both the original and conditional bounds \emph{regular} at~$o$.

\begin{lemma}\label{o:renew}
Suppose~$o\in\mathcal E$ and~$r$ is regular there. On a replacement satisfying (C1)--(C2), the two infima change by at most~$C_1 Q_r$, and~$E_z(C_0)$ holds in the new sample for a fixed sufficiently large~$C_0$. An arbitrary old walk of slack~$b$ can be restored to slack at most~$b+C_2 Q_r$ retaining its prefix to the first visit to the cylinder, or instead retaining its suffix from the last visit. A walk avoiding the cylinder can be kept as is. These constants are independent of~$\sigma$ in~\eqref{o:walks}.
\end{lemma}

\begin{proof}
For either old encounter witness let~$l_J,r_J$ be its costs, including the respective prices, up to~$u-2\overline R_0 r$ and from~$u+2\overline R_0 r$. By the old portion bound and~$P_n^* Q_L=o(Q_r)$,
\begin{equation*}
 |l_J+r_J-U_J^*|\le C Q_r\,.
\end{equation*}
By the original connections each old prefix to a cylinder site costs at least~$U_J^*-r_J-C_D Q_r$, and each suffix from one at least~$U_J^*-l_J-C_D Q_r$. New walks retain these bounds to first and from last visit. Use (C2) in between for the lower bound. Conversely join the two exterior parts of each witness through a site of the test box by (C1). These walks satisfy~$E_z(C_0)$ by (C1)--(C2) and item~1 since~$u-4\overline R_0 r\le o_1$. To restore any old prefix to first visit, join to the witness at~$u+2\overline R_0 r$. This costs at most~$r_J+C_D Q_r$ in place of at least~$U_J^*-l_J-C_D Q_r$. Reverse to retain a suffix.
\end{proof}

Fix~$C_0$ as in Lemma~\ref{o:renew} and use~$I_z=\one_{E_z(C_0)\cap G_z}$ with second moment and exception~$1/10$. At a regular radius of an encounter,
\begin{equation}\label{o:out}
 \E[I_{z_r(o)}\mid\mathcal F_{z_r(o)}]\ge 1/2\,.
\end{equation}
To see precisely what is conditioned on, fix a full old sample and its encounter witnesses. At a regular radius the set of interiors giving (C1)--(C2) has product measure at least~$9/10$. The set giving~$G_z$ has measure at least~$9/10$, since all its coordinates are replaced. On the intersection the old witnesses give~$I_z=1$ in the new sample by Lemma~\ref{o:renew}. This is a lower bound for the integral~\eqref{o:integral}. We never condition the new weights on the old encounter.

\subsection{Detecting a failure from the outside}

Given~$\mathcal F_z$ price crossings of~$\mathcal C_z$ by arrival and continuation infima in the earlier and later layers. They are finite since any cut heights can be connected in positive time and a prefix or suffix infimum of~$-\infty$ would contradict finiteness of~$U_J^*$. The constrained infimum is at least~$U_J^*$.

For each problem take crossings within~$2\sigma Q_r$ of this infimum with cost at most~$M_0 Q_r$ and~$|P_z|\le(D-1)W_r$ throughout. On
\begin{equation}\label{o:middle}
 [u-(R_0+1)r,u+(R_0+1)r]
\end{equation}
require cut diameter at most~$\eta_0 W_r/2$ and a common edge for each pair on every interval of whole layers of length at least~$\eta_0 r/5$. Denote failure for either problem by~$B_z$. Given~$M_0$ and~$\xi>0$, Lemma~\ref{o:cylinder} gives for small~$0<\sigma\le1$
\begin{equation}\label{o:prob}
 \PP(B_z\mid\mathcal F_z)\le\xi
\end{equation}
for large~$n$. Indeed the units at length~$2\overline R_0 r$ are comparable by~\eqref{w:growth}, and both margins are fixed. Take~$H$ large, then~$2\sigma\le H^{-\Gamma_0}$.

\begin{lemma}\label{o:project}
Choose~$M_0$ sufficiently large. After the choice of~$\sigma$ take~$B_*$ sufficiently large. Suppose~$o\in\mathcal E$, $r$ is a regular radius failing the test of~\eqref{o:walks}, and~$r'\le r/B_*$ is another regular radius. Write~$z=z_r(o)$ and~$w=z_{r'}(o)$. Then~$\mathcal C_w\subset\mathcal C_z$ and
\begin{equation}\label{o:child}
 \E[I_w\one_{B_z}\mid\mathcal F_w]\ge1/2\,.
\end{equation}
\end{lemma}

\begin{proof}
Nesting follows from~\eqref{o:grid} and~\eqref{w:growth}. For a diameter failure at a cut inside or within~$r'$ of the smaller time interval, move to a cut just to its left outside the interval, by at most~$(2\overline R_0+5)r'$. The motion bound in item~2 retains separation greater than~$\eta_0 W_r/2$ in~\eqref{o:middle} for large~$B_*$. Keep other offending cuts. If two walks have no common edge on an interval of length at least~$\eta_0 r$, there remains a subinterval of whole layers of length at least~$\eta_0 r/5$ on one side, since~$L/r'\to0$.

Resample~$\mathcal C_w$ imposing (C1)--(C2) and~$G_w$. Use Lemma~\ref{o:renew} on the side retaining the failure for both walks. Their slack is at most~$\sigma Q_r+C_2 Q_{r'}\le2\sigma Q_r$ for large~$B_*$. Within the larger interval the old pieces and encounter witnesses obey items~1--2, and any new connection has range~$C_D W_{r'}$ and cost at most~$C_D Q_{r'}$. Thus all pieces lie in~$|P_z|\le(D-1)W_r$ and~$M_0$ can be chosen independently of~$\sigma,B_*$. Minimizing exterior costs can only decrease prices. These crossings witness~$B_z$ and Lemma~\ref{o:renew} gives~$I_w=1$. Now use the probability bound preceding~\eqref{o:out}.
\end{proof}

\begin{proof}[Proof of~\eqref{o:many}]
Take~$0<\delta<1$ and allow fewer than a fraction~$\delta/4$ of irregular radii. Write~$D_z,D_{z,w}$ for the indicators of~\eqref{o:out},~\eqref{o:child}. At fixed successive radii,
\begin{equation}\label{o:chain}
 \sum_z\E[D_z]\le C_3\,,\qquad
 \sum_{w:\,\mathcal C_w\subset\mathcal C_z}\E[D_{z,w}\mid\mathcal F_z]
                    \le C_3\sqrt{\xi}\,,
\end{equation}
with~$C_3$ independent of~$\sigma,B_*$. For the first bound sum~$\E[D_z]\le2\E[I_z]$. For the second, sum over the indicated smaller cylinders and use~\eqref{o:integral} twice to obtain
\begin{equation*}
 \sum_w\E[D_{z,w}\mid\mathcal F_z]
 \le 2\E\Big[\one_{B_z}\sum_w I_w\,\Big|\,\mathcal F_z\Big]
 \le 2\sqrt{\xi}\,
       \E\Big[\Big(\sum_w I_w\Big)^2\,\Big|\,\mathcal F_z\Big]^{1/2}\,.
\end{equation*}
Here~\eqref{o:prob} applies to a single event~$B_z$ common to all~$w$. The smaller test boxes lie inside~$\mathcal C_z$. Condition first outside their union for~\eqref{e:mom}, then integrate the remaining coordinates of~$\mathcal C_z$ to bound the last moment. This is the use of~\eqref{e:project} with threshold~$1/2$.

For any decreasing list of~$m+1$ radii, the expected number of nested sequences satisfying the first and successive tests is at most
\begin{equation}\label{o:seq}
 C_3(C_3\sqrt\xi)^m\,.
\end{equation}
Indeed each initial segment of tests is measurable outside its last cylinder. Condition there, sum over the next site by~\eqref{o:chain} and iterate.

\step{Choosing the constants and counting}
The geometric estimates and Lemma~\ref{o:renew} first fix~$D,C_0$, the moment bound and hence~$C_3$. The restored walks in Lemma~\ref{o:project} determine a sufficient~$M_0$ using only~$\sigma\le1$ and~$r'\le r$. Take~$\xi$ so small that~$2(C_3\sqrt\xi)^{\delta/4}<1/2$, then~$\sigma$ by~\eqref{o:prob} and finally~$B_*$ by Lemma~\ref{o:project}.

Split dyadic indices modulo a fixed~$b$ with~$2^b\ge B_*$. At an encounter in~\eqref{o:many} some class of length~$j\ge c_b\log n$ has at least~$\delta j/2$ regular failing radii, since fewer than a fraction~$\delta/4$ are irregular. In descending order these give a nested sequence with~$m\ge\delta j/4$. For each of the at most~$2^j$ index sets the probability of at least one such sequence is bounded by its expected count~\eqref{o:seq}. Summing also over the~$b$ classes, the event~$B$ that even one such encounter exists has
\begin{equation*}
 \PP(B)\le C n^{-20}+C b\,2^{-c_b\log n}\,,
\end{equation*}
including the geometric exceptions. The count on the left of~\eqref{o:many} before taking expectation is at most~$|\mathcal E|\one_B$. Apply~\eqref{o:rare} to this product.
\end{proof}

\section{Where a layer contributes}\label{m:sec}

Both the cost change and the first common cut in Section~\ref{i:sec} are supported on encounters. To prove this we locate the cutoff when moving the displacement changes the minimum.

Use primes for units at~$t'=t_q$, and recall~\eqref{h:tilts}. We will repeatedly use
\begin{equation}\label{m:units}
 Q_L/Q\le C n^{-1/200}\,,\qquad d/W\le C n^{-1/100}\,,\qquad
 c n^{\zeta_*/10}Q\le Q_N'\le C n^{\zeta_*/2}Q\,,
\end{equation}
by~\eqref{w:growth} at both slopes. In particular~$|\delta|d\le C Q_L$ for~$\delta=q-p$.

\subsection{Repair in one layer}

Use Definition~\ref{i:options} at any layer~$i$, extending cutoffs to~$|z|\le n^3$ and both infinities. There are polynomially many choices of layer, cutoff and displacement. We first impose bounds on this entire list without consulting any labels.

\begin{lemma}\label{m:optional}
On an event of overwhelming probability each option minimum differs from~$M_J$ by at most~$\mathcal L_n Q_L$ and at every lag
\begin{equation}\label{m:uniform}
 |V_i^\pm(b)-V(b)|\le \mathcal L_n Q_L\,.
\end{equation}
For fixed~$B_1$, optional walks of value at most~$M_J+(\log n)^{B_1}Q_L$ have heights in~$[-n^2,n^2]$ and transverse motion at most~$\mathcal L_n W_L$ in layer~$i$. Replacing this layer and removing the displacement gives ordinary walks of slack at most~$\mathcal L_n Q_L$, preserving heights before any displacement at~$i$ and after any displacement at~$i+1$.
\end{lemma}

\begin{proof}
\step{The list of fields}
For a fixed choice, use~\eqref{i:fill} first, and undo the displacement by translating every subsequent layer up by~$d$, including the modified layer if the displacement precedes it. These are distinct coordinates of independent fields. After translation the problem has the ordinary law up to an additive terminal correction bounded by~$|\delta|d$. This also covers a displacement at the final cut. By Proposition~\ref{l:whole} with~$s_0=L$, in every field on the list the height and motion bounds hold relative to its own minimum, for any fixed polylogarithmic slack in units of~$Q_L$. Indeed the slack for the walk's own start is no larger. The probability assertion follows by a polynomial union, including over the starting sites.

In all these fields, for pairs across one layer of heights bounded by~$2n^2$ and transverse displacement at most~$\mathcal L_n W_L$, the minimum has absolute reduced cost at most~$\mathcal L_n' Q_L$ by~\eqref{l:sub} and~\eqref{g:upper}. Thus we can replace the layer of an ordinary minimizer by a crossing for a prescribed option, moving one endpoint by at most~$d$. The same replacement from an option minimizer gives an ordinary crossing. This proves the minimum comparison. Reapply the motion bounds with the enlarged tolerance to get the repair assertion.

\step{Putting the labels back}

For the lower bound in~\eqref{m:uniform} drop label constraints. For the upper bound in~\eqref{i:minus} use an ordinary minimizer of~$D_i+H_i$ and from the assigned shifted site connect to the old next height. For~\eqref{i:plus} use a minimizer of~$D_{i+1}+H_{i+1}$ and
\begin{equation}\label{m:continuation}
 |H_{i+1}(w)-H_{i+1}(w+d)|\le \mathcal L_n Q_L\qquad(|w|\le 2n^2)\,.
\end{equation}
Indeed repair the first layer of the optimal continuation in either direction, using the motion estimate at these starts. At~$i+1=m$ the change is at most~$|\delta|d$.

These deductions apply to every~$b$ on the same measurable event. In particular no union over real lags is needed. After~\eqref{m:uniform} a minimizing walk for either charged value has uncharged cost at most~$M_J+\mathcal L_n Q_L$ in its own class, since~$V(b)$ is no greater than either charged class minimum. All its relevant heights lie in~$[-n^2,n^2]$. On this range the label tests compare~$b$ with a finite list of numbers. To decide the clipped cutoff it suffices to add the comparisons for~$|y|\le n^3+1$. Between successive thresholds the charged minima are minima of finitely many affine functions of~$b$, with slopes zero or one. At thresholds we use the specified tie rule.
\end{proof}

\subsection{The two strict labels}

\begin{lemma}\label{m:strict}
With overwhelming probability, for every layer~$i$ and almost every lag~$b$, if~$V_i^*(b)\ne0$ then~$i\ge1$, the cutoff~$z=z_i(b)$ is finite with~$|z|\le2n^2$, and
\begin{equation}\label{m:lag}
 \begin{split}
 |b-\Delta|&\le \mathcal L_n Q_L\,,\\
 D_i^A(z)+H_i(z)&\le M_A+\mathcal L_n Q_L\,,\\
 D_i^B(z+1)+H_i(z+1)&\le M_B+\mathcal L_n Q_L\,.
 \end{split}
\end{equation}
The two ordinary minimizing walks through the indicated sites have edge-disjoint prefixes up to cut~$i$.
\end{lemma}

\begin{proof}
Work on the event in Lemma~\ref{m:optional} and omit the countable set~\eqref{i:ties} for this sample. Each optimizer of~\eqref{i:plus} or~\eqref{i:minus} costs at most~$V(b)+\mathcal L_n Q_L$ by~\eqref{m:uniform}, so Lemma~\ref{m:optional} applies after removing the lag. For the strictly cheaper optimizer its height~$y$ at~$i$ before displacement satisfies
\begin{equation}\label{m:cut}
 |y-z_i(b)|\le \mathcal L_n W_L\,.
\end{equation}

To verify~\eqref{m:cut}, measure the height in layer~$i$ after subtracting~$tu$ at horizontal distance~$u$ from its left edge. Suppose first that~$z_i(b)$ is finite and unclipped. If~$y$ is farther than a sufficiently large polylogarithmic multiple of~$W_L$ from the cutoff, the entire piece is on one side of the dividing line, even with a margin of~$2d+2$. This uses the motion bound for both options. On the lower side translation down by~$d$ is cost preserving from the original layer to the modified one, and translation up is its inverse. On the upper side the weights coincide. These facts follow edge by edge from~\eqref{i:fill}.

If~$V_i^+<V_i^-$, a minimizing prefix through~$y$ to~$w$ at~$i+1$ has the same label at both cuts. Indeed a cheaper charged prefix at~$y$ could replace the given one. Translate the piece on the lower side and keep it on the upper side. The resulting endpoint is~$w-d\alpha_{i+1}(w)$ in both cases (Figure~\ref{fig:jump}). With the old suffix this contradicts strict improvement.

If~$V_i^-< V_i^+$, let the modified piece run from~$y-d\alpha_i(y)$ to~$w$. Far from the cutoff it translates back exactly to end at~$w'=w+d\alpha_i(y)$. Equal labels at~$y,w'$ would contradict strict improvement. Otherwise minimize~$D_{i+1}(w')$ and continue optimally. This gives charged value at most
\begin{equation*}
 V_i^-(b)+H_{i+1}(w')-H_{i+1}(w)\le V(b)+\mathcal L_n Q_L
\end{equation*}
by~\eqref{m:continuation}. Its height at~$i$ has the opposite label to~$y$ and differs by at most~$\mathcal L_n W_L$, by applying the two motion bounds from~$w'$ and~$w$. The cutoff lies between the heights, proving~\eqref{m:cut}.

If~$z_i(b)=+\infty$ the translation applies to the whole layer and all labels at~$i$ are one. For~$-\infty$ the layer is unchanged and the labels are zero. In either case the comparison just given works without a distance restriction, and opposite labels at cut~$i$ are impossible. If~$|z_i(b)|>n^3$ is finite, the layer is changed as for the corresponding infinity. Every height at~$i$ in the two comparisons is in~$[-n^2,n^2]$, where the labels are again constant. Thus none of these cases can give strict improvement.

Hence~$|z|\le 2n^2$ and~$i\ne0$, since starts are at distance at least~$n^{-a}W/2-1\gg \mathcal L_n W_L$ from the initial cutoff. Repair at~$y$, then replace both adjacent layers to pass through~$z$ or~$z+1$ and minimize the prefix. This costs at most~$\mathcal L_n Q_L$ extra, so
\begin{equation*}
 \max\{D_i^A(z)+H_i(z),\,D_i^B(z+1)+b+H_i(z+1)\}\le V(b)+\mathcal L_n Q_L\,.
\end{equation*}
The terms are at least~$M_A,M_B+b$, giving~\eqref{m:lag}. Finally suppose the two minimizing prefixes to~$z,z+1$ meet at a vertex in a common layer copy. Keep both starts, including their prices and the charge~$b$ at the start of~$B$, and exchange the portions from this vertex to the two sites at cut~$i$. These are ordinary prefixes with no displacement or label constraint along them. Their total charged cost is unchanged. The new~$B$ prefix to~$z$ must cost strictly more than the old~$A$ prefix there, and the new~$A$ prefix to~$z+1$ strictly more than the old~$B$ prefix there. This is impossible.
\end{proof}

We can now fix the exponent~$B_0$ in~$b_L=(\log n)^{B_0}Q_L$. First obtain~\eqref{m:uniform} using only minimizing walks and the continuation bounds. Apply Lemma~\ref{m:optional} with a fixed tolerance large enough for the walks in that comparison and the proof of~\eqref{m:cut}. This determines the powers in~\eqref{m:lag}. Choose~$B_0$ strictly larger than the powers in~\eqref{m:uniform} and~\eqref{m:lag}, then apply Lemma~\ref{m:optional} once more at tolerance~$4b_L$. Enlargements in this last application do not enter the choice of~$B_0$.

\subsection{Comparison on the entire strip}

Use a free terminal, reduction by~$\ell'$ at slope~$t'$, and prices of minimum zero on a finite set of starts in~$[-W_N',W_N']$. This includes our two problems up to a common constant by~\eqref{i:choice},~\eqref{m:units} and
\begin{equation*}
 f_J(y_0)+\delta y_0+A(\pi)-\delta y_m
       = f_J(y_0)+A'(\pi)+N(\psi(q)-\psi(p))\,.
\end{equation*}

\begin{corollary}\label{m:long}
Given~$\vartheta>0$ there is~$h_\vartheta>0$ depending only on the law and~$\vartheta$ such that outside probability~$C n^{-h_\vartheta}$ the following hold for all walks of slack~$n^{-\vartheta}Q_N'$ for these prices.
\begin{enumerate}
\item Their heights at each cut in~$[N n^{-h_\vartheta}, N-N n^{-h_\vartheta}]$ have diameter at most~$n^{-h_\vartheta}W_N'$.
\item Each pair has a common ordinary edge between times~$N/4$ and~$N/3$.
\end{enumerate}
\end{corollary}

\begin{proof}
Proposition~\ref{l:whole} with~$s_0=N$ gives cost and terminal displacement bounds in primed units up to polylogarithmic factors, since slack for the given start is no greater. Split at any visit and use~\eqref{l:lin} for the same position bound there. Apply Lemma~\ref{o:cylinder} with~$D=\infty$, $H=n^{h_\vartheta}$ and~$\Gamma_0 h_\vartheta<\min(\vartheta,1/20)$, since~$N/L\ge n^{1/20}$.
\end{proof}

\subsection{Excluding the ends of the strip}\label{m:ends}

The estimates so far apply to each choice in~\eqref{i:choice}. The exponent~$h_\vartheta$ is uniform there, so we may now choose~$0<h_0<10^{-4}$ less than the exponent~$h_\vartheta$ of Corollary~\ref{m:long} at~$\vartheta=1/1000$. This fixes~$\zeta_*,a$ by~\eqref{i:choice}, taking for instance~$a=\zeta_*/200$. The encounter exponent~$A_0$ in~\eqref{o:scale} will be chosen after the last repair above. With overwhelming probability,
\begin{equation}\label{m:delta}
 |\Delta|\le \mathcal L_n n^{a/2} Q\,.
\end{equation}
In fact each of the two minima in~\eqref{h:U} lies between the smallest and largest values of~$F$ on the union of the initial sets. Use~\eqref{g:holder} at tilt~$q$ and the comparison of the two profiles in the proof of~\eqref{h:join}, whose error of order~$n^{1/12}$ is smaller than~$Q$.

Temporarily allow all layer times in~\eqref{i:X},~\eqref{i:Y} with~$|jd|\le n^3/2$, taking the cost comparison zero at~$i=0$. No contributions are lost with overwhelming probability by Lemmas~\ref{m:optional},~\ref{m:strict}. Each~$\Lambda_o>0$ supplies two ordinary walks of slack~$b_L$ with disjoint prefixes through cut~$i$ and sites there within~$\mathcal L_n W_L$ of~$o$. For~$X_o^{\rm abs}>0$ use~\eqref{i:near} and Lemma~\ref{m:strict}. For~$Y_o=1$ use common continuation and motion from the shared site at~$i+1$. Proposition~\ref{l:whole} gives the remaining encounter bounds wherever the cuts are available. Fix~$A_0$ in~\eqref{o:scale} accordingly.

\step{Early layers}
If~$iL<n^{1-h_0/16}$ the two walks just described would start at distance at least~$n^{-a}W$ and reach distance at most~$\mathcal L_n W_L$. But by the same motion bounds each would have transverse change at most
\begin{equation*}
 \mathcal L_n W_{\max(L,iL)}\le C \mathcal L_n n^{-h_0/80}W=o(n^{-a}W)\,.
\end{equation*}
Thus with overwhelming probability the early layers make no contribution, including to~$Y$.

\step{Late layers}
Combine both groups with their given prices into one problem as in Corollary~\ref{m:long}. For~$\vartheta_1=\zeta_*/40$, the above walks have slack at most~$|\Delta|+b_L\le n^{-\vartheta_1}Q_N'$ by~\eqref{m:units} and~\eqref{m:delta}. Let~$B_{\rm late}$ mean that some two walks within this tolerance share no edge between~$N/4$ and~$N/3$. By Corollary~\ref{m:long} for some~$c_3>0$
\begin{equation}\label{m:late}
 \PP(B_{\rm late})\le C n^{-c_3}\,.
\end{equation}
Off~$B_{\rm late}$ and the overwhelming exceptions, the selected walks have a common edge between~$N/4$ and~$N/3$. They have the same continuation from a common vertex of that edge by Lemma~\ref{i:choicewalk}. Thus they agree by the next cut, before~$N/2$ for large~$n$. Their first common cut has a unique preceding cut~$i$ and the selected~$A$ height there lies in a unique cell~$J_o$. By the early exclusion and the height bound this~$o$ belongs to~$\mathcal O$. Hence~$\sum_{o\in\mathcal O}Y_o=1$ there and it is always at most one. This proves~\eqref{i:sumY}.

Mass at~$iL\ge N/2$ implies~$B_{\rm late}$ by disjoint prefixes, apart from overwhelming exceptions. Choose~$0<\epsilon_1<\min(c_3/4,1/100)$. For~$N-iL<n^{19/20+\epsilon_1}$ sum~\eqref{i:det} over~$O(n^{\epsilon_1})$ layers and use~\eqref{m:late}. For the remaining late layers use Theorem~\ref{o:count} with temporary exponents
\begin{equation*}
 19/20<1-\lambda_2'<1-\lambda_1'<19/20+\epsilon_1/2
\end{equation*}
and~$0<\upsilon'<\lambda_1'/2$ so small that~$2n^{1-\lambda_1'+\upsilon'}<n^{19/20+\epsilon_1}$. Each contributing site is an encounter. Use~\eqref{o:rare} with~$B=B_{\rm late}$ and~\eqref{i:det}. Thus for some~$c_4>0$
\begin{equation}\label{m:discard}
 \E\Big[\sum_{o\text{ outside the retained time range}}\Lambda_o\Big]\le C n^{-c_4}\,.
\end{equation}

\subsection{The mass bounds}

Use henceforth
\begin{equation}\label{m:radii}
 \lambda_1=h_0/8\,,\qquad \lambda_2=h_0/4\,,\qquad \upsilon=h_0/32\,,
 \qquad \mathcal D=\{r=2^jL:n^{1-h_0/4}\le r\le n^{1-h_0/8}\}\,.
\end{equation}
The required margin~$2n^{1-3h_0/32}$ is available on~$\mathcal O$. Use separate prices~$D_0^J,H_m$ as in~\eqref{e:value}. For each integer~$j\ge1$ and~$\epsilon>0$,~\eqref{i:det} and~\eqref{o:total} at a smaller exponent give
\begin{equation}\label{m:mass}
 \E\left[\left(\sum_{o\in\mathcal O}\Lambda_o\right)^j\right]\le C_{j,\epsilon}n^\epsilon\,.
\end{equation}
This proves~\eqref{i:mass}.

\begin{proof}[Proof of~\eqref{i:sumX}]
In~\eqref{i:sum} discard overwhelming exceptions by the moment bounds in Proposition~\ref{i:tel}. By~\eqref{m:uniform},~\eqref{m:lag} every nonzero term meets the conditions in~\eqref{i:X} and by~\eqref{m:delta} the integration includes~$[\Delta-b_L,\Delta+b_L]$. Use~\eqref{m:discard} for the ends. Replacing~$\phi((b-\delta d)/Q)$ by~$\phi(\Delta/Q)$ costs at most
\begin{equation*}
 \left(\frac{b_L}Q+\frac dW\right)\sum_{o\in\mathcal O}\E[X_o^{\rm abs}]\,.
\end{equation*}
Use~\eqref{m:mass} and~\eqref{m:units}.
\end{proof}

For an event~$F$ depending on the sample and the location, define its mass by
\begin{equation}\label{m:measure}
 \mathfrak m_1(F)=\sum_{o\in\mathcal O}\E\big[\Lambda_o\,\one_{\{F\text{ holds at }o\}}\big]\,.
\end{equation}
A property holds \emph{up to mass~$\eta$} if the mass of its exceptional set is at most~$\eta$.

\begin{proposition}\label{m:good}
Fix~$R_0,D_0,\eta_0$ as in Section~\ref{o:sec} and any~$\omega_0>0$. There exist~$\sigma,c_5>0$ such that up to mass~$C n^{-c_5}$ the following hold at locations of positive mass.
\begin{enumerate}
\item The encounter condition holds, and at least a fraction~$1-\omega_0$ of~\eqref{m:radii} pass the two tests for~\eqref{o:walks} with tolerance~$\sigma Q_r$.
\item All walks in~\eqref{i:short}, for both classes and every option at~$o$, have sites at cut~$i$ within
\begin{equation}\label{m:close}
 n^{-h_0/2} W_r
\end{equation}
of~$o$ for \emph{every}~$r\in\mathcal D$. This holds on both sides of any displacement there.
\end{enumerate}
\end{proposition}

\begin{proof}
For item~1 use~\eqref{o:many} and~\eqref{i:det}. Apply Corollary~\ref{m:long} separately to the two classes with~$\vartheta=1/1000$. Our interval lies within the cut range by~\eqref{i:choice}, and~\eqref{m:mass} and Cauchy--Schwarz give a negative power bound on exceptional mass.

Repair every walk in~\eqref{i:short} by Lemma~\ref{m:optional}. Its slack is now~$\mathcal L_n Q_L\le n^{-1/1000}Q_N'$. Thus its height before displacement is within~$n^{-h_0}W_N'$ of the ordinary witness of its class at cut~$i$. The displacement costs at most~$d$ in height, and
\begin{equation*}
 \frac{W_N'}{W_r}\le C n^{\zeta_*+h_0/4}\,,\qquad
 n^{-h_0}W_N'+\mathcal L_n W_L+d\le n^{-h_0/2} W_r
\end{equation*}
by~\eqref{m:units},~\eqref{h:tilts} and~\eqref{w:growth}. This proves~\eqref{m:close}.
\end{proof}

At any radius in~\eqref{m:radii} with~$Z_r\le Z$ use coordinates~\eqref{l:coords}. By~\eqref{m:close} and Lemma~\ref{l:center} all ordinary walks in~\eqref{i:short} and the repairs obey
\begin{equation}\label{m:window}
 |y|\le n^{-h_0/2}+C_Z(2h+L/r)^\alpha
                  \qquad (|u|\le h,\quad 0<h\le1/16)
\end{equation}
on the same simultaneous estimates. Their slack is~$o(Q_r)$ and both time margins exceed~$3r n^\upsilon$. For optional walks add~$\mathcal L_n W_L/W_r=o(1)$ inside the replaced layer by Lemma~\ref{m:optional}.

\section{Prescribing a cost along a curve}\label{v:sec}

To obtain exact agreement in Proposition~\ref{i:equal}, we first bring paths with different exterior data close together. We will prescribe a crossing cost along each of two curves, offsetting the difference in prices of reaching them. Even for a two-point law we can approximate these costs accurately. We use just two strengths of change in each short interval, choosing the next one according to the actual minimum reached so far.

Take an interval of whole layers of length~$\alpha r$ for~$r$ in~\eqref{m:radii}, $\alpha=1$ or~$1/2$. Relative to a given point at its initial time use coordinates
\begin{equation}\label{v:coord}
 a=v_1/r\,,\qquad y=P(v)/W_r\,,\qquad
 \mathcal A(\pi)=A(\pi)/Q_r\,.
\end{equation}
Fix~$D\ge2$ and~$0<\delta_0<1$. Take one or two real functions~$f_l$ on~$[0,\alpha]$ with
\begin{equation}\label{v:curves}
 |f_l|\le D\,,\qquad \Lip(f_l)\le D\,,\qquad
 f_2-f_1\ge\delta_0\quad\text{in the two-curve case}\,.
\end{equation}
Round each end height to the nearest site, called an anchor. Given offsets~$\omega_l\in[-D,D]$, the target cost is~$-S+\omega_l$ with the same large deterministic~$S$.

Allow a fixed finite number of product environments agreeing in~$|y|\le D+1$ by edge midpoints. The common weights are independent of all remaining variables, which may be coupled arbitrarily across environments. The data~$f_l,\omega_l$ can use the full sample. Call any one or two functions satisfying~\eqref{v:curves}, together with offsets in~$[-D,D]$, admissible data. The anchors use the same rounding convention in all environments.

Fix~$H\ge D+1$ and~$0<\epsilon<\delta_0/20$. We seek a change in a union of boxes in the common region such that the following hold in all the environments.
\begin{enumerate}
\item[(P1)] For each~$l$ there is a walk through the interval between its anchors staying within~$\epsilon$ of~$f_l$, of scaled cost at most~$-S+\omega_l+\epsilon$.
\item[(P2)] Any walk within the interval that visits a box and has scaled cost at most~$-S+H$ has initial time at most~$\epsilon$, final time at least~$\alpha-\epsilon$ and for one index~$l$ satisfies
\begin{equation}\label{v:force}
 |y-f_l(a)|\le\epsilon\quad\text{at every visit}\,,\qquad
 \mathcal A(\pi)\ge -S+\omega_l-\epsilon\,.
\end{equation}
\end{enumerate}
A visit is to a vertex in its layer copy. Walks may start or stop in a box. Thus every segment visiting the boxes costs at least~$-S-D-\epsilon$ in scaled units. Other walks are unchanged.

\begin{proposition}\label{v:main}
Given~$\eta_{\rm in}>0$, there are a measurable input test of probability at least~$1-\eta_{\rm in}$, a number~$10H\le S\le C$ and a list of at most~$C$ random changes of the common weights on the interval. Each decreases weights weakly and has output density at most~$C$ relative to the joint input law. There is a measurable event~$E$ of inputs and fresh uniforms with the following properties.
\begin{enumerate}
\item For every passing input~$x$, the section~$E_x$ has probability at least~$1/2$.
\item On~$E$, for every admissible choice of data some entry on the list gives (P1)--(P2) in all environments.
\end{enumerate}
\end{proposition}

The test, list and event~$E$ are specified without the data. In particular we need no measurability assertion for an intersection over curves. Each change uses just common weights and fresh randomness. Any measurable choice of an entry still has bounded density, by summing over the list. The number~$S$ may depend on~$r,t,\alpha$ and the fixed parameters, and can exceed any prescribed constant.

\subsection{The small boxes}

Let~$K$ be a large power of two, fixed independently of~$n$. Use~$K$ equal time intervals, with units
\begin{equation}\label{v:small}
s=\alpha r/K\,,\qquad w=W_s\,.
\end{equation}
All dyadic divisions are at cuts for large~$n$. By~\eqref{w:growth},
\begin{equation}\label{v:rat}
 Q_s/Q_r\le C K^{-\rho}\,,\qquad K Q_s/Q_r\ge\sqrt{\alpha K}\,.
\end{equation}
Write~$P_K$ for a sufficiently large fixed power of~$\log K$. Bounds as~$K$ grows hold uniformly for sufficiently large~$n$ depending on~$K$.

Place anchors at each division time. For each curve and interval take the line of slope~$t$ nearest the curve at the midpoint on a transverse grid of spacing~$\lfloor w\rfloor$. There are~$O_D(K)$ candidates per interval by~\eqref{w:growth}. Use a box in the middle quarter with transverse radius~$D_1w$ about this line for fixed~$D_1$ chosen below. Change only edges with both endpoints there in those layers. The chosen boxes lie inside the respective disjoint tubes
\begin{equation*}
 \mathcal T_l=\{(a,y):|y-f_l(a)|\le\delta_0/10\}\,,
\end{equation*}
since curve variation per interval is at most~$D W_r/K\le2D w$ in physical units and~$w/W_r\to0$.

\step{Original weights}
In every environment require
\begin{enumerate}
\item From any initial anchor of one short interval there are connections to every site of the box and from there to the final anchor of the interval, of reduced cost at most~$P_K Q_s$ each. These can be taken within transverse range~$P_K w$ of the line of the box, hence inside~$\mathcal T_l$.
\item For every segment of the original walk graph staying within~$m$ successive intervals with at least one endpoint in~$|y|\le D+1$, writing~$\Delta P$ for its physical transverse displacement,
\begin{equation}\label{v:old}
 A(\pi)\ge c_1|\Delta P|/Q_{ms}-P_K Q_{ms}\,,\qquad 1\le m\le K\,.
\end{equation}
\end{enumerate}
In item~1 test every candidate and all anchors within~$(2D+3)w$ of the line.

These tests fail with probability at most~$\eta_{\rm in}/3$ for large~$K,n$. For item~1 use~\eqref{l:sub} about each candidate line, with~\eqref{l:up} for cost and~\eqref{l:lin} split at a transverse extreme for range. Sites inside layers use also Section~\ref{l:ends} at cost~$\mathcal L_n Q_L=o(Q_s)$ and offset~$o(w)$ for fixed~$K$. Translate first if needed. For~\eqref{v:old} apply~\eqref{d:amp} to projections from either endpoint in~$O_D(K)$ cells per interval and length. Stretched exponential tails absorb all polynomial counts in~$K$.

\step{Two strengths}
For strength~$i$ condition a box on a crossing between the rounded central sites on its two faces, of cost at most~$-H_i Q_s$, $H_i\ge1$. The event is decreasing with probability at least
\begin{equation}\label{v:price}
 \exp(-C_2 H_i^2)\,.
\end{equation}
Indeed divide the middle quarter into~$J$ parts for the first power of two above~$C_3 H_i^2$. Independent trials of~\eqref{e:trial} along the central line fit for one fixed~$D_1$ and save at least~$c_2 J Q_{s/(4J)}\ge c_2\sqrt J\, Q_s/2$ on success. Take~$C_3$ sufficiently large.

For each candidate box and strength, apply Lemma~\ref{e:sampler} to the common weights on that box, with the crossing just specified as conditioning event. Compute this change on the original input, leaving the entire exterior fixed in each of the environments. With just this change require in every environment
\begin{equation}\label{v:boxlow}
 A_{\rm new}(\pi)\ge -B_i Q_s
\end{equation}
for every segment of the short interval between box sites, including excursions outside. Before conditioning the failure probability is at most~$C\exp(-c_3 B_i)$ by~\eqref{d:amp} in boundedly many cells. After conditioning it is at most
\begin{equation}\label{v:prob}
 C\exp(C_2 H_i^2-c_3 B_i)
\end{equation}
by~\eqref{v:price}. Choose~$H_1/P_K\to\infty$, then~$B_1\ge H_1$ to make~\eqref{v:prob} at most~$K^{-20}$. Put~$H_2=20 B_1$ and choose~$B_2\ge H_2$ likewise. All four can be bounded by powers of~$\log K$.

\step{The list}
Sample separate uniforms for all~$O_D(K^2)$ candidates and strengths. Some candidate boxes overlap. We test each candidate alone and combine outputs only on disjoint boxes. Let~$E$ require the original tests and that every individual output achieves its saving and satisfies~\eqref{v:boxlow}. This event is measurable. The anchors to be tested range over finite sets of sites and the lower bounds concern countably many walks. The probability of any individual output failing, summed over the candidates, is at most~$C_D K^{-18}$. Require the original tests and that~$\PP(E_x)\ge1/2$, integrating only the uniforms at input~$x$. By Markov's inequality this last requirement discards at most~$2C_D K^{-18}$ of the inputs passing the original tests.

List every fixed choice of disjoint candidate boxes in the common region and strengths, at most two boxes per interval. Take the precomputed output in each chosen box, leaving every other coordinate unchanged. Independence of the common weights from the other coordinates and Lemma~\ref{e:sampler} bound the joint density of each entry by~$\exp(2 C_2 K H_2^2)$. The number of entries depends on the fixed parameters alone. For any admissible data, the boxes along the curves are disjoint, and the list contains every choice of strengths in them.

\subsection{Controlling the accumulated error}

Fix a point of~$E$ and now choose the data arbitrarily. In tube~$l$ write~$U_j$ for the minimum from its first anchor to its anchor at the end of interval~$j$, restricted to the tube after the changes through~$j$, with~$U_0=0$. This minimum is common to all environments and independent of choices in the other tube.

\begin{lemma}\label{v:diff}
If the strength in interval~$j$ is~$i$, then independently of the previous choices,
\begin{equation}\label{v:increment}
 -(B_i+C_4 P_K) Q_s\le U_j-U_{j-1}\le -(H_i-2P_K) Q_s\,.
\end{equation}
\end{lemma}

\begin{proof}
For the upper bound keep the preceding optimum and use the original connections and new central walk. Thus each step saves at least~$H_1 Q_s/2$.

For the lower bound follow a minimizer to anchor~$j$. If its last box visit before interval~$j$ is in interval~$h$, cost to that visit is at least~$U_h-P_K Q_s$ by completing to anchor~$h$. Otherwise start at~$h=0$. Between first and last visits to the current box the cost is at least~$-B_i Q_s$ by~\eqref{v:boxlow}, since in this tube only that box changes in interval~$j$. All remaining pieces after the specified earlier visit use old weights. They cost at least~$-C_5 P_K\sqrt{j-h+1}\, Q_s$ in total by~\eqref{v:old} and~\eqref{w:growth}. Use
\begin{equation*}
 U_h\ge U_{j-1}+(j-1-h)H_1 Q_s/2
\end{equation*}
and absorb the square root up to~$O(P_K Q_s)$.
\end{proof}

Set
\begin{equation}\label{v:S}
 S=4B_1 K Q_s/Q_r\,,\qquad \theta_j^{(l)}=(-S+\omega_l)Q_r\,j/K\,.
\end{equation}
Choose strength~1 for~$U_{j-1}\le\theta_{j-1}^{(l)}$, strength~2 otherwise. By~\eqref{v:rat} and the choice of~$H_1$, for large~$K$ we have
\begin{equation*}
 D Q_r/K\le B_1 Q_s\,,\qquad C_4 P_K\le B_1\,,\qquad
 2P_K\le H_2/2\,.
\end{equation*}
Thus the target saving at each step lies in~$[3B_1 Q_s,5B_1 Q_s]$. By~\eqref{v:increment} the weaker step saves at most~$2B_1 Q_s$, and the stronger saves at least~$10B_1 Q_s$. Consequently the error~$U_j-\theta_j^{(l)}$ increases when the previous error was nonpositive and decreases otherwise. Until it changes sign its absolute value cannot grow. On crossing zero it has absolute value at most the larger of the step saving and the target saving, at most~$3B_2 Q_s$. Starting at zero gives (Figure~\ref{fig:target})
\begin{equation}\label{v:target}
 |U_j-\theta_j^{(l)}|\le 3 B_2 Q_s\,.
\end{equation}

\begin{figure}[tb]
\centering
\begin{tikzpicture}[x=1.36cm,y=1cm,font=\small]
 \foreach \x in {0,...,8}{
   \draw[guide!45,thin] (\x,-1.34)--(\x,2.88);
   \node[below] at (\x,-1.35) {$\x$};}
 \fill[window!70] (0,1.58)--(1,1.82)--(2,1.74)--(3,2.01)--(4,1.86)--(5,1.66)--(6,1.82)--(7,1.76)--(8,2.02)--(8,2.82)--(7,2.56)--(6,2.62)--(5,2.46)--(4,2.66)--(3,2.81)--(2,2.54)--(1,2.62)--(0,2.38)--cycle;
 \draw[pathA] (0,1.98)--(1,2.22)--(2,2.14)--(3,2.41)--(4,2.26)--(5,2.06)--(6,2.22)--(7,2.16)--(8,2.42);
 \foreach \x/\y in {0/1.98,1/2.22,2/2.14,3/2.41,4/2.26,5/2.06,6/2.22,7/2.16,8/2.42}
    \node[markpoint] at (\x,\y) {};
 \foreach \x/\y/\n in {.5/2.10/1,1.5/2.18/2,2.5/2.275/1,3.5/2.335/1,4.5/2.16/2,5.5/2.14/1,6.5/2.19/1,7.5/2.29/1}{
   \ifnum\n=2
    \draw[fill=upperline,draw=upperline] ({\x-.125},{\y-.21}) rectangle ({\x+.125},{\y+.21});
    \node[white,font=\footnotesize] at (\x,\y) {2};
   \else
    \draw[fill=white,draw=lowerline] ({\x-.125},{\y-.21}) rectangle ({\x+.125},{\y+.21});
    \node[lowerline,font=\footnotesize] at (\x,\y) {1};
   \fi}
 \node[left] at (0,1.98) {$f_l$};
 \draw[guide] (-.07,0)--(8.14,0);
 \node[left] at (0,0) {$0$};
 \node[above right] at (-.04,.63) {$U_j-\theta_j^{(l)}$};
 \node[below right] at (8.19,-1.35) {$j$};
 \draw[pathA] (0,0)--(1,.48) (2,-.8)--(3,-.32)--(4,.16) (5,-1.12)--(6,-.64)--(7,-.16)--(8,.32);
 \draw[pathB] (1,.48)--(2,-.8) (4,.16)--(5,-1.12);
 \foreach \x/\y in {0/0,1/.48,2/-.8,3/-.32,4/.16,5/-1.12,6/-.64,7/-.16,8/.32}
  \node[markpoint] at (\x,\y) {};
\end{tikzpicture}
\caption{Controlling the minimum along one curve. The boxes above indicate the two possible strengths. Below is a schematic plot of the error at the anchors. A positive error calls for the stronger change in the next interval. The bound on overshoot in~\eqref{v:target} is independent of the number of steps already taken.}\label{fig:target}
\end{figure}

\subsection{Walks that can compete}

List the visits of a walk to the chosen boxes. Group successive visits together if they are to the same tube and the intervening walk stays there. A \emph{run} is a maximal such group with the intervening walk. For run~$j$ of~$J$ in tube~$l$, let~$a_j,a_j'$ be its first and last interval indices. Its cost is at least
\begin{equation}\label{v:run}
 U_{a_j'}-U_{a_j-1}-2P_K Q_s
 \ge (-S+\omega_l)Q_r\,\frac{a_j'-a_j+1}{K}-C_6 B_2 Q_s\,.
\end{equation}
Indeed prepend a minimizer to the preceding anchor and a cheap connection, append a connection to the last anchor and use~\eqref{v:target}.

From the first visit to a box to the last, the successive interval indices are nondecreasing. A walk can backtrack within a layer, but the transition between layers is directed. Thus~$a_j'\le a_{j+1}$. The portions between runs and at both ends use old weights, since both ends of a changed edge are box sites in the same tube. Put
\begin{equation*}
 m_0=a_1-1\,,\qquad m_J=K-a_J'\,,\qquad
 m_j=a_{j+1}-a_j'-1\quad(1\le j<J)\,.
\end{equation*}
If consecutive runs use a common interval, the two runs count it twice and~$m_j=-1$ corrects for this. Telescoping gives
\begin{equation}\label{v:lengths}
 \sum_{j=1}^J (a_j'-a_j+1)+\sum_{j=0}^J m_j=K\,.
\end{equation}
Add~$4B_1 m_j Q_s$ to the cost of each such portion to obtain~$G_j$. The portion lies in at most~$\min(K,m_j+2)$ successive intervals, so by~\eqref{v:old}
\begin{equation}\label{v:bridge}
 G_j\ge (4B_1 m_j-P_K\sqrt{m_j+2})Q_s\,.
\end{equation}
At the ends this is at least~$-2P_K Q_s$. If~$m_j+2\ge K^{3/4}$ it exceeds~$c_4 B_1 K^{3/4} Q_s\gg Q_r$ by~\eqref{v:rat}.

\begin{lemma}\label{v:switch}
For every internal portion between successive runs,
\begin{equation*}
 G_j\ge A_K Q_r\,,\qquad A_K\longrightarrow\infty\,.
\end{equation*}
\end{lemma}

\begin{proof}
For~$m_j+2<K^{3/4}$ set~$h=(m_j+2)s$. Switching curves takes transverse change at least~$\delta_0 W_r/2$ since~$h/r\le K^{-1/4}$ and box sites are within~$O_D(w)$ of the curve. Returning to the same curve requires a visit outside the tube, hence motion at least~$\delta_0 W_r/20$. Apply~\eqref{v:old}, splitting there in the latter case, to get
\begin{equation*}
 G_j\ge c_5\delta_0 W_r/Q_h-2P_K Q_h-4B_1 Q_s\,.
\end{equation*}
Now~$Q_h/Q_r\le C K^{-\rho/4}$ and~$W_r=Q_r^2$. The conclusion follows.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{v:main}]
Summing~\eqref{v:run} and using~\eqref{v:lengths} gives
\begin{equation}\label{v:total}
 A_{\rm new}(\pi)\ge -S Q_r-J(D Q_r+C_6 B_2 Q_s)+\sum_{j=0}^J G_j\,.
\end{equation}
For cost at most~$(-S+H)Q_r$, Lemma~\ref{v:switch} forces~$J=1$ for large~$K$. Each internal portion would add at least~$A_K Q_r$ with~$A_K\to\infty$, whereas~$H$ is fixed and~$B_2 Q_s=o_K(Q_r)$. Both ends have~$m_j+2<K^{3/4}$ by~\eqref{v:bridge}, so the walk reaches within~$O(K^{-1/4})$ of both ends in scaled time. Retaining the actual offset in~\eqref{v:run} gives
\begin{equation}\label{v:one}
 A_{\rm new}(\pi)\ge (-S+\omega_l)Q_r-o_K(Q_r)\,.
\end{equation}

Consider any portion between consecutive box visits or at either end. A changed edge already has both endpoints near the curve. Otherwise, for an interior portion split the run there into two for~\eqref{v:run} and count the intervening missed intervals~$m$. By~\eqref{v:total} for this decomposition and the end bounds,
\begin{equation*}
 A_{\rm old}(\text{portion})+4B_1 m Q_s\le C_{D,H} Q_r\,.
\end{equation*}
The same holds at either end using one run. Thus~$m+2<K^{3/4}$ by~\eqref{v:bridge} and the cost is at most~$C'_{D,H}Q_r$ since~$m\ge-1$.

\step{Every visit is close to the curve}
Write~$x,z$ for the endpoints of such an unchanged portion, taking~$x$ at a box (reverse the names at the initial end). Put~$h=(m+2)s$. Since~$|y(x)|\le D+1$,~\eqref{v:old} on the whole portion gives
\begin{equation}\label{v:motion}
 |P(z-x)|\le C_{D,H} Q_r Q_h+C P_K Q_h^2=o_K(W_r)\,,
\end{equation}
using~$Q_h/Q_r\le C K^{-\rho/4}$. In particular~$|y(z)|\le D+1$, even for a portion at an end, because a box site has~$|y|\le D+O_D(w/W_r)$.

Now split at any visit~$v$ between~$x,z$. Apply~\eqref{v:old} on the two pieces, using one bounded endpoint on each. Their costs sum to at most~$C'_{D,H}Q_r$, so
\begin{equation*}
 c_1\big(|P(v-x)|+|P(z-v)|\big)
 \le C'_{D,H}Q_r Q_h+2P_K Q_h^2\,.
\end{equation*}
This controls motion at every visit, including a return to the same box. Over the intervening times the curve varies by at most~$D h/r\le D K^{-1/4}$. A visit at a changed edge is already within~$O_D(w/W_r)$ of the curve. All visits therefore lie within~$\epsilon$ of the same curve once~$K$ is large. Together with~\eqref{v:one} this proves (P2).

For (P1) use the minimizer for~$U_K$ in tube~$l$. It meets the cost bound by~\eqref{v:target} and must visit a box by~\eqref{v:old}, since~$S\ge c_6 B_1\sqrt K$. Apply (P2), which identifies its curve by disjointness. Fix~$K$ large enough for all requirements, including~$S\ge10H$. Then~$S\le4B_1 K$. All choices of~$K$ were uniform over the data, proving the deterministic implication on~$E$.
\end{proof}

\section{Matching two exterior problems}\label{y:sec}

Cut an interval out of each of two samples. We want the exterior costs on its faces to agree up to additive constants. Section~\ref{v:sec} gives only approximate control. In an unchanged band next to each face, an intersection will turn this approximation into an identity. To choose the exchange we need the identity to survive a later replacement in the interior.

\subsection{The four assignments}

Fix~$o,\bar o$ as in~\eqref{i:sites} in two independent samples. The second may be the reference problem of Section~\ref{i:goal}. Label the samples~$1,2$. Their prices, tilts and end cuts need not agree. For~$r$ in~\eqref{m:radii} use~$u=(v_1-o_1)/r$ and~$y=P(v-o)/W_r$ in each sample, with~$\bar o$ replacing~$o$ in the second. Translation by~$\bar o-o$ identifies these coordinates, including the two copies of each cut. The required layers exist in both samples by the margins in~\eqref{i:sites}.
\emph{Use~$Q_r$ as cost unit throughout this section} unless physical units are explicit. This scales all primary costs and prices, including~$M_J,D^J,H,\Delta$. Thus~$\mathcal A=A/Q_r$ and the threshold in~\eqref{i:short} is~$M_J+4 b_L/Q_r$.

For large~$D$, $0<w_0<1/4$ and a small fixed dyadic number~$h=2^{-j}<1/16$, put
\begin{equation}\label{y:regions}
 \begin{split}
 \mathcal C_r&=\{|u|\le1,\ |y|\le D\}\,,\qquad
 \mathcal H_r=\{|u|\le h,\ |y|\le D\}\,,\\
 \mathcal W_\pm&=\{u=\pm h,\ |y|\le w_0\}\,.
 \end{split}
\end{equation}
Dyadic times are cuts for large~$n$. Round heights to nearest sites. Use edge midpoints for membership, including in the auxiliary field.

The \emph{assignment}~$(k,k')$, $k,k'\in\{1,2\}$, uses sample~$k$ with the weights in~$\mathcal C_r$ taken from sample~$k'$, including secondary and auxiliary weights. Call~$\mathcal H_r$ the hole. We allow replacements of both holes, called completions, before making assignments.

Call an assignment \emph{confined} if every walk in~\eqref{i:short} relative to its own ordinary minimum uses both windows~$\mathcal W_\pm$ and stays in~$|y|<D/2$ between them. Test both sides of any displacement. Exterior arrays \emph{match} if~\eqref{i:windows} holds in the two lexicographic coordinates separately, allowing constants for each class on~$\mathcal W_-$ and a common constant on~$\mathcal W_+$. In particular these arrays are independent of how the holes are filled.

For two confined assignments with matching arrays and identical holes, the matching conditions of Definition~\ref{i:conditions} hold. Take the two cuts at~$\pm h$ and the region between them in~$|y|<D/2$. Indeed, if the centers are~$(iL,jd),(\bar iL,\bar j d)$, the translated cutoff is~$\bar z=z+(\bar j-j)d$. The midpoint heights~$\theta_e$ of~\eqref{i:fill} increase by exactly the same amount, since time there is measured from the beginning of the layer. The same branch of that rule therefore applies. Both the tested midpoint and its upward translate lie in~$|y|<D$ since~$d/W_r=o(1)$, and the auxiliary input at a vacancy is common as well. This accounts for every cutoff in the cell, with or without the displacement.

Consequently, when the minima and selected walks exist as in Lemma~\ref{i:choicewalk}, Proposition~\ref{i:equal} identifies the two vectors
\begin{equation}\label{y:vector}
 (X_o,X_o^{\rm abs},Y_o,\Lambda_o)
\end{equation}
in physical units. The common constant in~\eqref{i:windows} on the right is important here. It cancels when comparing the two lags relative to~$\Delta$.

\subsection{The required change}

We change weights outside the holes before making assignments, seeking the following for all four assignments and every admissible completion.
\begin{enumerate}
\item[(i)] The assignment~$(k,k')$ is confined and its ordinary minima satisfy
\begin{equation}\label{y:drop}
 |M_J^{k,k'}-(M_J^k-S_*)|\le1\,,\qquad J=A,B\,,
\end{equation}
for a common~$S_*$. The values on the right are those of sample~$k$ before any changes or completions.
\item[(ii)] Its exterior arrays match the original ones of sample~$k'$.
\end{enumerate}
Thus assignments with fixed~$k'$ have identical holes and matching arrays. For fixed~$k$ their values of~$\Delta$ differ by at most four scaled units.

\step{Interval estimates}
Extend beyond end cuts by independent layers as needed. For fixed~$Z\ge1$ require
\begin{equation}\label{y:Z}
 Z_I\le Z\chi(h_I,r)^\lambda
\end{equation}
on~\eqref{l:shell} about the center with~$\lambda$ as in~\eqref{l:weight}, in both original samples and all assignments before changes with original holes. On the layer immediately following the central cut include every modification of Definition~\ref{i:options}.

A completion is admissible if~\eqref{y:Z} holds in~$|u|\le h$ for all assignments including modifications. Test whole layers, including~$|y|>D$. Since~$hr,r$ are division points in~\eqref{l:shell}, each interval of the test lies entirely inside or outside the time range of the holes. Thus before the changes Proposition~\ref{l:compact} applies in every assignment with any admissible completion.

\step{Attainment under replacement}
Work on original samples satisfying the finiteness conclusions in the proof of Lemma~\ref{i:choicewalk}, in particular finiteness of the set of simple competitors below any fixed level. Include every fixed option and the exterior problems at the window sites. These requirements hold almost surely. For fixed~$n,r$ the holes, the exchange regions and the sets of edges to be changed are finite. Arbitrary replacements of finitely many weights by finite nonnegative weights preserve attainment. Indeed on a simple part the cost changes by at most the sum of the absolute changes to the edge weights, uniformly over the part. For~\eqref{i:fill} only finitely many output coordinates are affected for each cutoff. The same finite-sublevel argument therefore applies after replacement. Secondary weights in~$[1,2]$ again allow erasing cycles and minimizing the second coordinate.

The deterministic comparison below uses the minimum pairs, which exist even if several walks attain them. For the actual exchange we will also need uniqueness. Each fixed exchange permutes independent coordinates. Each random change has output law of bounded density, as proved below. Thus the null set of ties from Lemma~\ref{i:choicewalk} stays null in these laws and, by~\eqref{o:integral}, for almost every exterior and almost every fresh completion.

\step{Original samples}
Fix~$C_*$ large and set~$\varepsilon_n=(\log n)^{C_*} Q_L/Q_r$ and~$\eta_n=(\log n)^{C_*}W_L/W_r$. By~\eqref{w:growth} both vanish uniformly in~$r$. Require the following.
\begin{enumerate}
\item All option minima are at least~$M_J-\varepsilon_n$ for the corresponding class.
\item The estimates for end portions of Section~\ref{l:ends} hold throughout the polynomial location range there, both on ordinary and on the specified modified layers.
\item Every ordinary walk of slack at most one for either problem visiting~$|y|\le1$ at a cut in~$|u|\le1/16$ stays in~$|y|\le D_1$ for~$|u|\le8$. There subwalk costs have absolute value at most~$D_1$ and transverse motion over times~$v\le1$ is at most~$D_1(v+L/r)^\alpha$.
\end{enumerate}
On~\eqref{y:Z} these hold simultaneously with overwhelming probability by Lemma~\ref{m:optional}, Section~\ref{l:ends} and Lemma~\ref{l:center} with~$B=10,R=1$, including its final observation. Only~$Z$ and the law determine~$D_1$.

\step{Approaching walks and intersections}
In each sample require ordinary walks~$\pi_A,\pi_B$ of slack at most~$\varepsilon_n$ in their respective problems, with~$|y|\le\eta_n$ at the central transition and no common ordinary edge before it. Impose two tests with~$0<\xi,\xi'\le1$, $D_0\ge D_1$.
\begin{enumerate}
\item[(a)] Any two ordinary walks for the same problem of slack at most~$\xi$, staying in~$|y|\le D_0$ in~$|u|\le8$, share an ordinary edge in every interval of whole layers of length at least~$1/16$ in~$|u|\le4$.
\item[(b)] For these walks of slack also at most~$\xi'$, the central heights have diameter at most~$w_0/10$.
\end{enumerate}
These are tests from Section~\ref{o:sec}. We choose~$w_0$ after~$\xi$ and before~$\xi'$.

The changes will be made on the four intervals
\begin{equation}\label{y:four}
 [-2,-1]\,,\qquad [-1,-1/2]\,,\qquad [1/2,1]\,,\qquad [1,2]\,.
\end{equation}

\begin{proposition}\label{y:main}
For every~$Z$ there exist~$D_0,D$ as above. For each~$\xi$ choose~$w_0$ so that for every~$\xi'$ the following holds for all sufficiently small dyadic~$h$. Given~$\eta>0$, there are additional tests on~\eqref{y:four} of joint probability at least~$1-\eta$, a random change there of bounded density, and a measurable event of inputs and fresh randomness. For every input satisfying the hypotheses and tests the event has section probability at least~$p_*>0$. On this event the change gives (i)--(ii) for every admissible completion.
\end{proposition}

The change is a uniform choice from a fixed finite list. Each uses only primary weights on these intervals and fresh randomness, changes only primary weights in~$|y|<D-1$ and has bounded density. The tests can use both samples on each interval. The constants are uniform for large~$n$, with~$S_*$ deterministic given~$r,t$ and the fixed parameters. The constants in the density bound and~$p_*$ may depend on~$\eta$ and all earlier choices, and are uniform in the prices,~$r,t$ and the completion.

\step{Order of choices}
First obtain~$D_1$ from~$Z$, then~$C_1,D_c$ and the range in Lemma~\ref{y:upper}. The bounds after all four visits in Lemma~\ref{y:hit}, including~$C_2$, use only~$Z,C_1,D_c$ and the law. This fixes~$D,D_0$ and the threshold~$H_*$ ensuring all four visits before we choose~$\xi$. The first test gives a separation depending on~$\xi$, which determines the window width~$w_0$. Only after the second test is fixed do we choose~$h$ and the accuracy of the changes.

\subsection{Which curves and which costs?}

Work first in either original sample, suppressing the sample index. Write~$y_J(u)$ for the height of~$\pi_J$ at a cut. Let~$c_0$ be the cost of the suffix of~$\pi_A$ from time zero with terminal price. Define on the two witnesses
\begin{align*}
 x_J(u)&=\text{prefix cost to }u\text{ including price} - M_J+c_0\,,\\
 z_J(u)&=\text{suffix cost from }u\text{ including price} - c_0\,.
\end{align*}
Then~$0\le x_J(u)+z_J(u)\le\varepsilon_n$ and~$z_B(0)=o(1)$. Indeed exchange the suffixes from~$1/2$ onward, adjusting the starting heights on~$[0,1/2]$. By Proposition~\ref{l:compact} and~$|y_J(0)|\le\eta_n$ each suffix is available to the other problem at extra cost~$o(1)$, since terminal prices agree. By optimality and the estimates with~$D_1$,
\begin{equation}\label{y:bounds}
 |y_J(u)|+|x_J(u)|+|z_J(u)|\le C_1\quad (|u|\le3)
\end{equation}
at cuts, with~$C_1$ depending only on~$Z$ and the law.

\begin{lemma}\label{y:sep}
At~$u=-2,-1/2$ we have~$y_B(u)-y_A(u)\ge\delta_1>0$, where~$\delta_1$ can depend also on~$\xi$.
\end{lemma}

\begin{proof}
The starts are strictly ordered. If~$y_B(u)\le y_A(u)$, take the first cut at which the strict order is lost. For equality the two walks use a common exit of the preceding layer. For strict reversal, erase cycles from the two crossings of that layer. Their four ends alternate on the boundary of a rectangle containing both crossings, so the two paths intersect. On the square lattice an intersection gives a common vertex. It belongs to the same layer copy for the two original walks.

Exchange suffixes at this vertex. Prices at the two starts are retained and both terminal prices are the same function of the exit height. Thus the sum of the two priced costs is unchanged. The new slacks are nonnegative and sum to at most~$2\varepsilon_n$. The new walk for~$A$ follows~$\pi_B$ through~$[-1/4,-1/8]$, sharing no edge there with~$\pi_A$. Both have small height at zero and thus satisfy the bound with~$D_1$, contradicting (a).

For small positive separation~$v$ exchange suffixes from~$u+1/8$ onward, adjusting starting heights on the intervening interval by Proposition~\ref{l:compact}. Total increase is at most~$C(v+L/r)^\alpha$. Each new competitor still has slack below~$\xi$ for small enough~$v$, giving the same contradiction.
\end{proof}

Set~$s_A=-1$, $s_B=1$. Prescribe linear curves with the endpoints and offsets in Figure~\ref{fig:four}. The outer offsets subtract the costs of approaching from sample~$k$. The inner ones restore those costs in sample~$k'$.

\begin{figure}[tb]
\centering
\begin{tikzpicture}[x=3cm,y=1.12cm,font=\small]
 \foreach \a/\b in {-2/-1,1/2}{\fill[guide!9] (\a,-1.34) rectangle (\b,1.34);}
 \foreach \a/\b in {-1/-.5,.5/1}{\fill[window] (\a,-1.34) rectangle (\b,1.34);}
 \foreach \a/\b in {-.375/-.25,.25/.375}{
   \fill[pattern=north east lines,pattern color=guide!55] (\a,-1.34) rectangle (\b,1.34);}
 \draw[thin,guide] (-2,-1.34) rectangle (2,1.34);
 \draw[guide,densely dotted] (-2,0)--(2,0);
 \foreach \a/\n in {-2/-2,-1/-1,-.5/{-\frac12},.5/{\frac12},1/1,2/2}{
   \draw[thin,guide] (\a,-1.34)--(\a,1.34);
   \node[below] at (\a,-1.4) {$\n$};}
 \fill[saving!9] (-.055,-1.33) rectangle (.055,1.33);
 \foreach \a in {-.055,.055}{\draw[trace] (\a,-1.34)--(\a,1.34);}
 \node[below] at (0,-1.4) {$0$};
 \foreach \a/\n in {-1.5/k,-.75/k',0/k',.75/k',1.5/k}
    \node[above] at (\a,1.38) {sample $\n$};
 \draw[pathA] (-2,-.55)--(-1,-1)--(-.5,-.69);
 \draw[pathB] (-2,.82)--(-1,1)--(-.5,.57);
 \draw[saving,line width=1.35pt] (.5,.41)--(1,0)--(2,-.32);
 \draw[lowerline,thin] (-.5,-.69)--(-.41,-.49)--(-.30,-.54)--(-.23,-.33)--(-.18,-.39)--(-.12,-.17)--(-.055,-.09);
 \draw[upperline,thin,dashed] (-.5,.57)--(-.44,.45)--(-.37,.64)--(-.32,.37)--(-.2,.39)--(-.145,.21)--(-.055,.10);
 \draw[saving,thin] (.055,.06)--(.155,.10)--(.21,.26)--(.25,.19)--(.31,.38)--(.36,.31)--(.5,.41);
 \foreach \a in {-.055,.055}{\draw[black,line width=1.5pt] (\a,-.17)--(\a,.17);}
 \node[left,lowerline] at (-2,-.55) {$A$};
 \node[left,upperline] at (-2,.82) {$B$};
 \node[fill=window,inner sep=1.5pt,right] at (-.99,-1.12) {$-1$};
 \node[fill=window,inner sep=1.5pt,right] at (-.99,1.12) {$+1$};
 \foreach \a/\b in {-2/-.55,-1/-1,-.5/-.69,-2/.82,-1/1,-.5/.57,.5/.41,1/0,2/-.32}
    \node[markpoint] at (\a,\b) {};
\end{tikzpicture}
\par\medskip
{\small\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}clcc@{}}
 \toprule
 Row & Time interval & End heights & Offset\\
 \midrule
 1 & $[-2,-1]$ & $(y_J^k(-2),s_J)$ & $-x_J^k(-2)$\\
 2 & $[-1,-1/2]$ & $(s_J,y_J^{k'}(-1/2))$ & $x_J^{k'}(-1/2)$\\
 3 & $[1/2,1]$ & $(y_A^{k'}(1/2),0)$ & $z_A^{k'}(1/2)$\\
 4 & $[1,2]$ & $(0,y_A^k(2))$ & $-z_A^k(2)$\\
 \bottomrule
\end{tabular}}
\caption{The crossings for assignment~$(k,k')$. The heights at~$u=-1$ are~$s_A=-1$ and~$s_B=1$. Both problems use the same terminal price, so on the right we use only the suffix of~$A$. Thin lines connect the prescribed segments to the windows at~$\pm h$. The hatched bands give exact agreement.}\label{fig:four}
\end{figure}

In Proposition~\ref{v:main} the data bound~$D_c$ depends only on~$C_1$, with separation~$\min(\delta_1,1/2)$. Account for a common shift at most~$1/W_r$ when centering each interval to make the physical anchors identical at~$\pm1$ across samples.

Take~$D>D_c+5$. Each row in Figure~\ref{fig:four} prescribes two changes, one for each source of the row weights. More precisely, for a fixed sample~$b\in\{1,2\}$ consider the following two uses of its data.
\begin{enumerate}
\item In rows~1 and~4 take~$k=b$. The weights in the row are those of~$b$ for either choice of~$k'$, because the assignment only replaces layers between~$-1$ and~$1$.
\item In rows~2 and~3 take~$k'=b$. The two choices of~$k$ give environments agreeing in~$|y|\le D$ by midpoints. The common weights from~$b$ are independent of their joint exterior. Both the curves and the offsets for this row depend only on~$b$.
\end{enumerate}
Apply Proposition~\ref{v:main} to each of these eight problems, using identical parameters for both samples in each row. Its entire common region~$|y|\le D_c+1$ in the local coordinates lies in~$|y|<D-1$. The two changes in one row act on different samples. Different rows have disjoint ordinary edge sets, since they consist of whole layers and the shared cuts carry no vertical edges. Thus every walk tested by (P1)--(P2) in one row keeps its cost under the other row changes and under all completions. In an inner row the simultaneous assertion of Proposition~\ref{v:main} covers both choices of exterior, even for walks leaving~$|y|\le D$.

Write~$S_1,\ldots,S_4$ for the gains, $S_*=\sum_i S_i$, $H_*$ for the allowed excess in (P2) and~$\epsilon$ for the accuracy. Thus~$S_i\ge10H_*$. Assume for now the two conclusions (P1)--(P2) of Proposition~\ref{v:main}.

Below~$\delta_r$ denotes an error bound of the form
\begin{equation}\label{y:omega}
 \delta_r=C(h+\epsilon+L/r)^\beta+o(1)\,,
\end{equation}
with~$\beta>0$ decreased as needed, from Proposition~\ref{l:compact},~\eqref{l:short} and the motion bound with~$D_1$. The constant~$C$ may increase a bounded number of times. The~$o(1)$ is uniform in~$r$. These bounds and constants in~$C w_0^\beta$ are independent of~$H_*,S_i$ and the completion.

\subsection{Which crossings must a competitor use?}\label{y:hitsec}

Fix~$(k,k')$ and any admissible completion. Normalize prefixes for~$J$ by subtracting~$M_J^k-c_0^k$ and suffixes by subtracting~$c_0^k$, with superscripts denoting the original sample.

\begin{lemma}\label{y:upper}
For either~$J$ there is an ordinary competitor of priced cost at most
\begin{equation}\label{y:top}
 M_J^k-S_*+\delta_r\,.
\end{equation}
For an ordinary competitor required to use one given site of either window in~\eqref{y:regions}, the same holds with error~$C w_0^\beta+\delta_r$.
\end{lemma}

\begin{proof}
Use~$\pi_J^k$ to~$-2$, the two incoming prescribed crossings for~$J$, the two outgoing ones, and~$\pi_A^k$ from time~2. By the offsets in Figure~\ref{fig:four} it suffices to join the two inside anchors with cost at most
\begin{equation}\label{y:coreup}
 -x_J^{k'}(-1/2)-z_A^{k'}(1/2)+C w_0^\beta+\delta_r\,.
\end{equation}
Use the prescribed height at both~$-h,h$ up to rounding, or zero in the first assertion. In sample~$k'$ the portions of~$\pi_J^{k'}$ from~$-1/2$ to zero and~$\pi_A^{k'}$ from zero to~$1/2$ have the desired total cost up to~$o(1)$ by the suffix comparison. Omit their parts in~$[-h,h]$ at cost increase at most~$\delta_r$ by~\eqref{l:short}. Adjust the endpoints by at most~$w_0+\delta_r$ using Proposition~\ref{l:compact}. It keeps the adjusted walks bounded in terms of~$Z$ and the witness bounds, hence available unchanged for large~$D$. In the completed center use the short upper bound following~\eqref{l:short}. For height zero omit the term in~$w_0$.
\end{proof}

Consider any option for class~$J$ with priced value at most
\begin{equation}\label{y:comp}
 M_J^k-S_*+1\,.
\end{equation}

\begin{lemma}\label{y:hit}
For sufficiently large~$H_*$ depending on~$D$ and the geometric bounds, each walk in~\eqref{y:comp} visits a box in every row of Figure~\ref{fig:four}. In each row take the segment from its first to its last box visit in that row. The four segment costs are at most~$-S_i+H_*$. Each segment follows one prescribed curve as in~\eqref{v:force}, and the two incoming indices are the same.
\end{lemma}

\begin{proof}
Mark all visits in chosen boxes and all visits in central layers~$|u|\le1$ with~$|y|\le D+2$, using layer copies and including either side of any displacement. Every edge differing from the original option in sample~$k$ has both endpoints marked, since the enlargement covers midpoint choices, shifts and auxiliary weights. With no marks the original option bound excludes~\eqref{y:comp}.

\step{The two exterior pieces}
The normalized prefix to first mark and suffix from last mark cost at least~$-C_D$ each. Indeed in sample~$k$ connect the first mark to~$\pi_J^k$ at time~3 and continue. Its suffix there costs~$c_0^k+O(1)$ by~\eqref{y:bounds} and the resulting option costs at least~$M_J^k-\varepsilon_n$. For the reverse comparison connect from~$\pi_J^k$ at~$-3$. Both connections cost at most~$C_D$ by Section~\ref{l:ends} and Proposition~\ref{l:compact}.

Here is why both comparisons are legitimate options in sample~$k$. The retained piece has its original weights up to the mark. A displacement already in the piece is kept. If we stop inside a modified layer, finish it with that same modification in sample~$k$. In the reverse construction, if the retained suffix starts inside this layer, enter without a displacement, as allowed by Definition~\ref{i:options}. When adjoining at a transition keep the height on the specified side, shifting the other height by at most~$d/W_r=o(1)$ if the displacement is retained. If the retained piece has used neither the modification nor the displacement, an ordinary connection suffices. There is no label constraint on the new walk.

\step{Counting the four visits}

The order of visits to distinct rows is their time order, even if a walk backtracks inside one layer. Between the two extreme marks remove each visited row's first-to-last box segment. At most five complementary pieces remain. They use the completed assignment before the changes, and their endpoints are bounded, so each costs at least~$-C_D$ by the bounds after Proposition~\ref{l:compact}, including options. If~$\mathcal I$ denotes the visited rows and~$b_i$ the removed costs,~\eqref{y:comp} implies
\begin{equation*}
 \sum_{i\notin\mathcal I} S_i+\sum_{i\in\mathcal I}(b_i+S_i)
     \le 1+7 C_D\,.
\end{equation*}
Each summand in the second sum is at least~$-D_c-1$ by (P2), also when~$b_i>-S_i+H_*$. Take~$H_*>1+7C_D+4(D_c+1)$. Since~$S_i\ge10H_*$, no row can be missing and every~$b_i$ is at most~$-S_i+H_*$. Thus~\eqref{v:force} applies in all four rows.

All central marks occur after the visits in row~1 and before those in row~4. Hence the first and last marks are box visits in these two outer rows. All segment endpoints are bounded in terms of~$D_c$, so the prefix, suffix and three intervening lower bounds are independent of~$D$. By~\eqref{y:comp} the three intervening pieces also have bounded upper cost independently of~$D,H_*,S_i$. Those across~$\pm1$ span at most~$2\epsilon$ in time. Their transverse changes are at most~$\delta_r$ and costs at least~$-\delta_r$ by Proposition~\ref{l:compact} and~\eqref{l:short}. Hence the two heights near~$-1$ agree on the choice of~$s_J$.
\end{proof}

Denote this incoming index by~$l$, the four segments by~$B_1,\ldots,B_4$ and the piece between~$B_2,B_3$ by~$\pi_0$. Proposition~\ref{l:compact} gives on~$\pi_0$ the motion bound~\eqref{l:motion} and height and absolute subwalk cost bounds~$C_2$ independent of~$D,H_*,S_i$. We take~$D>4C_2+10$.

\subsection{Comparison with the original walks}\label{y:compare}

\begin{lemma}\label{y:outside}
The normalized prefix before~$B_1$ and suffix after~$B_4$ have respective costs at least
\begin{equation}\label{y:outerbound}
 x_l^k(-2)+(\xi/2)\one_{\{l\ne J\}}-\delta_r\,,\qquad z_A^k(2)-\delta_r\,.
\end{equation}
\end{lemma}

\begin{proof}
The prefix uses original edges of sample~$k$. Its end site is within time~$\epsilon$ and height~$C\epsilon+o(1)$ of the anchor of~$\pi_l^k$ at~$-2$. In sample~$k$ connect to~$\pi_l^k$ at~$-3/2$, at most~$\delta_r$ above its cost between~$-2,-3/2$. Indeed finish the current layer by Section~\ref{l:ends}. At the resulting cut~$\pi_l^k$ is within~$\delta_r$ by motion. Use the endpoint estimate and~\eqref{l:short} for its omitted initial part.

Continue on~$\pi_l^k$. For~$l=J$ the resulting walk costs at least~$M_J^k$. For~$l\ne J$ we claim that it costs more than~$M_J^k+\xi$. Otherwise we have two walks for~$J$ of slack at most~$\xi$, namely this competitor and~$\pi_J^k$. Both pass near zero at the central cut, so both obey the bound with~$D_1\le D_0$. On~$[-5/4,-1]$ the competitor agrees with~$\pi_l^k$. The two approaching walks have no common edge there, contradicting (a).

Subtracting the connection and continuation costs thus gives the first bound of~\eqref{y:outerbound}, since~$\pi_l^k$ has slack at most~$\varepsilon_n=o(1)$. For the second connect from~$\pi_A^k$ at~$3/2$ to the last site of~$B_4$ and use optimality for~$A$ with the common terminal price.
\end{proof}

We preserve the two hatched bands in Figure~\ref{fig:four},
\begin{equation}\label{y:bands}
 [-3/8,-1/4]\,,\qquad [1/4,3/8]\,.
\end{equation}

\begin{lemma}\label{y:restore}
In the original sample~$k'$ there is an ordinary walk from the site of~$\pi_l^{k'}$ at~$-1/2$ to the site of~$\pi_A^{k'}$ at~$1/2$ costing at most~$\mathcal A(\pi_0)+\delta_r$. It coincides with~$\pi_0$ in both bands of~\eqref{y:bands} and at the cut~$-h$. It has height at zero within~$\delta_r$ of the heights of~$\pi_0$ at both~$-h,h$.
\end{lemma}

\begin{proof}
Trim~$\pi_0$ to~$[-1/2,1/2]$ at cost increase at most~$\delta_r$ by~\eqref{l:short}. The new endpoints are within~$\delta_r$ of the anchors by~\eqref{v:force} and motion. Outside~$[-h,h]$ the retained pieces use the original sample~$k'$ by the height bound~$C_2$. Correct the endpoints by minimizing up to the old site at~$-7/16$ and from the old site at~$7/16$. By Proposition~\ref{l:compact} this costs at most~$\delta_r$ extra.

Between~$-h,h$ the old piece costs at least~$-\delta_r$ and its endpoints differ in height by at most~$\delta_r$, even with an option. In sample~$k'$ join the same site at~$-h$ to the rounded equal transverse height at~$h$. By the short upper bound and motion a minimizer costs at most~$\delta_r$ and moves at most~$\delta_r$. Adjust the piece up to~$1/8$ to rejoin the walk there at extra cost at most~$\delta_r$.
\end{proof}

Attach the original prefix of~$\pi_l^{k'}$ and suffix of~$\pi_A^{k'}$ to the walk in Lemma~\ref{y:restore}. Write~$s_{k'}\ge0$ for the resulting slack for~$l$ in sample~$k'$. Then
\begin{equation}\label{y:slack}
 s_{k'}\le x_l^{k'}(-1/2)+\mathcal A(\pi_0)+z_A^{k'}(1/2)+\delta_r\,.
\end{equation}
Heights on~$|u|\le8$ are bounded by the witness estimates outside~$[-1/2,1/2]$ and Proposition~\ref{l:compact} inside. Choose~$D_0$ to include them.

For the full priced value~$V$ add~\eqref{y:outerbound}, the segment costs with offsets and the short joining costs. Rows~1 and~4 cancel~$x_l^k(-2),z_A^k(2)$. The remaining offsets are exactly those in~\eqref{y:slack}. Thus
\begin{equation}\label{y:key}
 V-(M_J^k-S_*)\ge s_{k'}+(\xi/2)\one_{\{l\ne J\}}-\delta_r\,.
\end{equation}

\subsection{Localization and exact identities}

Equations~\eqref{y:top},~\eqref{y:key} give~\eqref{y:drop} with error~$\delta_r$. Walks in~\eqref{i:short} have at most~$4b_L/Q_r=o(1)$ further excess, so~$l=J$ and~$s_{k'}\le\xi'$ for small errors. By test (b) the restored height at zero is within~$w_0/10$ of that of~$\pi_J^{k'}$. Lemma~\ref{y:restore} puts both window heights within~$w_0/10+\delta_r$ of zero. This and~$C_2<D/2$ give (i).

\step{Prescribed sites}
For any~$w\in\mathcal W_-$ concatenate a lexicographically minimal prefix in the assignment with a minimizing continuation. By Lemma~\ref{y:upper} its excess above~$M_J^k-S_*$ is at most~$C w_0^\beta+\delta_r$. For this smaller than~$\xi/4$ and~$\delta_r$ small,~\eqref{y:key} gives~$l=J$ and a restored walk of slack at most~$\xi$ in sample~$k'$. The prefix agrees with it in the first band of~\eqref{y:bands} and stays in~$|y|<D/2$ from there to the window. Likewise use a minimizing prefix and lexicographically minimal suffix from the later window with the second band.

In sample~$k'$ ordinary minima through these sites cost at most~$M_J^{k'}+C w_0^\beta+\delta_r$. Adjust~$\pi_J^{k'}$ between~$-1/2,1/2$ by Proposition~\ref{l:compact} on either side of the site, since its height there is within~$\delta_r$ of zero. All such minimizers satisfy the~$D_1$ bound by their window visit. Take~$D>2D_1+2$.

\step{Splicing}
For fixed~$J$ the prefix to~$w$ above shares an edge in the first band with every lexicographically minimal prefix in sample~$k'$ to any~$w'\in\mathcal W_-$. Apply test (a) to the restored walk and the original walk through~$w'$. From a shared vertex to the window both pieces use the same environment. Interchange them as in Figure~\ref{fig:splice}, even if the common edge was traversed in opposite directions. Thus
\begin{equation}\label{y:lex}
 D_{k,k'}^J(w')+D_{k'}^J(w)
 \ \le_{\rm lex}\ D_{k,k'}^J(w)+D_{k'}^J(w')\,.
\end{equation}
Here each~$D$ denotes the pair of minimum primary and secondary costs. To obtain the reverse inequality start with a minimizing prefix to~$w'$ in the assignment and one to~$w$ in the original sample. The argument gives a common vertex for this pair too. Antisymmetry of lexicographic order gives equality of the pairs in~\eqref{y:lex}. Subtracting coordinatewise,
\begin{equation*}
 D_{k,k'}^J(w')-D_{k'}^J(w')
       =D_{k,k'}^J(w)-D_{k'}^J(w)\,.
\end{equation*}
This is precisely a constant shift in each coordinate on the earlier window. For suffixes use the second band with~$J=A$ and the common terminal price. The same subtraction gives a shift independent of the class. This proves (ii), the exterior condition in Definition~\ref{i:conditions}.

\begin{figure}[tb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
 \foreach \x/\titletext in {0/{Minimizing prefixes},7.32/{Interchanged pieces}}{
   \begin{scope}[xshift=\x cm]
     \node at (2.18,1.42) {\titletext};
     \fill[window] (1.24,-1.06) rectangle (2.48,1.06);
     \draw[trace] (1.24,-1.06)--(1.24,1.06) (2.48,-1.06)--(2.48,1.06);
     \draw[black,line width=1.5pt] (4.38,-.88)--(4.38,.88);
     \node[below] at (1.86,-1.12) {shared band};
     \node[below] at (4.38,-1.12) {$\mathcal W_-$};
     \draw[pathA] (0,-.8)--(.7,-.64)--(.95,-.74)--(1.47,-.28)--(1.86,0);
     \draw[pathB] (0,.8)--(.54,.55)--(1.04,.68)--(1.56,.36)--(1.86,0);
     \draw[saving,line width=2pt] (1.86,0)--(2.29,.10);
     \node[markpoint] at (1.86,0) {};
     \node[markpoint] at (2.29,.1) {};
     \node[left,lowerline] at (0,-.8) {$(k,k')$};
     \node[left,upperline] at (0,.8) {$k'$};
     \node[right] at (4.38,-.58) {$w$};
     \node[right] at (4.38,.6) {$w'$};
   \end{scope}}
 \def\lowerpiece{(2.29,.1)--(2.89,-.39)--(3.43,-.25)--(3.79,-.67)--(4.38,-.58)}
 \def\upperpiece{(2.29,.1)--(2.78,.44)--(3.22,.33)--(3.82,.77)--(4.38,.6)}
 \draw[pathA] \lowerpiece;
 \draw[pathB] \upperpiece;
 \begin{scope}[xshift=7.32cm]
   \draw[pathB] \lowerpiece;
   \draw[pathA] \upperpiece;
 \end{scope}
\end{tikzpicture}
\caption{Splicing at a common vertex. Line styles indicate which initial problem the prefix belongs to. All weights agree along the interchanged pieces, so the sum of the two costs stays fixed. The intersection used for another pair of endpoints may be elsewhere in the band.}\label{fig:splice}
\end{figure}

\begin{proof}[Completion of the proof of Proposition~\ref{y:main}]
Given~$\xi$ obtain the separation in Lemma~\ref{y:sep} and take~$w_0$ small enough for all errors~$C w_0^\beta$ together to be at most~$\xi/10$. Given~$\xi'$ take~$h,\epsilon$ small and~$n$ large so the errors~$\delta_r$ total less than~$\min(\xi,\xi',w_0)/20$, with~$\epsilon$ small relative to separation.

Use the eight applications of Proposition~\ref{v:main} with input exceptions at most~$\eta/8$ each. The additional tests are their eight input tests. These use only the indicated rows. For the random change, generate all eight lists with independent uniforms and choose an entry uniformly on each list, independently of everything else. For fixed entry indices the operations use disjoint sets of independent coordinates, so the density bounds multiply. Averaging gives the same bound for the random change.

\step{One event for all completions}
On inputs with approaching walks choose the first witnessing pair in a fixed enumeration in each sample. The witnesses determine the straight lines, anchors and offsets in Figure~\ref{fig:four}. Form the event that the hypotheses and input tests hold, that the eight events~$E$ of Proposition~\ref{v:main} occur, and that the chosen entries satisfy (P1)--(P2) for these data. All these conditions are measurable. In particular with these specified curves the last tests compare countably many walks to measurable heights and costs. The choice of witnesses is used only in defining the event. The change itself inspects no weights outside the rows.

On every passing input the eight events have joint conditional probability at least~$2^{-8}$ by independence of the fresh uniforms. On their intersection each list has at least one suitable entry. If~$N_1,\ldots,N_8$ bound the list sizes, the section probability is therefore at least
\begin{equation}\label{y:prob}
 p_*=2^{-8}\prod_{i=1}^8 N_i^{-1}\,.
\end{equation}
The deterministic argument from Lemma~\ref{y:upper} through~\eqref{y:lex} works on this event for every admissible completion. No probability is taken over a universal condition on completions.
\end{proof}

\section{Choosing the exchange without bias}\label{x:sec}

Return to physical costs in the two samples of Section~\ref{i:goal}, with radii~\eqref{m:radii}. Take the product of the measures~\eqref{m:measure}, writing events for their indicators. By independence and~\eqref{m:mass},
\begin{equation}\label{x:measure}
 \mathfrak m(F)=\sum_{o\in\mathcal O,\,\bar o\in\bar{\mathcal O}}
       \E[\Lambda_o\bar\Lambda_{\bar o} F(o,\bar o,\text{samples})]\,,\qquad
 \mathfrak m(1)\le C_\epsilon n^\epsilon\quad(\epsilon>0)\,.
\end{equation}
For a \emph{fixed} pair of sites we use two operations.
\begin{enumerate}
\item The \emph{swap}~$\sigma_r$ interchanges all edge data in~$\mathcal C_r$ of~\eqref{y:regions}, using the same identification as in Section~\ref{y:sec}. This fixed permutation preserves the law and is its own inverse. It permutes the four assignments~$(k,k')$ by interchanging their second indices.
\item The \emph{change}~$\Xi_r$ of Proposition~\ref{y:main} acts on the four intervals~\eqref{y:four} in~$|y|<D-1$ and leaves the holes~$\mathcal H_r$ intact. It uses independent fresh randomness, and for every event~$B$ in the two samples,
\begin{equation}\label{x:density}
 \PP(\Xi_r\in B)\le C_\Xi\PP(B)
\end{equation}
under product law, writing~$\Xi_r$ also for the output. By simple function approximation, for any nonnegative measurable~$f$ of the two samples,
\begin{equation}\label{x:function}
 \E[f(\Xi_r)]\le C_\Xi\E[f]\,.
\end{equation}
The left side averages also over the fresh randomness. These bounds hold for each fixed site pair, with the change depending on that pair and~$r$.
\end{enumerate}
The swap cancels terms in~\eqref{i:exchange}. The change lets us count how often a swap is possible. We will swap at the first successful radius in decreasing order. For this to be an involution the swap must preserve every earlier failure.

\subsection{Interval tests invariant under swaps}

Extend by independent layers as in Section~\ref{l:sec}, identifying the intervals~$I$ of~\eqref{l:shell}. For~$E(I,r)$ require in both samples after \emph{any subset} of the swaps~$\sigma_l$ with~$l\in\mathcal D$, $l\le r$,
\begin{equation}\label{x:test}
 Z_I\le Z\chi(h_I,r)^\lambda\,.
\end{equation}
Include the empty subset. On the layer immediately following the central cut impose~\eqref{x:test} also after~\eqref{i:fill} for every cutoff in the cell, in each arrangement of the ordinary and auxiliary fields. This is the entire fixed list of modifications in Definition~\ref{i:options}. We test it without using labels, prices or the walks selected by either optimization. Write
\begin{equation}\label{x:split}
 E_r=\bigcap_I E(I,r)=A_r\cap B_r\,,
\end{equation}
where~$A_r$ uses the intervals in~$|u|\le h$ and~$B_r$ the others. The boundaries~$\pm h$ are division points for large~$n$. The test~$A_r$ uses all heights of these layers, including exterior heights at the same times. The swaps commute, since on each corresponding pair of coordinates they act by the same transposition or by the identity. Composing with any one of them permutes the subsets tested in~$A_r$. In particular~$A_r$ is invariant under every indicated swap.

\begin{lemma}\label{x:freq}
For every~$\delta_1,D'>0$ there is~$Z$ such that with probability at least~$1-C n^{-D'}$ every pair of sites passes~$E_r$ on at least a fraction~$1-\delta_1$ of~$\mathcal D$. The choice of~$Z$ is independent of the fixed transverse bound~$D$.
\end{lemma}

\begin{proof}
Fix the sites and~$I,r$. An interval at time distances~$[h_I,2h_I]$ from the central cut can only be affected by swaps at radii at least~$h_I$. For the two initial intervals at distances~$[0,L]$ the same assertion follows from~$h_I=L$ and the minimum radius. When~$r\ge h_I$ there are at most~$1+\lfloor\log_2(r/h_I)\rfloor$ dyadic radii between~$h_I$ and~$r$. Taking all subsets therefore gives at most~$2r/h_I$ arrangements on~$I$. For~$r<h_I$ there is just one. Each arrangement is a fixed permutation of coordinates and has product law. Omitting modifications put
\begin{equation}\label{x:U}
 U_I=\sup_{r\in\mathcal D}\chi(h_I,r)^{-\lambda/2}
      \max_{\text{arrangements for }r,\ \text{both samples}} Z_I\,.
\end{equation}
Summing the bounds~$C(1+r/h_I)\exp(-c z^\omega \chi(h_I,r)^{\lambda\omega/2})$ from Lemma~\ref{l:one} over dyadic radii gives a uniform stretched exponential tail. The~$U_I$ are independent and a failure requires~$U_I>Z\chi(h_I,r)^{\lambda/2}$. Repeat the proof of Lemma~\ref{l:freq} with exponent~$\lambda/2$ and sum over site pairs.

For~$h_I=L$ the threshold in~\eqref{x:test} is at least~$n^{\lambda(1/20-h_0/4)}$. The polynomially many modifications in all arrangements have product marginals, so Lemma~\ref{l:one} excludes their failures with overwhelming probability.
\end{proof}

\subsection{The success test}

Let~$\mathcal F_r$ be the sigma field outside the two holes~$\mathcal H_r$, including exterior heights at the same times. Let~$J_r$ require the following conditions, declaring failure if any of the four assignments lacks the attainment or uniqueness required in Proposition~\ref{i:equal}.
\begin{enumerate}
\item All four assignments~$(k,k')$ are confined.
\item The exterior arrays match for the two assignments with each fixed second index~$k'$.
\item At each fixed first index~$k$, the values of~$\Delta$ for the two choices of~$k'$ differ by at most~$4 Q_r$.
\end{enumerate}
All four assignments are fixed coordinate maps. Confinement fails if some finite walk in a specified option has the required cost but misses a window or leaves the region. This is a countable union. The arrays are measurable by Lemma~\ref{i:choicewalk}. Subtracting their values at one fixed site in each window reduces the matching test to finitely many equalities. Thus~$J_r$ is measurable.

For the decision use
\begin{equation}\label{x:G}
 G_r^0=\left\{\PP(A_r\cap J_r^c\mid\mathcal F_r)=0\right\}\,,
 \qquad G_r=A_r\cap G_r^0\,.
\end{equation}
More explicitly, split a realization into exterior~$x$ and interior~$z$ and write~$\rho_r$ for the joint product law of all weights in the two holes, including auxiliary and secondary weights. Then
\begin{equation}\label{x:integral}
 g_r(x)=\int\one_{A_r}(x,z)\one_{J_r^c}(x,z)\,\rho_r(\diff z)\,,
 \qquad G_r^0=\{g_r=0\}\,.
\end{equation}
This is the version~\eqref{o:integral}. It tests only the exterior. In particular~$\PP(G_r\cap J_r^c)=\E[\one_{\{g_r=0\}}g_r]=0$. The separate requirement~$A_r$ in~$G_r$ tests the actual filling.

\begin{lemma}\label{x:decision}
Up to null sets,~$G_r$ is invariant under~$\sigma_r$ and also under~$\sigma_l$ for~$l\in\mathcal D$ and~$l\le h r$. On~$G_r$, applying~$\sigma_r$ interchanges the two vectors in~\eqref{y:vector}, preserves their product weight and changes~$\Delta$ of the first sample by at most~$4 Q_r$.
\end{lemma}

\begin{proof}
The swap~$\sigma_r$ permutes the second indices in the four assignments. Hence it preserves~$J_r$ as well as~$A_r$. It acts separately on the exterior and interior coordinates in~\eqref{x:integral}, and its interior permutation preserves~$\rho_r$. Changing variables there gives~$g_r(\sigma_r x)=g_r(x)$, writing~$\sigma_r x$ for the swapped exterior. For~$l\le hr$ the entire region~$\mathcal C_l$ lies inside~$\mathcal H_r$, since~$W_l\le W_r$. Thus~$\sigma_l$ leaves~$x$ fixed and preserves~$A_r$ by the subset test. This proves both invariances.

On~$J_r$ the assignments~$(1,1)$ and~$(2,1)$ have the same hole and matching exterior arrays. So do~$(2,2)$ and~$(1,2)$. Proposition~\ref{i:equal} identifies their respective vectors, as explained at~\eqref{y:vector}. The actual swap sends the original pair~$(1,1),(2,2)$ to~$(1,2),(2,1)$. This exchanges the two vectors, and item~3 controls the change of~$\Delta$.
\end{proof}

\begin{lemma}[First successful radius]\label{x:first}
Fix a pair of sites and a list~$r_1>\cdots>r_J$ with~$r_{i+1}\le h r_i$. Write~$j_*$ for the first~$j$ with~$G_{r_j}$, or~$J+1$ if none. The map
\begin{equation}\label{x:phi}
 \Phi(\omega)=
 \begin{cases}
  \sigma_{r_{j_*}}(\omega)&j_*\le J\,,\\
  \omega&j_*=J+1
 \end{cases}
\end{equation}
on the pair of samples preserves the product law. Almost surely~$j_*\circ\Phi=j_*$ and~$\Phi^2$ is the identity. On success it exchanges the two vectors in~\eqref{y:vector} and changes the first~$\Delta$ by at most~$4Q_{r_{j_*}}$.
\end{lemma}

\begin{proof}
For~$j\le J$ the event of first success at~$j$ is
\begin{equation*}
 \mathcal S_j=G_{r_j}\cap\bigcap_{i<j}G_{r_i}^c\,.
\end{equation*}
The fixed swap~$\sigma_{r_j}$ preserves the first factor by Lemma~\ref{x:decision}. It preserves each earlier failure by the other invariance in that lemma, since~$r_j\le h r_i$. Hence it maps~$\mathcal S_j$ to itself up to null sets. The list is finite, so the exceptional sets and their images under the fixed swaps can all be discarded. On~$\mathcal S_j$ the second application of~$\Phi$ then uses the very same swap. On~$\mathcal S_{J+1}=\{j_*=J+1\}$ neither application changes anything.

For any measurable~$B$ the fixed permutations give
\begin{align*}
 \PP(\Phi^{-1}B)
 &=\PP(\mathcal S_{J+1}\cap B)
       +\sum_{j=1}^J\PP(\mathcal S_j\cap\sigma_{r_j}^{-1}B)\\
 &=\PP(\mathcal S_{J+1}\cap B)
       +\sum_{j=1}^J\PP(\mathcal S_j\cap B)=\PP(B)\,.
\end{align*}
The statements on success follow on each piece from Lemma~\ref{x:decision}.
\end{proof}

It remains to show that a suitable list makes the mass of~$\mathcal S_{J+1}$ small. This is where we use the changes~$\Xi_r$.

\subsection{Which decisions can the change affect?}

Choose~$\delta_*=1/200$ and~$D'$ so large by~\eqref{i:det} that a simultaneous exception of probability~$C n^{-D'}$ has measure at most~$C n^{-2}$. Take~$Z$ by Lemma~\ref{x:freq} for fraction~$\delta_*$, then~$D_0,D$ by Proposition~\ref{y:main}. Use Proposition~\ref{m:good} with~$R_0=4$, range~$D_0$, $\eta_0=1/16$ to obtain~$\xi$ for test (a). Choose~$w_0$, then use the proposition again at~$\eta_0=w_0/10$ for~$\xi'$ in (b). Take~$h$ small as in Proposition~\ref{y:main}, requiring also that~\eqref{m:window} including optional errors be strictly below~$w_0$. We choose the test error~$\eta$ in the proof of Proposition~\ref{x:typical} below. This fixes the law of~$\Xi_r$, the lower bound~$p_*$ in~\eqref{y:prob} and the density bound~$C_\Xi$. Only then do we choose a second error~$\eta_1$ and the spacing~$B$.

For a positive integer~$B$ satisfying~$2^{1-B}\le h$ and for~$r\in\mathcal D$ put
\begin{equation}\label{x:guard}
 P_r=\bigcap_{\substack{s\in\mathcal D\\s\ge 2^B r}}
       \ \bigcap_{I\text{ in }\eqref{y:four}\text{ at }r} E(I,s)\,.
\end{equation}
The four intervals belong to~\eqref{l:shell}. Thus~$P_r$ checks precisely the parts of earlier inner tests affected by~$\Xi_r$.

\begin{lemma}\label{x:protect}
Given~$\eta_1>0$ take~$B$ sufficiently large. For fixed sites and~$r$, with probability at least~$1-\eta_1$ both tests pass,
\begin{equation}\label{x:safe}
 P_r\,,\qquad \PP_\Xi(P_r\text{ fails after }\Xi_r)\le p_*/2\,.
\end{equation}
Here~$\PP_\Xi$ averages over fresh randomness given the input. Both tests use only the four intervals.
\end{lemma}

\begin{proof}
Since~$h_I=r/2$ or~$r$, failure of~$P_r$ requires~$U_I>Z 2^{B\lambda/2}$ on one of the four intervals. This probability tends uniformly to zero. By~\eqref{x:density} the mean failure probability after the change is at most~$C_\Xi\PP(P_r^c)$. Use Markov's inequality.
\end{proof}

Let~$K_r$ require that after~$\Xi_r$ both~$G_r^0$ and~$P_r$ hold and each sample's exterior arrays match its original ones. Since~$\Xi_r$ and the arrays use no data in the holes, $\PP_\Xi(K_r)$ is~$\mathcal F_r$-measurable. Set
\begin{equation}\label{x:op}
 L_r=A_r\cap B_r\cap P_r\cap\{\PP_\Xi(K_r)\ge p_*/2\}\,.
\end{equation}
Only~$A_r$ uses interior data. The approaching walks will show that~$L_r$ holds often.

\subsection{How often the change is available}

\begin{proposition}\label{x:typical}
With the choices just made there is a set~$\mathcal U$ of sample and site pairs such that~$\mathfrak m(\mathcal U^c)\le C n^{-c_1}$ for some~$c_1>0$. On~$\mathcal U$ both original samples are confined at every radius where~$E_r$ passes, and
\begin{equation}\label{x:many}
 \#\{r\in\mathcal D:L_r\text{ holds}\}\ge0.9|\mathcal D|\,.
\end{equation}
\end{proposition}

\begin{proof}
Restrict to positive weight. By the two applications of Proposition~\ref{m:good}, require approaching walks and tests (a),(b) of Section~\ref{y:sec} with combined exceptional fraction at most~$\delta_*$, and~\eqref{m:close} for all options. Their discarded mass is bounded by a negative power by independence and~\eqref{m:mass} at sufficiently small exponent. Impose also the simultaneous estimates preceding Proposition~\ref{y:main}. At \emph{every} radius with~$E_r$,~\eqref{m:window} and the choice of~$h$ now give confinement even if the intersection test fails.

Require~$E_r$ except on a fraction~$\delta_*$ by Lemma~\ref{x:freq}. We explain the probability bounds for the two remaining groups of tests. For fixed sites the tests of Proposition~\ref{y:main} at~$r$ use just the layers at time distances~$[r/2,2r]$ on either side of the central cut, in the two samples. At~$4r$ the corresponding range is~$[2r,8r]$. Only the cut is shared, with no ordinary edges in common. Thus within either parity of dyadic indices these tests are independent. If more than a fraction~$\delta_*$ fail, one parity has at least~$\delta_*|\mathcal D|/2$ failures. Summing over subsets bounds the probability by
\begin{equation*}
 2\cdot 2^{|\mathcal D|}\eta^{\delta_*|\mathcal D|/2}\,.
\end{equation*}
Since~$|\mathcal D|\ge c\log n$, choose~$\eta$ small enough to sum over all pairs with exponent~$D'$. With~$p_*,C_\Xi$ now fixed, choose~$\eta_1$ small enough for the same sum and then~$B$ by Lemma~\ref{x:protect}. The second group~\eqref{x:safe} has the same independence by that lemma. Its conditional probability test integrates out the fresh randomness and uses only the four intervals at~$r$.

At a remaining radius the empty subset and~$\{r\}$ in~$E_r$ give the interval hypotheses of Proposition~\ref{y:main} for all four assignments. Use its measurable event of section probability at least~$p_*$. The exterior arrays then match as required by~$K_r$. Let~$x'$ be the new exterior. For each interior~$z$ with~$A_r(x',z)$ the same two subsets of swaps give the interval tests in the central layers. Thus~$z$ is an admissible completion.

For almost every original input and almost every choice of the change, at~$x'$ the four assignments have the required minima and uniqueness for~$\rho_r$-almost every completion. Indeed under product law the set of exteriors with a positive integral of the exceptional indicator has probability zero by~\eqref{o:integral}. The law of the output exterior is absolutely continuous by~\eqref{x:density}. Integrating first in the randomness of the change gives the assertion for almost every original input. We discard these null sets for all the finitely many site pairs and radii.

On the event of Proposition~\ref{y:main} all four assignments are then confined for~$\rho_r$-almost every completion with~$A_r$. Arrays with common second index match the same original arrays, and~\eqref{y:drop} gives the~$4Q_r$ bound. This proves~$J_r$ for almost every completion with~$A_r$, hence~$g_r(x')=0$ in~\eqref{x:integral}. Requiring~$P_r$ as well loses at most~$p_*/2$ by~\eqref{x:safe}. Thus~$L_r$ holds except on a fraction below~$0.1$.
\end{proof}

\begin{lemma}\label{x:preserve}
On~$\mathcal U\cap L_r$, conditionally on the input, the following hold after~$\Xi_r$ with probability at least~$p_*/2$, up to null sets.
\begin{enumerate}
\item $G_r$ holds.
\item Both vectors~\eqref{y:vector} in the original assignments are unchanged.
\item For~$s\in\mathcal D$, $s\ge 2^B r$, the indicators of~$L_s$ and~$G_s$ are unchanged.
\end{enumerate}
\end{lemma}

\begin{proof}
Use~$K_r$. The change leaves~$A_r$ untouched, so~$G_r$ holds and implies~$J_r$ almost surely by~\eqref{x:density}. Thus both original assignments are confined after the change, as they were before it by~$\mathcal U$ and~$E_r$. The holes are unchanged. Use the matching of arrays in~$K_r$ and apply Proposition~\ref{i:equal}.

For~$s\ge2^B r$ the changes lie in~$\mathcal H_s$ since~$2^{1-B}\le h$ and~$W_r\le W_s$ (Figure~\ref{fig:nested}). Thus~$\mathcal F_s$ is untouched. Each affected interval test of~$A_s$ holds before and after the change by~$P_r$. This preserves even a negative decision of~$A_s$, giving item~3 by~\eqref{x:G} and~\eqref{x:op}.
\end{proof}

\begin{figure}[tb]
\centering
\begin{tikzpicture}[x=1.48cm,y=.89cm,font=\small]
 \fill[window!45] (-4,-1.92) rectangle (4,1.92);
 \draw[thin] (-4,-1.92) rectangle (4,1.92);
 \fill[white] (-1,-1.22) rectangle (1,1.22);
 \fill[upperline!16] (-2,-.89) rectangle (-.5,.89);
 \fill[upperline!16] (.5,-.89) rectangle (2,.89);
 \foreach \a in {-1,1}{\draw[upperline,thin] (\a,-.89)--(\a,.89);}
 \foreach \a/\b in {-2/-.5,.5/2}{\draw[upperline,thin] (\a,-.89) rectangle (\b,.89);}
 \draw[lowerline,line width=.95pt] (-1,-1.22) rectangle (1,1.22);
 \fill[guide!45] (-.055,-1.22) rectangle (.055,1.22);
 \draw[thin,guide] (-.055,-1.22) rectangle (.055,1.22);
 \foreach \a/\n in {-2/{-2r},-1/{-r},-.5/{-\tfrac r2},.5/{\tfrac r2},1/{r},2/{2r}}{
   \draw[trace] (\a,-1.26)--(\a,-1.91);
   \node[below] at (\a,-1.96) {$\n$};}
 \node[below] at (0,-1.96) {$0$};
 \node[below] at (-4,-1.96) {$-h\,s$};
 \node[below] at (4,-1.96) {$h\,s$};
 \node at (0,1.57) {swap in $\mathcal C_r$};
 \draw[flow,lowerline] (.92,1.55)--(.92,1.25);
 \node at (-3.19,1.42) {$\mathcal H_s$};
 \node[left,upperline] at (-2.32,0) {change $\Xi_r$};
 \draw[flow,upperline] (-2.26,0)--(-1.9,0);
 \node[right,upperline] at (2.32,0) {change $\Xi_r$};
 \draw[flow,upperline] (2.26,0)--(1.9,0);
 \node[below] at (0,-1.24) {$\mathcal H_r$};
\end{tikzpicture}
\caption{Two radii, enlarged near the center. The swap interchanges the whole rectangle~$\mathcal C_r$. The change acts only in the four shaded portions, outside~$\mathcal H_r$ and inside~$\mathcal H_s$. For an earlier decision at~$s$ all exterior data remain intact and~$P_r$ covers the four affected interval tests.}\label{fig:nested}
\end{figure}

\subsection{Counting before the first success}

Fix a list~$r_1>\cdots>r_J$ from~$\mathcal D$ with consecutive ratios at least~$2^B$. Since~$2^{-B}\le h$, Lemma~\ref{x:first} applies with first success index~$j_*$. Put~$a_j=\sum_{i<j}\one_{L_{r_i}}$, so~$a_{j_*}$ counts available changes strictly before the first success.

\begin{lemma}\label{x:exp}
There exists~$\varrho>1$ such that uniformly over the list
\begin{equation}\label{x:moment}
 \mathfrak m(\varrho^{a_{j_*}})\le 2\mathfrak m(1)+C n^{-c_1/2}\,,
\end{equation}
where~$c_1$ is from Proposition~\ref{x:typical}.
\end{lemma}

\begin{proof}
For each~$j$ the changes in Lemma~\ref{x:preserve} give
\begin{equation}\label{x:charge}
 \mathfrak m\big(\one_{\mathcal U}\one_{\{j_*>j\}}\one_{L_{r_j}} \varrho^{a_j}\big)
 \le (2C_\Xi/p_*)\,\mathfrak m\big(\one_{\{j_*=j\}}\varrho^{a_j}\big)\,.
\end{equation}
To see this before summing over sites, fix~$o,\bar o$ and put~$w(o,\bar o)=\Lambda_o\bar\Lambda_{\bar o}$. Use the change~$\Xi_{r_j}$ for this pair only. For the nonnegative function~$f=w(o,\bar o)\one_{\{j_*=j\}}\varrho^{a_j}$, Lemma~\ref{x:preserve} gives at each eligible input, up to null sets,
\begin{equation*}
 \E_\Xi[f(\Xi_{r_j})]\ge
 \frac{p_*}{2} w(o,\bar o)\,\one_{\mathcal U}\one_{\{j_*>j\}}
       \one_{L_{r_j}}\varrho^{a_j}\,.
\end{equation*}
Indeed all earlier failures persist and all the earlier indicators counted by~$a_j$ are unchanged. The two vectors are unchanged as well. Integrate in the input and apply~\eqref{x:function} to bound the left side by~$C_\Xi\E[f]$. Only now sum over the pairs of sites, giving~\eqref{x:charge}.

Each available change increases the count by one. Thus
\begin{equation*}
 \sum_{j<j_*}\one_{L_{r_j}}\varrho^{a_j}=\frac{\varrho^{a_{j_*}}-1}{\varrho-1}\,.
\end{equation*}
On the right the events are disjoint, with~$a_j=a_{j_*}$. Summing~\eqref{x:charge} gives
\begin{equation*}
 \mathfrak m(\varrho^{a_{j_*}})\le\mathfrak m(1)+(\varrho-1)(2C_\Xi/p_*)\mathfrak m(\varrho^{a_{j_*}})
                           +\varrho^J\mathfrak m(\mathcal U^c)\,.
\end{equation*}
Choose~$\varrho$ close enough to one that the coefficient on the right is at most~$1/2$ and~$\varrho^{|\mathcal D|}\le n^{c_1/2}$, possible since~$|\mathcal D|\le C\log n$. Use Proposition~\ref{x:typical} and absorb.
\end{proof}

\step{Selecting a list}
Partition decreasing~$\mathcal D$ into blocks of~$2B$ radii, discarding the last incomplete block. Draw one of the first~$B$ entries uniformly and independently in each block, independently of the samples. This ensures the spacing with~$J\ge c_B\log n$. For each pair in~$\mathcal U$ the expected number of failed~$L$ tests is at most~$0.1|\mathcal D|/B\le J/4$. The exponential bound for independent indicators gives, averaging over lists,
\begin{equation*}
 \E_*\big[\mathfrak m(a_{J+1}< J/2)\big]
       \le C n^{-c_1}+ C\exp(-cJ)\mathfrak m(1)\,.
\end{equation*}
On~$\{j_*=J+1,\,a_{J+1}\ge J/2\}$ we have~$a_{j_*}\ge J/2$. Apply Lemma~\ref{x:exp} for each list. We obtain
\begin{equation}\label{x:none}
 \E_*\big[\mathfrak m(j_*=J+1)\big]\le C n^{-c_4}
\end{equation}
for some~$c_4>0$, using~\eqref{x:measure} with exponent sufficiently small compared with~$c_B\log \varrho$ and~$c_B c$.

\subsection{Cancellation}

\begin{proof}[Proof of Theorem~\ref{h:response}]
Fix the sampled list. For each pair of sites set~$Z_{o,\bar o}=X_o\bar Y_{\bar o}-Y_o\bar X_{\bar o}$. Since~$|X_o|\le X_o^{\rm abs}$ and~$Y_o\ge0$,
\begin{equation*}
 |Z_{o,\bar o}|\le X_o^{\rm abs}\bar Y_{\bar o}+Y_o\bar X_{\bar o}^{\rm abs}
       \le\Lambda_o\bar\Lambda_{\bar o}\,.
\end{equation*}
Use the involution~$\Phi$ of Lemma~\ref{x:first} for this pair. It preserves the event~$\{j_*\le J\}$, reverses the sign of~$Z_{o,\bar o}$ there and preserves the product weight. Write~$\Delta'=\Delta\circ\Phi$. Changing variables by~$\Phi$ and averaging the two expressions gives
\begin{align*}
 &\E\big[\one_{\{j_*\le J\}} Z_{o,\bar o}\phi(\Delta/Q)\big]\\
 &\hspace{12mm}
 =\tfrac12\E\big[\one_{\{j_*\le J\}}Z_{o,\bar o}
                 \big(\phi(\Delta/Q)-\phi(\Delta'/Q)\big)\big]\,.
\end{align*}
On success~$|\Delta'-\Delta|\le4 Q_{r_{j_*}}$, and~$Q_r/Q\le C (r/n)^{1/10}\le C n^{-h_0/80}$ by~\eqref{w:growth} and~\eqref{m:radii}. The Lipschitz bound and summation over pairs give
\begin{equation*}
 \left|\sum_{o,\bar o}\E\left[Z_{o,\bar o}\phi(\Delta/Q)\right]\right|
 \le C n^{-h_0/80}\mathfrak m(1)+\mathfrak m(j_*=J+1)\,.
\end{equation*}
The left side does not depend on the sampled list. Averaging the right side and applying~\eqref{x:none} and~\eqref{x:measure} proves~\eqref{i:exchange}. Section~\ref{i:goal} gives~\eqref{R} with coefficient~\eqref{i:coefficient}.
\end{proof}

Section~\ref{j:sec} now gives the curvature bound and the fluctuation estimates. This completes the proof of Theorem~\ref{th:main}.

\clearpage
\markboth{References}{}
\phantomsection


\addcontentsline{toc}{section}{References}
\begin{thebibliography}{99}
\small\raggedright\setlength{\itemsep}{5pt}\setlength{\parsep}{0pt}
\item[]\emph{Where an arXiv version is listed, we use its numbering.}
\bibitem{A93} K.~S.~Alexander, \emph{A note on some rates of convergence in first-passage percolation}, \href{https://doi.org/10.1214/aoap/1177005508}{Ann.\ Appl.\ Probab.\ \textbf{3} (1993), 81--90}.

\bibitem{Ale} K.~S.~Alexander, \emph{Approximation of subadditive functions and convergence rates in limiting-shape results}, \href{https://doi.org/10.1214/aop/1024404277}{Ann.\ Probab.\ \textbf{25} (1997), 30--55}.

\bibitem{Alex} K.~S.~Alexander, \emph{Uniform fluctuation and wandering bounds in first passage percolation}, \href{https://doi.org/10.1214/23-ejp1036}{Electron.\ J.\ Probab. \textbf{29} (2024), 1--86},
\href{https://arxiv.org/abs/2011.07223v2}{arXiv:2011.07223v2}.

\bibitem{AC} K.~S.~Alexander, \emph{Geodesics, bigeodesics, and coalescence in first passage percolation in general dimension}, \href{https://doi.org/10.1214/23-ejp1011}{Electron.\ J.\ Probab. \textbf{28} (2023), 1--83},
\href{https://arxiv.org/abs/2001.08736v2}{arXiv:2001.08736v2}.

\bibitem{AB} S.~Armstrong and A.~Bou-Rabee, \emph{Curvature and variance in lattice first-passage percolation}, \href{https://github.com/nitromannitol/FPP-variance/blob/95ee324efc21343ba0149ef092418dffaf728ace/papers/CurvatureVariance.pdf}{preprint, 31~October 2026, \texttt{nitromannitol/FPP-variance}}.

\bibitem{ABI} S.~Armstrong and A.~Bou-Rabee, \emph{Fluctuation bounds for rotationally invariant first-passage percolation}, \href{https://arxiv.org/abs/2610.42124v1}{arXiv:2610.42124v1} (2026).

\bibitem{ABG} S.~Armstrong and A.~Bou-Rabee, \emph{Geodesics and the limit shape in planar first-passage percolation}, \href{https://github.com/nitromannitol/FPP-Geodesics/blob/9e730be7ed4d18f8fbc5b5d78447c65f77e258cd/papers/simplified/Combined/paper.pdf}{preprint, 28~November 2026, \texttt{nitromannitol/FPP-Geodesics}}.

\bibitem{AGH} R.~Arratia, S.~Garibaldi and A.~W.~Hales, \emph{The van den Berg--Kesten--Reimer operator and inequality for infinite spaces}, \href{https://doi.org/10.3150/16-bej883}{Bernoulli \textbf{24} (2018), 433--448},
\href{https://arxiv.org/abs/1508.05337v3}{arXiv:1508.05337v3}.

\bibitem{AD} A.~Auffinger and M.~Damron, \emph{A simplified proof of the relation between scaling exponents in first-passage percolation}, \href{https://doi.org/10.1214/13-aop854}{Ann.\ Probab. \textbf{42} (2014), 1197--1211},
\href{https://arxiv.org/abs/1109.0523v2}{arXiv:1109.0523v2}.

\bibitem{ADHm} A.~Auffinger, M.~Damron and J.~Hanson, \emph{Rate of convergence of the mean for sub-additive ergodic sequences}, \href{https://doi.org/10.1016/j.aim.2015.07.028}{Adv.\ Math. \textbf{285} (2015), 138--181},
\href{https://arxiv.org/abs/1408.4444v2}{arXiv:1408.4444v2}.

\bibitem{ADH} A.~Auffinger, M.~Damron and J.~Hanson, \emph{50 years of first-passage percolation}, University Lecture Series \textbf{68}, Amer.\ Math.\ Soc., 2017, \href{https://arxiv.org/abs/1511.03262v2}{arXiv:1511.03262v2}.

\bibitem{BSS3} R.~Basu, S.~Sarkar and A.~Sly, \emph{Coalescence of geodesics in exactly solvable models of last passage percolation}, \href{https://doi.org/10.1063/1.5093799}{J.\ Math.\ Phys. \textbf{60} (2019), 093301},
\href{https://arxiv.org/abs/1704.05219v3}{arXiv:1704.05219v3}.

\bibitem{BSS} R.~Basu, V.~Sidoravicius and A.~Sly, \emph{Rotationally invariant first passage percolation: Concentration and scaling relations}, \href{https://arxiv.org/abs/2312.14143v1}{arXiv:2312.14143v1} (2023).

\bibitem{BSS2} R.~Basu, V.~Sidoravicius and A.~Sly, \emph{Rotationally invariant first passage percolation: Breaking the~$n/\log n$ variance barrier}, \href{https://arxiv.org/abs/2604.01214v1}{arXiv:2604.01214v1} (2026).

\bibitem{BGHH} R.~Basu, S.~Ganguly, A.~Hammond and M.~Hegde, \emph{Interlacing and scaling exponents for the geodesic watermelon in last passage percolation}, \href{https://doi.org/10.1007/s00220-022-04388-9}{Comm.\ Math.\ Phys.\ \textbf{393} (2022), 1241--1309}.

\bibitem{BC} E.~Bates and S.~Chatterjee, \emph{Fluctuation lower bounds in planar random growth models}, \href{https://doi.org/10.1214/19-aihp1043}{Ann.\ Inst.\ H.\ Poincar\'e Probab.\ Statist. \textbf{56} (2020), 2406--2427},
\href{https://arxiv.org/abs/1810.03656v5}{arXiv:1810.03656v5}.

\bibitem{BR} M.~Bena\"im and R.~Rossignol, \emph{Exponential concentration for first passage percolation through modified Poincar\'e inequalities}, \href{https://doi.org/10.1214/07-AIHP124}{Ann.\ Inst.\ H.~Poincar\'e Probab.\ Statist.\ \textbf{44} (2008), 544--573}.

\bibitem{BKS} I.~Benjamini, G.~Kalai and O.~Schramm, \emph{First passage percolation has sublinear distance variance}, \href{https://doi.org/10.1214/aop/1068646373}{Ann.\ Probab.\ \textbf{31} (2003), 1970--1978}.

\bibitem{Brock} A.~E.~Brockwell, \emph{Universal residuals: A multivariate transformation}, \href{https://doi.org/10.1016/j.spl.2007.02.008}{Statist.\ Probab.\ Lett.\ \textbf{77} (2007), 1473--1478}.

\bibitem{Bur} D.~Burago, \emph{Periodic metrics}, \href{https://doi.org/10.1090/advsov/009/10}{Adv.\ Soviet Math.\ \textbf{9} (1992), 205--210}.

\bibitem{Ch} S.~Chatterjee, \emph{The universal relation between scaling exponents in first-passage percolation}, \href{https://doi.org/10.4007/annals.2013.177.2.7}{Ann.\ of Math. \textbf{177} (2013), 663--697},
\href{https://arxiv.org/abs/1105.4566v3}{arXiv:1105.4566v3}.

\bibitem{Ch2} S.~Chatterjee, \emph{A general method for lower bounds on fluctuations of random variables}, \href{https://doi.org/10.1214/18-aop1304}{Ann.\ Probab. \textbf{47} (2019), 2140--2171},
\href{https://arxiv.org/abs/1706.04290v3}{arXiv:1706.04290v3}.

\bibitem{CD} J.~T.~Cox and R.~Durrett, \emph{Some limit theorems for percolation processes with necessary and sufficient conditions}, \href{https://doi.org/10.1214/aop/1176994364}{Ann.\ Probab.\ \textbf{9} (1981), 583--603}.

\bibitem{DH} M.~Damron and J.~Hanson, \emph{Busemann functions and infinite geodesics in two-dimensional first-passage percolation}, \href{https://doi.org/10.1007/s00220-013-1875-y}{Comm.\ Math.\ Phys. \textbf{325} (2014), 917--963},
\href{https://arxiv.org/abs/1209.3036v1}{arXiv:1209.3036v1}.

\bibitem{DHHX} M.~Damron, J.~Hanson, C.~Houdr\'e and C.~Xu, \emph{Lower bounds for fluctuations in first-passage percolation for general distributions}, \href{https://doi.org/10.1214/19-aihp1004}{Ann.\ Inst.\ H.\ Poincar\'e Probab.\ Statist. \textbf{56} (2020), 1336--1357},
\href{https://arxiv.org/abs/1810.08270v2}{arXiv:1810.08270v2}.

\bibitem{DHS} M.~Damron, J.~Hanson and P.~Sosoe, \emph{Sublinear variance in first-passage percolation for general distributions}, \href{https://doi.org/10.1007/s00440-014-0591-7}{Probab.\ Theory Relat.\ Fields \textbf{163} (2015), 223--258}.

\bibitem{DHSc} M.~Damron, J.~Hanson and P.~Sosoe, \emph{Subdiffusive concentration in first-passage percolation}, \href{https://doi.org/10.1214/ejp.v19-3680}{Electron.\ J.\ Probab. \textbf{19} (2014), 1--27},
\href{https://arxiv.org/abs/1401.0917v2}{arXiv:1401.0917v2}.

\bibitem{DK} M.~Damron and N.~Kubota, \emph{Rate of convergence in first-passage percolation under low moments}, \href{https://doi.org/10.1016/j.spa.2016.04.001}{Stochastic Process.\ Appl. \textbf{126} (2016), 3065--3076},
\href{https://arxiv.org/abs/1406.3105v3}{arXiv:1406.3105v3}.

\bibitem{DEP} B.~Dembin, D.~Elboim and R.~Peled, \emph{Coalescence of geodesics and the BKS midpoint problem in planar first-passage percolation}, \href{https://doi.org/10.1007/s00039-024-00672-z}{Geom.\ Funct.\ Anal. \textbf{34} (2024), 733--797},
\href{https://arxiv.org/abs/2204.02332v5}{arXiv:2204.02332v5}.

\bibitem{Dor} J.~R.~Dorronsoro, \emph{A characterization of potential spaces}, \href{https://doi.org/10.1090/S0002-9939-1985-0796440-3}{Proc.\ Amer.\ Math.\ Soc.\ \textbf{95} (1985), 21--31}.

\bibitem{DL} R.~Durrett and T.~M.~Liggett, \emph{The shape of the limit set in Richardson's growth model}, \href{https://doi.org/10.1214/aop/1176994460}{Ann.\ Probab.\ \textbf{9} (1981), 186--193}.

\bibitem{Elb} D.~Elboim, \emph{Small ball probabilities for the passage time in planar first-passage percolation}, \href{https://doi.org/10.1214/25-ecp699}{Electron.\ Commun.\ Probab. \textbf{30} (2025), 1--6},
\href{https://arxiv.org/abs/2406.10971v2}{arXiv:2406.10971v2}.

\bibitem{GM} O.~Garet and R.~Marchand, \emph{Coexistence in two-type first-passage percolation models}, \href{https://doi.org/10.1214/105051604000000503}{Ann.\ Appl.\ Probab. \textbf{15} (2005), 298--330},
\href{https://arxiv.org/abs/math/0312369v1}{arXiv:math/0312369v1}.

\bibitem{GR} L.~Goldstein and Y.~Rinott, \emph{Functional van den Berg--Kesten--Reimer inequalities and their duals, with applications}, \href{https://arxiv.org/abs/1508.07267v2}{arXiv:1508.07267v2} (2015), revised version of \href{https://doi.org/10.1007/s10959-007-0068-z}{J.\ Theoret.\ Probab.\ \textbf{20} (2007), 275--293}.

\bibitem{Gou} J.-B.~Gou\'er\'e, \emph{Shape of territories in some competing growth models}, \href{https://doi.org/10.1214/105051607000000113}{Ann.\ Appl.\ Probab. \textbf{17} (2007), 1273--1305},
\href{https://arxiv.org/abs/math/0607226v2}{arXiv:math/0607226v2}.

\bibitem{GQ} Y.~Gu and J.~Quastel, \emph{Integration by parts and invariant measure for KPZ}, \href{https://doi.org/10.1090/tran/9542}{Trans.\ Amer.\ Math.\ Soc. \textbf{379} (2026), 1435--1452},
\href{https://arxiv.org/abs/2409.08465v2}{arXiv:2409.08465v2}.

\bibitem{GQX} Y.~Gu, J.~Quastel and T.~Xian, \emph{Height function covariance and point-to-line coalescence in the directed landscape}, \href{https://arxiv.org/abs/2611.33444v1}{arXiv:2611.33444v1} (2026).

\bibitem{HW} J.~M.~Hammersley and D.~J.~A.~Welsh, \emph{First-passage percolation, subadditive processes, stochastic networks, and generalized renewal theory}, \href{https://doi.org/10.1007/978-3-642-49750-6_7}{in Bernoulli 1713, Bayes 1763, Laplace 1813, Springer, 1965, 61--110}.

\bibitem{H} T.~E.~Harris, \emph{A lower bound for the critical probability in a certain percolation process}, \href{https://doi.org/10.1017/S0305004100034241}{Proc.\ Cambridge Philos.\ Soc.\ \textbf{56} (1960), 13--20}.

\bibitem{Has} M.~Hassler, \emph{Lower bounds on non-random fluctuations in planar first passage percolation}, \href{https://arxiv.org/abs/2511.06166v2}{arXiv:2511.06166v2} (2026).

\bibitem{HR} C.~R.~Hobby and J.~R.~Rice, \emph{A moment problem in $L_1$ approximation}, \href{https://doi.org/10.1090/S0002-9939-1965-0178292-5}{Proc.\ Amer.\ Math.\ Soc.\ \textbf{16} (1965), 665--670}.

\bibitem{Hoff} C.~Hoffman, \emph{Geodesics in first passage percolation}, \href{https://doi.org/10.1214/07-aap510}{Ann.\ Appl.\ Probab. \textbf{18} (2008), 1944--1969},
\href{https://arxiv.org/abs/math/0508114v2}{arXiv:math/0508114v2}.

\bibitem{J} A.~Jacquet, \emph{Geodesics cross any pattern in first-passage percolation without any moment assumption and with possibly infinite passage times}, \href{https://doi.org/10.1016/j.spa.2024.104496}{Stochastic Process.\ Appl. \textbf{179} (2025), 104496},
\href{https://arxiv.org/abs/2310.04091v1}{arXiv:2310.04091v1}.

\bibitem{K80} H.~Kesten, \emph{The critical probability of bond percolation on the square lattice equals~$1/2$}, \href{https://doi.org/10.1007/BF01197577}{Comm.\ Math.\ Phys.\ \textbf{74} (1980), 41--59}.

\bibitem{K86} H.~Kesten, \emph{Aspects of first passage percolation}, \href{https://doi.org/10.1007/BFb0074919}{in \'Ecole d'\'Et\'e de Probabilit\'es de Saint-Flour XIV--1984, Lecture Notes in Math.\ \textbf{1180}, Springer, 1986, 125--264}.

\bibitem{K93} H.~Kesten, \emph{On the speed of convergence in first-passage percolation}, \href{https://doi.org/10.1214/aoap/1177005426}{Ann.\ Appl.\ Probab.\ \textbf{3} (1993), 296--338}.

\bibitem{Mar} R.~Marchand, \emph{Strict inequalities for the time constant in first passage percolation}, \href{https://doi.org/10.1214/aoap/1031863179}{Ann.\ Appl.\ Probab.\ \textbf{12} (2002), 1001--1038}.

\bibitem{Nak} S.~Nakajima, \emph{Divergence of non-random fluctuation in first passage percolation}, \href{https://doi.org/10.1214/19-ecp267}{Electron.\ Commun.\ Probab. \textbf{24} (2019), 1--13},
\href{https://arxiv.org/abs/1804.09533v3}{arXiv:1804.09533v3}.

\bibitem{New} C.~M.~Newman, \emph{A surface view of first-passage percolation}, \href{https://doi.org/10.1007/978-3-0348-9078-6_94}{Proc.\ Internat.\ Congress Math.\ (Z\"urich, 1994), Birkh\"auser, 1995, 1017--1023}.

\bibitem{NP} C.~M.~Newman and M.~S.~T.~Piza, \emph{Divergence of shape fluctuations in two dimensions}, \href{https://doi.org/10.1214/aop/1176988171}{Ann.\ Probab.\ \textbf{23} (1995), 977--1005}.

\bibitem{OAI} OpenAI, \emph{Strict convexity and differentiability of the planar exponential first-passage limit shape}, \href{https://github.com/openai/math/blob/1581d4cbdd69a0faf34b2089614fe2a814316a6a/preprints/Strict-convexity-and-differentiability-of-the-planar-exponential-first-passage-limit-shape-September-24-2026/main.pdf}{preprint, 24~September 2026, \texttt{openai/math}}.

\bibitem{Orp} T.~Orponen, \emph{An integralgeometric approach to Dorronsoro estimates}, \href{https://doi.org/10.1093/imrn/rnz317}{Int.\ Math.\ Res.\ Not. 2021, no.~22, 17170--17200},
\href{https://arxiv.org/abs/1811.01702v2}{arXiv:1811.01702v2}.

\bibitem{PP} R.~Pemantle and Y.~Peres, \emph{Planar first-passage percolation times are not tight}, in Probability and Phase Transition, NATO ASI Ser.\ C \textbf{420}, Kluwer, 1994, 261--264, \href{https://arxiv.org/abs/math/0404050v1}{arXiv:math/0404050v1}.

\bibitem{Pim} L.~P.~R.~Pimentel, \emph{On the location of the maximum of a continuous stochastic process}, \href{https://doi.org/10.1239/jap/1395771420}{J.\ Appl.\ Probab. \textbf{51} (2014), 152--161},
\href{https://arxiv.org/abs/1207.4469v3}{arXiv:1207.4469v3}.

\bibitem{RSZZ} F.~Rassoul-Agha, X.~Shen, R.~Zhang and G.~Zheng, \emph{Coalescence and fluctuations of O'Connell--Yor polymers via the free-energy correlation profile}, \href{https://arxiv.org/abs/2609.02064v1}{arXiv:2609.02064v1} (2026).

\bibitem{Rich} D.~Richardson, \emph{Random growth in a tessellation}, \href{https://doi.org/10.1017/S0305004100077288}{Proc.\ Cambridge Philos.\ Soc.\ \textbf{74} (1973), 515--528}.

\bibitem{Ros} M.~Rosenblatt, \emph{Remarks on a multivariate transformation}, \href{https://doi.org/10.1214/aoms/1177729394}{Ann.\ Math.\ Statist.\ \textbf{23} (1952), 470--472}.

\bibitem{Tal} M.~Talagrand, \emph{Concentration of measure and isoperimetric inequalities in product spaces}, \href{https://doi.org/10.1007/BF02699376}{Publ.\ Math.\ Inst.\ Hautes \'Etudes Sci.\ \textbf{81} (1995), 73--205}.

\bibitem{Tes} R.~Tessera, \emph{Speed of convergence in first passage percolation and geodesicity of the average distance}, \href{https://doi.org/10.1214/16-aihp810}{Ann.\ Inst.\ H.\ Poincar\'e Probab.\ Statist. \textbf{54} (2018), 569--586},
\href{https://arxiv.org/abs/1410.1701v3}{arXiv:1410.1701v3}.

\bibitem{G} \emph{Two sources and the fluctuation scale in planar first-passage percolation}. Companion manuscript, version~5, 29~pp. PDF SHA-256 digest\par
{\ttfamily\footnotesize acd2280d67d15ca938f56c5b957f669808d32d355d33f54483c61d7255ca1dcf}

\bibitem{BK} J.~van den Berg and H.~Kesten, \emph{Inequalities with applications to percolation and reliability}, \href{https://doi.org/10.2307/3213860}{J.\ Appl.\ Probab.\ \textbf{22} (1985), 556--569}.

\bibitem{BK93} J.~van den Berg and H.~Kesten, \emph{Inequalities for the time constant in first-passage percolation}, \href{https://doi.org/10.1214/aoap/1177005507}{Ann.\ Appl.\ Probab.\ \textbf{3} (1993), 56--80}.

\bibitem{Ver} J.~Verges, \emph{Large deviation principle at speed~$n$ for the random metric in first-passage percolation}, \href{https://arxiv.org/abs/2412.03320v1}{arXiv:2412.03320v1} (2024).

\bibitem{WA} J.~Wehr and M.~Aizenman, \emph{Fluctuations of extensive functions of quenched random couplings}, \href{https://doi.org/10.1007/BF01314921}{J.\ Stat.\ Phys.\ \textbf{60} (1990), 287--306}.

\bibitem{RZ} R.~Zhang, \emph{Coalescence and the two-point covariance in the directed landscape}, \href{https://arxiv.org/abs/2611.30085v1}{arXiv:2611.30085v1} (2026).

\bibitem{zhang} Y.~Zhang, \emph{Shape fluctuations are different in different directions}, Ann.\ Probab.\ \textbf{36} (2008), 331--362, \href{https://arxiv.org/abs/math/0512537v3}{arXiv:math/0512537v3}.
\end{thebibliography}
\end{document}